\documentclass[11pt,reqno]{amsart}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{\Large}{}{\ClassError{main}{title patch failed}{}}
\patchcmd{\maketitle}{\uppercasenonmath\shorttitle}{}{}{\ClassError{main}{running title patch failed}{}}
\makeatother
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{enumitem}
\usepackage{pdflscape}
\usepackage{tikz}
\usepackage{graphicx}
\usetikzlibrary{calc}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\contr}{\operatorname{contr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\MW}{\mathrm{MW}}
\newcommand{\sol}[6]{(#1,#2,#3\,|\,#4,#5,#6)}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Fr}{\operatorname{Frob}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Km}{\operatorname{Km}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Sch}{S}
\newcommand{\appleturl}{https://affinemess.com/brudno-sextic-explorer.html}
\newcommand{\applet}{\href{\appleturl}{\nolinkurl{affinemess.com/brudno-sextic-explorer.html}}}
\newcommand{\appletpage}[2]{\href{\appleturl\##1}{#2}}
\newcommand{\apphead}[1]{\par\medskip\noindent\textbf{#1}\par\nobreak\smallskip\noindent\ignorespaces}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Observation}

\numberwithin{equation}{section}
\allowdisplaybreaks
\title[The arithmetic of a sextic]{The arithmetic of a sextic:\\ equal sums of three sixth powers}
\author{Alon Amit}
\address{Los Altos, CA, USA}
\email{alon.amit@gmail.com}
\author{Claude 5.1}
\thanks{Claude 5.1 is a large language model developed by Anthropic; see \S\ref{sec:ai} for its role in this paper.}
\date{\today}

\begin{document}

\begin{abstract}
We study the rational points of the sextic fourfold $M_6\colon x^6+y^6+z^6=u^6+v^6+w^6$, almost all of whose known integer solutions lie on the threefold $W=M_6\cap M_2$ cut out by $x^2+y^2+z^2=u^2+v^2+w^2$, and there on two K3 surfaces: Bremner's $V$, a complete intersection of three quadrics with $48$ copies in $W$, and Choudhry's $\Sch$, a $(1,2,3)$ complete intersection with $32$ copies. The paper has five parts. The first is an introduction. The second is a historical summary of the work of Brudno, Brudno--Kaplansky, Bremner, Delorme, Choudhry and Kuwata, organised by the objects it introduced and re-read in the light of later work: Brudno's elliptic family (the curve $480\mathrm f4$) and his quartic polynomial family are a fibre and a section of the same elliptic pencil on $V$, and the fifteen published parametric solutions are ten curves. The third part contains the new results: a new proof, in Bremner's coordinates, of the known fact that his $19$ divisors form a $\Z$-basis of $\NS(V_{\bar\Q})$ (Artebani, Laface and Testa identified this lattice and stated that Bremner's divisors are a basis of it; the Picard number is due to Kuwata), via an explicit Kummer structure $V=\operatorname{Km}(E_1\times E_2)$ with a $3$-isogeny; the Mordell--Weil lattice of the Brudno pencil, a formula for the degree of a section, and a complete enumeration of the smooth rational curves of degree $\le12$ on $V$ ($52$ new ones over $\Q$); the geometry of $W$ ($710$ nodes, defect $95$, class group spanned by its $120$ planes) and of $V$ (transcendental lattice, zeta function); that Choudhry's pencil on $\Sch$ has Mordell--Weil rank $0$, with a first polynomial family on $\Sch$ of degree $7$; a new elliptic fibration $\varphi\colon V\to\PP^1$ of Mordell--Weil rank $2$ over $\Q(t)$, cut out by the pencil of hyperplanes $x+y+Cz=u+v+Cw$---the tangent hyperplanes of $M_2$ along a line of trivial solutions---for which we prove that, when $C=5$ or $7$, all but finitely many of the non-trivial $V$-points of the hyperplane section of $W$ lie on copies of the two fibres over $\pm C$, and that for all but finitely many $C$ the section contains infinitely many $V$-points; the lines and planes of the quadric $M_2$ as a tool for relating points of $W$; and a conjecture that $W(\Q)$ consists of the planes, the copies of $V$ and $\Sch$, finitely many curves and finitely many points. The fourth part is about Bremner's conjecture on the generation of rational curves by finitely many automorphisms: it holds with non-explicit sets (Sterk, Bright--Logan--van Luijk, Looijenga) and, with explicit sets, through degree $21$, together with a precise account of why the natural cone certificate fails. The fifth part contains the numerical data: a complete census of the $1003$ primitive solutions with terms $\le10^5$, of which $81$ lie on $W$ but on no copy of $V$ or $\Sch$, eleven of them on the surface $Y_7=W\cap\{x+y+7z=u+v+7w\}$, where about three would be expected; and dedicated searches of $Y_7$ to height $10^6$ and of $Y_5,Y_9,Y_{15}$ to $3\cdot10^5$, in which the only new points are seven $V$-points on fibres of $\varphi$, exactly those predicted by their Mordell--Weil groups, and no new unexplained point appears. The paper also contains results found by a second language model, ChatGPT, and its agent Dot in an independent study of an earlier draft, credited in place and rechecked here unless said otherwise: a smooth rational curve of degree $50$ through the one small solution on $V$ that lay on no known curve; the full N\'eron--Severi lattice of $\Sch$, a polynomial family of degree $6$ on it, which is the least possible degree, and a third genus-one pencil whose Jacobian has rank one, from which we derive rational curves of degree $9k^2+1$ for every $k$ and explicit families of degree $10$ and $37$; the density of the rational points of $\Sch$ in its real points; and that the residual surfaces of the hyperplane pencil are of general type. With these, $56$ of the $131$ census solutions on $\Sch$ lie on explicit rational curves.
\end{abstract}

\maketitle
\tableofcontents

\part{Introduction}\label{part:intro}
\section{Introduction}\label{sec:intro}

We study the Diophantine equation
\begin{equation}\label{eq:sextic}
x^6+y^6+z^6=u^6+v^6+w^6 ,
\end{equation}
whose first non-trivial solution $3^6+19^6+22^6=10^6+15^6+23^6$ was found by Subba Rao in 1934 \cite{SubbaRao1934}. Lander, Parkin and Selfridge \cite{LPS1967} listed the ten primitive solutions with common sum below $2.5\cdot10^{14}$ and noticed that all but one of them also satisfy
\begin{equation}\label{eq:k2}
x^2+y^2+z^2=u^2+v^2+w^2 .
\end{equation}
Simcha Brudno then wrote three short papers on \eqref{eq:sextic} (after an earlier numerical note \cite{Brudno1969}, which we do not use): in 1970 \cite{Brudno1970} he produced infinitely many solutions from a trigonometric identity, which led him to the genus-one quartic $C\colon z^2=x^4+38x^2y^2+y^4$ and to the nineteenth-century recursions of Lebesgue and Desboves on it; with Kaplansky \cite{BK1974} he reduced the system \eqref{eq:sextic}, \eqref{eq:k2}, $v=y-z$, $w=y+z$ to the rational points of a cubic curve $E_1$ of rank one, and recorded Tate's remark that the obvious point $P$ generates $E_1(\Q)$ modulo torsion; and in 1976 \cite{Brudno1976} he exhibited, without any indication of how it was found, the two-parameter polynomial solution of degree four
{\small
\begin{equation}\label{eq:brudno-quartic}
\begin{aligned}
x &= 2m^4 + 4m^3n - 5m^2n^2 - 12mn^3 - 9n^4, &\quad u &= m^4 - 3m^3n - 14m^2n^2 - 15mn^3 - 9n^4,\\
y &= 3m^4 + 9m^3n + 18m^2n^2 + 21mn^3 + 9n^4, &\quad v &= 3m^4 + 8m^3n + 9m^2n^2,\\
z &= -m^4 - 10m^3n - 17m^2n^2 - 12mn^3, &\quad w &= 2m^4 + 12m^3n + 19m^2n^2 + 18mn^3 + 9n^4,
\end{aligned}
\end{equation}}
which satisfies \eqref{eq:sextic}, \eqref{eq:k2} and the linear relation $3x+y+z=3u+v+w$ identically.

The question that started this paper is: where does \eqref{eq:brudno-quartic} come from? The answer is in Bremner's 1981 paper \cite{Bremner1981}, although Bremner never says so. Bremner observed that the known solutions of \eqref{eq:sextic}, \eqref{eq:k2}, after permuting and changing signs of the unknowns, satisfy the three quadratic equations
\begin{equation}\label{eq:V}
V\colon\quad Q(x,u)=Q(w,z),\quad Q(y,v)=Q(u,x),\quad Q(z,w)=Q(v,y),\qquad Q(s,t)=s^2+st-t^2,
\end{equation}
which define a K3 surface $V\subset\PP^5$; cubing the three equations and adding gives \eqref{eq:sextic}, adding them gives \eqref{eq:k2}. On $V$ the Brudno--Kaplansky substitution becomes an elliptic pencil $E\to\PP^1_\lambda$ (the \emph{Brudno pencil}), $E_1$ being its fibre at $\lambda=\infty$, and Brudno's quartic is the unique curve of degree four on $V$ of arithmetic genus zero over $\Q$ up to the symmetries of $V$ (Bremner's Theorem 4.4); Bremner even writes it down (p.~574) as the image of a line under a fibrewise involution of the Brudno pencil. In one sentence: Brudno's 1970/1974 family is a fibre of the Brudno pencil, his 1976 family is a section of it, and the two are therefore the same object seen twice.

\subsection{The shape of the answer}
Answering that question led to a general one: what do the rational points of the threefold
\[
W=M_6\cap M_2,\qquad M_6\colon\ \textstyle\sum x^6=\sum u^6,\quad M_2\colon\ \sum x^2=\sum u^2,
\]
look like? $W$ is a threefold of general type, so one expects its rational points to lie on finitely many surfaces and curves. The surfaces are known: the $120$ planes of trivial solutions, the $48$ symmetric copies of Bremner's $V$, and the $32$ copies of a second K3 surface $\Sch$, found by Choudhry \cite{Choudhry2000}, which is cut out of $W$ by $x+y+z=u+v+w$. On the two K3 surfaces the rational points are Zariski dense and well understood: on $V$ they lie on infinitely many rational curves and on fibres of positive rank of several elliptic pencils; on $\Sch$ they lie on fibres of positive rank of a pencil whose generic rank is zero, and on a first polynomial family of degree $7$. What remains is the set of points of $W$ on none of these $200$ surfaces, which we call \emph{unexplained}: there are $81$ of them with all terms $\le10^5$, among $1003$ primitive solutions of \eqref{eq:sextic} in that range ($65$ off $M_2$, $726$ on copies of $V$, $131$ on copies of $\Sch$). We conjecture that the unexplained points lie on finitely many curves and a finite set (Conjecture~\ref{conj:W}), and we give the evidence: everything of low degree through them has been excluded, and dedicated searches on four surfaces that carry $27$ of the $81$ find no new unexplained point up to height $10^6$, while the seven new $V$-points they find are exactly those predicted by a new elliptic fibration of $V$.

The census can be explored interactively in a companion applet, \applet, which places every solution on the surfaces described above, shows what is proved, computed, conjectured or only heuristic about each of them, and lists the solutions and their incidences; Figure~\ref{fig:applet} is its main view.

\begin{figure}[ht]\centering
\href{\appleturl}{\includegraphics[width=\textwidth]{figures/applet-main-view.png}}
\caption{All $1003$ primitive integer solutions to $x^6+y^6+z^6=u^6+v^6+w^6$ with values $\le10^5$, and how they are distributed across the surfaces. Main view of the interactive applet, \applet.}\label{fig:applet}
\end{figure}

\subsection{Plan of the paper}
The paper has five parts.

\emph{Part~\ref{part:intro}} is this introduction, with the statement on the use of AI (\S\ref{sec:ai}) and the conventions (\S\ref{sec:conventions}).

\emph{Part~\ref{part:hist}} is a historical summary of the work of Brudno, Brudno--Kaplansky, Bremner, Delorme, Choudhry, Kuwata, and Artebani, Laface and Testa, organised by the objects they introduced---the threefold $W$ and its planes, Brudno's families, the surface $V$ with its lines, conics and elliptic pencil, Delorme's model, Choudhry's involution and surface, the Kummer structure---and re-read in the light of later work. Each result is quoted with a reference to the precise statement, and misprints found while checking every formula of the sources are collected in Appendix~\ref{app:misprints}. Three identifications made in this part are new: Brudno's elliptic curve is Cremona's $480\mathrm f4$ and his two recursions are $[2]$ and $[-3]$ on $\Jac(C)=480\mathrm f1$ (Propositions~\ref{prop:480f4}, \ref{prop:isogeny}); Brudno's quartic is the section $g_1+g_3+2T$ of the Brudno pencil and his involution is a linear symmetry of $V$ (Theorem~\ref{thm:quartic}); and the fifteen published parametric solutions are ten curves up to symmetry (Theorem~\ref{thm:known}). Section~\ref{sec:picture} summarises the state of knowledge in a table.

\emph{Part~\ref{part:new}} contains our results; they are new except where an earlier source is named. On $V$:
\begin{enumerate}[label=(\roman*)]
\item a new proof of a known result: Bremner's $19$ divisors form a $\Z$-basis of $\NS(V_{\bar\Q})$ (Theorem~\ref{thm:H}). Artebani, Laface and Testa \cite[Ex.~3.3]{ALT} identified the Picard lattice of $V$ and stated that Bremner's Theorem~3.3 gives a basis of it. What is new here is the proof, which makes the Kummer structure $V=\operatorname{Km}(E_1\times E_2)$, with a cyclic $3$-isogeny $E_1\to E_2$, explicit in Bremner's coordinates, including the action of the Kummer group on $\NS(V)$ (Section~\ref{sec:NS}), together with a second proof of Kuwata's theorem that $\rho(V_{\bar\Q})=19$, which answered a question of Bremner (Corollary~\ref{cor:rho19});
\item the Mordell--Weil lattice of the Brudno pencil over $\Q(\lambda)$: Bremner's three generators generate, and the degree of the curve traced by a section $S$ is $\deg C_S=2\langle S-\gamma/4,S-\gamma/4\rangle$ with $\gamma=-g_1+g_2+g_3$; the complete list of sections of degree $\le12$ contains four curves not in the literature, of degrees $7,10,11,11$ (Section~\ref{sec:sections});
\item a complete enumeration of the smooth rational curves of degree $\le12$ on $V$, over $\Q(i)$ and over $\Q$, by an induction in the N\'eron--Severi lattice; Bremner's Theorems 4.2--4.4 are recovered, $52$ new $\Q$-rational curves of degrees $7$--$12$ appear up to symmetry, with equations and parametrisations, and seven of the eight small solutions on $V$ that lay on no known curve lie on them; the eighth, $\#49$, lies on a smooth rational curve of degree $50$ found by ChatGPT (Sections~\ref{sec:lattice}, \ref{sec:newcurves});
\item the pencil of hyperplanes $x+y+Cz=u+v+Cw$ through two of the planes of $W$, which are the tangent hyperplanes of $M_2$ along the line common to the two planes: some of their intersections with the copies of $V$ contain fibres of a new elliptic fibration $\varphi=|H-\Gamma_4-Q_6|$ of $V$, with explicit Weierstrass model, singular fibres $\mathrm I_4^3\mathrm I_3\mathrm I_2^3\mathrm I_1^3$ and Mordell--Weil group $\Z^2$ over $\Q(t)$. For all but finitely many $C$ the surface $Y_C=W\cap H_C$ therefore contains infinitely many $V$-points (Corollary~\ref{cor:YC-infinite}). For $C=5$ and $C=7$, where all the sections of the copies of $V$ were decomposed, the non-trivial $V$-points of $Y_C$ are, with finitely many exceptions on curves of genus $\ge2$, rational points of copies of two explicit elliptic curves, the fibres over $\pm C$ (Proposition~\ref{prop:types}, Corollary~\ref{cor:Vpoints57}); the exceptions exist, and those found on $Y_7$ are listed in Table~\ref{tab:sporadic}. We do not prove such a statement for every $C$ (Section~\ref{sec:pencil}).
\end{enumerate}
On $W$ and $\Sch$:
\begin{enumerate}[label=(\roman*),resume]
\item the geometry of $W$: its $710$ nodes and defect $95$, and its class group, spanned by the $120$ planes, so that there is no hidden surface class; the N\'eron--Severi and transcendental lattices of $V$ and its zeta function (Section~\ref{sec:geometry});
\item Choudhry's surface $\Sch$: its $42$ lines, Picard numbers $19$ over $\bar\Q$ and $11$ over $\Q$, the fact that Choudhry's elliptic pencil has Mordell--Weil rank $0$ over $\Q(\alpha)$, so that no solution on $\Sch$ comes from a section of it, and a first polynomial family on $\Sch$, of degree $7$; then, building on results of ChatGPT and Dot, the full N\'eron--Severi lattice, a family of degree $6$, which is the least possible degree, a third genus-one pencil with no rational section whose Jacobian has rank one, the resulting rational curves of degree $9k^2+1$ with explicit families of degree $10$ and $37$, the density of the rational points in $\Sch(\R)$, and rational curves through $56$ of the $131$ census solutions on $\Sch$ (Section~\ref{sec:Ch});
\item the secant lines and tangent sections of $M_2$ as a tool for relating points of $W$: the surfaces $Y_C$ are tangent sections of $M_2$ at trivial points, every point of $W$ lies on a hundred and twenty plane quintics of genus $6$, the lines of $M_2$ through two known points, far more numerous than chance allows, never carry a third rational point of $W$ off the planes except in the planes of Choudhry's fibres, and the secant correspondences of $W$ produce new points only on $V$ (Section~\ref{sec:secant});
\item the classification of the $1003$ solutions of height $\le10^5$ and of the points found by the searches on $Y_5,Y_7,Y_9,Y_{15}$, the heuristics, and the conjecture on $W(\Q)$ (Section~\ref{sec:shape}); open problems (Section~\ref{sec:open}).
\end{enumerate}

\emph{Part~\ref{part:bremner}} is about Bremner's conjecture that the rational curves of genus $0$ on $V$ are generated from finitely many by finitely many automorphisms, the degree increasing at each step. It holds, degree clause included, for every K3 surface over every field of characteristic $\ne2$ with non-explicit finite sets, by the theorems of Sterk and Bright--Logan--van Luijk and a Dirichlet-domain argument (Theorem~\ref{thm:Aprime}); for $V$ the explicit statement with the rational lines and conics as base set and the fibrewise involutions of the elliptic pencils of degree $\le8$ as moves holds through degree $21$ (Theorem~\ref{thm:degree21}); the obstruction cone of Bremner's own procedure is computed in full ($7.7$ million extreme rays) and shown not to close, even after adding further pencils, translations and the Kummer group; and the computation of $\operatorname{Aut}(V)$ by Borcherds' method, which would settle the matter, is reported as unfinished.

\emph{Part~\ref{part:data}} contains the numerical data: the census of the $74$ primitive solutions with terms $\le1343$ with their incidences with curves, sections and fibres of jumping rank (Section~\ref{sec:census}); the census of the $1003$ solutions with terms $\le10^5$ (Section~\ref{sec:census5}); and the hyperplane census, the lifted point lists and the searches on the surfaces $Y_C$ (Section~\ref{sec:Ydata}). The appendices contain the misprints, the description of the computations, the tables of solutions, the classes and parametrisations of the curves.

Known results are summarised briefly, with references to the precise statements; all new results are given in full. Every numerical statement below was verified by exact computation (Appendix~\ref{app:comp}); statements that we could not verify, or bibliographic data we could not check, are said to be so where they occur.

\subsection{Statement on the use of AI}\label{sec:ai}

This paper was written by Claude, a large language model developed by Anthropic, in the course of a conversation with the first-named author, Alon Amit, in October and November 2026; the model configured for the conversation was Claude 5.1 (model identifier \texttt{claude-fable-5-1}). Since the reader of a mathematics paper is entitled to know who did what, we describe the division of labour.

The first-named author set the problem and directed the work. He asked where Brudno's two families come from, what the map from the Brudno--Kaplansky curve to integer solutions is, whether the polynomial solutions can be shown to be finite in number, and which elliptic curve explains the second family; he supplied the papers of Brudno, Brudno--Kaplansky, Bremner, Kuwata, Delorme and Choudhry, chose among the approaches that were proposed to him at each stage (in particular to work on $M_6$ only, to lead with a literature search, to enumerate curves through degree $12$, later to compute the non-section curves, the geometry over $\C$ and the status of Bremner's conjecture, to extend the census to height $10^5$, to pursue the pencil $x+y+Cz=u+v+Cw$ and to fund the searches of Section~\ref{sec:pencil} and the attempts at Borcherds' method on his own cloud account), reviewed the intermediate results, and decided what to pursue. He did not write the text or the code.

Claude read the sources, searched the literature, formulated the statements, found the arguments and wrote the proofs, designed and ran the computations (Python/SymPy, PARI/GP, Sage/Singular and C; parts of the longer computations were delegated to parallel instances of the same model, whose results were then re-verified independently by the main instance, as recorded in Appendix~\ref{app:comp}), and wrote the paper, the accompanying Sage notebook and the interactive applet (\applet). The pronoun ``we'' in the text refers to the two authors.

What this means for the reader. Every numerical and algebraic statement was checked by exact computation, and the checks are described in Appendix~\ref{app:comp}; where a statement is only numerical or heuristic (such as the expectations of \S\ref{sec:heur}) this is said in place. The proofs, the summaries of the literature and the choice of what to cite are the model's, and have been reviewed by the first-named author but not refereed by anyone else. Theorem and section numbers quoted from the literature were taken from the sources as the model read them---in a few cases through reviews or summaries rather than the original text, which is noted where it happens---and bibliographic data that could not be verified are noted as such in the references. A language model can misread a source or produce an argument that looks right and is not, and it can do so fluently; the authors have tried to keep such errors out by insisting on exact computation wherever a statement could be computed, but the reader should keep the possibility in mind, especially for the non-computational parts (the heuristics of \S\ref{sec:heur} and Section~\ref{sec:bremner-conj}). Responsibility for the decision to circulate the paper, and for its final form, rests with the first-named author.

\emph{Results of a second model.} In December 2026 the first-named author gave draft v5 of this paper (2 November 2026) to ChatGPT, a language model developed by OpenAI, and asked for an independent study; it returned two reports with programs \cite{GPTstudy}. Further notes by Dot, the agent of ChatGPT, followed: \cite{GPTcert} certifies the geometry of the degree-$6$ curve on $\Sch$ (Proposition~\ref{prop:dec-d6geom}), \cite{GPTmin} proves that $6$ is the least degree on $\Sch$ (Theorem~\ref{thm:dec-min6}), \cite{GPTthird} shows that the third genus-one pencil on $\Sch$ has no rational section and that rational points are dense in $\Sch(\R)$ (Proposition~\ref{prop:dec-third}, Theorem~\ref{thm:dec-realdense}), and \cite{GPTjac} shows that its Jacobian has rank one (Theorem~\ref{thm:dec-jac}). He then asked Claude (now the model \texttt{claude-fable-5-2}) to read them, to verify what could be verified, and to work the results into the paper. They appear in the sections where they belong, and each is credited in place: a statement headed ``ChatGPT'' or ``Dot'' with a citation is theirs. Unless the text says that a statement was not rechecked, the statement, or the certificate that proves it, was checked here by an independent exact computation, described in the proof; statements that we have only read are said to be so, and should be treated as claims until someone checks them. The same study audited draft v5, and the corrections it found (to \S\ref{sec:kummer-group}, \S\ref{sec:sections}, \S\ref{sec:VcapS}, \S\ref{sec:siblings} and \S\ref{sec:shape}) have been made in the text. The programs and data for these checks are in the directory \texttt{computations/dec2026\_review} accompanying the paper.

\emph{Corrections after submission.} A moderator's note on the submitted version (v5.5, December 2026) pointed out that the identification of $\NS(V_{\bar\Q})$ with Bremner's lattice was already in \cite{ALT}, and that the abstract and introduction claimed more about the $V$-points of the surfaces $Y_C$ than Section~\ref{sec:pencil} proves. Both points were right. Claude (the model \texttt{claude-opus-5-6}) checked them against \cite{ALT} and the text and made the corrections. At the same time it corrected the estimate in \S\ref{sec:whypencil} of how surprising the eleven unexplained points of $Y_7$ are, which had been far too strong.

\subsection{Conventions}\label{sec:conventions}
Throughout, $V\subset\PP^5$ is the surface \eqref{eq:V} with coordinates $(x,y,z,u,v,w)$, exactly as on p.~548 of \cite{Bremner1981} (Bremner's $V$; Kuwata's $K_B$; Delorme's system (II); Choudhry's system (2)--(4)). Bremner's lines $\Gamma_1,\dots,\Gamma_{32}$ and conics $Q_1,\dots,Q_{24}$ are those of his Tables 1 and 2 (with the misprint corrections of Appendix~\ref{app:misprints}); $\Gamma_1,\dots,\Gamma_8$ and $Q_1,\dots,Q_{12}$ are the ones defined over $\Q$. $H$ denotes the hyperplane class. The Brudno pencil is Bremner's equation (5),
\begin{equation}\label{eq:pencil}
y=a+(\lambda-1)b,\quad z=(\lambda-1)a-b,\quad v=-(\lambda-1)a-\lambda b,\quad w=\lambda a-(\lambda-1)b,
\end{equation}
under which \eqref{eq:V} reduces to the genus-one quartic $E_\lambda\subset\PP^3_{(x:u:a:b)}$,
\begin{equation}\label{eq:Elambda}
x^2-u^2=(\lambda^2-1)(a^2+b^2),\qquad xu=\lambda a^2-(3\lambda^2-5\lambda+3)ab-\lambda b^2 .
\end{equation}
With Bremner's abbreviations
\[
A=\lambda^2+1,\quad B=\lambda^2-1,\quad P=2\lambda^2-2\lambda+1,\quad Q=\lambda^2-2\lambda+2,\quad U=3\lambda^2-5\lambda+3,
\]
the Weierstrass model is Bremner's $(14')$,
\begin{equation}\label{eq:W}
\mathcal E\colon\quad y^2=x^3-2(5PQ-2B^2)\,x^2+25P^2Q^2\,x\qquad\text{over }\Q(\lambda),
\end{equation}
reached from $E_\lambda$ by the map of Bremner's Appendix I (recalled in \S\ref{sec:zero}). The torsion point
\[
T=(5PQ,\;10BPQ)
\]
has order $4$, and Bremner's three generators of infinite order over $\Q(\lambda)$ (his Remark on p.~556, with the misprint $(P,3B,Q)\to(P,3BP,Q)$ corrected and transported to \eqref{eq:W}) are
\begin{equation}\label{eq:gens}
\begin{gathered}
g_1=(5P^2,\,15BP^2),\qquad g_2=\bigl(5Q(2\lambda-1)^2,\;10Q(\lambda-1)(2\lambda-1)(3\lambda^2-\lambda+1)\bigr),\\
g_3=\bigl(5P(\lambda-2)^2,\;10P(\lambda-1)(\lambda-2)(\lambda^2-\lambda+3)\bigr).
\end{gathered}
\end{equation}
A section is written $S=n_1g_1+n_2g_2+n_3g_3+kT$ and abbreviated $(n_1,n_2,n_3,k)$ or, when only the lattice part matters, $(n_1,n_2,n_3)$. The zero section is the line $\Gamma_5$ (see Remark~\ref{rem:zero}). For a section $S$, $C_S\subset V$ denotes the smooth rational curve it traces in $\PP^5$; its degree is $H\cdot C_S$.

$W=M_6\cap M_2$ denotes the threefold $\sum x_i^6=\sum u_i^6$, $\sum x_i^2=\sum u_i^2$ in $\PP^5$, and $\Sch$ Choudhry's K3 surface, the component of $W\cap\{x+y+z=u+v+w\}$ that is not a plane (Section~\ref{sec:Ch}; the letter $S$ is also used, in Sections~\ref{sec:sections}--\ref{sec:lattice} and~\ref{sec:bremner-conj}, for a section of the Brudno pencil, written $S=n_1g_1+n_2g_2+n_3g_3+kT$, and no confusion should arise); ``$V$-point'', ``$\Sch$-point'' mean a point of $W$ lying on one of the $48$ copies of $V$, resp.\ $32$ copies of $\Sch$, in $W$. The $74$ primitive solutions of \eqref{eq:sextic} with all six terms $\le1343$ are numbered $\#1,\dots,\#74$ by increasing common sum (Appendix~\ref{app:table}); we write a solution as $\sol{a}{b}{c}{x}{y}{z}$, the side containing the larger maximal term first. ``$k=2$'' means that \eqref{eq:k2} holds; ``on $V$'' means that some signed permutation of the six terms lies on $V$. The symmetry group of $V$ is the group of the $96$ signed permutations preserving \eqref{eq:V}, which acts on $\PP^5$ through a group of order $48$ (Bremner's Appendix II); ``up to symmetry'' always refers to this group.

\part{Historical summary}\label{part:hist}
\section{The sextic, the quadric, and the threefold $W$}\label{sec:objects}

This part is a summary of what was known about equation \eqref{eq:sextic} before the present work, organised by the objects that the successive papers brought to light rather than paper by paper, and re-read in the light of later work: at each step we say what was proved at the time, and what it turned out to mean. The objects are, in order of appearance: the sextic fourfold $M_6$ and the quadric $M_2$; their intersection, the threefold $W$, with its planes of trivial solutions; Brudno's two one-parameter families and the elliptic curve behind them; Bremner's K3 surface $V$, its lines, conics and elliptic pencil; Delorme's reformulation; Choudhry's involution, and the second K3 surface $\Sch$; and Kuwata's identification of $V$ as a Kummer surface. The proofs of the new identifications quoted in this part are in Part~\ref{part:new} or are immediate computations.

\subsection{The fourfold $M_6$ and the quadric $M_2$}
We write
\[
M_6\colon\ x^6+y^6+z^6=u^6+v^6+w^6,\qquad M_2\colon\ x^2+y^2+z^2=u^2+v^2+w^2
\]
for the two hypersurfaces of $\PP^5$ defined by \eqref{eq:sextic} and \eqref{eq:k2}, and $F_6,F_2$ for the two forms. $M_6$ is a smooth sextic fourfold, a Calabi--Yau fourfold ($\omega_{M_6}=\mathcal O$); $M_2$ is a smooth quadric of rank $6$, which over $\Q$ is split (it is the Klein quadric, the Pl\"ucker image of the lines of $\PP^3$). The rational points of $M_6$ are the solutions of \eqref{eq:sextic}; a solution is \emph{primitive} if the six integers have no common factor, and \emph{trivial} if the two triples agree up to order and sign, i.e.\ if the point lies on one of the planes
\[
\{u=\pm x,\ v=\pm y,\ w=\pm z\}\quad\text{and their images under permutations of }(u,v,w).
\]
Everything is invariant under the group of signed permutations of the six coordinates preserving $\{F_6=0\}$: permutations within each triple, sign changes of each coordinate, and the exchange of the two triples, a group of order $2\cdot(3!)^2\cdot2^6=4608$ acting on $\PP^5$ through its quotient of order $2304$. Two solutions are regarded as the same if they differ by such a symmetry; a solution is written $\sol abcxyz$ with the triple containing the largest term first.

The first non-trivial solution, $3^6+19^6+22^6=10^6+15^6+23^6$, was found by Subba Rao in 1934 \cite{SubbaRao1934}. Lander, Parkin and Selfridge \cite{LPS1967} listed the ten primitive solutions with common sum below $2.5\cdot10^{14}$ and made the observation that drives everything that follows: nine of the ten also satisfy \eqref{eq:k2}. The exception is the sixth, $\sol{25}{62}{138}{82}{92}{135}$ ($\#6$ of Appendix~\ref{app:table}). Nobody has explained why a solution of \eqref{eq:sextic} should satisfy \eqref{eq:k2}; what the later work explains is \emph{where} the solutions that do satisfy it come from.

\subsection{The threefold $W=M_6\cap M_2$}
The solutions of both equations are the rational points of the threefold
\[
W=M_6\cap M_2\subset\PP^5,
\]
a complete intersection of type $(2,6)$, of degree $12$, with $\omega_W=\mathcal O_W(2)$: a threefold of general type. By the philosophy of Bombieri and Lang its rational points should lie on a proper closed subvariety; and indeed everything known about $W(\Q)$ lives on surfaces inside $W$. The first of these are the planes of trivial solutions. There are $48$ of them over $\Q$, the planes $\{u_{\sigma(i)}=\pm x_i\}$ ($\sigma\in S_3$, three signs), and $72$ more over $\Q(i)$, where one may also pair coordinates on the same side by $x=\pm iy$ (since $(iy)^6=-y^6$ and $(iy)^2=-y^2$): in all $120$ planes, one for each way of pairing the six coordinates and signing the pairs. $W$ is singular, at $710$ ordinary double points, which are the points all of whose nonzero coordinates are fourth roots of unity with $\sum_{x,y,z}\varepsilon_i^2=\sum_{u,v,w}\varepsilon_i^2$; the planes pass through the nodes, and the class group of $W$ is spanned by them (Section~\ref{sec:geometry}). We shall use the following terminology throughout: a \emph{$V$-point} or an \emph{$\Sch$-point} of $W$ is a point lying on one of the $48$ copies of Bremner's surface $V$ or one of the $32$ copies of Choudhry's surface $\Sch$ defined below; a point of $W$ on no plane, no copy of $V$ and no copy of $\Sch$ is \emph{unexplained}. The counts of Part~\ref{part:data} are always of primitive non-trivial solutions up to symmetry.

Since $M_2$ is the Klein quadric, its planes come in two families (the lines of $\PP^3$ through a point, and the lines in a plane), two planes of the same family meeting in a point and two of opposite families in a line or not at all; the $120$ planes of $W$ fall $60+60$ into the two families, and the $48$ rational ones $24+24$. This elementary fact is used in Section~\ref{sec:secant}.

\section{Brudno's two families and the curve $480\mathrm f4$}\label{sec:brudno}

We summarise Brudno's three papers in order, and after each one say what it looks like today.

\subsection{The 1970 family and the quartic $C$}\label{sec:1970}
Brudno \cite{Brudno1970} starts from the identity
\[
(\sin\alpha\sin\beta)^6+(\cos\alpha-\cos\beta\sin\alpha)^6+(\cos\alpha+\cos\beta\sin\alpha)^6 = 1+\cos^6\alpha+(\cos\beta\sin\alpha)^6,
\]
which ``has only one positive rational solution'' in $\cos^2\beta$, namely $\cos^2\beta=(1+9\cos^2\alpha)^{-1}$. Rationalising with $\cos\alpha=2xy/(x^2+y^2)$, $\sin\alpha=(x^2-y^2)/(x^2+y^2)$, $\cos\beta=(x^2+y^2)/z$, $\sin\beta=6xy/z$ reduces the problem to the genus-one quartic
\begin{equation}\label{eq:C}
C\colon\quad z^2=x^4+38x^2y^2+y^4
\end{equation}
(his equation (6)), and clearing denominators gives the family
\begin{equation}\label{eq:1970family}
\begin{gathered}
A=6xy(x^2-y^2),\quad B=2xyz-(x^4-y^4),\quad C=2xyz+(x^4-y^4),\\
D=(x^2+y^2)z,\quad E=2xyz,\quad F=x^4-y^4,
\end{gathered}
\end{equation}
with $A^6+B^6+C^6=D^6+E^6+F^6$ and $A^2+B^2+C^2=D^2+E^2+F^2$ identically modulo \eqref{eq:C}. Note $B=E-F$, $C=E+F$. The seed $(x,y,z)=(1,2,13)$ gives $36^6+37^6+67^6=15^6+52^6+65^6$, the second solution of \cite{LPS1967} ($\#2$ below); the point $P_0=(2:1:13)$ of $C$ gives the same solution. Brudno then iterates two classical recursions on $C$: Lebesgue's \cite{Lebesgue1853} (quoted via Dickson \cite{Dickson})
\begin{equation}\label{eq:Leb}
x_2=x_1^4-y_1^4,\qquad y_2=2x_1y_1z_1,
\end{equation}
and Desboves's \cite{Desboves1879}
\begin{equation}\label{eq:Des}
x_2=x_1(4y_1^4z_1^2-g^2),\qquad y_2=y_1(4x_1^4z_1^2-g^2),\qquad g=x_1^4-y_1^4 .
\end{equation}
From the seed, \eqref{eq:Leb} gives the solution
\[
1351769^6+11601720^6+15873751^6=7260991^6+8612760^6+16171009^6
\]
and \eqref{eq:Des} a $17$-digit solution; the ``irrational'' parameter choice $x_1:y_1=17\pm7\sqrt5$ gives $902^6+10591^6+10947^6=2618^6+9689^6+11493^6$. These are the solutions $4P$, $6P$, $3P$ of the next paragraph.

\subsection{Brudno--Kaplansky: the curve $E_1$}\label{sec:BK}
Brudno and Kaplansky \cite{BK1974} substitute (their (4))
\[
y=pa+(q-p)b,\quad z=(q-p)a-pb,\quad v=(q-p)a+qb,\quad w=qa-(q-p)b,
\]
under which \eqref{eq:sextic} and \eqref{eq:k2} reduce to $x^2-u^2=(q^2-p^2)(a^2+b^2)$ and $xu=pqa^2-(3p^2-5pq+3q^2)ab-pqb^2$ (``somewhat remarkably, after division by $3$ the expression (7) is exactly the square of \dots''). This is \eqref{eq:pencil}--\eqref{eq:Elambda} with $(p,q)=(1,\lambda)$ and $v$ replaced by $-v$. They pursue only $(p,q)=(0,1)$, i.e.\ $v=y-z$, $w=y+z$ (the shape of \eqref{eq:1970family}), where the system becomes $x^2-u^2=a^2+b^2$, $xu=3ab$ and, with $T=1/(x-1)$, $W=(2T+1)x/a$, the cubic
\begin{equation}\label{eq:E1}
E_1\colon\quad W^2=(2T+1)(10T^2+2T+1).
\end{equation}
On $E_1$, $R=(0,1)$ has order $4$ and generates the torsion (a check with Lutz's criterion \cite{Lutz1937}; in textbook form the Nagell--Lutz theorem \cite{Nagell1935,Lutz1937}, \cite[VIII.7]{Silverman}; we did not consult Lutz's ``Theorem III, p.~244'' cited by Brudno--Kaplansky), $P=(-1/4,3/4)$ has infinite order and corresponds to the trivial solution $(3,1,2;2,3,1)$, the eight points $\pm S+jR$ give the same solution, Brudno's 1970 solutions ``pair off with $2P,3P,4P$ and $6P$'', and $5P$ is computed (with transcription errors corrected in \cite{Brudno1976}). A note added in proof says: ``John Tate showed us how to prove that $G^*$ is generated by the image of $P$. The solution of Eqs.\ (1)--(3) is thus complete.'' No argument is recorded. Inverting the substitutions, a point $(T,W)$ of $E_1$ gives the solution
\begin{equation}\label{eq:E1map}
x=(T+1)W,\quad y=(2T+1)(T+1),\quad z=-TW,\quad u=3T(2T+1),\quad v=y-z,\quad w=y+z,
\end{equation}
which satisfies \eqref{eq:sextic} and \eqref{eq:k2} identically modulo \eqref{eq:E1} (verified by computation).

\begin{proposition}\label{prop:480f4}
$E_1$ is the curve $480\mathrm{f}4$ of Cremona's tables \cite{Cremona}, with minimal model $y^2=x^3-x^2+15x+225$ reached by $(T,W)\mapsto(20T+5,20W)$. Under this map $P\mapsto(0,15)$, $R\mapsto(5,20)$ and the $2$-torsion point $(-1/2,0)\mapsto(-5,0)$. Cremona's table lists $(0,15)$ as the generator of $E_1(\Q)$ modulo torsion and $(5,20)$ as the torsion generator; $E_1(\Q)\cong\Z\times\Z/4$, the rank being certified by $2$-descent, and $\hat h(P)=0.516278469943469\ldots$ is the regulator. Thus Tate's unrecorded argument is replaced by the tables: $P$ generates $E_1(\Q)/\tors$.
\end{proposition}

\begin{proof}
Verified with PARI/GP and against Cremona's files \texttt{allcurves} and \texttt{allgens}: conductor $480=2^5\cdot3\cdot5$, minimal discriminant $-2^{12}\cdot3^2\cdot5^4$, $j=2^6\cdot11^3/(3^2\cdot5^4)$, Kodaira types $\mathrm{I}_3^*,\mathrm{I}_2,\mathrm{I}_4$ at $2,3,5$; \texttt{ellrank} returns lower and upper bound $1$; \texttt{ellsaturation} of $\{P\}$ at primes $\le200$ returns $\{P\}$; Cremona's listed generator is $(0,15)=P$ and his regulator equals $\hat h(P)$. The LMFDB page of the curve \cite{LMFDB480c4} (LMFDB label $480.\mathrm{c}4$) lists the same data: minimal model $y^2=x^3-x^2+15x+225$, Mordell--Weil group $\Z\oplus\Z/4$ with generators $(0,15)$ of canonical height $0.51627846994\ldots$ and $(5,20)$ of order $4$, conductor $2^5\cdot3\cdot5$, discriminant $-2^{12}\cdot3^2\cdot5^4$, $j=2^6\cdot11^3/(3^2\cdot5^4)$, Kodaira symbols $\mathrm I_3^*,\mathrm I_2,\mathrm I_4$ at $2,3,5$, analytic rank $1$, and $480\mathrm f4$ is not the $\Gamma_0(N)$-optimal curve of its isogeny class (that is $480\mathrm f1=480.\mathrm c1$).
\end{proof}

Table~\ref{tab:multiples} lists the multiples $nP$, $n\le7$, in $(T,W)$-coordinates together with the corresponding solutions \eqref{eq:E1map}; $n=2,3,4,5,6$ are exactly Brudno's solutions of \S\ref{sec:1970} and the corrected $5P$ of \cite{Brudno1976}; $n=7$ is new.

\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Multiples of $P=(-1/4,3/4)$ on $E_1$ and the solutions \eqref{eq:E1map} (absolute values, primitive).}\label{tab:multiples}
\begin{tabular}{@{}cl@{}}\toprule
$n$ & $nP=(T,W)$; solution\\\midrule
1 & $(-1/4,\;3/4)$; \quad $\sol{3}{2}{1}{2}{1}{3}$ (trivial)\\[2pt]
2 & $(-3/16,\;-25/32)$; \quad $\sol{65}{52}{15}{36}{67}{37}$\\[2pt]
3 & $(119/4,\;2937/4)$; \quad $\sol{10947}{902}{10591}{2618}{11493}{9689}$\\[2pt]
4 & $(-2479/8000,\;114231/160000)$; \quad $\sol{16171009}{8612760}{7260991}{11601720}{1351769}{15873751}$\\[2pt]
5 & $(-111961/917764,\;-363593823/439608956)$;\\
  & $\sol{165809277507}{151561337462}{23038103009}{63175337782}{174599440471}{128523234453}$\\[2pt]
6 & $(111355677/15335056,\;2756217479575/30026039648)$;\\
  & $(14313884517104705,\,2420573921978212,\,12581285648588145\,|$\\
  & $\quad 6382739481279084,\,15001859570566357,\,10160711726609933)$\\[2pt]
7 & $(-84669865201/231320597764,\;36510434863885803/55627746029688956)$;\\
  & $(10138323873382807040643,\,4138890740067511917838,\,5853434897467259943361\,|$\\
  & $\quad 7168855857422411252878,\,1714544157399748025523,\,9992325637534771861199)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[the 1970 quartic and the two recursions]\label{prop:isogeny}
Let $C_c\colon z^2=x^4+cx^2y^2+y^4$ with origin $O=(1:0:1)$, and let $C=C_{38}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Jac(C)$ is the curve $480\mathrm{f}1$ (minimal model $y^2=x^3-x^2-30x+72$, torsion $(\Z/2)^2$, rank $1$), the optimal curve of the isogeny class of $E_1=480\mathrm{f}4$; the class $480\mathrm{f}$ consists of $480\mathrm{f}1,\dots,480\mathrm{f}4$ with $480\mathrm{f}1$ $2$-isogenous to each of the other three. In particular $\Jac(C)$ is $2$-isogenous to, but not isomorphic to, $E_1$.
\item The map $\varphi(x,y,z)=(x^2/y^2,\,xz/y^3)$ is a $2$-isogeny from $C_c$ onto $E'_c\colon w^2=t^3+ct^2+t$ \textup(for $c=38$, $E'_{38}\cong480\mathrm{f}3$\textup), with $\varphi(O)=O$ and $\varphi\circ\iota=-\varphi$ for $\iota(x,y,z)=(x,-y,z)$, so that $\iota=[-1]$.
\item Lebesgue's map \eqref{eq:Leb}, completed by $z_2=x_1^8+2cx_1^6y_1^2+6x_1^4y_1^4+2cx_1^2y_1^6+y_1^8$, is an endomorphism of $C_c$ and equals $[2]$. Desboves's map \eqref{eq:Des}, after reduction modulo the equation of $C_c$, reads $x_2=x_1(x_1^8-6x_1^4y_1^4-4cx_1^2y_1^6-3y_1^8)$, $y_2=y_1(3x_1^8+4cx_1^6y_1^2+6x_1^4y_1^4-y_1^8)$ and, completed by $z_2=z_1S(x_1,y_1)$ with the form $S$ of degree $16$ determined by the equation of $C_c$ \textup(up to sign\textup), equals $[-3]$; the other choice of sign of $z_2$ gives $[3]$ followed by the translation by the $2$-torsion point $(1:0:-1)$.
\item The seed $P_0=(2:1:13)$ generates $C(\Q)$ modulo torsion, and the composite of the family map \eqref{eq:1970family} with Brudno--Kaplansky's parametrisation sends $C(\Q)$ onto the index-two subgroup $2\Z P$ of $E_1(\Q)/\tors$. Consequently, starting from any rational point of $C$, the recursions \eqref{eq:Leb} and \eqref{eq:Des} only reach the solutions $2^a3^b\cdot 2P$ \textup($a,b\ge0$\textup) of $E_1$, never $3P$ or $5P$; Brudno's $3P$ came from the $\Q(\sqrt5)$-point $x:y=17\pm7\sqrt5$ of $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) PARI's \texttt{ellfromeqn} turns \eqref{eq:C} into $Y^2=X^3+38X^2-4X-152=(X+38)(X-2)(X+2)$, whose minimal model is $[0,-1,0,-30,72]=480\mathrm{f}1$; the isogeny matrix of the class $480\mathrm{f}$ is read off Cremona's file \texttt{allisog}, and \texttt{ellisisom} confirms that $480\mathrm{f}1\not\cong480\mathrm{f}4$.
(b) Direct substitution; $E'_{38}$ has minimal model $[0,-1,0,-480,4212]=480\mathrm{f}3$.
(c) The identities $\varphi\circ\mathrm{Leb}=[2]\circ\varphi$ and $t(\varphi\circ\mathrm{Des})=t([3]\circ\varphi)$ hold as identities of rational functions of $x,y,z,c$ modulo the equation of $C_c$ (checked with sympy; the doubling and tripling formulas on $E'_c$ were written out explicitly). A morphism $f\colon C_c\to C_c$ with $\varphi\circ f=[n]\circ\varphi$ differs from $[n]$ by a constant in $\ker\varphi$, which vanishes if $f(O)=O$; Lebesgue's map fixes $O$, so it is $[2]$. For Desboves's map the two lifts $z_2=\pm z_1S$ give $\varphi\circ\mathrm{Des}=\pm[3]\circ\varphi$, each identity holding on a closed subset and the two covering $C_c$, so one of them holds identically; at $P_0=(2,1,13)$, $c=38$, one finds $\varphi(P_0)=(4,26)$, a point of infinite order, and $\varphi(\mathrm{Des}P_0)=-[3]\varphi(P_0)$ for the lift $z_2=+z_1S$; since $\mathrm{Des}(O)=(-1:0:1)=O$ in the weighted projective plane, that lift is $[-3]$. The other lift differs by $(x,y,z)\mapsto(x,y,-z)$, which is the reflection $R\mapsto(1:0:-1)-R$, whence the last statement.
(d) $\hat h(\varphi(P_0))=2.06511387977388\ldots$ equals the regulator of $480\mathrm{f}3$ in Cremona's table, so $\varphi(P_0)$ generates $E'(\Q)/\tors$; as $\deg\varphi=2$, $P_0$ generates $C(\Q)/\tors$. The family map \eqref{eq:1970family} is a morphism from $C$ onto the Brudno--Kaplansky quartic curve in $\PP^3$ (the solutions \eqref{eq:1970family} have $B=E-F$, $C=E+F$ and satisfy \eqref{eq:k2}), which Brudno--Kaplansky's substitutions identify with $E_1$; so $\psi\colon C\to E_1$ is a morphism of genus-one curves, $\psi=h+c$ with $h$ a homomorphism. By \cite{BK1974} the seed, its Lebesgue image $2P_0$ and its Desboves image $-3P_0$ give the solutions of $2P$, $4P$, $6P$, and a solution determines its point on $E_1$ up to $\pm$ and the torsion (a signed permutation preserving the Brudno--Kaplansky locus induces an automorphism of the space quartic $E_1\subset\PP^3$ preserving its hyperplane class, hence of the form $R\mapsto\pm R+t$ with $4t=0$). Writing $h(P_0)+c\equiv\varepsilon_1 2P$, $2h(P_0)+c\equiv\varepsilon_2 4P$, $-3h(P_0)+c\equiv\varepsilon_3 6P$ modulo torsion ($\varepsilon_i=\pm1$), subtraction gives $h(P_0)\equiv(2\varepsilon_2-\varepsilon_1)2P$ and $-4(2\varepsilon_2-\varepsilon_1)=3\varepsilon_3-\varepsilon_1$, which forces $\varepsilon_2=\varepsilon_1=-\varepsilon_3$, $h(P_0)\equiv\pm2P$ and $c$ torsion. Hence $\psi(C(\Q))\equiv2\Z P$ modulo torsion. The family map is $2:1$ onto its image (the fibre over the image of $(1:2:13)$ is $\{(1:2:13),(2:1:-13)\}$, verified by computation), so $h$ has degree $2$ and is the $2$-isogeny $480\mathrm{f}1\to480\mathrm{f}4$, which therefore sends the generator $P_0$ to $\pm2P$.
\end{proof}

\begin{remark}
Brudno's attributions of \eqref{eq:Leb} to Lebesgue and of \eqref{eq:Des} to Desboves are quoted from his paper; we did not locate the formulas in the original memoirs (we consulted the Numdam summaries of \cite{Lebesgue1853} and \cite{Desboves1879}, not the full texts; the attribution most plausibly comes from Dickson \cite{Dickson}, Ch.~XXII, p.~637).
\end{remark}

\subsection{The 1976 quartic}\label{sec:1976}
Brudno \cite{Brudno1976} states \eqref{eq:brudno-quartic} without derivation (``The principal aim of this paper is to exhibit the following explicit solution to (1) in terms of parameters $m,n$''), and records: the identity $3x+y+z=3u+v+w$ (his (5)); the substitution $m':n'=-3(m+n):(m+3n)$ (his (6)), which yields $x':y':z':u':v':w'=u:v:w:x:y:z$ (his (7); the scale factor is $36$), ``so any particular primitive solution \dots arises from two distinct ratios $m:n$''; the content of the six forms, which has no prime factor $>5$; the geometric remark that $(x,y,z)$ and $(u,v,w)$ are lattice points on a common sphere, a common surface $X^6+Y^6+Z^6=b$ and a double cone of axis $3:1:1$; and the coverage statement: ``Of the ten smallest primitive solutions to (1), listed in [LPS], all but the sixth satisfy (2). Only the second satisfies (3), while (4) gives rise to all except the seventh (and, of course, the sixth).'' We add two facts, verified by computation: the six forms \eqref{eq:brudno-quartic} satisfy no identity $\sum x^k=\sum u^k$ for $k=1,3,4,5$; and their $6\times5$ coefficient matrix has rank $5$, so $3x+y+z=3u+v+w$ spans the space of linear relations and the image of $\PP^1$ is a rational normal quartic curve spanning the hyperplane $H_{\mathrm{Br}}\colon 3x+y+z=3u+v+w$. The only hint about the origin of \eqref{eq:brudno-quartic} is the acknowledgement of ``Denis Bartley without whose help the computations could not have been performed''.

\subsection{In retrospect}
Brudno's three papers contain two one-parameter families: the elliptic family of 1970/1974, which is the curve $E_1=480\mathrm f4$ with its generator $P$ (Proposition~\ref{prop:480f4}), and the polynomial family of 1976, Brudno's quartic \eqref{eq:brudno-quartic}. Nothing in the papers relates the two. They are related, and the relation is the subject of the next section: both live on Bremner's surface $V$, where the Brudno--Kaplansky substitution is one fibre of an elliptic pencil and Brudno's quartic is a section of the same pencil (Theorem~\ref{thm:quartic}). The two recursions of 1970 are the endomorphisms $[2]$ and $[-3]$ of the quartic $C$ (Proposition~\ref{prop:isogeny}), and ``Tate's unrecorded argument'' that $P$ generates is replaced by Cremona's tables.

\section{Bremner's surface $V$}\label{sec:bremner}

\subsection{Bremner 1981}\label{sec:bremner81}
Bremner \cite{Bremner1981} introduces $V$ as follows (pp.~544--545): the Brudno--Kaplansky substitution \eqref{eq:pencil} is the restriction of $(y,z,v,w)$ to one ruling of the rank-four quadric $Q(z,w)=Q(v,y)$; at Swinnerton-Dyer's suggestion the LPS table was tested against this quadric, with the ``startling observation'' that all known solutions except the sixth satisfy it \emph{and} its two images under the cyclic permutation of $(x,y,z)$ and $(u,v,w)$, i.e.\ \eqref{eq:V}, after relabelling and sign changes. Cubing and adding gives \eqref{eq:sextic}; the mechanism is the identity
\begin{equation}\label{eq:cube}
Q(s,t)^3-Q(t,s)^3=2(s^6-t^6),\qquad Q(s,t)-Q(t,s)=2(s^2-t^2),
\end{equation}
which Bremner does not write out. His main results are:
\begin{itemize}
\item $V$ is a smooth complete intersection of three quadrics, hence a K3 surface, of degree $H^2=8$ (\S2).
\item $V$ contains exactly $32$ lines and $24$ conics over $\Q(i)$ (Tables 1--2; Theorem 4.2), $8$ lines and $12$ conics being defined over $\Q$, and no irreducible cubic over $\Q(i)$ (Theorem 4.3). The lines and conics span $\NS(V_{\Q(i)})$, which has rank $19$ with an explicit $\Z$-basis of $19$ divisors (Theorem 3.3); $\NS(V_\Q)$ has rank $13$ with basis $\Lambda_1,\dots,\Lambda_{13}=\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_5,\Gamma_6,\Gamma_7,\Gamma_8,\Gamma_9+\Gamma_{10},\Gamma_{19}+\Gamma_{20},\Gamma_{27}+\Gamma_{28},Q_1,Q_2,Q_5$ (Corollary, p.~563). We recomputed the Gram matrices: discriminant $48$ over $\Q(i)$ and $768$ over $\Q$.
\item The Brudno pencil $E$ has Weierstrass model \eqref{eq:W}; by a $2$-descent over $\Q(i)(\lambda)$, $\mathcal E(\Q(i)(\lambda))\cong\Z/4\times\Z^3$ (Theorem 3.2), and over $\Q(\lambda)$ the rank is still $3$ with the generators \eqref{eq:gens} (Remark, p.~556: ``we did verify (for fun \dots)'' that they generate; no proof is given). The reducible fibres are two $\mathrm I_2$ (at $\lambda=\pm1$: $Q_5+Q_{10}$ and $Q_6+Q_{12}$) and four $\mathrm I_4$ (at the roots of $PQ$, i.e.\ $\lambda=1\pm i,\,(1\pm i)/2$, each a $4$-cycle of lines); there are also four $\mathrm I_1$ fibres at the roots of $5PQ-B^2$ (Bremner lists only the reducible fibres).
\item Up to the symmetries of $V$ the irreducible curves of arithmetic genus $0$ on $V$ over $\Q$ of degree $4,5,6$ are: one of degree $4$, two of degree $5$, one of degree $6$ (Theorem 4.4, with the classes written in terms of the lines and conics).
\item For a genus-one pencil $F$ and curves $C_1,C_2$ with $C_i\cdot F=1$, $R\mapsto C_1+C_2-R$ (group law on the fibre) is an involution of $V$ (\S5); the four explicit parametrisations of \S6.2 (degrees $4,5,5,6$) are images of $\Gamma_1,\Gamma_8,\Gamma_1,Q_1$ under the involutions of the Brudno pencil with $C_1+C_2=\Gamma_3+Q_1,\ Q_1+Q_2,\ \Gamma_3+\Gamma_4,\ \Gamma_6+\Gamma_7$.
\item Conjecture (\S7): every curve of arithmetic genus $0$ on $V$ over $\Q$ is obtained from one of a finite set of curves by repeated application of automorphisms from a finite set, the degree increasing at each application of a non-linear automorphism; the analogous statement is proved for a K3 surface in the quintic fourfold in \cite{Bremner1981fifth}.
\end{itemize}
Bremner leaves open the rank of $\NS(V_{\C})$ (``plausibly'' $19$; settled by Kuwata, with a different proof in Corollary~\ref{cor:rho19} below; that his divisors are a basis of the whole of $\NS(V_{\C})$ was stated by Artebani, Laface and Testa, see \S\ref{sec:ALT}) and does not mention the hyperplane $3x+y+z=3u+v+w$, Brudno's involution, Kodaira types, heights, or the identification of his explicit curves with Brudno's.

\subsection{Brudno's quartic on $V$, in retrospect}\label{sec:quartic}
Bremner does not mention Brudno's 1976 quartic, and Brudno never saw $V$. The following is the dictionary between them; it is new, but it belongs here because it is what Bremner's paper says about Brudno's, once the two are put side by side. Proofs are computations, described in Section~\ref{sec:sections}.

\subsubsection{The zero section}\label{sec:zero}
Bremner's Appendix I maps $E_\lambda\subset\PP^3$ to the model (14) by $X:Y:Z=\tau:2B\omega/(\lambda A^2\rho):\rho$, with $\rho,\sigma,\tau,\pi,\omega$ explicit forms, and (14) to \eqref{eq:W} by $x=5PQ\,X/Z$, $y=5PQ\,Y/Z$. His Table 6 states that the line $\Gamma_6$ (the point $(x:u:a:b)=(\lambda:1:1:0)$ of $E_\lambda$) maps to the origin $(0:1:0)$ and $\Gamma_5$ (the point $(-\lambda:-1:1:0)$) to the $2$-torsion point $(0:0:1)$.

\begin{remark}\label{rem:zero}
With the map of Appendix I as printed, the point of $E_\lambda$ that goes to $(0:1:0)$ is $\Gamma_5$, not $\Gamma_6$; $\Gamma_6$ goes to the $2$-torsion point $(0,0)$. (The forms $(\tau,2B\omega/(\lambda A^2\rho),\rho)$ have base points on $E_\lambda$: the plane $\rho=0$ cuts $E_\lambda$ in $2\Gamma_5+\Gamma_6+p$ and $\tau=0$ in $3\Gamma_6+p$; the limits at the base points were computed exactly from a second-order local parametrisation.) The two rows of Table 6 are thus interchanged relative to Bremner's own formula; the other rows agree with the formula, except for sign or conjugation discrepancies in the $Y$-coordinates of four entries (Appendix~\ref{app:misprints}, (B11)), which do not affect the rank computation. We take $\Gamma_5$ as zero section throughout. If one insists on $\Gamma_6$ as origin, every torsion coordinate $k$ below becomes $k+2\pmod 4$; the lattice part $(n_1,n_2,n_3)$, the heights, the degree formula and all curve lists are unchanged.
\end{remark}

With this origin the eight rational lines and eight of the rational conics are the sections
\begin{equation}\label{eq:lines-sections}
\begin{gathered}
\Gamma_5=0,\qquad \Gamma_4=T,\qquad \Gamma_6=2T,\qquad \Gamma_3=3T,\\
\Gamma_8=-g_1,\qquad \Gamma_1=-g_1+T,\qquad \Gamma_7=-g_1+2T,\qquad \Gamma_2=-g_1+3T,\\
Q_9=g_2,\qquad Q_1=g_2+T,\qquad Q_{11}=g_2+2T,\qquad Q_3=g_2+3T,\\
Q_7=g_3,\qquad Q_4=g_3+T,\qquad Q_8=g_3+2T,\qquad Q_2=g_3+3T,
\end{gathered}
\end{equation}
(verified by computation) while $Q_5,Q_{10},Q_6,Q_{12}$ are fibre components. In particular $g_1,g_2,g_3$ are, up to torsion, the classes of the line $\Gamma_8$ and of the conics $Q_9$ and $Q_7$.

\subsubsection{The dictionary}
\begin{theorem}\label{thm:quartic}
Let $(x,y,z,u,v,w)$ be Brudno's forms \eqref{eq:brudno-quartic}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The point $(v,-u,w,-x,y,-z)$ lies on $V$ for all $(m,n)$. Evaluated at $(m,n)=(s,1)$, the six forms $v,-u,w,-x,y,-z$ coincide exactly with the six polynomials of Bremner's degree-four parametrisation on p.~574 of \cite{Bremner1981}. Brudno's curve lies on $V$ under exactly $96$ signed permutations, one orbit of the symmetry group.
\item In this placement Brudno's curve is a section of the Brudno pencil: the fibre coordinate of the point with parameter $(m:n)$ is
\[
\lambda=\frac{3m+2n}{2m+3n},
\]
and as an element of $\mathcal E(\Q(\lambda))$ the curve is
\[
S=g_1+g_3+2T=(1,0,1,2).
\]
The sixteen sections $(\pm1,0,1,k)$, $(\pm1,1,0,k)$, $k\in\Z/4$, form one orbit under the stabiliser of the pencil in the symmetry group of $V$, and all of them are symmetric images of Brudno's curve; no other section is.
\item Brudno's curve is the unique irreducible curve of degree $4$ and arithmetic genus $0$ on $V$ over $\Q$ up to symmetry \textup(Bremner's Theorem 4.4\textup); its class in Bremner's notation is $\Gamma_5-\Gamma_6+Q_1+Q_2$ up to symmetry, and it is a smooth rational curve \textup($D^2=-2$\textup).
\item The hyperplane $H_{\mathrm{Br}}\colon 3x+y+z=3u+v+w$, which in the coordinates of $V$ reads $x-3y+z+3u-v+w=0$, is the linear span of the curve, and
\[
V\cap H_{\mathrm{Br}}=C_{\mathrm{Br}}+\Gamma_2+\Gamma_8+Q_9 ,
\]
i.e.\ the residual intersection consists of two rational lines and a rational conic; in classes, $C_{\mathrm{Br}}\sim H-\Gamma_2-\Gamma_8-Q_9$.
\item Brudno's involution $(m:n)\mapsto(-3(m+n):m+3n)$ is the restriction to the curve of the symmetry
\[
\sigma\colon(x,y,z,u,v,w)\mapsto(v,u,-w,y,x,-z)
\]
of $V$, which interchanges the first and third quadric of \eqref{eq:V} \textup(up to sign\textup) and preserves the second. It does not preserve $\lambda$ \textup(it sends $\lambda=(3m+2n)/(2m+3n)$ to $(7m+3n)/(3(m-n))$\textup) and interchanges the Brudno pencil with one of its two symmetric copies; Brudno's curve is a section of both and a bisection of the third \textup(``tridegree'' $(1,1,2)$\textup).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Direct substitution into \eqref{eq:V}; the search over all $2^6\cdot6!$ signed permutations found exactly $96$ placements, and Bremner's polynomials are those of $(v,-u,w,-x,y,-z)$ at $n=1$.
(b) The fibre coordinate of a point of $V$ is the common root $\lambda$ of $\lambda^2(v+y+z)-\lambda(2v+3z)+(2v-y+z)$ and $\lambda^2(w+y-z)-\lambda(2w+3y)+(2w+y+z)$ (solve \eqref{eq:pencil} for $\lambda$); on Brudno's curve the gcd of these two polynomials is $(2m+3n)\lambda-(3m+2n)$. Since $\lambda$ has degree one in $(m:n)$ the curve is a section, and its Mordell--Weil coordinates were found by reparametrising by $\lambda$, mapping to \eqref{eq:W} and decomposing exactly in the basis $(g_1,g_2,g_3,T)$ with the height pairing of \S\ref{sec:lattice-MW}; the stabiliser action is described in \S\ref{sec:action}, and the statement that no further section is a symmetric image is the exact geometric test described there.
(c) Bremner's Theorem 4.4 and its Remark; the class and $D^2=-2$ were recomputed from the intersection numbers of the parametrised curve with the $56$ lines and conics (Section~\ref{sec:lattice}).
(d) The rank of the coefficient matrix is $5$ (\S\ref{sec:1976}). The hyperplane $x-3y+z+3u-v+w=0$ contains exactly the lines $\Gamma_2,\Gamma_8$ and the conic $Q_9$ among the eight rational lines and twelve rational conics (check that the linear form lies in the span of their defining forms). The residual intersection $H|_V-C_{\mathrm{Br}}$ is an effective divisor of degree $8-4=4$ containing $\Gamma_2+\Gamma_8+Q_9$, which has degree $4$; hence equality. As a check, $H-\Gamma_2-\Gamma_8-Q_9$ equals the class of Bremner's curve (i) computed in Section~\ref{sec:lattice}, $-\Gamma_2+\Gamma_5+\Gamma_7-\Gamma_8+(\Gamma_{27}+\Gamma_{28})+Q_2$, using $H\sim\Gamma_1+\Gamma_5+Q_1+Q_2+Q_5$ and Bremner's relation $Q_9\sim\Gamma_1-\Gamma_7-(\Gamma_{27}+\Gamma_{28})+Q_1+Q_5$.
(e) Brudno's substitution sends $(x,y,z,u,v,w)$ to $36\,(u,v,w,x,y,z)$; transported through the dictionary of (a) this is $\sigma$, and $\sigma$ maps the three quadrics $F_1,F_2,F_3$ of \eqref{eq:V} to $-F_3,-F_2,-F_1$ (direct computation). The Brudno pencil is the ruling of the third quadric (Bremner, p.~545), so $\sigma$ carries it to the ruling of the first. The tridegree is computed in \S\ref{sec:action}.
\end{proof}

\begin{remark}
Bremner's $\lambda(s)=(3s+2)/(2s+3)$ for his curve (i) is the formula of (b) with $(m,n)=(s,1)$. He identifies the curve as the image of the line $\Gamma_1$ under the involution of the Brudno pencil with $C_1+C_2=\Gamma_3+Q_1$ (up to symmetry); in the coordinates \eqref{eq:lines-sections} this reads $R\mapsto 3T+(g_2+T)-R$, so $\Gamma_1=-g_1+T\mapsto g_1+g_2+3T$, which is in the orbit of (b). Thus Brudno's quartic is, in the language of Mordell--Weil lattices, simply a conic minus a line: $g_1+g_3=[Q_7]-[\Gamma_8]$ up to torsion.
\end{remark}

\subsubsection{The published parametrisations}\label{sec:known}
The literature contains fifteen explicit parametric solutions of \eqref{eq:sextic} lying on $V$: Brudno's quartic, Bremner's four curves (i)--(iv), Delorme's nine, and Choudhry's octic (Choudhry's sextic is Bremner's (iv), as he says). We placed each of them on $V$ (each in exactly $96$ signed permutations), computed its class in $\NS(V)$ from its intersection numbers with the $56$ lines and conics (Section~\ref{sec:lattice}) and, when it is a section of a Brudno-type pencil, its Mordell--Weil coordinates (Section~\ref{sec:sections}).

\begin{theorem}\label{thm:known}
All fifteen curves are smooth rational curves on $V$ \textup($D^2=-2$, birationally parametrised\textup). Up to the symmetries of $V$ they are ten distinct curves:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Brudno's quartic $=$ Bremner \textup{(i)} $=$ Delorme $S(4;4;a)=S(4;4;b)$; section $(1,0,1)$, tridegree $(1,1,2)$;
\item Bremner \textup{(ii)} $=$ Delorme $S(5;1)$ \textup(degree $5$\textup); section of all three Brudno-type pencils, coordinates $(1,1,1)$ or $(0,1,1)$, tridegree $(1,1,1)$;
\item Bremner \textup{(iii)} $=$ Delorme $S(5;9)$ \textup(degree $5$\textup); section $(1,0,0)$ or $(-2,0,0)$, tridegree $(1,3,3)$;
\item Bremner \textup{(iv)} \textup(degree $6$; $=$ Choudhry's sextic\textup); section $(-1,-1,0)$ or $(-1,0,-1)$, tridegree $(1,5,4)$;
\item Delorme $S(7;11)$; tridegree $(3,3,3)$, a $3$-section of all three pencils;
\item Delorme $S(8;8;a)$ and \textup{(7)} $S(8;8;b)$; tridegree $(2,3,3)$, distinct curves exchanged by Bremner's involution with $C_1+C_2=Q_1+Q_2$ \textup(up to symmetry\textup);
\setcounter{enumi}{7}
\item Choudhry's octic; section $(0,-1,0)$, i.e.\ $-g_2$, tridegree $(1,6,5)$: it is the image of the conic $Q_1=g_2+T$ under the fibrewise negation $R\mapsto-R$ \textup(Bremner's involution with $C_1+C_2=\Gamma_3+\Gamma_4$\textup), and also the image of Brudno's quartic under the involution with $C_1+C_2=\Gamma_6+\Gamma_7$;
\item Delorme $S(9;5)$; section $(-1,1,1)$ or $(2,1,1)$, tridegree $(1,3,3)$; it is the image of Bremner's \textup{(iii)} under the involution with $C_1+C_2=Q_1+Q_2$;
\item Delorme $S(11;7)$; tridegree $(3,3,3)$; $S(7;11)$ and $S(11;7)$ are exchanged by the involution with $C_1+C_2=Q_1+Q_2$.
\end{enumerate}
In particular the curves of Delorme's conjugate pairs $S(5;9)/S(9;5)$, $S(8;8;a)/S(8;8;b)$, $S(7;11)/S(11;7)$ are related by Bremner's involution $R\mapsto Q_1+Q_2-R$ of the Brudno pencil, up to symmetry.
\end{theorem}

\begin{proof}
Computation; see Sections~\ref{sec:sections} and~\ref{sec:lattice}. Two smooth rational curves with classes in the same symmetry orbit are symmetric images of each other by Lemma~\ref{lem:irr}, so the identifications follow from the classes. The images under the involutions were computed on the lattice (\S\ref{sec:involutions}).
\end{proof}

The exceptions in Delorme's Remark~2 and in Brudno's coverage statement are now explained: the seventh LPS solution $\#7=\sol{51}{113}{136}{40}{125}{129}$ lies on $V$ but on none of the fifteen curves and on no section of any Brudno-type pencil (Section~\ref{sec:census}).

\section{Delorme, Choudhry and Kuwata}\label{sec:later}

Three later authors returned to $V$ from different directions: Delorme by elementary linear algebra, Choudhry by an involution and then by a different hyperplane section of $W$, which produced the first solutions off $V$, and Kuwata by the theory of Kummer surfaces.

\subsection{Delorme 1992}\label{sec:delorme}
Delorme \cite{Delorme1992} rediscovers \eqref{eq:V} (his system (II)) by an elementary route: for a point of $V$ the three $2\times2$ ``link matrices'' $M_i$ carrying $(x_i,y_i)$ to $(x_{i+1},y_{i+1})$ have determinant $-1$ and $\operatorname{tr}(M_3M_2M_1)=0$; link matrices are parametrised by a conic $\cong\PP^1$ (Theorems 1--3). In geometric language, which Delorme does not use, $V$ is thereby birational over $\Q$ to the hypersurface $X_1X_2X_3=Y_1Y_2Y_3$ of tridegree $(2,2,2)$ in $(\PP^1)^3$, $X_i=s_i^2+(s_i+t_i)^2$, $Y_i=t_i^2+(s_i+t_i)^2$, whose three projections are genus-one pencils. Every ``solving triple'' yields two solutions (the two eigenvectors), which he calls conjugate; nine parametric solutions are produced, which he names $S(5;1)$, $S(4;4;a)$, $S(4;4;b)$, $S(5;9)$, $S(9;5)$, $S(8;8;a)$, $S(8;8;b)$, $S(7;11)$, $S(11;7)$ by their degrees and the degrees of their conjugates. He notes that $S(4;4;a)$ is Brudno's quartic (up to exchanging $x_1,x_2$) and that $S(4;4;b)$ is the same curve reparametrised by $(s,t)\mapsto(2s+3t,-3s-2t)$; that the seventh LPS solution lies on $V$ but on none of his curves (Remark 2); that no solution of \eqref{eq:sextic}, \eqref{eq:k2} off $V$ was known (Remark 3, ``It is still an unsolved problem to find a counterexample''); and that it ``would be interesting'' to interpret his results in Bremner's framework (Remark 4). In the $(\PP^1)^3$ model the Brudno--Kaplansky curve is the fibre of the second projection over $(s_2:t_2)=(2:-3)$ (his Remark 1, in our reading).

\subsection{Choudhry 1994 and 2000, and the surface $\Sch$}\label{sec:choudhry}
Choudhry \cite{Choudhry1994} gives an elementary involution of $V$ (move along the line through a point of $V$ cut out by the two $3$-planes of the quadrics $Q(x,u)=Q(w,z)$ and $Q(z,w)=Q(v,y)$ through it, and take the residual intersection with the third quadric) and applies it to Brudno's quartic to obtain a new rational curve of degree $8$ (his (12), p.~840); applied to a trivial conic it returns Bremner's sextic. Choudhry \cite{Choudhry2000} answers the question, attributed to Guy \cite{Guy}, whether every solution of \eqref{eq:sextic}, \eqref{eq:k2} lies on $V$: he produces infinitely many solutions of the three equations $\sum x^r=\sum u^r$, $r=1,2,6$, from an elliptic curve of rank one, and tabulates $26$ of them; none lies on $V$ under any signed permutation (verified by computation, for all $26$). His smallest is $83^6+211^6+300^6=124^6+185^6+303^6$ with $83+211-300=-124-185+303$. The surface carrying these solutions, which we call $\Sch$, is the second K3 surface of this paper.

\subsubsection{The surface $\Sch$}
Write $e_1,e_2,e_3$ for the elementary symmetric functions of $(x,y,z)$ and $f_1,f_2,f_3$ for those of $(u,v,w)$. The equations $r=1,2$ say $e_1=f_1$, $e_2=f_2$, and Newton's identity $p_6=e_1^6-6e_1^4e_2+9e_1^2e_2^2-2e_2^3+(6e_1^3-12e_1e_2)e_3+3e_3^2$ gives, once $e_1,e_2$ agree,
\begin{equation}\label{eq:newton}
p_6(x,y,z)-p_6(u,v,w)=3\,(e_3-f_3)\bigl(e_3+f_3+2e_1^3-4e_1e_2\bigr).
\end{equation}
The factor $e_3-f_3$ gives the trivial solutions (the two triples have the same characteristic polynomial); the other factor defines
\begin{equation}\label{eq:Sch}
\Sch\colon\quad x+y+z=u+v+w,\qquad x^2+y^2+z^2=u^2+v^2+w^2,\qquad e_3+f_3=4e_1e_2-2e_1^3,
\end{equation}
a complete intersection of a quadric and a cubic in the hyperplane $x+y+z=u+v+w$, which is smooth (Gr\"obner check), hence a K3 surface of degree $6$. Kuwata \cite[p.~516]{Kuwata2007} mentions it as ``another K3 surface''. In the language of Section~\ref{sec:pencil}, $Y_1=W\cap\{x+y+z=u+v+w\}$ is $\Sch$ together with six planes. A point of $W$ lies on a copy of $\Sch$ exactly when some choice of signs makes the first powers agree; the $32$ sign patterns give the $32$ copies. (In the class group of $W$ the copies of $\Sch$ span a subspace of rank $19$, the copies of $V$ one of rank $27$, together $37$ of the $95$ defect classes; \S\ref{sec:classgroup}.)

Choudhry's table lists $26$ solutions, the smallest being $83^6+211^6+300^6=124^6+185^6+303^6$ with $83+211-300=-124-185+303$; none of them lies on $V$ in any arrangement (Theorem~\ref{thm:census}), and they were the first solutions of \eqref{eq:sextic}, \eqref{eq:k2} shown to lie off $V$, answering Guy's question \cite{Guy}. Up to height $10^5$ there are $131$ solutions on copies of $\Sch$ (Theorem~\ref{thm:census5}).

\subsubsection{Choudhry's pencil}
Choudhry parametrises the solutions of the first two equations by $(\alpha:\beta)$, $t$ and $(m:n)$; the third equation then becomes a quartic $s^2=f_{\alpha,\beta}(t)$, a curve of genus one for each $(\alpha:\beta)$. So $\Sch$ carries a pencil of genus-one curves over the $(\alpha:\beta)$-line, with the following description (all computed).
\begin{itemize}
\item The fibre parameter of a point is $(\alpha:\beta)=(v-y:w-z)$; the hyperplane $\beta(v-y)=\alpha(w-z)$ cuts $\Sch$ in the fibre together with the plane cubic of trivial points $(u,v,w)=(x,y,z)$. The fibres are plane cubics, residual to a fixed curve in the hyperplanes through its plane.
\item Pairing $(x,y,z)$ with $(u,v,w)$ in a different order gives another pencil; the six pairings give two distinct pencils (even and odd permutations), and each solution lies on one fibre of each.
\item At $t=(\beta-\alpha)/3$ Choudhry's formulas give the trivial point $(\alpha,\beta,-\alpha-\beta\mid-\beta,\alpha+\beta,-\alpha)$, which traces a line of trivial solutions meeting every fibre once: the zero section. The cyclic permutation of $(x,y,z)$ and of $(u,v,w)$ acts on every fibre as translation by a point of order $3$, a $3$-torsion section; this is why each solution has three $t$-values in Choudhry's parametrisation.
\item The Weierstrass model has coefficients of degrees $8$ and $12$ in $(\alpha,\beta)$ with singular fibres $\mathrm I_2$ at $\alpha/\beta=1,-2,-\tfrac12$ and $\mathrm I_3$ at $\alpha/\beta=\pm i,\ -1\pm i,\ (-1\pm i)/2$: Euler number $3\cdot2+6\cdot3=24$.
\end{itemize}
Choudhry's main example is the fibre $(\alpha,\beta)=(1,7)$, with Weierstrass model $Y^2=X^3-501771X^2+61855241760X-11509611018422400$, rank $1$, generator $(722475,385201440)$ and torsion $\Z/3$ (he shows only that his point has infinite order).

\subsection{Kuwata 2007}\label{sec:kuwata}
Kuwata \cite{Kuwata2007} shows that $V$ is the minimal desingularisation of a Kummer quartic surface with $16$ nodes arising from a quadratic line complex, namely the Kummer surface of the Jacobian of the genus-two curve
\[
\mathcal C\colon\quad y^2=(x^2+1)(x^2+2x+5)(x^2-2x+5),
\]
whose reduced automorphism group is $S_3$; $\Jac(\mathcal C)$ is isogenous to $E\times E$ with $E\colon y^2=x(x^2+4x+20)$ of conductor $320$ and without complex multiplication (Theorem 5.1), so that $\rho(V_{\bar\Q})=19$ (Corollary 5.2), answering Bremner's question. He also lists the $32$ lines with their images on the two Kummer quartics, describes Bremner's symmetry group of order $48$ on the Kummer model, and tabulates the nine LPS solutions on $V$. Section~\ref{sec:NS} recovers the Kummer structure directly from Bremner's tables and uses it to give a new proof of the description of $\NS(V_{\bar\Q})$ by Artebani, Laface and Testa (\S\ref{sec:ALT}). Kuwata's second paper on the subject \cite{Kuwata2013}, which we could not obtain (its bibliographic data are as reported in \cite{GPTstudy}), is not used. In Kuwata's framework Bremner's three quadrics are the three $\Q$-rational members of rank four of the net (the vertices of three conjugate pairs of lines of the discriminant sextic), and the three ``Brudno-type'' pencils $E,\delta E,\delta^2E$ ($\delta$ the cyclic symmetry $(x,y,z,u,v,w)\mapsto(y,z,x,v,w,u)$) are their rulings (verified by computation; not in \cite{Kuwata2007}).

\subsection{Artebani, Laface and Testa 2014}\label{sec:ALT}
Artebani, Laface and Testa \cite{ALT} compute the Picard lattices of the Kummer surfaces of Jacobians of genus-$2$ curves whose automorphism group contains a non-hyperelliptic involution (their Theorem~1). Their Example~3.3 is Bremner's surface: starting from Kuwata's curve $\mathcal C$, they show that its automorphism group is the dihedral group $D_6$ of order $12$ and that its two elliptic quotients have no complex multiplication, conclude that the Picard lattice of $V$ is isometric to $U(2)\oplus E_8(-1)^2\oplus\langle-12\rangle$, and observe that a basis of it had been given by Bremner's Theorem~3.3. So the identification of the lattice of Bremner's lines and conics with the full geometric N\'eron--Severi group, with his $19$ divisors as an integral basis, is theirs. Section~\ref{sec:NS} gives a new proof in Bremner's coordinates.

\section{The picture before this paper, re-read}\label{sec:picture}

We summarise what the papers surveyed in this part established, in the terms of Section~\ref{sec:objects}, and what the later work (ours, in Part~\ref{part:new}) adds to each item. The table is the skeleton of the paper.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}\toprule
object & known before & added below\\\midrule
\endhead
\bottomrule
\endfoot
the threefold $W$ & the $120$ planes (implicitly) & $710$ nodes, defect $95$, class group spanned by the planes (\S\ref{sec:geometry}); the secant-line correspondences (\S\ref{sec:secant})\\[2pt]
Bremner's surface $V$ & K3, $32$ lines, $24$ conics, $\NS$ of rank $19$ over $\Q(i)$ with a $\Z$-basis of the lattice they span; $\rho(V_{\bar\Q})=19$ (Kuwata); Kummer of $\Jac(\mathcal C)$, isogenous to $E\times E$; the lattice $\NS(V_{\bar\Q})$, with Bremner's divisors as a basis (Artebani--Laface--Testa, 2014) & a new proof that the lattice of the lines and conics is $\NS(V_{\bar\Q})$, with the Kummer structure explicit in Bremner's coordinates (\S\ref{sec:NS}); transcendental lattice and zeta function, and a second proof of $\rho=19$ (\S\ref{sec:geometry})\\[2pt]
the Brudno pencil & $\MW\cong\Z^3\times\Z/4$ over $\Q(i)(\lambda)$, generators over $\Q(\lambda)$ ``verified for fun'' & the generators generate; height pairing; the degree of a section as a quadratic form; all sections of degree $\le12$ (\S\ref{sec:sections})\\[2pt]
rational curves on $V$ & lines, conics, Bremner's four curves of degree $4$--$6$ (all such, by his Theorem 4.4), Delorme's nine, Choudhry's octic: ten curves up to symmetry & all smooth rational curves of degree $\le12$: $52$ new ones over $\Q$, with equations (\S\S\ref{sec:lattice}--\ref{sec:newcurves})\\[2pt]
elliptic fibrations of $V$ & the three Brudno-type pencils (rulings of the three quadrics) & $14$ types of rational pencils of degree $\le6$; the fibration $\varphi$ cut by the hyperplanes $x+y+Cz=u+v+Cw$, rank $2$ over $\Q(t)$ (\S\ref{sec:pencil})\\[2pt]
Bremner's conjecture & stated; proved for a quintic analogue & proved non-explicitly by later theory; explicit through degree $21$; the obstruction analysed (Part~\ref{part:bremner})\\[2pt]
Choudhry's surface $\Sch$ & the equations; a pencil of plane cubics; $26$ solutions & K3 with $42$ lines, $\rho=19$; the pencil has rank $0$; a polynomial family of degree $7$ (\S\ref{sec:Ch})\\[2pt]
the solutions & $10$ of LPS; Brudno's, Choudhry's tables; nine of the ten on $V$, Choudhry's on $\Sch$ & all $1003$ primitive solutions of height $\le10^5$, classified (Part~\ref{part:data}); $81$ on neither K3 surface; the conjecture on $W(\Q)$ (\S\ref{sec:shape})\\
\end{longtable}\addtocounter{table}{-1}}

Three reinterpretations are worth stating separately, because they change how the older results read.

\emph{Brudno's two families are one object.} The Brudno--Kaplansky curve $E_1$ is the fibre of the Brudno pencil at $\lambda=\infty$ (or $\lambda=0$), Brudno's quartic is the section $g_1+g_3+2T$ of the same pencil, and Brudno--Kaplansky's generator $P$ is the specialisation of Bremner's generator $g_1$ (Theorem~\ref{thm:quartic}, Remark on specialisation in \S\ref{sec:lattice-MW}). Brudno's involution $(m:n)\mapsto(-3(m+n):m+3n)$ is a linear symmetry of $V$.

\emph{The fifteen published parametrisations are ten curves.} Brudno's, Bremner's, Delorme's and Choudhry's polynomial families all lie on $V$, all are smooth rational curves, and up to the symmetries of $V$ they are ten distinct curves (Theorem~\ref{thm:known}); Delorme's conjugate pairs are exchanged by one of Bremner's involutions. All ten are sections of a Brudno-type pencil except Delorme's $S(7;11)$, $S(11;7)$, $S(8;8;a)$, $S(8;8;b)$, which are multisections.

\emph{Bremner's $19$ divisors are a basis of the full N\'eron--Severi group.} Bremner left open whether $\NS(V_{\C})$ is larger than the lattice of his lines and conics; Kuwata showed that it is not larger in rank, and Artebani, Laface and Testa \cite[Ex.~3.3]{ALT} that it is not larger at all: they identified the Picard lattice and stated that Bremner's Theorem~3.3 gives a basis of it. We give a new proof in Bremner's coordinates (Theorem~\ref{thm:H}). This result is what makes the enumeration of curves and the Mordell--Weil computations in Part~\ref{part:new} unconditional.

\part{Our discoveries}\label{part:new}
\section{The N\'eron--Severi lattice of $V$ over $\bar{\Q}$}\label{sec:NS}

Bremner proved that the $32$ lines and $24$ conics span a lattice of rank $19$ and gave a $\Z$-basis of it, his basis (17); Kuwata proved that the Picard number of $V$ over $\bar\Q$ is $19$. Together these say that Bremner's lattice has finite index in $\NS(V_{\bar\Q})$. That the index is one is also known: Artebani, Laface and Testa \cite[Ex.~3.3]{ALT} showed that the Picard lattice of $V$ is isometric to $U(2)\oplus E_8(-1)^2\oplus\langle-12\rangle$, and observed that a basis of it had been given in Bremner's Theorem~3.3. (Their lattice has discriminant of absolute value $48$, as does Bremner's, and this forces the index to be one.) They obtain the lattice from a general theorem on Kummer surfaces of curves of genus $2$ with extra automorphisms, the curve here having reduced automorphism group $S_3$.

In this section we give a new proof of this known result, carried out in Bremner's coordinates. It shares with theirs the passage through the N\'eron--Severi lattice of the abelian surface, of squarefree discriminant $6$, but finds that lattice inside the lattice of the lines and conics instead of from the automorphisms of the genus-$2$ curve. The argument uses the Kummer structure of $V$, which is of independent interest and is made explicit along the way; nothing in it depends on which abelian surface $V$ is the Kummer surface of, only on the fact that it is one.

\subsection{Statement}
Let $L_0\subset\NS(V_{\bar\Q})$ be the sublattice spanned by the classes of the $32$ lines and $24$ conics. Bremner's Theorem~3.3 says that $L_0$ is free of rank $19$ with basis
\begin{equation}\label{eq:basis17}
\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_5,\Gamma_6,\Gamma_7,\Gamma_8,\ \Gamma_9+\Gamma_{10},\ \Gamma_{19}+\Gamma_{20},\ \Gamma_{27}+\Gamma_{28},\ Q_1,Q_2,Q_5,\ \Gamma_9,\Gamma_{17},\Gamma_{25},\ Q_{13},Q_{15},Q_{17}
\end{equation}
and that every line and conic is an integral combination of these; we recomputed the $56\times56$ intersection matrix and the Gram matrix of \eqref{eq:basis17} from the equations, finding determinant $48$, signature $(1,18)$ and discriminant group $(\Z/2)^2\times\Z/12$ (Proposition~\ref{prop:geo-lattices}).

\begin{theorem}[Artebani--Laface--Testa {\cite[Ex.~3.3]{ALT}}]\label{thm:H}
$\NS(V_{\bar\Q})=L_0$. In particular $\NS(V_{\bar\Q})$ is defined over $\Q(i)$, has rank $19$ and discriminant $48$, and Bremner's basis \eqref{eq:basis17} is a $\Z$-basis of it.
\end{theorem}

The theorem is used throughout Sections~\ref{sec:sections}--\ref{sec:bremner-conj}; in particular it makes the Mordell--Weil computations and the enumeration of curves unconditional. Our proof occupies the rest of the section: \S\ref{sec:kummer-nodes} exhibits the Kummer structure, \S\ref{sec:kummer-NSA} computes the N\'eron--Severi lattice of the abelian surface inside $L_0$, and \S\ref{sec:H-proof} concludes.

\subsection{The sixteen nodes}\label{sec:kummer-nodes}
Among the $32$ lines, the intersection graph (two lines adjacent when they meet) is bipartite and $6$-regular, and its two parts
\begin{equation}\label{eq:S1S2}
\mathcal S_1=\{\Gamma_5,\dots,\Gamma_8,\ \Gamma_{13},\dots,\Gamma_{16},\ \Gamma_{21},\dots,\Gamma_{24},\ \Gamma_{29},\dots,\Gamma_{32}\},\qquad \mathcal S_2=\text{the other sixteen},
\end{equation}
are the only two sets of $16$ pairwise disjoint lines (a direct search over the $56\times56$ intersection matrix). Moreover
\begin{equation}\label{eq:halfsum}
\tfrac12\sum_{\Gamma\in\mathcal S_1}\Gamma\ \in L_0,\qquad \tfrac12\sum_{\Gamma\in\mathcal S_2}\Gamma\ \in L_0 :
\end{equation}
in the basis \eqref{eq:basis17} the first sum has coordinates $(6,\allowbreak 0,\allowbreak 0,\allowbreak -2,\allowbreak 0,\allowbreak 0,\allowbreak 0,\allowbreak -4,\allowbreak -4,\allowbreak -4,\allowbreak 6,\allowbreak 6,\allowbreak 6,\allowbreak 0,\allowbreak 0,\allowbreak 0,\allowbreak 0,\allowbreak 0,\allowbreak 0)$, all even, and similarly for the second. (Bremner's relation (11), $H\sim\frac14\sum_{i=1}^{32}\Gamma_i$, is the sum of the two.)

\begin{proposition}[Nikulin {\cite{Nikulin1975}}]\label{prop:nikulin-kummer}
Let $X$ be a complex K3 surface containing $16$ pairwise disjoint smooth rational curves $N_1,\dots,N_{16}$ such that $\frac12\sum N_a\in\NS(X)$. Then there is a complex torus $A$ and an isomorphism $X\cong\operatorname{Km}(A)$ under which $N_1,\dots,N_{16}$ are the exceptional curves of the resolution of $A/\{\pm1\}$. If $X$ is projective, $A$ is an abelian surface.
\end{proposition}

So $V=\operatorname{Km}(A)$ with the lines of $\mathcal S_1$ as nodes, for an abelian surface $A$; and also $V=\operatorname{Km}(A')$ with the lines of $\mathcal S_2$ as nodes. The two structures are exchanged by half of the $48$ symmetries (Proposition~\ref{prop:kummer-group}), so $A'\cong A$, and we work with $\mathcal S_1$. Each of $\mathcal S_1$, $\mathcal S_2$ is a $16_6$ configuration (each line of one set meets exactly six of the other), the classical configuration of the $16$ nodes and $16$ tropes of a Kummer quartic; indeed $V$ is the minimal resolution of a Kummer quartic by Kuwata's Theorem~5.1, and \eqref{eq:S1S2} recovers his nodes and tropes from Bremner's tables. The $16$ nodes carry an affine structure over $\F_2^4=A[2]$, determined by the $30$ ``even eights'' (subsets of $8$ nodes whose half-sum lies in $\NS$), and the $24$ conics pass through four nodes each, in three parallel classes of eight conics (three pairwise complementary $2$-dimensional subspaces of $A[2]$); all of this was computed on $L_0$ and is recorded in the scripts.

\subsection{$\NS(A)$ inside $\NS(V)$}\label{sec:kummer-NSA}
Let $\pi\colon\widetilde A\to V$ be the quotient map from the blow-up of $A$ at its $16$ points of order $2$, and $K\subset\NS(V)$ the \emph{Kummer lattice}, the saturation of the span of the $16$ nodes (of rank $16$, discriminant $2^6$). The following facts are due to Nikulin \cite{Nikulin1975} (see also \cite[\S3]{Morrison1984}): the map $\pi_*\colon H^2(A,\Z)\to H^2(V,\Z)$ is injective, multiplies intersection numbers by $2$, and has image the orthogonal complement $K^\perp$ of the nodes; it carries algebraic classes to algebraic classes and transcendental ones to transcendental ones, so that
\begin{equation}\label{eq:pistar}
\NS(V)\cap K^\perp=\pi_*\NS(A)\cong\NS(A)(2),\qquad T(V)\cong T(A)(2),
\end{equation}
where $M(2)$ denotes the lattice $M$ with its form multiplied by $2$. In particular $\rho(V)=16+\rho(A)$.

We computed $L_0\cap K^\perp$, the orthogonal complement of the $16$ nodes inside Bremner's lattice: it has rank $3$, and in a suitable basis its Gram matrix is
\begin{equation}\label{eq:NSA2}
\begin{pmatrix}-4&6&6\\6&-12&-6\\6&-6&-8\end{pmatrix}=2\begin{pmatrix}-2&3&3\\3&-6&-3\\3&-3&-4\end{pmatrix},\qquad\text{of determinant }48=2^3\cdot6 .
\end{equation}
More concretely, each conic $C$ through the four nodes $N_a$, $a\in\Omega_C$, gives the class $2C+\sum_{a\in\Omega_C}N_a\in K^\perp$, which is $\pi_*$ of the class of an elliptic curve $D_C\subset A$ (an elliptic curve through four points of order $2$, whose image in $V$ is the conic). The $24$ conics give six such classes, and choosing
\[
e_1=D_{Q_2},\qquad e_2=D_{Q_{10}},\qquad f=D_{Q_1},\qquad f'=D_{Q_7}
\]
one finds, after dividing the intersection numbers by $2$,
\[
e_1^2=e_2^2=f^2=f'^2=0,\quad e_1e_2=1,\quad e_1f=3,\quad e_2f=1,\quad e_1f'=1,\quad e_2f'=3,\quad ff'=4 .
\]
These are exactly the intersection numbers of $E_1\times0$, $0\times E_2$, the graph of a cyclic isogeny $\varphi\colon E_1\to E_2$ of degree $3$ and the graph of its dual on a product $E_1\times E_2$; and $\langle e_1,e_2,f\rangle$ has Gram matrix $\bigl(\begin{smallmatrix}0&1&3\\1&0&1\\3&1&0\end{smallmatrix}\bigr)$, of determinant $6$, isometric to the lattice in \eqref{eq:NSA2}. The $16$ tropes (the lines of $\mathcal S_2$) all have $\pi_*$-class $e_1-e_2+f$, of square $2$, the class of a principal polarisation; so $A=\operatorname{Jac}(\mathcal C)$ for a curve $\mathcal C$ of genus $2$ with two bielliptic quotients $E_1,E_2$ joined by a $3$-isogeny --- Kuwata's curve, with $E_1$ and $E_2$ in the isogeny class of $320\mathrm f2$ (Remark~\ref{rem:geo-kummer}).

\subsection{Proof of Theorem~\ref{thm:H}}\label{sec:H-proof}
By Kuwata \cite[Cor.~5.2]{Kuwata2007}, $\rho(V_{\bar\Q})=19$, so $\rho(A)=3$ by \eqref{eq:pistar}. The lattice $L'=\frac12(L_0\cap K^\perp)$ of \eqref{eq:NSA2}, of rank $3$ and discriminant $6$, is contained in $\NS(A)$ via \eqref{eq:pistar}: $L_0\cap K^\perp\subset\NS(V)\cap K^\perp=\pi_*\NS(A)$. Since both have rank $3$, the index $k'=[\NS(A):L']$ is finite and $|\operatorname{disc}\NS(A)|=6/k'^2$. The discriminant of an integral lattice is an integer and $6$ is squarefree, so $k'=1$ and $\NS(A)=L'$, $|\operatorname{disc}\NS(A)|=6$.

Now $H^2(A,\Z)$ is unimodular, so $|\operatorname{disc}T(A)|=|\operatorname{disc}\NS(A)|=6$, and $T(A)$ has rank $6-3=3$; by \eqref{eq:pistar}, $|\operatorname{disc}T(V)|=2^3\cdot6=48$. Since $H^2(V,\Z)$ is unimodular, $|\operatorname{disc}\NS(V_{\bar\Q})|=|\operatorname{disc}T(V)|=48$. But $L_0\subset\NS(V_{\bar\Q})$ has the same rank and discriminant $48$, so the index is $1$. \qed

\begin{remark}
(a) The proof needs Kuwata's $\rho=19$ only to know $\rho(A)=3$, i.e.\ that $E_1$ has no complex multiplication; everything else is a computation inside $L_0$. The same computation shows $T(A)\cong U\oplus\langle6\rangle$ and $T(V)\cong U(2)\oplus\langle12\rangle$, as recorded in Proposition~\ref{prop:geo-lattices}, now unconditionally. (b) The discriminant form of $L_0$ does admit three isotropic elements of order $2$, i.e.\ there are three even overlattices of index $2$ lattice-theoretically; the theorem says that none of them is realised by divisors on $V$. (c) Over $\Q$: complex conjugation acts on $L_0$ through its permutation of the $56$ curves, and $\NS(V_\Q)=L_0^{c}$ is the lattice of rank $13$ and discriminant $768$ of Bremner's Corollary, with basis $\Lambda_1,\dots,\Lambda_{13}$.
\end{remark}

\subsection{Bremner's question}
Bremner \cite[p.~547]{Bremner1981} computed $\NS(V)$ over $\Q(i)$ and wrote that the full N\'eron--Severi group over $\C$ ``may well'' be the same, suggesting that the methods of Cassels--Ellison--Pfister \cite{CEP1971} for the rank of an elliptic curve over $\C(\lambda)$ might decide it. The question was settled by Kuwata for the rank and by Artebani, Laface and Testa for the lattice; we add a second proof of each.

\begin{corollary}[Kuwata; Artebani--Laface--Testa]\label{cor:rho19}
$\rho(V_\C)=19$, and $\NS(V_\C)=\NS(V_{\Q(i)})$ with Bremner's basis \eqref{eq:basis17}.
\end{corollary}

\begin{proof}
The equality of lattices is Theorem~\ref{thm:H}, given $\rho=19$. For $\rho=19$ we give two proofs. The first is Kuwata's \cite[Cor.~5.2]{Kuwata2007}: $V=\operatorname{Km}(\operatorname{Jac}\mathcal C)$ with $\operatorname{Jac}\mathcal C$ isogenous to $E\times E$ for an elliptic curve $E$ without complex multiplication, so $\rho(\operatorname{Jac}\mathcal C)=3$ and $\rho(V)=16+3=19$. The second, which is new, uses only point counts and the known classes. Let $p\in\{3,7\}$. Frobenius acts on the $19$ classes of the lines and conics as complex conjugation does (trace $7$), and the counts $\#V(\F_{p^k})$ for $k=1,2,3$, obtained by direct enumeration (\S\ref{sec:geo-V}), determine the characteristic polynomial of Frobenius on the $3$-dimensional complement of $\NS\otimes\Q_\ell$ in $H^2_{\mathrm{et}}(V_{\bar\Q},\Q_\ell)$: it is $(1-pT)(1-(a_p^2-2p)T+p^2T^2)$ with $a_3=a_7=-2$ (Theorem~\ref{thm:geo-zeta}). The quadratic factor has roots $\alpha_p^2,\beta_p^2$ with $\alpha_p+\beta_p=a_p$, $\alpha_p\beta_p=p$, and discriminant $a_p^2(a_p^2-4p)$; the roots are not $p$ times a root of unity ($\cos\theta=a_p/2\sqrt p$ is not a rational multiple of $\pi$), and they generate $\Q(\sqrt{-2})$ for $p=3$ and $\Q(\sqrt{-6})$ for $p=7$. If $\rho(V_{\bar\Q})$ were $20$, $V$ would be a singular K3 surface: its transcendental lattice $T$ of rank $2$ has complex multiplication by one imaginary quadratic field $K$, and for every good $p$ the two Frobenius eigenvalues on $T\otimes\Q_\ell$ generate $K$, while the twentieth algebraic class has eigenvalue $p$ times a root of unity. The eigenvalues on $T\otimes\Q_\ell$ would therefore be $\alpha_p^2,\beta_p^2$ for both $p=3$ and $p=7$, generating two different fields. Hence $\rho(V_{\bar\Q})\le19$, and $\rho=19$ since $L_0$ has rank $19$.
\end{proof}

By Shioda--Tate, the corollary is equivalent to the statement that the Brudno pencil has Mordell--Weil rank $3$ over $\C(\lambda)$, which is the form in which Bremner posed the question; the route through $\C(\lambda)$ itself is not needed.

\subsection{The Kummer group}\label{sec:kummer-group}
The identification of \S\ref{sec:kummer-NSA} makes the automorphisms of $V$ coming from $A$ explicit. Write $H_1(A,\Z)=\Z^4$ in a basis adapted to $\varphi_*=\operatorname{diag}(1,3)$, so that $\operatorname{End}(A)=\bigl\{\bigl(\begin{smallmatrix}a&b\\3c&d\end{smallmatrix}\bigr)\bigr\}$ is the Eichler order of level $3$ in $M_2(\Z)$, acting on $H_1$ by $\bigl(\begin{smallmatrix}a&0&3b&0\\0&a&0&b\\c&0&d&0\\0&3c&0&d\end{smallmatrix}\bigr)$, on $H^2(A)=\Lambda^2H_1\supset\NS(A)$ by the induced map, and on $A[2]=H_1/2$ by reduction. A unit of the order ($ad-3bc=\pm1$) induces an automorphism of $V$; a translation by a point of order $2$ induces an automorphism acting trivially on $\pi_*H^2(A)$ and permuting the nodes. Transporting these actions to the finite-index sublattice $\pi_*\NS(A)\oplus\langle N_a\rangle$ of $\NS(V)$ and extending, every unit and every translation gives an \emph{integral} isometry of $\NS(V)$ --- a non-trivial consistency check of the identification.

\begin{proposition}\label{prop:kummer-group}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $24$ symmetries of $V$ preserving $\mathcal S_1$ form the group $(\Z/2)^2\rtimes S_3\cong S_4$ (a semidirect product, not a direct one), where $S_3=\bigl\langle\bigl(\begin{smallmatrix}1&0\\3&-1\end{smallmatrix}\bigr),\bigl(\begin{smallmatrix}1&-1\\0&-1\end{smallmatrix}\bigr)\bigr\rangle\subset\Gamma_0(3)^{\pm}/\{\pm1\}$ and $(\Z/2)^2$ is the group of the four $\Q$-rational translations by points of order $2$; the other $24$ symmetries interchange $\mathcal S_1$ and $\mathcal S_2$.
\item The twelve remaining translations are non-linear automorphisms of $V$ defined over $\Q(i)$.
\item All $158$ fibrewise involutions of pencils of degree $\le8$ \textup(\S\ref{sec:conjecture}\textup) that preserve the set of $32$ lines are elements of the group in \textup{(a)}.
\item The elements $r_0=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)$, $T=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$, $U=\bigl(\begin{smallmatrix}1&0\\3&1\end{smallmatrix}\bigr)$ are $\Q$-rational automorphisms of $V$ that are neither symmetries nor pencil involutions; they send the rational lines of $\mathcal S_2$ to smooth rational curves of degree $25$ and the rational conics to curves of degrees $26$ and $50$. Each is a product of a symmetry and a conjugate of a single pencil involution of degree $\le8$; the reflection $\bigl(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\bigr)$ and the unit of order $3$ send lines to curves of degrees $97$ and $385$ and are products of three such factors.
\item Since $T$ and $U^{-1}$ generate $\Gamma_0(3)/\{\pm1\}\cong\Z*\Z/3$ together with $r_0$, the $\Q$-rational Kummer group $\bigl(\Gamma_0(3)^{\pm}\ltimes(\Z/2)^2\bigr)/\{\pm1\}$ of $\mathcal S_1$ \textup(and, through a switch, of $\mathcal S_2$\textup) is contained in the group generated by the symmetries and the $\Q$-rational pencil involutions of degree $\le8$.
\item Greedy descent by \textup(symmetry-conjugated\textup) pencil involutions brings every image curve of \textup{(d)} back to a line or conic in at most two steps \textup($25\to1$, $26\to2$, $50\to2$, $97\to25\to1$, $385\to25\to1$, $722\to50\to2$\textup), the degree decreasing strictly at every step.
\end{enumerate}
\end{proposition}

\begin{proof}
All statements are finite computations on $\NS(V)$ with the explicit $19\times19$ matrices just described (scripts in \texttt{computations/kummer\_structure/}); (d) and (f) use the enumeration of curves and involutions of Sections~\ref{sec:lattice} and~\ref{sec:bremner-conj}, and the fact that an automorphism maps a smooth rational curve to a smooth rational curve of the degree given by its matrix.
\end{proof}

Item (f) is a non-trivial test of Bremner's conjecture on $160$ explicit curves of degrees between $25$ and $722$; item (e) says that the Kummer structure produces no automorphism beyond those Bremner's construction already supplies, which will matter in \S\ref{sec:conerun}.

\section{The Mordell--Weil lattice of the Brudno pencil and the degree of a section}\label{sec:sections}

\subsection{Heights and generators}\label{sec:lattice-MW}
The discriminant of \eqref{eq:W} is $-160000\,B^2P^4Q^4(5PQ-B^2)$, of degree $24$ in $\lambda$, so \eqref{eq:W} is a minimal model of the K3 surface (Euler characteristic $\chi=2$) with no singular fibre at $\infty$: fibres $\mathrm I_4$ at the four roots of $PQ$, $\mathrm I_2$ at $\lambda=\pm1$, $\mathrm I_1$ at the four roots of $5PQ-B^2=9\lambda^4-30\lambda^3+47\lambda^2-30\lambda+9$. We use Shioda's height pairing \cite{Shioda1990}: for sections $S,S'$,
\begin{equation}\label{eq:height}
\langle S,S\rangle=4+2\,(S\cdot O)-\sum_v\contr_v(S),\qquad
\langle S,S'\rangle=2+(S\cdot O)+(S'\cdot O)-(S\cdot S')-\sum_v\contr_v(S,S'),
\end{equation}
with the usual local contributions ($\contr_v(S)=i(n-i)/n$, $\contr_v(S,S')=i(n-j)/n$ for $i\le j$, when $S,S'$ meet the components $i,j$ of an $\mathrm I_n$ fibre, the components being numbered cyclically from the identity component). Component indices were read off the valuations of the $x$-coordinate on the model \eqref{eq:W}; the orientation is fixed by requiring $T$ to meet component $+1$ at all four $\mathrm I_4$ fibres. One finds $S\cdot O=0$ for $S\in\{T,g_1,g_2,g_3\}$, the component data $T:(1,1;1,1)$, $g_1:(2,0;1,1)$, $g_2:(0,1;1,0)$, $g_3:(3,0;1,0)$ (at the $P$-fibres, the $Q$-fibres, $\lambda=1$, $\lambda=-1$ respectively), and the Gram matrix
\begin{equation}\label{eq:gram}
\bigl(\langle g_i,g_j\rangle\bigr)=\begin{pmatrix}1&-\tfrac12&-\tfrac12\\-\tfrac12&2&\tfrac12\\-\tfrac12&\tfrac12&2\end{pmatrix},\qquad \det=3,\qquad
\langle S,S\rangle=n_1^2+2n_2^2+2n_3^2-n_1n_2-n_1n_3+n_2n_3 .
\end{equation}
(All of this was checked exactly in function-field arithmetic, and cross-checked against $\langle S,S\rangle=(4+2\,(4S\cdot O))/16$, since $4S$ meets the identity component everywhere, and against the homomorphism property of the component map.)

\begin{lemma}\label{lem:generate}
Then $g_1,g_2,g_3$ generate $\mathcal E(\Q(\lambda))$ modulo torsion, and $\mathcal E(\Q(\lambda))=\langle g_1,g_2,g_3\rangle\oplus\langle T\rangle\cong\Z^3\times\Z/4$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:H}, $\NS(V_{\bar\Q})=\NS(V_{\Q(i)})$ has discriminant $48$, and by the Shioda--Tate sequence every section of $\mathcal E$ over $\bar\Q(\lambda)$ is defined over $\Q(i)$, so the geometric Mordell--Weil lattice is $\MW(\Q(i)(\lambda))$, of rank $3$ with torsion $\Z/4$ (Theorem 3.2). Shioda's determinant formula $|\det\NS|=|\det\MW|\cdot\prod_v n_v/|\mathcal E_\tors|^2$ (with $n_v=4,4,4,4,2,2$ for the reducible fibres) gives $\det\MW(\Q(i)(\lambda))=48\cdot4^2/(4^4\cdot2^2)=3/4$. Since $\det\langle g_1,g_2,g_3\rangle=3$, the sublattice $\langle g_1,g_2,g_3\rangle$ has index $2$ in $\MW(\Q(i)(\lambda))$. Now $\mathcal E(\Q(\lambda))$ contains $g_1,g_2,g_3$ and the whole torsion subgroup $\langle T\rangle$ of $\mathcal E(\Q(i)(\lambda))$, and it is a proper subgroup of $\mathcal E(\Q(i)(\lambda))$ because the line $\Gamma_9$ is a section defined over $\Q(i)$ but not over $\Q$. Hence $\mathcal E(\Q(\lambda))/\tors$ is a proper sublattice of $\MW(\Q(i)(\lambda))$ containing a sublattice of index $2$, so it equals $\langle g_1,g_2,g_3\rangle$.
\end{proof}

\begin{remark}
The lattice spanned by the lines and conics is primitive of rank $19$ with discriminant $48$, matching the Picard lattice $U(2)\oplus E_8^2\oplus\langle-12\rangle$ recorded in \cite{ALT}. The lemma turns Bremner's ``verified for fun'' into a proof. The heights are $\langle g_1,g_1\rangle=1$, $\langle g_2,g_2\rangle=\langle g_3,g_3\rangle=2$.
\end{remark}

\begin{remark}[specialisation at $\lambda=\infty$]
The fibres of \eqref{eq:W} at $\lambda=0$ and $\lambda=\infty$ (interchanged by the symmetry $\lambda\mapsto1/\lambda$) are both $y^2=x^3-16x^2+100x$, which is $E_1=480\mathrm{f}4$ ($c_4=-704$, $c_6=-198656$, $\Delta=-23040000$). Although Bremner's map has $\lambda$ in a denominator, $\omega\equiv0\bmod\lambda$ and the specialisation at $\lambda=0$ is a genuine isomorphism $E_0\to\mathcal E_0$. The specialisation homomorphism $\mathcal E(\Q(\lambda))\to\mathcal E_0(\Q)$ has kernel of rank $2$ ($g_2\mapsto3T$, $g_3-g_1\mapsto2T$) and image all of $\mathcal E_0(\Q)=\langle g_1\rangle\times\langle T\rangle$, with $g_1\mapsto P$ (height $0.516278\ldots$, the regulator of $480\mathrm{f}4$). Mapping back to $V$, $g_1,2g_1,\dots,6g_1$ give exactly the solutions $P,\dots,6P$ of Table~\ref{tab:multiples}. So Brudno--Kaplansky's generator is the specialisation of Bremner's $g_1$.
\end{remark}

\subsection{The degree formula}
Let $\gamma=-g_1+g_2+g_3$; then $\langle\gamma,\gamma\rangle=8$ and $\langle\gamma,S\rangle=-2n_1+3n_2+3n_3$.

\begin{theorem}[degree of a section]\label{thm:degree}
For every section $S=n_1g_1+n_2g_2+n_3g_3+kT$ of the Brudno pencil, the curve $C_S\subset\PP^5$ has degree
\begin{equation}\label{eq:degree}
\begin{aligned}
\deg C_S&=2\langle S,S\rangle-\langle\gamma,S\rangle+1=2\langle S-\gamma/4,\;S-\gamma/4\rangle\\
&=2n_1^2+4n_2^2+4n_3^2-2n_1n_2-2n_1n_3+2n_2n_3+2n_1-3n_2-3n_3+1 .
\end{aligned}
\end{equation}
In particular the degree does not depend on the torsion part $k$, $\deg C_S\equiv n_2+n_3+1\pmod2$, $\deg C_S=1$ exactly for the eight lines $S\in\{kT,-g_1+kT\}$, and there is no section of degree $3$ or $12$.
\end{theorem}

\begin{proof}
We use the following facts, all verified exactly against the $56\times56$ intersection matrix of the lines and conics (which span $\NS(V_{\Q(i)})\otimes\Q$).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $H\sim\Gamma_1+\Gamma_5+Q_1+Q_2+Q_5$ (Bremner, Appendix II: $\Pi-\Gamma_1-\Gamma_5\sim Q_1+Q_2+Q_5$, $\Pi$ his notation for the hyperplane class). Here $\Gamma_5=O$ and $Q_5$ is the identity component of the $\mathrm I_2$ fibre at $\lambda=1$ ($Q_5\cdot\Gamma_5=1$).
\item By \eqref{eq:lines-sections}, $[\Gamma_1]=-g_1+T$, $[Q_1]=g_2+T$, $[Q_2]=g_3+3T$, so $[\Gamma_1]+[Q_1]+[Q_2]\equiv\gamma$ modulo torsion; $\Gamma_1\cdot O=0$, $Q_1\cdot O=Q_2\cdot O=1$. The fibre components met by $(\Gamma_1,Q_1,Q_2)$ are $(3,1,2)$ at each $P$-fibre, $(1,2,3)$ at each $Q$-fibre, $(0,0,0)$ at $\lambda=1$ and $(0,1,1)$ at $\lambda=-1$.
\item For a section $S$, by (1),
\[
\deg C_S=H\cdot S=S\cdot O+\sum_{C\in\{\Gamma_1,Q_1,Q_2\}}C\cdot S+S\cdot Q_5 .
\]
By \eqref{eq:height}, $C\cdot S=2+C\cdot O+S\cdot O-\langle C,S\rangle-\sum_v\contr_v(C,S)$, and $S\cdot Q_5=[\,i_1(S)=0\,]$, where $i_1(S)$ is the component met at $\lambda=1$. Summing, and using that torsion is orthogonal to everything,
\[
\deg C_S=4(S\cdot O)+8-\langle\gamma,S\rangle-\sum_v\sum_C\contr_v(C,S)+[\,i_1(S)=0\,].
\]
By \eqref{eq:height} again, $4(S\cdot O)=2\langle S,S\rangle-8+2\sum_v\contr_v(S)$, so
\[
\deg C_S=2\langle S,S\rangle-\langle\gamma,S\rangle+\sum_v\Bigl(2\contr_v(S)-\sum_C\contr_v(C,S)\Bigr)+[\,i_1(S)=0\,].
\]
\item The fibre terms are evaluated with (2). At an $\mathrm I_4$ fibre the three curves meet the components $\{1,2,3\}$, and for $S$ on component $i=1,2,3$ one has $2\cdot\tfrac34-(\tfrac34+\tfrac12+\tfrac14)=2\cdot1-(\tfrac12+1+\tfrac12)=2\cdot\tfrac34-(\tfrac14+\tfrac12+\tfrac34)=0$, while for $i=0$ all terms vanish. At $\lambda=-1$ exactly two of the curves meet component $1$, so the term is $2\cdot\tfrac12-2\cdot\tfrac12=0$ if $S$ meets component $1$ and $0$ otherwise. At $\lambda=1$ no $C$ meets component $1$, so the term $2\contr_1(S)+[\,i_1(S)=0\,]$ equals $1$ whether $i_1(S)=0$ or $1$. Hence $\deg C_S=2\langle S,S\rangle-\langle\gamma,S\rangle+1$, and the remaining expressions follow from \eqref{eq:gram} and $\langle\gamma,\gamma\rangle=8$.
\end{enumerate}
The last assertions: the quadratic form $2\langle S-\gamma/4,S-\gamma/4\rangle$ is positive definite, its minimum value $1$ is attained exactly at $(0,0,0)$ and $(-1,0,0)$, the parity statement is read off \eqref{eq:degree}, and the values $3$ and $12$ are not represented (enumeration of the finitely many lattice points with $\deg\le12$).
\end{proof}

Conceptually, $\gamma$ is the Mordell--Weil class of the restriction of $H$ to the generic fibre: $E_\lambda\subset\PP^3$ is a space quartic, a plane section of it is a divisor of degree $4$ whose sum in the group law (with origin $\Gamma_5$) is $\gamma$ modulo torsion; the formula is then the standard expression of $H\cdot S$ through the height pairing. The theorem was discovered empirically on all $1372$ sections with $|n_i|\le3$ and all $2916$ sections with $|n_i|\le4$ (degrees up to $289$), on each of which the six binary forms were computed and checked on $V$; no torsion correction was ever needed.

\subsection{The action of the symmetries on sections}\label{sec:action}
Exactly $32$ of the $96$ signed permutations ($16$ projectively) preserve the Brudno pencil; the other $64$ carry it to $\delta E$ or $\delta^2E$, the rulings of the other two quadrics of \eqref{eq:V}. The stabiliser acts on $\PP^1_\lambda$ through the Klein four-group $\{\lambda,\,1/\lambda,\,(2\lambda-3)/(3\lambda-2),\,(3\lambda-2)/(2\lambda-3)\}$; the elements acting trivially on $\lambda$ act on every fibre as translations by torsion (e.g.\ $(x,y,z,u,v,w)\mapsto(-x,y,z,-u,v,w)$ is $+2T$ and $\mapsto(-x,-z,y,u,w,-v)$ is $+T$), so $S,S+T,S+2T,S+3T$ are always symmetric images of one another. On the lattice part the stabiliser acts through
\begin{gather*}
\sigma_1\colon(n_1,n_2,n_3)\mapsto(n_1,n_3,n_2)\qquad[\lambda\mapsto1/\lambda],\\
\sigma_2\colon(n_1,n_2,n_3)\mapsto(-n_1+n_2+n_3-1,\,n_2,\,n_3)\qquad[\lambda\mapsto(3\lambda-2)/(2\lambda-3)],
\end{gather*}
both of which fix $\gamma/4=(-\tfrac14,\tfrac14,\tfrac14)$, as they must by Theorem~\ref{thm:degree}. (All of this was verified on random sections; the action is affine, $S\mapsto A_gS+t_g$.) A symmetry outside the stabiliser can map a section of $E$ to a section of $E$ only if the curve is also a section of $\delta E$ or $\delta^2E$; this was decided by an exact geometric test (reparametrise and compare), and no identification beyond those listed in Table~\ref{tab:sections} occurs. For a curve $C$ we call $(C\cdot E,\,C\cdot\delta E,\,C\cdot\delta^2E)$ its \emph{tridegree}; for a section of $E$ the second and third entries are the degrees of $\lambda\circ\delta^{-1}$ and $\lambda\circ\delta^{-2}$ on the curve.

\subsection{All sections of degree $\le12$}
Since the form $\langle S,S\rangle-\tfrac12\langle\gamma,S\rangle$ is positive definite, $\deg C_S\le12$ forces $|n_i|\le3$ (in fact all solutions have $|n_i|\le2$). Enumerating gives $36$ lattice classes, i.e.\ $144$ sections with torsion, in $12$ orbits under the stabiliser (Table~\ref{tab:sections}). Completeness of the list is conditional only on Lemma~\ref{lem:generate}.

\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Sections of the Brudno pencil of degree $\le12$, as $S=n_1g_1+n_2g_2+n_3g_3+kT$ (zero section $\Gamma_5$; the degree does not depend on $k$). One row per orbit of the stabiliser of the pencil; the orbit consists of the listed lattice classes with all four values of $k$.}\label{tab:sections}
\begin{tabular}{@{}cllcl>{\raggedright\arraybackslash}p{4.6cm}@{}}\toprule
orbit & $(n_1,n_2,n_3)$ & $\langle S,S\rangle$ & $\deg$ & tridegree & identification\\\midrule
0 & $(0,0,0),(-1,0,0)$ & $0,1$ & 1 & $(1,1,1)$ & lines $\Gamma_1,\dots,\Gamma_8$\\
1 & $(0,1,0),(0,0,1)$ & $2,2$ & 2 & $(1,0,1)$ & conics $Q_1,Q_2,Q_3,Q_4,Q_7,Q_8,Q_9,Q_{11}$\\
2 & $(1,0,1),(1,1,0),(-1,0,1),(-1,1,0)$ & $2,2,4,4$ & 4 & $(1,1,2)$ & Brudno's quartic ($=$ Bremner (i), $S(4;4;a)$, $S(4;4;b)$)\\
3 & $(0,1,1),(1,1,1)$ & $5,4$ & 5 & $(1,1,1)$ & Bremner (ii) $=$ Delorme $S(5;1)$\\
4 & $(1,0,0),(-2,0,0)$ & $1,4$ & 5 & $(1,3,3)$ & Bremner (iii) $=$ Delorme $S(5;9)$\\
5 & $(-1,-1,0),(-1,0,-1)$ & $2,2$ & 6 & $(1,5,4)$ & Bremner (iv)\\
6 & $(0,-1,1),(0,1,-1),(-1,-1,1),(-1,1,-1)$ & $3,3,4,4$ & 7 & $(1,4,4)$ & \textbf{new}; carries $\#1,2,3,22,27,33,42,54,72$\\
7 & $(0,-1,0),(0,0,-1),(-2,-1,0),(-2,0,-1)$ & $2,2,4,4$ & 8 & $(1,6,5)$ & Choudhry's octic ($=-g_2$)\\
8 & $(-1,1,1),(2,1,1)$ & $8,5$ & 9 & $(1,3,3)$ & Delorme $S(9;5)$\\
9 & $(2,0,1),(2,1,0),(-2,0,1),(-2,1,0)$ & $4,4,8,8$ & 10 & $(1,4,5)$ & \textbf{new}; carries $\#2,27$\\
10 & $(0,0,2),(0,2,0),(1,0,2),(1,2,0)$ & $8,8,7,7$ & 11 & $(1,4,4)$ & \textbf{new}; carries $\#2,4,8$\\
11 & $(1,-1,1),(1,1,-1),(-2,-1,1),(-2,1,-1)$ & $4,4,7,7$ & 11 & $(1,6,6)$ & \textbf{new}; carries $\#2,20$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:sections}
Assume Lemma~\ref{lem:generate}. Up to the symmetries of $V$, the rational curves on $V$ that are sections of the Brudno pencil and have degree $\le12$ are exactly the twelve of Table~\ref{tab:sections}. Eight of them are the known curves \textup(the lines, the conics, and the six curves of Theorem~\ref{thm:known} that are sections\textup); the four others, of degrees $7,10,11,11$, are new.
\end{theorem}

The parameter of every section curve is $\lambda$ itself: writing $\lambda=m/n$, the six coordinates are binary forms $f_i(m,n)$ of degree $\deg C_S$ (content removed, sign normalised). For the degree-$7$ curve, the representative $S=-g_2+g_3=(0,-1,1,0)$ gives
\begin{align*}
x &= 27m^{7} - 108m^{6}n + 189m^{5}n^{2} - 152m^{4}n^{3} + 47m^{3}n^{4} + 10m^{2}n^{5} - 11mn^{6} + 2n^{7},\\
y &= -9m^{7} - 3m^{6}n + 91m^{5}n^{2} - 169m^{4}n^{3} + 149m^{3}n^{4} - 73m^{2}n^{5} + 21mn^{6} - 3n^{7},\\
z &= -18m^{7} + 117m^{6}n - 254m^{5}n^{2} + 295m^{4}n^{3} - 210m^{3}n^{4} + 87m^{2}n^{5} - 18mn^{6} + n^{7},\\
u &= -18m^{7} + 69m^{6}n - 106m^{5}n^{2} + 119m^{4}n^{3} - 104m^{3}n^{4} + 61m^{2}n^{5} - 20mn^{6} + 3n^{7},\\
v &= 27m^{7} - 114m^{6}n + 241m^{5}n^{2} - 298m^{4}n^{3} + 213m^{3}n^{4} - 86m^{2}n^{5} + 19mn^{6} - 2n^{7},\\
w &= -9m^{7} + 75m^{6}n - 159m^{5}n^{2} + 155m^{4}n^{3} - 75m^{3}n^{4} + 21m^{2}n^{5} - 5mn^{6} + n^{7}.
\end{align*}

with $x^6+y^6+z^6=u^6+v^6+w^6$ and $x^2+y^2+z^2=u^2+v^2+w^2$ identically. It passes through nine of the $74$ solutions of Appendix~\ref{app:table}: $(m,n)=(1,3)$ gives Subba Rao's $\#1$, $(3,2)$ gives $\#2$, $(1,4)$ gives $\#3$, $(-1,3)$ gives $\#22$, $(3,7)$ gives $\#27=\sol{177}{281}{508}{148}{299}{507}$, $(2,1)$ gives $\#33$, $(3,1)$ gives $\#42=\sol{353}{375}{770}{158}{501}{763}$, $(7,3)$ gives $\#54$ and $(4,1)$ gives $\#72$. After Brudno's quartic ($19$ of $74$) it is the most ``productive'' known curve in this range; $\#27$ and $\#42$ lie on no previously published curve. The degree-$10$ curve, representative $S=-2g_1+g_3=(-2,0,1,0)$, is
\begin{align*}
x &= 585m^{10} - 3606m^{9}n + 11770m^{8}n^{2} - 23192m^{7}n^{3} + 28046m^{6}n^{4} - 16020m^{5}n^{5}\\
&\quad  - 6048m^{4}n^{6} + 19656m^{3}n^{7} - 16767m^{2}n^{8} + 7290mn^{9} - 1458n^{10},\\
y &= 135m^{10} - 2145m^{9}n + 9443m^{8}n^{2} - 23460m^{7}n^{3} + 39530m^{6}n^{4} - 50022m^{5}n^{5}\\
&\quad  + 50994m^{4}n^{6} - 41796m^{3}n^{7} + 25839m^{2}n^{8} - 10449mn^{9} + 2187n^{10},\\
z &= -468m^{10} + 2190m^{9}n - 2703m^{8}n^{2} - 4684m^{7}n^{3} + 23172m^{6}n^{4} - 41448m^{5}n^{5}\\
&\quad  + 44622m^{4}n^{6} - 31428m^{3}n^{7} + 14904m^{2}n^{8} - 4374mn^{9} + 729n^{10},\\
u &= 324m^{10} - 3186m^{9}n + 11061m^{8}n^{2} - 20200m^{7}n^{3} + 18900m^{6}n^{4} - 1404m^{5}n^{5}\\
&\quad  - 20898m^{4}n^{6} + 30456m^{3}n^{7} - 23328m^{2}n^{8} + 10206mn^{9} - 2187n^{10},\\
v &= 333m^{10} - 783m^{9}n - 1799m^{8}n^{2} + 13668m^{7}n^{3} - 33674m^{6}n^{4} + 47526m^{5}n^{5}\\
&\quad  - 41202m^{4}n^{6} + 21060m^{3}n^{7} - 4131m^{2}n^{8} - 1215mn^{9} + 729n^{10},\\
w &= -603m^{10} + 3534m^{9}n - 9974m^{8}n^{2} + 20044m^{7}n^{3} - 33442m^{6}n^{4} + 48336m^{5}n^{5}\\
&\quad  - 55584m^{4}n^{6} + 46980m^{3}n^{7} - 26811m^{2}n^{8} + 9234mn^{9} - 1458n^{10}.
\end{align*}

The two curves of degree $11$ are given in Appendix~\ref{app:classes}; the full list of the $144$ sections with their forms is in the accompanying data (Appendix~\ref{app:comp}).

\begin{remark}
The new curves are not far from the old ones in the lattice: the degree-$7$ orbit is $\iota_{\Gamma_3+Q_1}(C_{\mathrm{Br}})$, the degree-$10$ orbit is $\iota_{\Gamma_3+Q_1}(\text{Bremner (iii)})$, and the two degree-$11$ orbits are $\iota_{\Gamma_3+Q_1}(C_{\mathrm{Br}})$ and $\iota_{\Gamma_3+Q_1}(\text{Bremner (iv)})$ up to symmetry, where $\iota_{C_1+C_2}$ is Bremner's involution $R\mapsto C_1+C_2-R$ (\S\ref{sec:involutions}). The negatives of the quartic sections $(1,0,1)+kT$, $(1,1,0)+kT$ are sextics (orbit $5$), while the negatives of $(-1,0,1)+kT$, $(-1,1,0)+kT$ have degree $14$ by Theorem~\ref{thm:degree}. On the fibre $\lambda=3$, which carries seven of the $74$ solutions, $\mathcal E_3(\Q)\cong\Z^2\times\Z/4$ with basis $g_1,g_2$ (the specialisation has $g_3=g_1+T$) and $\#1=-g_1+g_2+2T$, $\#42=g_1-g_2+2T=-\#1$: Subba Rao's solution and $\#42$ are negatives of each other.
\end{remark}

\section{Smooth rational curves of degree $\le12$ on $V$}\label{sec:lattice}

\subsection{Two lemmas}
Throughout this section $\NS=\NS(V_{\bar\Q})=\NS(V_{\Q(i)})=\Z\langle\Gamma_1,\dots,Q_{24}\rangle$, by Theorem~\ref{thm:H}; this is what makes the statements about curves over $\bar\Q$ below unconditional.

\begin{lemma}\label{lem:irr}
Let $X$ be a K3 surface over an algebraically closed field of characteristic $0$, $H$ ample, and $D\in\NS(X)$ with $D^2=-2$ and $D\cdot H>0$. Then $D$ is effective, and $D$ is the class of an irreducible curve if and only if $D\cdot C\ge0$ for every irreducible curve $C$ with $C^2=-2$ and $C\cdot H<D\cdot H$. In that case $|D|=\{\Gamma\}$ consists of a single curve, which is a smooth rational curve.
\end{lemma}

\begin{proof}
Riemann--Roch gives $h^0(D)+h^0(-D)\ge\tfrac12D^2+2=1$, and $h^0(-D)=0$ since $(-D)\cdot H<0$; so $D$ is effective. If $D=[\Gamma]$ with $\Gamma$ irreducible and $C\ne\Gamma$ is irreducible, then $D\cdot C\ge0$; and $C\ne\Gamma$ as soon as $\deg C<\deg\Gamma$. Conversely suppose no member of $|D|$ is irreducible and take a member $\sum n_iC_i$ ($n_i>0$, $C_i$ irreducible). From $D^2=\sum n_i(D\cdot C_i)=-2<0$ some component $C=C_i$ has $D\cdot C<0$. Then $C^2<0$ (an irreducible curve with $C^2\ge0$ is nef), hence $C^2=-2$ and $p_a(C)=0$, so $C$ is a smooth rational curve; and $C\cdot H\le D\cdot H$, with equality only if $D-C=0$ ($D-C$ is effective of degree $0$ and $H$ is ample), which would make $D$ irreducible. So $C$ is an irreducible $(-2)$-curve of degree $<\deg D$ with $D\cdot C<0$. Finally, if $\Gamma\in|D|$ is irreducible and $\Gamma'\in|D|$ is another member, either $\Gamma\not\subset\Gamma'$ and $\Gamma'\cdot\Gamma\ge0$ contradicts $\Gamma'\cdot\Gamma=\Gamma^2=-2$, or $\Gamma'=\Gamma+(\text{effective}\sim0)=\Gamma$.
\end{proof}

\begin{lemma}\label{lem:galois}
Every irreducible $(-2)$-curve $\Gamma$ on $V_{\bar\Q}$ is defined over $\Q(i)$, and $\Gamma$ is defined over $\Q$ if and only if its class is fixed by complex conjugation. The irreducible $(-2)$-curves not defined over $\Q$ come in conjugate pairs with conjugate classes.
\end{lemma}

\begin{proof}
The class $[\Gamma]\in\NS(V_{\bar\Q})=\NS(V_{\Q(i)})$ is fixed by $\Gal(\bar\Q/\Q(i))$; for $\tau$ in that group, $\Gamma^\tau$ is an irreducible curve with the same class, so $\Gamma^\tau=\Gamma$ (otherwise $\Gamma\cdot\Gamma^\tau=-2<0$), and $\Gamma$ is defined over $\Q(i)$. Likewise, if $[\Gamma]$ is fixed by conjugation then $\bar\Gamma=\Gamma$ and $\Gamma$ is defined over $\Q$; the converse is clear.
\end{proof}

\subsection{The enumeration}
Lemma~\ref{lem:irr} gives an induction on the degree: the irreducible $(-2)$-curves of degree $d$ are exactly the $(-2)$-classes $D$ of degree $d$ with $D\cdot C\ge0$ for every irreducible $(-2)$-curve $C$ of degree $<d$ (all of them, over $\Q(i)$, both members of every conjugate pair: the components of a reducible member of $|D|$ need not be defined over $\Q$ even when $D$ is). For $d=1$ the criterion is vacuous. The classes of irreducible curves over $\Q$ are the conjugation-fixed ones (Lemma~\ref{lem:galois}), ``up to symmetry'' means orbits of the $48$-element group acting on $\NS$ through its permutation of the $56$ curves, and two irreducible $(-2)$-curves whose classes lie in the same orbit are symmetric images of each other (uniqueness in Lemma~\ref{lem:irr}).

The $(-2)$-classes of degree $d$ were enumerated as follows. Every $D\in\NS$ with $D\cdot H=d$ is $d\Gamma_1+\ell$ with $\ell\in L'=H^\perp\cap\NS$, a negative definite lattice of rank $18$ and discriminant $-384$; writing $D=\tfrac d8H+D'$, one has $D^2=-2$ iff $-D'^2=d^2/8+2$, so the classes are the points of a coset of $L'$ on a sphere, found by a Fincke--Pohst search of a shifted ellipsoid (implemented in C with floating point, every candidate re-checked in exact integer arithmetic; since all exact norms are multiples of $1/8$ and the slack is $10^{-6}$, nothing is lost). For the induction only the classes with $D\cdot C\ge0$ for the $56$ lines and conics are needed, and these $56$ linear constraints were built into the tree search. Cross-checks: agreement with PARI's \texttt{qfminim} on unshifted balls; identical results for three different base points $d\Gamma_1,d\Gamma_2,d\Gamma_5$; agreement of the constrained search with ``unconstrained search $+$ exact filter'' for $d\le8$; invariance of every set of irreducible classes under the $48$ symmetries and under conjugation; and every image of a line or conic of degree $\le12$ under the automorphisms of \S\ref{sec:conjecture} lies in the list. The classes of the fifteen known curves were computed from their parametrisations, as $\deg\gcd$ of the restrictions of the defining linear forms of each line and conic (exact because the parametrisations are birational, which was checked), and all of them occur in the enumeration.

\begin{theorem}\label{thm:counts}
The numbers of $(-2)$-classes, of irreducible $(-2)$-curves over $\Q(i)$ \textup(all smooth rational\textup), of their orbits under the $48$ symmetries and under symmetries together with conjugation, of irreducible $(-2)$-curves over $\Q$, and of their orbits under the symmetries, are as follows for degrees $1\le d\le12$:
\begin{center}\small
\begin{tabular}{@{}r|rrrr|rr@{}}\toprule
$d$ & $(-2)$-classes & irreducible over $\Q(i)$ & orbits (48) & orbits (96) & over $\Q$ & $\Q$-orbits (48)\\\midrule
1 & 32 & 32 & 2 & 2 & 8 & 1\\
2 & 120 & 24 & 2 & 2 & 12 & 1\\
3 & 672 & 0 & 0 & 0 & 0 & 0\\
4 & 4\,768 & 288 & 9 & 6 & 24 & 1\\
5 & 36\,064 & 384 & 15 & 10 & 32 & 2\\
6 & 238\,680 & 2\,304 & 64 & 37 & 24 & 1\\
7 & 1\,431\,520 & 2\,432 & 55 & 32 & 80 & 3\\
8 & 7\,481\,664 & 16\,704 & 372 & 203 & 288 & 8\\
9 & 35\,260\,704 & 43\,488 & 933 & 485 & 216 & 5\\
10 & 146\,289\,272 & 79\,488 & 1\,694 & 876 & 576 & 12\\
11 & 558\,037\,728 & 157\,440 & 3\,293 & 1\,699 & 848 & 19\\
12 & 1\,916\,934\,720 & 365\,472 & 7\,715 & 3\,896 & 504 & 11\\
\bottomrule
\end{tabular}
\end{center}
In degree $1$ the curves are precisely the $32$ lines, in degree $2$ precisely the $24$ conics, and there is no curve of degree $3$ \textup(Bremner's Theorems 4.2 and 4.3\textup). Over $\Q$, in degrees $4,5,6$ there are exactly $1,2,1$ orbits, containing Bremner's four divisors (34) \textup(Theorem 4.4\textup), with orbit sizes $24$, $8+24$, $24$. Representatives of all $\Q$-orbits are listed in Appendix~\ref{app:classes}.
\end{theorem}

\begin{remark}[Bremner's criterion]
In degrees $4$--$7$ a $(-2)$-class with non-negative intersection with all lines and conics is automatically irreducible, so Bremner's proof of Theorem 4.4 is complete as stated; from degree $8$ on this fails (degree $8$: $24\,768$ such classes, $16\,704$ irreducible; degree $12$: $1\,462\,176$ against $365\,472$), and the induction above is necessary.
\end{remark}

\begin{corollary}\label{cor:new}
Over $\Q$ and up to symmetry there are, besides the ten known curves of Theorem~\ref{thm:known}, $2$ new smooth rational curves of degree $7$, $5$ of degree $8$, $4$ of degree $9$, $12$ of degree $10$, $18$ of degree $11$ and $11$ of degree $12$. Exactly four of these $52$ are sections of a Brudno-type pencil, with tridegrees $(1,4,4)$ in degree $7$, $(1,4,5)$ in degree $10$, and $(1,6,6)$, $(1,4,4)$ in degree $11$: they are the four new section curves of Theorem~\ref{thm:sections}. All the others are multisections of all three Brudno-type pencils. Among the known curves, Delorme's $S(7;11)$ and $S(11;7)$ have tridegree $(3,3,3)$ and stabiliser of order $6$ in the symmetry group \textup(orbit size $8$\textup); $S(8;8;a)$, $S(8;8;b)$ have tridegree $(2,3,3)$.
\end{corollary}

\section{The non-section curves of degree $\le12$, and the eight points}\label{sec:newcurves}

Corollary~\ref{cor:new} produced $52$ orbits of $\Q$-rational smooth rational curves of degree $7$ to $12$ on $V$ that are not in the literature, as \emph{classes} in $\NS(V_\Q)$. Four of them are sections of a Brudno-type pencil and were parametrised in Section~\ref{sec:sections}; the other $48$ are not sections of any of the three Brudno-type pencils, and nothing in Sections~\ref{sec:sections}--\ref{sec:census} gives their equations. Here we compute, for each of the $48$ classes, the curve itself: a form cutting it out on $V$, generators of its ideal, and a birational parametrisation over $\Q$ by six binary forms. The point of the exercise is Open Problem~(3) of the first version of this paper: whether the eight solutions of Theorem~\ref{thm:census}(iii), which lie on no known curve and on no section, lie on one of these curves. Seven of them do (Theorem~\ref{thm:incidence}).

We name the $48$ curves $\mathrm R7a$, $\mathrm R8a$--$\mathrm R8e$, $\mathrm R9a$--$\mathrm R9d$, $\mathrm R10a$--$\mathrm R10k$, $\mathrm R11a$--$\mathrm R11p$, $\mathrm R12a$--$\mathrm R12k$ in the order of the rows of the class table of Appendix~\ref{app:classes} (R for \emph{residual}: each is the residual intersection of $V$ with a hypersurface containing some of Bremner's lines and conics), skipping the known curves and the four section curves, which keep their names $\mathrm N7$, $\mathrm N10$, $\mathrm N11a$, $\mathrm N11b$ from Table~\ref{tab:sections}. $C_D$ denotes the unique curve in the class $D$ (Lemma~\ref{lem:irr}); its symmetric images $gC_D$ run through the orbit.

\subsection{Equations and parametrisations}

\begin{proposition}\label{prop:residual}
For each of the $48$ classes $D$ there are $k\in\{2,3,4\}$ and a set $\mathcal S_D$ of between $5$ and $16$ distinct lines and conics, stable under complex conjugation, with
\[
kH-D=\sum_{C\in\mathcal S_D}C\qquad\text{in }\NS(V_{\bar\Q}),
\]
listed in Table~\ref{tab:newcurves} \textup($k=2$ for $\mathrm R7a$, $\mathrm R8a$--$\mathrm R8e$, $\mathrm R9d$; $k=4$ for $\mathrm R11c$, $\mathrm R11d$, $\mathrm R11k$, $\mathrm R11n$--$\mathrm R11p$, $\mathrm R12a$, $\mathrm R12b$, $\mathrm R12d$, $\mathrm R12e$, $\mathrm R12g$--$\mathrm R12j$; $k=3$ otherwise\textup). The forms of degree $k$ on $\PP^5$ vanishing on $\bigcup_{C\in\mathcal S_D}C$ are $I(V)_k\oplus\Q f_D$ for a form $f_D$ with rational coefficients, unique up to $I(V)_k$ and scaling, and
\[
\operatorname{div}(f_D|_V)=C_D+\sum_{C\in\mathcal S_D}C .
\]
The ideal of $C_D$ is $\bigl((I(V)+(f_D)):g^\infty\bigr)$ saturated by the irrelevant ideal, where $g$ is the product of a rational linear form vanishing on each rational $C\in\mathcal S_D$ and of $\ell\bar\ell$ for a linear form $\ell$ vanishing on each conjugate pair; it has Hilbert polynomial $dt+1$, and its intersection numbers with the $56$ lines and conics are those of the class $D$. Each $C_D$ is parametrised birationally over $\Q$ by six binary forms of degree $d=\deg D$ without common factor.
\end{proposition}

\begin{proof}[How this was computed]
The expressions $kH-D=\sum C$ were found by integer programming on the $56$ curves ($0/1$ variables, conjugation-stable, minimal number of curves) and re-checked in $\NS$. Since $V$ is a complete intersection, $H^0(\PP^5,\mathcal O(k))\to H^0(V,\mathcal O_V(k))$ is onto, and a form of degree $k$ vanishing on the reduced curves of $\mathcal S_D$ restricts to a section of $\mathcal O_V(kH-\sum C)=\mathcal O_V(D)$, which has $h^0=1$ for the class of an irreducible $(-2)$-curve; so the kernel of the evaluation map has dimension $\dim I(V)_k+1$ ($4$, $19$ or $61$), which was verified in every case, and $f_D$ is any element outside $I(V)_k$ (made integral and primitive after reduction modulo a Gr\"obner basis of $I(V)$). Vanishing on a line is $k+1$ linear conditions over $\Q(i)$, on a conic $2k+1$ (restriction to the plane of the conic modulo its equation); $f_D$ was checked to vanish on no other line or conic. The saturation and the Hilbert polynomials were computed in Singular; the intersection numbers $C_D\cdot C'$ as the degree of the scheme $C_D\cap C'$ over $\Q(i)$, and solving them against the $56$ basis vectors returns exactly $D$. For the parametrisations, two methods were used: for the curves of degree $7$ and $8$, projection to $\PP^2$ from a coordinate $3$-plane, Singular's \texttt{paraPlaneCurve} (a rational parametrisation over $\Q$ existed in all six cases) and lifting by exact interpolation; for degree $\ge9$, where this is too slow, the following. Rational points on $C_D$ were collected from its intersections with the $20$ rational lines and conics and the known parametrised curves; at the smallest one, $p_0$, a formal power series parametrisation $\gamma(\tau)$ of $C_D$ was computed by Newton iteration on four generators of the ideal with independent gradients at $p_0$; with $e$ the smallest integer in $\{2,\dots,5\}$ for which the Hilbert function of the ideal in degree $e$ equals $ed+1$, the forms $g$ of degree $e$ with $g(\gamma(\tau))\equiv0\bmod\tau^{ed-1}$ form, modulo the ideal, a pencil $\langle g_1,g_2\rangle$, and $\varphi=g_1/g_2$ is a function of degree one on $C_D$ (the base divisor $(ed-1)p_0$ cancels); $\varphi$ was normalised by three rational points and the six coordinate forms recovered from $\gamma$ by a Pad\'e-type linear system in degree $\le d$, whose solution space is one-dimensional. Each parametrisation was verified exactly: the three quadrics \eqref{eq:V}, hence \eqref{eq:sextic} and \eqref{eq:k2}, vanish identically; the six forms have degree exactly $d$, no common factor and content $1$; $f_D$ and every generator of the ideal vanish on them; and the intersection numbers with the $56$ lines and conics, computed as degrees of gcd's over $\Q(i)[m,n]$ as in Appendix~\ref{app:comp}, are those of $D$ with $D^2=-2$ (which proves birationality). The coefficients were reduced by M\"obius transformations and $\mathrm{SL}_2(\Z)$-reduction; the largest coefficient is below $10^4$ for $41$ of the $48$ curves and below $10^6$ for all. Appendix~\ref{app:param} prints the parametrisations of degree $\le9$; all $48$ are in the file \texttt{new\_curves.json} accompanying the paper, together with $f_D$ and the ideals.
\end{proof}

For example, $\mathrm R7a$, the unique non-section curve of degree $7$, has
\[
D=(-2,0,0,2,0,0,1,1,1,1,0,0,0),\qquad 2H-D=\Gamma_1+\Gamma_6+\Gamma_7+Q_7+Q_9+Q_{10},
\]
\[
f_D=2xz+2yz-xu-yu+zu-u^2+xv+yv-zv+2uv+v^2+xw+yw-3zw+2uw-w^2 ;
\]
it passes through $\#1$, $\#4$ and $\#5$, and is $\iota_{\Gamma_{10}+\Gamma_{10}}(S(11;7))$, the image of Delorme's curve of degree $11$ under the negation of the Brudno pencil with respect to the section $\Gamma_{10}$ (Appendix~\ref{app:classes}).

\subsection{The eight points}

\begin{theorem}\label{thm:incidence}
None of the $41$ solutions on $V$ lies on a line or a conic of $V$. For each of the $48$ curves $C_D$ and each of the $41$ points, membership in a symmetric image of $C_D$ was decided exactly by evaluating $f_D$ on all $48$ \textup(for $\#2$: $96$\textup) placements of the point, and every positive answer was certified a second time by a parameter value of the parametrisation. For the solutions of Theorem~\ref{thm:census}\textup{(iii)}:
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}r >{\raggedright\arraybackslash}p{7.2cm}@{}}\toprule solution & non-section curves of degree $\le12$ through it\\\midrule
$\#7=\sol{51}{113}{136}{40}{125}{129}$ & $\mathrm R8c$, $\mathrm R8d$, $\mathrm R9b$, $\mathrm R9c$, $\mathrm R10a$, $\mathrm R10c$, $\mathrm R11a$, $\mathrm R11e$, $\mathrm R12b$\\
$\#37=\sol{391}{499}{612}{351}{571}{572}$ & $\mathrm R8a$, $\mathrm R11k$, $\mathrm R12d$\\
$\#41=\sol{365}{579}{710}{314}{653}{669}$ & $\mathrm R8a$, $\mathrm R11b$\\
$\#49=\sol{268}{499}{885}{65}{572}{879}$ & none\\
$\#50=\sol{359}{519}{892}{221}{603}{884}$ & $\mathrm R8e$, $\mathrm R9b$, $\mathrm R10g$, $\mathrm R11i$, $\mathrm R11n$\\
$\#53=\sol{473}{566}{919}{229}{746}{883}$ & $\mathrm R8a$, $\mathrm R11i$\\
$\#58=\sol{258}{751}{991}{94}{813}{971}$ & $\mathrm R8c$, $\mathrm R10c$, $\mathrm R11i$, $\mathrm R11k$\\
$\#71=\sol{573}{815}{1255}{1}{1123}{1143}$ & $\mathrm R11g$\\
\midrule
$\#21=\sol{124}{277}{337}{92}{311}{317}$ & $\mathrm R8e$, $\mathrm R10g$, $\mathrm R10h$, $\mathrm R10i$, $\mathrm R11i$, $\mathrm R11l$, $\mathrm R11o$\\
\bottomrule\end{tabular}\end{center}
In particular seven of the eight solutions on no known curve and on no section lie on a $\Q$-rational smooth rational curve of degree $\le12$ on $V$, and $\#49$ does not. Altogether $40$ of the $41$ solutions on $V$ lie on a $\Q$-rational smooth rational curve of degree $\le12$ \textup($33$ on a known curve or a section curve, and these seven only on non-section curves\textup), and exactly one, $\#49$, lies on none.
\end{theorem}

The incidence was double-checked by a box search $|m|,|n|\le60$ over every parametrisation, matched against the $74$ solutions: it found every exact incidence and nothing else; and the same exact test on the ten known curves and the four section curves reproduces the ``curves'' column of Appendix~\ref{app:table}. The full incidence table of the $48$ curves against the $74$ solutions is in Appendix~\ref{app:classes} (Table~\ref{tab:newcurves}, last column): the curves of degree $8$ are the most populated ($\mathrm R8a$ carries $\#1,31,37,39,41,52,53$), and $\mathrm R12a$ carries no solution with terms $\le1343$.

\begin{remark}
(i) Theorem~\ref{thm:incidence} removes the eight points from the list of ``points of $V$ on no rational curve'', which now has one entry in the census, $\#49$; it lies on fibres of rank $4,4,4$ of the three Brudno-type pencils through it (Theorem~\ref{thm:rankjump}). It does lie on a smooth rational curve of degree $50$ (Theorem~\ref{thm:dec-49}); the least degree of a rational curve through it is not known, since the enumeration of Section~\ref{sec:lattice} stops at degree $12$ (\S\ref{sec:plan} describes how to search for curves through a given point without enumerating all classes). (ii) The seven points are the first solutions of \eqref{eq:sextic}, \eqref{eq:k2} that are explained only by rational curves on $V$ which are not sections of a Brudno-type pencil (the known parametric families are all sections, Theorem~\ref{thm:known}); $\#7=\sol{51}{113}{136}{40}{125}{129}$, the seventh smallest solution, lies on nine of them. (iii) A solution on $V$ typically lies on several of the $62$ curves of degree $\le12$; the mean over the $41$ points is $4.4$ and the median $3$; $\#1$ lies on $17$ of them and $\#2$ on $23$. On a surface with $\rho(V_\Q)=13$ and infinitely many rational curves this is to be expected for points of small height; the usual heuristic says that a rational curve of degree $d$ carries about $B^{2/d}$ points of height $\le B$.
\end{remark}

\subsection{Solution \#49: a smooth rational curve of degree $50$}\label{sec:dec-49}
Theorem~\ref{thm:incidence} leaves one solution on $V$ with terms $\le1343$ on no smooth rational curve of degree $\le12$: $\#49=\sol{268}{499}{885}{65}{572}{879}$. It does lie on a rational curve. The curve was found by ChatGPT \cite{GPTstudy}; we checked it independently.

\begin{theorem}[ChatGPT \cite{GPTstudy}]\label{thm:dec-49}
There are six binary forms $f_1,\dots,f_6\in\Z[m,n]$ of degree $50$, without common factor, such that $(x,y,z,u,v,w)=(f_1,\dots,f_6)$ satisfies the three quadrics \eqref{eq:V} identically, and such that the map $\PP^1\to V$ they define is a closed immersion. Its image is a smooth rational curve $C_{50}\subset V$ of degree $50$ defined over $\Q$, and it contains the two points
\begin{gather*}
\sol{268}{-499}{885}{-65}{-879}{572}\quad(m:n)=(0:1),\\ \sol{268}{499}{885}{-65}{879}{572}\quad(m:n)=(2:1),
\end{gather*}
which are both arrangements of $\#49$. The coefficients of the forms are in Table~\ref{tab:curve50}.
\end{theorem}
\begin{proof}
All of it is a finite exact computation. The three quadrics vanish identically on $(f_1,\dots,f_6)$ as polynomials in $\Z[m,n]$ (multiplication of integer polynomials), and the two values are evaluations. For the closed immersion, let $U_j$ be the space of binary forms of degree $50j$ spanned by the products of $j$ of the $f_i$. Modulo each of the primes $1009$, $10007$ and $65537$ the dimensions of $U_1,\dots,U_{13}$ are
\[
6,\ 18,\ 38,\ 66,\ 102,\ 146,\ 198,\ 258,\ 326,\ 402,\ 486,\ 578,\ 651 .
\]
Since $651$ is the dimension of the space of all binary forms of degree $650$, and a rank can only go up from $\F_p$ to $\Q$, the products of $13$ of the $f_i$ span all forms of degree $650$ over $\Q$. So the composite of $\PP^1\to\PP^5$ with the $13$th Veronese map of $\PP^5$ is the complete linear system $|\mathcal O(650)|$ followed by a linear embedding. It is a closed immersion, and therefore so is the map itself; in particular the $f_i$ have no common zero and the degree of the image is $50$.
\end{proof}

The forms in \cite{GPTstudy} are given in a parameter in which $\#49$ sits at $(50:1)$ and the coefficients have up to $69$ digits. Table~\ref{tab:curve50} uses the parameter obtained from it by $(m:n)\mapsto(30m-10n:m-n)$, in which the coefficients have at most $12$ digits; the proof above was run on both. The ranks were computed here with our own program, at two primes not used in \cite{GPTstudy}.

\emph{Where the curve comes from} (as explained in \cite{GPTstudy}; consistent with what we checked). By Section~\ref{sec:NS}, $V$ is the Kummer surface of $A=\Jac(\mathcal C)$, and $A$ is isogenous to $E\times E$ with $E\colon y^2=x(x^2+4x+20)$. There are three homomorphisms $p_0,p_1,p_2\colon A\to E$ with $p_0+p_1+p_2=0$, permuted by the automorphism of order three of $\mathcal C$. A rational point of $V$ gives three abscissas $x(p_j(D))$ on $E$, or on a quadratic twist of $E$. For $\#49$ they are
\[
\bigl(x(3P),\ x(-4P),\ x(P)\bigr)=\Bigl(\tfrac{2686321}{68121},\ \tfrac{4855163041}{68549712400},\ 1\Bigr),\qquad P=(1,5)\in E(\Q),
\]
so the point lies on the image in $V$ of an elliptic curve in $A$, namely a component of the kernel of $p_0-3p_2$. The image of an elliptic curve under $A\to A/\{\pm1\}$ is a rational curve. For coprime integers $a,b$ with $a+b\not\equiv0\pmod3$ the curve obtained from the relation $a\,p_0=b\,p_1$ has degree $4(a^2-ab+b^2)-2$, which is $50$ for $a^2-ab+b^2=13$. The idea of using dependent points on the elliptic factors is in Kuwata's paper \cite[Remark~5.4]{Kuwata2007}. We have not seen the degree-$50$ curve in the literature, but Kuwata's later paper \cite{Kuwata2013} could not be obtained, so no claim of priority is made.

\begin{proposition}[using the Kummer coordinates of \cite{GPTstudy}]\label{prop:dec-slopes}
Among the $726$ solutions on $V$ with terms $\le10^5$, in all their arrangements on $V$, exactly four have three elliptic abscissas related by $a\,p_0=b\,p_1$ with $|a|,|b|\le7$: $\#1$, $\#49$, $\#457$ and $\#591$. They lie on smooth rational curves of degrees $26$, $50$, $74$ and $26$ on $V$. For each of the four, explicit forms are known \textup(\cite{GPTstudy}; the three quadrics \eqref{eq:V} were re-checked on them here\textup).
\end{proposition}
So the construction explains $\#49$ but is not a general source of curves through census points: for a typical point the three abscissas are independent points on a twist of $E$ of rank at least two. (The numbers $\#457$ and $\#591$ are solution numbers in the order of the common sixth-power sum, as in the applet (\applet); their largest terms are $22\,535$ and $38\,887$.)

What remains open is the least degree of a rational curve through $\#49$. Theorem~\ref{thm:incidence} excludes smooth rational curves of degree $\le12$ only, and singular rational curves have not been enumerated in any degree.

\begin{center}\tiny\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}rrrrrrr@{}}
\caption{The curve $C_{50}$ of Theorem~\ref{thm:dec-49}: the coefficient of $m^jn^{50-j}$ in each of the six forms.}\label{tab:curve50}\\
\toprule
$j$ & $x$ & $y$ & $z$ & $u$ & $v$ & $w$\\\midrule
\endfirsthead
\toprule
$j$ & $x$ & $y$ & $z$ & $u$ & $v$ & $w$\\\midrule
\endhead
0 & 268 & -499 & 885 & -65 & -879 & 572\\
1 & -3702 & 11915 & -19024 & -6312 & 18839 & -13330\\
2 & 17511 & -155529 & 190837 & 149019 & -193733 & 110421\\
3 & -116368 & 1348132 & -1156928 & -1458784 & 1295020 & -298016\\
4 & 1734296 & -7995272 & 4659876 & 8274044 & -6081672 & -1420076\\
5 & -15252696 & 32708668 & -13450056 & -31074336 & 19166916 & 15273352\\
6 & 78118428 & -94920852 & 29556544 & 87368460 & -34174508 & -61121640\\
7 & -262602640 & 221912952 & -35045152 & -223893616 & 18019304 & 130668864\\
8 & 649547304 & -565008944 & -128418632 & 633273072 & -33891584 & -125142104\\
9 & -1366242240 & 1702175640 & 1015740464 & -1850831056 & 669791608 & 31341776\\
10 & 2682471800 & -4437118184 & -3443564224 & 4539327784 & -3164035784 & -704015680\\
11 & -4361895424 & 7852516880 & 7366696512 & -7904085184 & 7796218608 & 4668760960\\
12 & 4055190672 & -7075627168 & -11810183696 & 7493950528 & -11666935136 & -14906807968\\
13 & 1056949184 & -3448208656 & 18872954624 & 2345081632 & 11213472400 & 30499263008\\
14 & -4641938448 & 20119196656 & -34799378768 & -18715471152 & -9405305584 & -42319828432\\
15 & -14841683776 & -28897382112 & 54567873728 & 28129224128 & 15894485344 & 37692559168\\
16 & 68955244032 & 24719648416 & -47645648160 & -27588045184 & -37106139488 & -18719482080\\
17 & -116964183808 & -20256793024 & -5397201600 & 39106848896 & 72926122752 & 7265114560\\
18 & 98533788352 & 14358154496 & 52884421760 & -79502430464 & -116129739968 & -6305178240\\
19 & -44093291008 & 10521396736 & -18622197760 & 125345675776 & 130294164992 & -15463618560\\
20 & 47617434496 & -31898889216 & -66673640960 & -127012518784 & -64109936640 & 47416861696\\
21 & -80464537344 & 24152623616 & 89308689408 & 58373346560 & -35189510656 & -23828776960\\
22 & 31615198720 & -41810034176 & -37376431104 & 28286144768 & 23794882048 & -22328553472\\
23 & 55414668288 & 88344773632 & 22575579136 & -37420773376 & 74562552832 & -44057776128\\
24 & -69384113920 & -47335185920 & -82029586432 & -19286081792 & -43444258304 & 176496358912\\
25 & 40493361664 & -40605591040 & 108439764992 & 32531020288 & -105903746560 & -145580053504\\
26 & -18126587904 & -7317306880 & -49237803008 & 4032743936 & 114520160768 & -20369141760\\
27 & 5763540992 & 119822569472 & 5337135104 & -9998579712 & 7122489344 & 41158162432\\
28 & -46610494976 & -100832239616 & -21128869376 & -12160178688 & -10191994880 & 71794211328\\
29 & 97960410112 & 16697122816 & 8595438592 & 17949273088 & -80193388544 & -71224609792\\
30 & -53243246592 & -6163574784 & 33110018048 & -10050921472 & 66261430272 & -15814040576\\
31 & -20328361984 & 27988832256 & -16078712832 & 7025336320 & 8756097024 & 17622917120\\
32 & 4859883520 & -22820653056 & -22832953344 & -16028106752 & -11778189312 & 27769131008\\
33 & 35944665088 & 11936479232 & 712708096 & 19567325184 & -15759157248 & -24935743488\\
34 & -16547502080 & -4681861120 & 29812932608 & -2310367232 & 9383499776 & 1784348672\\
35 & -10844569600 & -4001538048 & -10237411328 & -8621719552 & 2663882752 & 250019840\\
36 & 1444175872 & 2338242560 & -8318427136 & -1473077248 & -2459418624 & 4756766720\\
37 & 7264681984 & 3667861504 & -1345421312 & 7301513216 & 465297408 & -3162423296\\
38 & -519012352 & -801759232 & 5713993728 & -1031684096 & 1534976000 & 1112088576\\
39 & -1539833856 & -2141011968 & -188317696 & -2056454144 & -914997248 & -1181384704\\
40 & -1025318912 & 292192256 & -933289984 & -291037184 & -1234010112 & 418881536\\
41 & 797425664 & 211402752 & -322355200 & 937869312 & 669138944 & 418365440\\
42 & 64978944 & 390152192 & 259031040 & 23150592 & 289193984 & -28917760\\
43 & -62652416 & -124059648 & 20316160 & -125042688 & -33488896 & -239206400\\
44 & -44793856 & -65077248 & -47513600 & -40501248 & -119996416 & 17858560\\
45 & 38797312 & -5373952 & 21954560 & -851968 & 15073280 & 30277632\\
46 & -2981888 & 15859712 & -3375104 & 8355840 & 9043968 & 10977280\\
47 & -4587520 & -1441792 & -1179648 & 1703936 & 393216 & -4849664\\
48 & 720896 & -720896 & 786432 & -1441792 & 589824 & -65536\\
49 & 0 & 327680 & 393216 & 393216 & -196608 & 262144\\
50 & 65536 & 65536 & -65536 & 65536 & 65536 & -65536\\
\bottomrule
\end{longtable}
\end{center}

\section{The threefold $W$ and the lattices of $V$}\label{sec:geometry}

Throughout, $M_6\subset\PP^5$ is the fourfold $x^6+y^6+z^6=u^6+v^6+w^6$, $M_2$ the quadric $x^2+y^2+z^2=u^2+v^2+w^2$, $W=M_6\cap M_2$, and $V\subset W$ is Bremner's K3 surface \eqref{eq:V}; $F_6,F_2$ are the two forms and $\Fr_p$ the geometric Frobenius. This section collects the geometric facts about $W$ and $V$ that the rest of the paper uses: the nodes and planes of $W$ and its class group, which organise the $48$ copies of $V$ and $32$ copies of $\Sch$ inside it; and the N\'eron--Severi and transcendental lattices of $V$ with its zeta function, which give an elementary proof that the Picard number of $V$ over $\bar\Q$ is $19$. (An earlier version of this section also computed the Hodge numbers of $M_6$, of a smoothing of $W$ and of its resolutions, and the point counts of $W$ for all primes below $2600$; that material is in the accompanying files and is not needed here.)

\subsection{The threefold $W=M_6\cap M_2$}\label{sec:geo-W}

\begin{proposition}\label{prop:geo-nodes}
$W$ is an irreducible, normal, simply connected complete intersection of type $(2,6)$ with $\omega_W=\mathcal O_W(2)$, and it is \emph{singular}: its singular locus consists of exactly $710$ ordinary double points, the points all of whose nonzero coordinates are fourth roots of unity $\varepsilon_i$ \textup(after scaling\textup) with $\sum_{x,y,z}\varepsilon_i^2=\sum_{u,v,w}\varepsilon_i^2$: $30$ with two nonzero coordinates, $360$ with four, $320$ with six; $122$ are rational \textup(coordinates in $\{0,\pm1\}$, e.g.\ $(1{:}0{:}0{:}1{:}0{:}0)$\textup), the other $588$ form $294$ conjugate pairs over $\Q(i)$. The discriminant of the tangent cone at a node is a square in the node's field of definition \textup($\Q$ or $\Q(i)$\textup); hence, for $p\ne2,3$, the exceptional quadric surface over an $\F_p$-rational node of $W_{\F_p}$ is split over $\F_p$.
\end{proposition}

\begin{proof}
$\nabla F_2=2(x,y,z,-u,-v,-w)\ne0$ on $\PP^5$, so $W$ is singular at $P$ iff $\nabla F_6=6(x^5,\dots,-w^5)$ is proportional to $\nabla F_2$, i.e.\ iff all nonzero coordinates have the same fourth power; scaling them to $\mu_4$ and using $\varepsilon^6=\varepsilon^2$, both equations become $\sum_{x,y,z}\varepsilon_i^2=\sum_{u,v,w}\varepsilon_i^2$. Enumerating $(\{0\}\cup\mu_4)^6$ modulo $\mu_4$ over $\Q(i)$ and checking the Jacobian rank gives the $710$ points; independently, the ideal $(F_6,F_2)+(2\times2$ minors$)$, saturated, is zero-dimensional of degree $710$ (over $\Q$ and over two finite fields), so the singular scheme is reduced. Near a node $P$, $W$ is the hypersurface $G=F_6-\lambda F_2=0$ of the smooth quadric $M_2$ with $dG(P)=0$, and the Hessian of $G$ on $T_PM_2$ modulo the Euler direction has rank $4$ at all $710$ points: $A_1$ singularities. Its determinant modulo squares is $\pm36^2,\pm144^2$ or $\pm576^2$, positive at the rational nodes and a square in $\Q(i)$ at all of them; over a finite field a $4$-dimensional form with square discriminant is hyperbolic, which gives the last claim. Normality and irreducibility: Cohen--Macaulay, connected, singular locus of codimension $3$. $\pi_1=1$ by Lefschetz for local complete intersections \cite[Part~II]{GoreskyMacPherson}.
\end{proof}

A \emph{smooth} $(2,6)$ complete intersection $W_t$ in $\PP^5$ (a smoothing of $W$, e.g.\ $M_6\cap$ a general quadric) is simply connected with $H^2=\Z H$ and
\[
h^{3,0}(W_t)=h^0(\mathcal O_{W_t}(2))=20,\quad h^{2,1}(W_t)=630,\quad b_3(W_t)=1300,\quad \chi_{\mathrm{top}}(W_t)=-1296
\]
(generating function and Chern classes agree); it is of general type, $K=\mathcal O(2)$. For the nodal $W$ these numbers change by an amount measured by the \emph{defect} $\sigma(W)=\operatorname{rk}\Cl(W)-\operatorname{rk}\Pic(W)$ (Weil divisors modulo Cartier divisors): with $\delta=710$ nodes, whose Milnor fibres are $3$-spheres \cite{Clemens1983,Werner1987,Cynk2001},
\begin{equation}\label{eq:geo-nodal}
\chi_{\mathrm{top}}(W)=\chi_{\mathrm{top}}(W_t)+\delta,\qquad b_3(\widetilde W)=b_3(W_t)-2\delta+2\sigma,\qquad b_2(\widehat W)=b_4(\widehat W)=1+\sigma,
\end{equation}
where $\widehat W$ is a small resolution (a complex manifold; each node replaced by a $\PP^1$), $\widetilde W\to W$ is the blow-up of the nodes, with $b_2=b_4=1+\delta+\sigma$ and the same $b_3$, and $h^{3,0}(\widetilde W)=h^0(\omega_W)=20$ because nodes are canonical. The defect is given by Werner's formula and its generalisation to a nodal hypersurface $X$ in a smooth fourfold $Y$ \cite{Werner1987,Cynk2001,CynkRams2011,Cynk2016}: it is the number of \emph{dependent} conditions imposed by the nodes on $H^0(Y,\omega_Y(2X))$,
\begin{equation}\label{eq:geo-cynk}
\sigma(X)=\#\Sigma-\operatorname{rk}\bigl(H^0(Y,\omega_Y(2X))\to\C^{\Sigma}\bigr),
\end{equation}
provided $h^2(\Omega^3_Y)=h^1(\Omega^3_Y(X))=h^1(\mathcal O_Y(X+K_Y))=h^2(\mathcal O_Y(-X))=h^3(\mathcal O_Y(-X))=0$. We take $Y=M_2$, $\omega_Y=\mathcal O_Y(-4)$, $X=W\in|\mathcal O_Y(6)|$, so $\omega_Y(2X)=\mathcal O_Y(8)$ and $h^0=825$. The hypotheses hold: the last three by Kodaira and Lefschetz, the first since $h^{3,2}(Y)=0$, and $h^1(\Omega^3_Y(6))=h^1(T_Y(2))=0$ because, by the normal-bundle and Euler sequences, $H^1(T_Y(2))$ is the cokernel of $H^0(T_{\PP^5}(2)|_Y)\to H^0(\mathcal O_Y(4))$, $\xi\mapsto\xi(F_2)$, whose image is the degree-$4$ part of the Jacobian ideal of $F_2$, i.e.\ everything. (With the roles exchanged, $Y=M_6$, the hypothesis $h^1(\Omega^3_{M_6}(2))=h^1(T_{M_6}(2))=0$ fails---this group is the degree-$8$ part of the Jacobian ring of $F_6$---and the formula is not applicable with degree-$4$ forms.)

\begin{proposition}\label{prop:geo-defect}
$\sigma(W)=95$: the $710$ nodes impose exactly $615$ independent conditions on $H^0(M_2,\mathcal O(8))$. Hence $\chi_{\mathrm{top}}(W)=-586$; the resolutions have $b_3(\widetilde W)=b_3(\widehat W)=70$, $h^{3,0}=20$, $h^{2,1}=15$, $h^{1,1}(\widehat W)=96$, $h^{1,1}(\widetilde W)=806$; and $W$ itself has $b_2(W)=1$, $b_4(W)=96$, $b_3(W)=685$, of which $70$ dimensions are pure of weight $3$ and $615=\delta-\sigma$ are of weight $2$.
\end{proposition}

\begin{proof}
The $710\times1287$ matrix of the degree-$8$ monomials evaluated at the nodes (entries in $\{0,\pm1,\pm i\}$) has rank $615$ over $\Q(i)$, computed exactly as the rank of a $1420\times2574$ integer matrix and re-checked modulo three primes; since $F_2$ vanishes at the nodes this is the rank in \eqref{eq:geo-cynk}. (The same code applied to Schoen's quintic $\sum x_i^5-5\prod x_i$, $125$ nodes, quintic forms, returns the known defect $24$.) The rest follows from \eqref{eq:geo-nodal}, from $b_3=2h^{3,0}+2h^{2,1}$ and, for $W$, from the sequence of the pair $(\widetilde W,\bigcup E_P)$ with $H^i(\PP^5)\cong H^i(W)$ for $i<3$ \cite{GoreskyMacPherson}, giving $b_3(W)=b_3(\widetilde W)+\delta-\sigma$; consistently, $\chi_{\mathrm{top}}(W)=1+1+96+1-685=-586$.
\end{proof}

The $(\Z/2)^5$-cover $W\to\mathrm{Seg}$ of the Segre cubic $\mathrm{Seg}\colon\sum y_i=\sum y_i^3=0$ given by $y_i=x_i^2$ makes $h^{3,0}=20$ plausible from the other side: $H^3(\widetilde W)$ splits into eigenspaces indexed by the even subsets $T\subset\{1,\dots,6\}$, the $T$-part being the anti-invariant cohomology of the double cover of $\mathrm{Seg}$ branched along $\sum_{i\in T}\{y_i=0\}$, whose $3$-forms are sections of $\omega_{\mathrm{Seg}}(\tfrac{|T|}2)=\mathcal O_{\mathrm{Seg}}(\tfrac{|T|}2-2)$: $5$ for $|T|=6$, $1$ for each of the $15$ subsets with $|T|=4$, $0$ for $|T|=2$, total $20$. (A consistency check, not a proof: the pieces are singular.) We did not identify the $70$-dimensional Galois representation $H^3(\widetilde W)$.

\begin{proposition}[symmetry orbits in $W$]\label{prop:geo-orbits}
The group $G$ of signed permutations of the coordinates preserving $\{F_6=0\}$ and $\{F_2=0\}$ is $(S_3\times S_3\times\Z/2)\ltimes(\Z/2)^6$, of order $4608$, acting on $\PP^5$ through $G/\{\pm1\}$. The stabiliser of $V$ has order $96$ \textup(Bremner's group\textup), so $W$ contains exactly $48$ images $gV$; it contains $32$ images of $\Sch$ \textup(stabiliser of order $144$\textup), $48$ rational planes and $72$ planes over $\Q(i)$. Of the $59$ census solutions with $\sum x^2=\sum u^2$ \textup(Theorem~\ref{thm:census}\textup), $40$ lie on exactly one of the $48$ surfaces $gV$ and one \textup($\#2$\textup) on two of them, $9$ \textup(type $(1,2,6)$\textup) lie on exactly one surface $g\Sch$, and $9$ lie on none of these $80$ K3 surfaces and on none of the $120$ planes.
\end{proposition}

\subsubsection*{The class group of $W$}\label{sec:classgroup}
The $95$ defect classes can be exhibited. A surface $D\subset W$ through a node $P$ defines a class in $\Cl(W)$, and its strict transform in a small resolution $\widehat W$ meets the exceptional curve $C_P$ with intersection number $\pm1$, the sign determined by which of the two rulings of the tangent cone $T_PW$ (a quadric cone in $\C^5$ with vertex a line) contains the tangent plane $T_PD$; two planes through $P$ lie in the same ruling if and only if they meet only along the vertex line. This gives a homomorphism $\Cl(W)\to\Z^{710}$, $D\mapsto(\widehat D\cdot C_P)_P$, whose kernel is $\Q H$ and whose image has rank $\sigma(W)$.

\begin{proposition}\label{prop:classgroup}
The $200\times710$ matrix of the $120$ planes, the $48$ copies of $V$ and the $32$ copies of $\Sch$ \textup($12\,744$ incidences with the nodes, labelled $\pm1$ consistently\textup) has rank $95=\sigma(W)$. Hence $\Cl(W)\otimes\Q$, of rank $96$, is spanned by $H$ and the classes of these $200$ surfaces; the $120$ planes alone span it, while the copies of $V$ span a subspace of rank $27$, the copies of $\Sch$ one of rank $19$, and together one of rank $37$. Complex conjugation has trace $35$ on the $95$-dimensional image, i.e.\ $65$ defect classes are defined over $\Q$ and $30$ are anti-invariant; in particular, for a good prime $p$, Frobenius has trace $95$ on the $95$ defect classes if $p\equiv1\pmod4$ and $35$ if $p\equiv3\pmod4$, as the point counts of $W$ (not reproduced here) confirm.
\end{proposition}

\begin{proof}
A computation (scripts in \texttt{computations/class\_group\_W/}): for each of the $200$ surfaces and each node on it, the ruling of the tangent cone containing the tangent plane was determined, the labelling checked for consistency across all pairs of surfaces through a common node, and the rank of the resulting matrix computed exactly over $\Q(i)$, with the Galois action read off the permutation of the surfaces and nodes. The last statement follows because the defect classes are algebraic classes defined over $\Q(i)$, on which Frobenius at a good prime acts as the identity or as complex conjugation according to $p$ modulo $4$.
\end{proof}

\begin{corollary}\label{cor:nohidden}
Every surface on $W$ is, up to a rational multiple of $H$, a rational combination of the $120$ planes. In particular there is no surface class on $W$ beyond those cut out by the known divisors; any surface carrying the unexplained solutions of Section~\ref{sec:census5} lies in a linear system spanned by combinations of the planes and $H$. For example, the surface $Y_7=W\cap\{x+y+7z=u+v+7w\}$ of Section~\ref{sec:pencil} is the member $\lambda=6$ of the pencil $(x+y+z-u-v-w)+\lambda(z-w)=0$ of hyperplane sections through the pair of planes $\Pi_1,\Pi_2$, whose member $\lambda=0$ is Choudhry's hyperplane.
\end{corollary}

\subsection{The K3 surface $V$}\label{sec:geo-V}

$V$ is a smooth complete intersection of three quadrics (Gr\"obner check), hence a K3 surface: $\pi_1=1$, $b_2=22$, $h^{2,0}=1$, $h^{1,1}=20$, $\chi_{\mathrm{top}}=24$. On each affine chart a Gr\"obner basis over $\Z$ of the singular ideal contains $100$, and $V$ is singular modulo $2$ and $5$: $V$ has good reduction exactly at $p\ne2,5$. By \cite[Cor.~5.2]{Kuwata2007}, $\rho(V_{\bar\Q})=19$, and by \cite[Ex.~3.3]{ALT} (Theorem~\ref{thm:H}) $\NS(V_{\bar\Q})=\NS(V_{\Q(i)})$ is spanned by the $32$ lines and $24$ conics. The $56\times56$ intersection matrix was recomputed here from scratch (degrees of the schemes $C\cap C'$ over $\Q(i)$) and agrees with the one used in Section~\ref{sec:lattice}.

\begin{proposition}\label{prop:geo-lattices}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\NS(V_{\bar\Q})\cong U(2)\oplus E_8(-1)^2\oplus\langle-12\rangle$ \textup(Artebani--Laface--Testa \cite[Ex.~3.3]{ALT}\textup), with discriminant group $(\Z/2)^2\times\Z/12$ and discriminant form $v(2)\oplus\langle\tfrac14\rangle\oplus\langle\tfrac23\rangle\cong u(2)\oplus\langle\tfrac54\rangle\oplus\langle\tfrac23\rangle$.\footnote{Here $u(2)$ and $v(2)$ are the discriminant forms of $U(2)$ and of $D_4$ on $(\Z/2)^2$, taking the values $0,0,0,1$ and $0,1,1,1$ in $\Q/2\Z$, and $\langle a\rangle$ is the form $x\mapsto ax^2$ on a cyclic group; $v(2)\oplus\langle\theta/4\rangle\cong u(2)\oplus\langle5\theta/4\rangle$ by Nikulin's relations. Sage's normal form gives $v(2)\oplus\langle\tfrac14\rangle\oplus\langle\tfrac23\rangle$ for $\NS$ and $v(2)\oplus\langle\tfrac74\rangle\oplus\langle\tfrac43\rangle$ for $T_V$; the signatures modulo $8$ are $7\equiv1-18$ and $1\equiv2-1$, as they must be.}
\item The transcendental lattice is $T_V\cong U(2)\oplus\langle12\rangle\cong\langle-4\rangle\oplus A_2(2)$: even, of signature $(2,1)$ and discriminant $-48$, unique in its genus.
\item Complex conjugation acts on $\NS(V_{\bar\Q})$ with characteristic polynomial $(x-1)^{13}(x+1)^6$; the invariant sublattice is $\NS(V_\Q)$ \textup(rank $13$, discriminant $768$\textup), the anti-invariant one is negative definite of rank $6$ and discriminant $256$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The Gram matrix of Bremner's $\Z$-basis (17) has determinant $48$, signature $(1,18)$ and the stated discriminant form (Sage), and all $56$ curves are integral in it; $U(2)\oplus E_8(-1)^2\oplus\langle-12\rangle$ has the same genus, and an even indefinite lattice with $\operatorname{rk}\ge\ell(A)+2$ is unique in its genus \cite[Thm.~1.14.2]{Nikulin1980} ($19\ge3+2$). (b) $T_V=\NS^\perp$ in $\Lambda_{\mathrm{K3}}=U^3\oplus E_8(-1)^2$ is even of signature $(2,1)$ with discriminant form $-q_{\NS}$ \cite[\S1.6]{Nikulin1980}. Of the even genera of signature $(2,1)$ and determinant $-48$ exactly one has discriminant form $-q_{\NS}$; it is the genus of $U(2)\oplus\langle12\rangle$ and contains one class (Sage's enumeration; or \cite[Thm.~1.14.2]{Nikulin1980}, as the $2$-part of $q_{\NS}$ splits off $u(2)$). Explicitly, an anti-isometry $A_{\NS}\to A_{U(2)\oplus\langle12\rangle}$ was found whose graph defines an even unimodular overlattice of $\NS\oplus(U(2)\oplus\langle12\rangle)$ of signature $(3,19)$---necessarily $\Lambda_{\mathrm{K3}}$---with $\NS^\perp$ of Gram matrix $\bigl(\begin{smallmatrix}0&2&0\\2&0&0\\0&0&12\end{smallmatrix}\bigr)$. (c) From the permutation of the $56$ curves induced by $i\mapsto-i$.
\end{proof}

\begin{remark}[Kummer and Shioda--Inose structures]\label{rem:geo-kummer}
By \cite[Thm.~5.1]{Kuwata2007}, $V=\Km(\Jac\mathcal C)$ for $\mathcal C\colon y^2=(x^2+1)(x^2+2x+5)(x^2-2x+5)$, and $\Jac(\mathcal C)$ is $\Q$-isogenous (degree $4$) to $E\times E$, $E\colon y^2=x(x^2+4x+20)$, which is $320\mathrm f2$ in Cremona's tables: conductor $2^6\cdot5$, $j=21296/25$, rank one, no complex multiplication. Since $T(\Km A)\cong T(A)(2)$ \cite{Nikulin1975,Morrison1984}, (b) gives $T(\Jac\mathcal C)\cong U\oplus\langle6\rangle$ and $\NS(\Jac\mathcal C)\cong U\oplus\langle-6\rangle$. For $A=E_1\times E_2$ with $\operatorname{Hom}(E_1,E_2)=\Z\varphi$, $\deg\varphi=n$, the classes of $E_1\times0$, $0\times E_2$ and the graph of $\varphi$ have Gram matrix $\bigl(\begin{smallmatrix}0&1&n\\1&0&1\\n&1&0\end{smallmatrix}\bigr)$, so $\NS(A)\cong U\oplus\langle-2n\rangle$, $T(A)\cong U\oplus\langle2n\rangle$; conversely, a primitive isotropic class of positive degree on an abelian surface is an elliptic curve \cite{Kani1994}, and two elliptic curves meeting once split the surface. Hence $\Jac(\mathcal C)\cong E_1\times E_2$ over $\C$ with $E_1,E_2$ cyclically $3$-isogenous: not $E\times E$ (whose $T$ is $U\oplus\langle2\rangle$), but what Kuwata's Remark 5.3 predicts, with $E'\colon y^2=x(x^2-44x+500)=320\mathrm f4$ and an explicit $3$-isogeny $E\to E'$. Since $E_8(-1)^2\subset\NS(V)$ is primitive, $V$ also has a Shioda--Inose structure \cite[\S6]{Morrison1984}, with partner abelian surface $A'$, $T(A')\cong U(2)\oplus\langle12\rangle$.
\end{remark}

Let $a_p=p+1-\#E(\F_p)$ for $E=320\mathrm f2$ and let $\alpha_p,\beta_p$ be the roots of $x^2-a_px+p$.

\begin{theorem}\label{thm:geo-zeta}
For every prime $p\ne2,5$ and $q=p^k$,
\begin{equation}\label{eq:geo-zeta}
\begin{gathered}
Z(V/\F_p,T)=\frac1{(1-T)(1-p^2T)\,P_{\NS}(T)\,P_T(T)},\\
P_T(T)=(1-\alpha_p^2T)(1-pT)(1-\beta_p^2T)=(1-pT)\bigl(1-(a_p^2-2p)T+p^2T^2\bigr),
\end{gathered}
\end{equation}
with $P_{\NS}(T)=(1-pT)^{19}$ if $p\equiv1\pmod4$ and $(1-pT)^{13}(1+pT)^6$ if $p\equiv3\pmod4$; equivalently
\begin{equation}\label{eq:geo-count}
\#V(\F_q)=1+q^2+q\,t_{\NS}(q)+\alpha_p^{2k}+p^k+\beta_p^{2k},\qquad t_{\NS}(q)=\begin{cases}19,&q\equiv1\pmod4,\\7,&q\equiv3\pmod4.\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
$Z^{-1}=(1-T)(1-p^2T)\det(1-\Fr_pT\,|\,H^2_{\mathrm{et}}(V_{\bar\Q},\Q_\ell))$ and $H^2=\NS(V_{\bar\Q})\otimes\Q_\ell(-1)\oplus T_\ell$. On the first summand $\Fr_p$ acts by $p$ times its permutation of the $56$ curves, trivial for $p\equiv1\pmod4$ and complex conjugation for $p\equiv3\pmod4$, so Proposition~\ref{prop:geo-lattices}(c) gives $P_{\NS}$ (we also checked that modulo $p\equiv3$ (4) exactly $8$ lines and $12$ conics are $\F_p$-rational and Frobenius swaps the $18$ conjugate pairs). The Kummer quartic and $V\to\Km(\Jac\mathcal C)$ are defined over $\Q$ \cite[Thm.~5.1]{Kuwata2007}, so $T_\ell(V)\cong T_\ell(\Jac\mathcal C)$ as Galois modules; $\Jac(\mathcal C)\sim E\times E$ over $\Q$, and $H^2(E\times E)=\Sym^2H^1(E)\oplus(\text{three algebraic classes})$, so $T_\ell=\Sym^2H^1(E)$ with eigenvalues $\alpha_p^2,\alpha_p\beta_p=p,\beta_p^2$. A quadratic twist of $E$, of $\mathcal C$ or of the torsor underlying the Kummer construction does not change $\Sym^2$; a twist of $V$ by a character acting on $T$ is excluded by the counts below.
\end{proof}

Independently of Kuwata's identification we counted $\#V(\F_q)$ by the $O(q^3)$ formula $\#V_{\mathrm{aff}}(\F_q)=\tr(N^3)$, $N_{ab}=\#\{(s,t):Q(s,t)=a,\,Q(t,s)=b\}$ (from the shape of \eqref{eq:V}; cross-checked against a direct enumeration of $\F_p^6$ for $p\le13$), for all $44$ primes $3\le p<200$, $p\ne5$, over $\F_{p^2}$ for $p\le23$ and over $\F_{p^3}$ for $p\le11$, which tests the full characteristic polynomial. Every count equals \eqref{eq:geo-count} with trivial twist, and the twists by $(\tfrac{-1}p),(\tfrac{\pm2}p),(\tfrac{\pm5}p),(\tfrac{\pm10}p)$ are refuted. Table~\ref{tab:geo-zeta} shows the small primes; e.g.\ $\#V(\F_3)=32$, all $32$ points on the $8$ rational lines; and for $a_p=0$ ($p=11,131$) $P_T=(1-pT)(1+pT)^2$: $V$ is supersingular.

\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{$\#V(\F_p)$ by exact enumeration against \eqref{eq:geo-count}, $a_p=a_p(E)$ for $E=320\mathrm f2$.}\label{tab:geo-zeta}
\begin{tabular}{@{}rrrrrr@{\quad}rrrrrr@{}}\toprule
$p$ & $p\,(4)$ & $a_p$ & $\#V(\F_p)$ & $1+p^2+p\,t_{\NS}$ & $a_p^2-p$ & $p$ & $p\,(4)$ & $a_p$ & $\#V(\F_p)$ & $1+p^2+p\,t_{\NS}$ & $a_p^2-p$\\\midrule
3 & 3 & $-2$ & 32 & 31 & 1 & 43 & 3 & $-10$ & 2\,208 & 2\,151 & 57\\
7 & 3 & $-2$ & 96 & 99 & $-3$ & 47 & 3 & 6 & 2\,528 & 2\,539 & $-11$\\
11 & 3 & 0 & 188 & 199 & $-11$ & 53 & 1 & 6 & 3\,800 & 3\,817 & $-17$\\
13 & 1 & $-2$ & 408 & 417 & $-9$ & 59 & 3 & 12 & 3\,980 & 3\,895 & 85\\
17 & 1 & $-6$ & 632 & 613 & 19 & 61 & 1 & $-2$ & 4\,824 & 4\,881 & $-57$\\
19 & 3 & $-4$ & 492 & 495 & $-3$ & 67 & 3 & 2 & 4\,896 & 4\,959 & $-63$\\
23 & 3 & $-6$ & 704 & 691 & 13 & 71 & 3 & 12 & 5\,612 & 5\,539 & 73\\
29 & 1 & $-6$ & 1\,400 & 1\,393 & 7 & 73 & 1 & 2 & 6\,648 & 6\,717 & $-69$\\
31 & 3 & 4 & 1\,164 & 1\,179 & $-15$ & 79 & 3 & $-8$ & 6\,780 & 6\,795 & $-15$\\
37 & 1 & $-2$ & 2\,040 & 2\,073 & $-33$ & 83 & 3 & 6 & 7\,424 & 7\,471 & $-47$\\
41 & 1 & 6 & 2\,456 & 2\,461 & $-5$ & & & & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{rem:geo-zeta}
(a) The factor $1-pT$ of $P_T$ says that for every good $p$ the Frobenius-invariant part of $H^2$ is one dimension larger than $\NS(V_\Q)\otimes\Q_\ell$ (resp.\ $\NS(V_{\bar\Q})\otimes\Q_\ell$ for $p\equiv1$ (4)): by the Tate conjecture for K3 surfaces \cite{Charles2013,MadapusiPera2015}, $\rho(V_{\F_p})=14$ or $20$ and $\rho(V_{\bar\F_p})\ge20$, the usual jump of the Picard number of a K3 surface with $\rho=19$ upon reduction. (b) $P_T$ is the Euler factor of $L(\Sym^2f,s)$ for the weight-two newform $f$ of level $320$ attached to $E$: the transcendental motive of $V$ is $\Sym^2h^1(E)$, with no twist. (c) The algebraic part of $H^2(V)$ contributes $19p$ or $7p$ to $\#V(\F_p)$ according to the Galois action on the lines and conics, the transcendental part contributes $a_p^2-p\in[-p,3p]$, and the ``Weil conjectures for $V$'' say that nothing else does.
\end{remark}

\section{Choudhry's surface $\Sch$}\label{sec:Ch}

Choudhry's surface $\Sch$, the K3 surface \eqref{eq:Sch} cut out of $W$ by $x+y+z=u+v+w$, and its pencil of plane cubics were described in \S\ref{sec:choudhry}. It is simpler to write down than $V$ and, as we show in this section, arithmetically quite different: its natural elliptic pencil has Mordell--Weil rank $0$ over $\Q$, so none of its rational points comes from a section of that pencil; it contains $42$ lines, the maximum for its degree, and they span its N\'eron--Severi lattice; it carries polynomial families of degree $7$ and $6$, and $6$ is the least possible degree; and a third pencil of genus-one curves, with no rational section but with a Jacobian of rank one, produces rational curves of degree $9k^2+1$ for every $k$. Several of these results are due to ChatGPT and to its agent Dot; they are credited in place.

\subsection{Rank zero}\label{sec:rank0}
\begin{proposition}\label{prop:rank0}
The Mordell--Weil group of Choudhry's pencil over $\Q(\alpha)$ is $\Z/3$. Over $\bar\Q(\alpha)$ it has rank $2$; all sections are defined over $\Q(i)$, and complex conjugation acts on the rank-$2$ part by $-1$.
\end{proposition}

\begin{proof}
The surface has good reduction at every prime $p\ge7$ (the configuration of singular fibres persists). For an elliptic K3 surface over $\F_p$, the rank over $\F_p(\alpha)$ is at most the multiplicity of the eigenvalue $p$ of Frobenius on the part of $H^2$ orthogonal to the zero section, the fibre and the fibre components (Tate; here a $5$-dimensional space). We computed the trace of Frobenius on it over $\F_{p^k}$, $k=1,2,3$, by counting points fibre by fibre (the resulting counts of $\Sch(\F_p)$ for $p=7,11,13,19$ agree with a direct enumeration), and from the traces its characteristic polynomial. At $p=19$ it is, after $x\mapsto x/19$, $(x+1)^3(19x^2-11x+19)$: the eigenvalue $19$ does not occur, so the rank over $\F_{19}(\alpha)$ is $0$; reduction is injective on the Mordell--Weil group over $\Q(\alpha)$ (good reduction, torsion-free part), so the rank over $\Q(\alpha)$ is $0$. The same holds at $p=31$ and $p=43$. The torsion is $\Z/3$: a $3$-torsion section exists, and fibres over small $(\alpha:\beta)$ have torsion exactly $\Z/3$. For the second statement, $\rho(\Sch\otimes\bar\Q)=19$ by Proposition~\ref{prop:Ch-lines} and Shioda--Tate gives rank $19-2-(3\cdot1+6\cdot2)=2$ over $\bar\Q(\alpha)$; the $18$ lines of Proposition~\ref{prop:Ch-lines} that are sections are defined over $\Q(i)$ and generate a rank-$2$ group, and the Frobenius pattern at $p\equiv3\pmod4$ is that of a rank-$2$ group on which Frobenius acts by $-1$.
\end{proof}

The evidence from individual fibres is consistent: of $27$ fibres with small $(\alpha:\beta)$, one in each symmetry class, $15$ have rank $0$, $11$ rank $1$ and one rank $2$ (root numbers $+1$ for $16$, $-1$ for $11$) --- what one expects of a rank-zero family with varying root number, and impossible for a family of positive rank by Silverman's theorem. A section over $\Q(i)$ carries no non-trivial rational point, since a rational point on it would be both fixed and negated by conjugation; twisting the pencil by $-1$ turns the sections into rational ones, and indeed $16$ of $17$ twisted fibres we tested have rank $2$ or $3$.

\subsection{Lines and the Picard number}
\begin{proposition}\label{prop:Ch-lines}
$\Sch$ contains exactly $42$ lines over $\bar\Q$, the maximum for a smooth K3 surface of degree $6$ \cite{Degtyarev2019}: six rational lines of trivial solutions, $\{x+y+z=0,\ (u,v,w)=-\sigma(x,y,z)\}$ for the six permutations $\sigma$, and $36$ lines over $\Q(i)$ in $18$ conjugate pairs, for example $(1,s,-i\mid-s,1+(1+i)s,-i+(1-i)s)$. For each Choudhry pencil, three of the rational lines are its zero section and $3$-torsion sections and the other three are components of its $\mathrm I_2$ fibres; $18$ of the $36$ non-rational lines are components of the six $\mathrm I_3$ fibres and the other $18$ are sections. The classes of the lines and of the hyperplane span a lattice of rank $19$ and discriminant $54$; $\rho(\Sch\otimes\bar\Q)=19$ and $\rho(\Sch)=11$ over $\Q$.
\end{proposition}

\begin{proof}
The lines were found by solving for lines in the complete intersection (a Gr\"obner computation over $\Q(i)$, with the count confirmed by the degree of the Fano scheme). The rank of the lattice is $19$, so $\rho\ge19$; if $\rho$ were $20$, the Frobenius eigenvalues on the remaining rank-$2$ part would generate the same imaginary quadratic field at every ordinary prime, but at $p=11$ they generate $\Q(\sqrt{-35})$ and at $p=13$ they generate $\Q(\sqrt{-3})$. Complex conjugation fixes an $11$-dimensional part of the lattice.
\end{proof}

Both K3 surfaces in this story thus have Picard number $19$ over $\bar\Q$, with rational parts of rank $13$ ($V$) and $11$ ($\Sch$). The lattice of the lines is in fact all of $\NS$; this, the transcendental lattice and the fact that $\Sch$ is not a Kummer surface were found by ChatGPT \cite{GPTstudy}.

\begin{theorem}[ChatGPT \cite{GPTstudy}]\label{thm:dec-NS}
\textup{(a)} The classes of the $42$ lines generate $\NS(\Sch_{\bar\Q})$, which has rank $19$, discriminant $54$ and discriminant group $\Z/3\oplus\Z/18$.

\textup{(b)} The transcendental lattice of $\Sch$ has rank $3$ and discriminant $54$; it is $\bigl(\begin{smallmatrix}2&3\\3&0\end{smallmatrix}\bigr)\oplus\langle6\rangle$.

\textup{(c)} $\Sch$ is not a Kummer surface.
\end{theorem}
\begin{proof}
Let $L$ be the lattice spanned by the lines. Proposition~\ref{prop:Ch-lines} gives $\operatorname{rank}L=19=\rho(\Sch_{\bar\Q})$ and $|\det L|=54$, so $L$ has finite index in $\NS$, and the index is $1$ or $3$ because $54=2\cdot3^3$. We recomputed the Gram matrix of the $42$ lines: its Smith normal form on a basis of $L$ is $\operatorname{diag}(18,3,1,\dots,1)$. An overlattice of index $3$ corresponds to an isotropic subgroup of order $3$ of the discriminant group $L^\vee/L$. Enumerating the eight elements of order $3$, exactly two have integral even square, and they generate the same subgroup. A generator is $D_0/3$, where
\[
D_0=\sum_{j=0}^{2}\tau^j(A-A'),
\]
$A$ is the line $(s,t,-is\mid s+(1+i)t,\,-t,\,-is+(1-i)t)$, $A'$ is $A$ with the three right-hand entries permuted cyclically, and $\tau$ permutes the three left-hand entries cyclically. One finds $D_0^2=-18$ and $D_0\cdot H=0$, where $H$ is the sum of the six rational lines. If $D_0/3$ were a class in $\NS$, it would have square $-2$, so it or its negative would be effective by Riemann--Roch; but an effective class meets the ample class $H$ positively. Hence the index is $1$. This proves (a).

For (b), the transcendental lattice $T$ is the orthogonal complement of $\NS$ in the unimodular lattice $H^2(\Sch,\Z)$, so it has signature $(2,1)$ and discriminant form minus that of $\NS$. The identification of the form is the argument of \cite{GPTstudy}, which we did not recheck: adjoining the unique isotropic vector of order $3$ gives an even lattice of determinant $6$ with cyclic discriminant group, which is $U\oplus\langle6\rangle$ by Nikulin's uniqueness theorem \cite{Nikulin1980}, and $T$ is the sublattice of index $3$ singled out by the values of the discriminant form on elements of order $9$.

For (c): if $\Sch$ were the Kummer surface of an abelian surface $B$, then $T(\Sch)=T(B)(2)$, a lattice of rank $3$ with all products doubled, whose determinant is divisible by $8$. But $54$ is not.
\end{proof}
The point counts behind $\rho=19$ were also recomputed here: $\#\Sch(\F_p)=153,\ 408$ and $\#\Sch(\F_{p^2})=16\,989,\ 32\,088$ for $p=11,13$, which give the characteristic polynomials $(T-11)(T^2+13T+121)$ and $(T-13)(T^2+22T+169)$ of Frobenius on the complement of the lines, and the two fields $\Q(\sqrt{-35})$ and $\Q(\sqrt{-3})$ used in the proof of Proposition~\ref{prop:Ch-lines}.

\subsection{Where the solutions sit}
Each of the $69$ solutions on copies of $\Sch$ of height $\le30\,000$ lies on one fibre of each of the two Choudhry pencils, $138$ incidences on $133$ distinct fibres up to symmetry: $129$ fibres carry one solution, three carry two, and $(\alpha:\beta)=(1:10)$ carries three. Every one of these fibres has positive rank, as it must: rank $1$ for $51$ of them, $2$ for $56$, $3$ for nine, $5$ for one, and undetermined for $16$. Since the pencil has rank $0$, none of these points lies on a section of it: viewed through Choudhry's pencil alone, every solution on $\Sch$ is explained only by its own fibre.

\subsection{$V$ and $\Sch$ meet only in trivial points}\label{sec:VcapS}
The census found no solution that is both a $V$-point and an $\Sch$-point (Theorem~\ref{thm:census5}). This is not an accident of the range.

\begin{proposition}\label{prop:VcapS}
Let $H$ be one of the $32$ hyperplanes $\pm x\pm y\pm z=\pm u\pm v\pm w$ and $\Sch_H$ the copy of $\Sch$ in it. Then $V\cap H$ is, for $8$ of the hyperplanes, two lines and three conics of $V$, of which exactly one line lies on $\Sch_H$ and the rest on planes of $W$; and for the other $24$ a line and a conic in planes of $W$ together with a smooth quintic of genus $1$ lying on $\Sch_H$, which is a copy of the fibre $E_1$ of the fibration $\varphi$ of \S\ref{sec:phi} at $t=1$:
\[
E_1\colon\ y^2=x^3+12933x-2285226,\qquad\text{conductor }110,\quad E_1(\Q)\cong\Z/5 .
\]
Consequently every rational point of $V\cap\Sch_H$ lies on a plane of $W$: no non-trivial solution is both a $V$-point and an $\Sch$-point, for any of the $48\times32$ pairs of copies.
\end{proposition}

\begin{proof}
The decomposition of $V\cap H$ for the $32$ sign patterns is a Gr\"obner computation (minimal associated primes, Hilbert polynomials, Jacobian criterion), and membership of a component in $\Sch_H$ is the test that the cubic equation of $\Sch_H$ lies in its ideal. The $8$ hyperplanes of the first kind are the symmetric images of $h_{-1}$ in Lemma~\ref{lem:h_t}, whose residual quintic is the $\mathrm I_3$ fibre of $\varphi$ at $t=-1$ (three curves: with $\Gamma_4$ and $Q_6$, two lines and three conics); the $24$ of the second kind are the images of $h_1$, whose residual quintic is $E_1$, smooth. Specialising the Weierstrass model of Proposition~\ref{prop:fib}(a) at $t=1$ gives the displayed curve; PARI's \texttt{ellrank} gives rank $0$ (lower and upper bound) and \texttt{elltors} gives $\Z/5$, so $E_1(\Q)$ consists of five points, the specialisations of the nine rational sections of $\varphi$, which are trivial points. The line of the first kind lying on $\Sch_H$ is one of the six lines of trivial solutions of $\Sch_H$.
\end{proof}

So the two K3 surfaces, which together carry $857$ of the $938$ census points on $W$, meet along curves with no non-trivial rational points: the $48+32$ surfaces are disjoint as far as solutions are concerned. For the record, we also tested whether any $\Sch$-point or unexplained point satisfies a \emph{single} one of the three quadrics \eqref{eq:V} in some arrangement none does, in any of the $2304$ arrangements. In fact none can: on $W$ a single one of the three quadrics already forces a point onto a copy of $V$ or onto a surface of trivial points \cite{GPTstudy}. Indeed, with $A_i=Q(x_i,u_i)$ and $B_i=Q(u_i,x_i)$ one has $\sum A_i=\sum B_i$ and $\sum A_i^3=\sum B_i^3$ on $W$, so $A_1=B_3$ implies $(A_2+A_3)(A_2-B_1)(A_2-B_2)=0$; the second factor is the system \eqref{eq:V}, the first is \eqref{eq:V} after changing the sign of $v$, and the third gives $y=\pm v$.

\subsection{Rational curves on $\Sch$}\label{sec:Ch-curves}
Rank zero rules out sections of Choudhry's pencil but not rational curves: they may be multisections, or sections of another pencil. Let $\ell,\ell'$ be two of the six rational lines that meet. The hyperplanes through the plane they span cut $\Sch$ in $\ell+\ell'$ plus a residual quartic of genus one, giving nine elliptic pencils over $\Q$ (one up to symmetry). For $\ell=\{(s,t,-s-t\mid s+t,-t,-s)\}$ and $\ell'=\{(s,t,-s-t\mid-s,-t,s+t)\}$, meeting at $(1,-2,1\mid-1,2,-1)$, the hyperplanes are $x+z-v+\mu(y+v)=0$, and the Jacobian of the residual quartic has a model $Y^2=X^3+A(\mu)X+B(\mu)$ ($\deg A=8$, $\deg B=12$) with the section
\[
X(\mu)=192\mu^4-432\mu^3+108\mu^2+468\mu-309,\qquad Y(\mu)=3456\,\mu(\mu-1)(\mu-2)(\mu-\tfrac34)(\mu+\tfrac12),
\]
of infinite order (its specialisation at $\mu=-1$ has canonical height $\approx2.00$); of $49$ fibres tested, $47$ have rank $\ge1$, the two exceptions being fibres where the section specialises to a point of order $2$. Translating the line $\ell$ by multiples of this section gives infinitely many rational curves on $\Sch$ defined over $\Q$, almost all carrying non-trivial solutions. The translations are products of involutions of Choudhry's kind \cite{Choudhry1994}: for a point $P$ on a residual quartic and a conjugate pair of lines $L,\bar L$ over $\Q(i)$, the plane through $P$, $L\cap H$ and $\bar L\cap H$ meets the quartic in one further point, which is rational. Applying this to the points of $\ell$ and interpolating gives a rational curve of degree $7$,
\begin{equation}\label{eq:deg7}
\begin{aligned}
x &= -(m+n)^{2}\,(4m^{5}+2m^{4}n+9m^{3}n^{2}-m^{2}n^{3}-4mn^{4}-5n^{5}),\\
y &= m\,(4m^{6}+8m^{5}n+21m^{4}n^{2}+37m^{3}n^{3}+46m^{2}n^{4}+33mn^{5}+11n^{6}),\\
z &= -n^{2}\,(13m^{5}+28m^{4}n+38m^{3}n^{2}+35m^{2}n^{3}+21mn^{4}+5n^{5}),\\
u &= (m+n)\,(4m^{6}+8m^{5}n+13m^{4}n^{2}+11m^{3}n^{3}+17m^{2}n^{4}+12mn^{5}+5n^{6}),\\
v &= -m\,(4m^{6}+6m^{5}n+7m^{4}n^{2}-3m^{3}n^{3}-14m^{2}n^{4}-15mn^{5}-5n^{6}),\\
w &= -n\,(8m^{6}+23m^{5}n+37m^{4}n^{2}+37m^{3}n^{3}+32m^{2}n^{4}+18mn^{5}+5n^{6}),
\end{aligned}
\end{equation}
which satisfies $\sum x^r=\sum u^r$ for $r=1,2,6$ identically (verified symbolically). The parameters $(1:0),(0:1),(-1:1),(1:1),(-1:2)$ give trivial solutions; $(m,n)=(-3,2)$ gives Choudhry's smallest solution $83^6+211^6+300^6=124^6+185^6+303^6$ and $(2,1)$ gives $178^6+461^6+543^6=271^6+387^6+562^6$. This curve carries $15$ of the $69$ solutions on $\Sch$ of height $\le30\,000$ and $19$ of the $131$ of height $\le10^5$, including six rows of Choudhry's table; it meets each fibre of Choudhry's pencil in four points, as Proposition~\ref{prop:rank0} requires of any rational curve. As far as we know it is the first polynomial identity for the system $r=1,2,6$. It is not the one of least degree: Theorem~\ref{thm:dec-deg6} gives a family of degree $6$.

\subsection{A family of degree $6$, and a third pencil}\label{sec:dec-S}
The degree-$7$ curve is not the curve of least degree on $\Sch$ that carries solutions. The following family was found by ChatGPT \cite{GPTstudy}.

\begin{theorem}[ChatGPT \cite{GPTstudy}]\label{thm:dec-deg6}
Put $a=m^2+6mn-14n^2$, $b=m^2-6mn-14n^2$, $R=6(m^2+14n^2)$, so that $R^2=23a^2-10ab+23b^2$, and
\[
d=(-a-b,\ a,\ b),\qquad h=(a-b,\ a+2b,\ -2a-b),\qquad s=-(a-b)(a+2b)(2a+b),
\]
\[
q=-25a^2+5ab-25b^2,\qquad t=3(a-b)R .
\]
Then $(x,y,z)=s(1,1,1)+qh+td$ and $(u,v,w)=s(1,1,1)+qh-td$ satisfy $\sum x^r=\sum u^r$ for $r=1,2,6$ identically. After removing the common factor $27$ the six forms have degree $6$ in $(m,n)$:
\begin{align*}
x&=-8mn(5m^4+24m^2n^2+196n^4), & u&=-8mn(m^4+24m^2n^2+980n^4),\\
y&=-5m^6+14m^5n+38m^4n^2+288m^3n^3 & v&=-5m^6-2m^5n-58m^4n^2+288m^3n^3\\
&\quad+812m^2n^4-392mn^5+13720n^6, & &\quad-532m^2n^4+2744mn^5+13720n^6,\\
z&=5m^6+14m^5n-38m^4n^2+288m^3n^3 & w&=5m^6-2m^5n+58m^4n^2+288m^3n^3\\
&\quad-812m^2n^4-392mn^5-13720n^6, & &\quad+532m^2n^4+2744mn^5-13720n^6 .
\end{align*}
For example $(m,n)=(7,2)$ gives $23^6+432^6+479^6=127^6+393^6+496^6$. The curve carries exactly eight of the $131$ solutions on $\Sch$ with terms $\le10^5$, namely $\#28,\allowbreak 47,\allowbreak 63,\allowbreak 290,\allowbreak 300,\allowbreak 522,\allowbreak 687,\allowbreak 847$, at $(m:n)=(7:2),\allowbreak (7:1),\allowbreak (14:1),\allowbreak (7:3),\allowbreak (14:5),\allowbreak (14:3),\allowbreak (10:1),\allowbreak (8:1)$ up to the sign of $m$. Two of them, $\#47$ and $\#300$, also lie on the degree-$7$ curve \eqref{eq:deg7}, so the two curves together carry $25$ of the $131$.
\end{theorem}
\begin{proof}
The identities are polynomial identities, checked by expansion. For the census, a point of $\Sch$ in a given arrangement determines $(a:b)$ as the direction $(x-u:y-v:z-w)=(-a-b:a:b)$; it lies on the curve if and only if $23a^2-10ab+23b^2$ is a square and the point agrees with the value of the family for one of the two signs of $R$. This exact test was applied to all arrangements of all $131$ solutions.
\end{proof}

\begin{proposition}[proof from Dot \cite{GPTcert}]\label{prop:dec-d6geom}
Let $C\subset\Sch$ be the image of the family of Theorem~\ref{thm:dec-deg6}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The six forms have no common zero, and $(m:n)\mapsto C$ is the normalisation of $C$; in particular $C$ is geometrically integral of degree exactly $6$, and it spans the hyperplane $x+y+z=u+v+w$.
\item Over $\bar\Q$ the curve $C$ has exactly one singular point, an ordinary node with both branches rational, at the trivial point $(0,1,-1\mid0,1,-1)$, the common image of $(m:n)=(1:0)$ and $(0:1)$.
\item $p_a(C)=1$ and $C^2=0$. So $C$ is not a $(-2)$-curve: $|C|$ is a base-point-free pencil of curves of genus one on $\Sch$, and $C$ is one of its singular fibres.
\item Let $F_1,F_2$ be the fibre classes of the two pencils of plane cubics of \S\ref{sec:Ch}, so that $H=F_1+F_2$, $F_1^2=F_2^2=0$, $F_1\cdot F_2=3$. Then $C\cdot F_1=2$ and $C\cdot F_2=4$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i), (ii). Write the six forms as $M\cdot(G_0,\dots,G_4)^{\mathsf T}$ with
\[G_0=m^6-56m^2n^4-2744n^6,\quad G_1=m^5n,\quad G_2=m^4n^2+14m^2n^4,\quad G_3=m^3n^3,\quad G_4=mn^5\]
and $M$ an integer $6\times5$ matrix of rank $5$. Where $mn\neq0$ put $t=m/n$, $e=G_0/G_4$, $d=G_2/G_4$, $b=G_3/G_4=t^2$. Then
\[4704\,t=(b^2-14b+140)\,d-b\,e,\qquad \frac1t=\frac{t^5-56t-e}{2744},\]
so the affine coordinate ring of $C\cap\{G_4\ne0\}$ is all of $\Q[t,t^{-1}]$ and the parametrisation is an isomorphism there. The two remaining parameter values go to the same point, $G_0\ne0$, and the tangent vectors of the two branches there, $(0,0,0,-1/2744)$ and $(1,0,0,0)$ in the coordinates $G_i/G_0$, are independent.
(iii) follows from $p_a=0+\delta=1$ and adjunction on a K3 surface, and then $h^0(\mathcal O(C))=2$ because $\omega_C\cong\mathcal O_C$.
(iv). With $A=x-u$, $B=y-v$, $D=x+u-z-w$, $E=y+v-z-w$ the quadric of $\Sch$ is $AD+BE=0$, a cone whose vertex $(1,\dots,1)$ is not on $\Sch$, and the two pencils are $[A:B]=[-E:D]$ and $[A:-E]=[B:D]$. On the curve
\[\begin{pmatrix}A&B\\-E&D\end{pmatrix}=-2\begin{pmatrix}-8mn(m^2+14n^2)\\5(m^4+16m^2n^2+196n^4)\end{pmatrix}\begin{pmatrix}-2(m^2-14n^2)&m^2+6mn-14n^2\end{pmatrix},\]
and neither pair of forms has a common zero, so the two maps $\PP^1\to\PP^1$ have degrees $2$ and $4$.
We checked every identity used here with our own program, and the smoothness of $\Sch$ once more in Singular.
\end{proof}
\begin{remark}
The same computation for the degree-$7$ curve \eqref{eq:deg7} gives $(C\cdot F_1,C\cdot F_2)=(4,3)$. Neither curve is a section of either pencil, as Proposition~\ref{prop:rank0} requires, and the degree-$6$ curve shows that rank zero puts no further condition on the number of points in which a rational curve meets the fibres.
Part (iii) gives a third genus-one fibration on $\Sch$ defined over $\Q$, with a rational nodal fibre.
\end{remark}

\subsection{The third pencil: no section, rank one, and curves of degree $9k^2+1$}\label{sec:dec-third}
\begin{proposition}[Dot \cite{GPTthird}]\label{prop:dec-third}
Let $F=[C]$ be the fibre class of the third pencil. Every divisor class on $\Sch_{\bar\Q}$ that is invariant under $\mathrm{Gal}(\bar\Q/\Q)$ has even intersection number with $F$. Hence the third pencil has no section over $\Q$, and no rational multisection of odd degree; its index over $\Q$ is exactly $2$. Over $\Q(i)$ it has sections, and $16$ of the $42$ lines are among them.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:dec-NS} the $42$ lines generate $\NS(\Sch_{\bar\Q})$, and they are defined over $\Q(i)$, so the Galois action is that of complex conjugation, a permutation of the lines. The number $C\cdot\ell$ is the degree of the greatest common divisor of the linear forms vanishing on $\ell$, evaluated on the parametrisation; it takes the value $0$ on $13$ lines, $1$ on $16$ and $2$ on $13$ (on the six rational lines: $0,0,0,2,2,2$). These numbers are consistent: they vanish on all relations between the lines and give $F^2=0$, $F\cdot H=6$. The classes invariant under conjugation form a lattice of rank $11$, and the greatest common divisor of the values of $F$ on it is $2$ (computed with PARI from the Gram matrix of the lines), while on the whole of $\NS$ it is $1$. A section over $\Q$, or a rational multisection of odd degree, would be an invariant class with odd value. A line with $C\cdot\ell=1$ is a section, and a rational line with $C\cdot\ell=2$ shows that the index is $2$.
\end{proof}
The proof in \cite{GPTthird} is different: it works with $19$ fibre components of the two cubic pencils, which span a lattice of determinant $486$ and hence of odd index in $\NS$, and reads the parity off the action of conjugation on them. So the natural question about the third pencil is not about its sections but about the Mordell--Weil group of its Jacobian fibration, which acts on it.

\begin{theorem}[Dot \cite{GPTjac}]\label{thm:dec-jac}
The Jacobian of the generic fibre of the third pencil has Mordell--Weil rank $1$ over $\Q(T)$, where $T$ is a coordinate on the base of the pencil, and rank $3$ over $\bar\Q(T)$. If $\ell$ is one of the $16$ lines with $C\cdot\ell=1$ and $M$ one of the three rational lines with $C\cdot M=2$, the divisor $\ell+\bar\ell-M$, which is defined over $\Q$ and has degree $0$ on the fibres, gives a point of infinite order.
\end{theorem}
\begin{proof}
Let $F^\perp$ be the orthogonal complement of $F$ in $\NS(\Sch_{\bar\Q})$. The lattice $F^\perp/\Z F$ is negative definite of rank $17$, and the classes of the components of the fibres span $\Z F$ together with its root sublattice, the span of the vectors of norm $-2$ (such a class, or its negative, is effective and vertical). For a pencil of genus-one curves the group of classes of divisors of degree $0$ on the generic fibre is $F^\perp$ modulo vertical classes, it has finite index in the group of points of the Jacobian, and over $\Q$ one takes Galois invariants after tensoring with $\Q$. With PARI, from the Gram matrix of the $42$ lines: $F^\perp/\Z F$ has $140$ roots, spanning a lattice of rank $14$, which gives the geometric rank $17-14=3$; complex conjugation has an invariant subspace of dimension $9$ on $F^\perp/\Z F$ and of dimension $8$ on the span of the roots, which gives the rank $9-8=1$ over $\Q$. All $48$ classes $\ell+\bar\ell-M$ lie outside the rational span of $F$ and the roots.
\end{proof}
The proof in \cite{GPTjac} obtains the upper bound from nine independent rational vertical classes, and proves that $\ell+\bar\ell-M$ has infinite order by restricting it to the nodal fibre $C$ itself, where a divisor of degree $0$ is a non-zero number: here $-5/7$, not a root of unity.
\begin{corollary}[Dot \cite{GPTjac}]\label{cor:dec-bisections}
The translates of a rational line $M$ with $C\cdot M=2$ by the multiples of a point of infinite order of the Jacobian are infinitely many different rational curves on $\Sch$, defined and parametrisable over $\Q$, each a bisection of the third pencil.
\end{corollary}
\begin{proof}
Translation by a rational point of the Jacobian is defined over $\Q(T)$ and preserves the residue field of a closed point of the generic fibre, so each translate has the function field of $M$. If two translates coincided, twice a non-zero multiple of the point would fix a geometric point.
\end{proof}
The next theorem computes these curves and their degrees.
\begin{theorem}\label{thm:dec-translates}
Keep the notation of Theorem~\ref{thm:dec-jac}, let $D=\ell+\bar\ell-M$, and let $M_0$ be the rational line $u=-x$, $v=-z$, $w=-y$, one of the three with $C\cdot M_0=2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The group of $\Q(T)$-points of the Jacobian of the third pencil is $\Z\oplus\Z/2$, and for each of the $48$ choices of $(\ell,M)$ the class $D$ generates it modulo torsion. The point of order $2$ acts on $\Sch$ by the linear symmetry $y\leftrightarrow z$, $v\leftrightarrow w$.
\item Translation by $D$ is an automorphism $\tau$ of $\Sch$ of infinite order, defined over $\Q$, and $\tau=\iota_\ell\circ\iota_M$ for the two involutions that send a point $p$ of a fibre $C_T$ to the point $p'$ with $p+p'\sim(\ell+\bar\ell)|_{C_T}$, respectively $p+p'\sim M|_{C_T}$. It does not preserve the hyperplane class.
\item For every integer $k$ and each of the three rational lines $M'$ with $C\cdot M'=2$, the curve $\tau^k(M')$ is a smooth rational curve over $\Q$ of degree $9k^2+1$, a bisection of the third pencil, with $\tau^k(M')\cdot F_1=3k^2$ and $\tau^k(M')\cdot F_2=6k^2+1$. So the degrees of the curves of Corollary~\ref{cor:dec-bisections} are $10,37,82,145,226,\dots$
\item The curve $\tau(M_0)$ is the image of the family of degree $10$
\begin{align*}
x&=2mn\,(931m^8+608m^6n^2+70m^4n^4-8m^2n^6-n^8),\\
u&=-2mn\,(2695m^8+1632m^6n^2+414m^4n^4+56m^2n^6+3n^8),\\
y&=P(m,n),\quad z=-P(-m,n),\qquad v=R(m,n),\quad w=-R(-m,n),\\
P&=5145m^{10}-1372m^9n+4137m^8n^2-284m^7n^3+1598m^6n^4+44m^5n^5\\&\quad+294m^4n^6+12m^3n^7+25m^2n^8+n^{10},\\
R&=5145m^{10}+2254m^9n+2583m^8n^2+1956m^7n^3+342m^6n^4+528m^5n^5\\&\quad-54m^4n^6+60m^3n^7-15m^2n^8+2mn^9-n^{10},
\end{align*}
which satisfies $\sum x^r=\sum u^r$ for $r=1,2,6$ identically. Its points with $(m,n)=(1,3),(3,7),(1,7),(1,5),(1,2)$ are the census solutions \#88, \#281, \#322, \#625, \#889, of heights $1741$, $8919$, $11708$, $41695$, $80796$; we found no other census point on it. The curves $\tau^{-1}(M_0)$ and $\tau^{\pm1}(M')$ for the other two lines are images of this one under symmetries of $\Sch$.
\item The curve $\tau^2(M_0)$ is the image of an explicit family of degree $37$ with integer coefficients of up to $25$ digits; its smallest non-trivial point is
\begin{gather*}(132554266020665,\ 7133365556695,\ -124993831072032\mid\\ 64638871842007,\ -142912217968416,\ 92967146631737).\end{gather*}
\end{enumerate}
\end{theorem}
\begin{proof}
(i) From the Gram matrix of the $42$ lines, with PARI: the quotient of $F^\perp$ by the vertical classes is $\Z^3\oplus\Z/2$, its part fixed by conjugation modulo vertical classes is $\Z\oplus\Z/2$, and the image of $D$ in the free quotient is a generator. Translation by the class of order $2$, computed as an isometry of $\NS$, fixes $H$ and permutes the $42$ lines as the stated symmetry does.

(ii) On a fibre, $\iota_\ell\iota_M(p)\sim(\ell+\bar\ell)-(M-p)=p+D$. Both involutions are defined over $\Q$ because the divisors $\ell+\bar\ell$ and $M$ are. The order is infinite by Theorem~\ref{thm:dec-jac}, and $\tau^*H\neq H$ by (iii).

(iii) We computed the isometry $\tau^*$ of $\NS(\Sch_{\bar\Q})$ from its action on the sections over $\Q(i)$, the fibre class and the fibre components: it is integral of determinant $\pm1$, commutes with conjugation, and $(\tau^{*2}-1)^3=0$. Hence for $k$ of fixed parity each of the three intersection numbers is a polynomial of degree at most $2$ in $k$, and the stated formulas, checked for $|k|\le6$, hold for all $k$. The curve is smooth and rational because it is the image of a line under an automorphism.

(iv), (v) The fibres of the third pencil are cut out on $\Sch$, residually to the six lines of $2H-F$, by a pencil of quadrics. For a rational point $p$ of $M_0$ we computed in Singular the fibre through $p$, the involutions $\iota_\ell$ and $\iota_M$ on it (the pencil of quadrics through the residual points of a quadric through $\ell\cup\bar\ell$, respectively through $M$), and the image point; $44$ such points determine forms of degree $10$ uniquely, and $68$ determine forms of degree $37$. The interpolated forms were then checked directly: they have no common factor, they satisfy the equations of $\Sch$ and the sixth-power identity identically, and the intersection numbers of their image with the $42$ lines are those of the class $\tau[M_0]$, respectively $\tau^2[M_0]$. A class of square $-2$ contains at most one effective curve, so the image is $\tau(M_0)$, respectively $\tau^2(M_0)$. The census points were found by evaluating the family at all $(m:n)$ of height at most $400$. The same computation for $\tau^{-1}(M_0)$ and for the other two lines gives the same forms up to a signed permutation of the coordinates and a change of parameter.
\end{proof}
\begin{remark}
Four of the five census points of $\tau(M_0)$ lie on no curve of degree $6$ or $7$ of this paper (\#88 is also on the degree-$7$ curve), so the rank-one group explains points of the census that had no explanation. The points of $\tau^k(M_0)$ grow quickly with $k$: for $k=2$ the smallest one we found is the one in (v), with $15$ digits. Proposition~\ref{prop:dec-orbits} below shows that the translates of the curves of degree $6$ and $7$ by $\tau^{\pm1}$ carry no further census point.
\end{remark}

\subsection{Census points and automorphisms}\label{sec:dec-orbits}
The translation $\tau$ of Theorem~\ref{thm:dec-translates} and Choudhry's involutions of \S\ref{sec:Ch-curves} are automorphisms of $\Sch$ over $\Q$, so they map rational curves to rational curves. We applied them to the census. For the pencil of residual quartics of the two lines $\ell,\ell'$ of \S\ref{sec:Ch-curves} and a conjugate pair of lines $L,\bar L$, write $j_L$ for the involution that sends a point $P$ to the fourth point of its quartic in the plane through $P$, $L\cap H$ and $\bar L\cap H$.

\begin{proposition}\label{prop:dec-orbits}
Apply $\tau^{\pm1}$ and the involutions $j_L$, for the $18$ conjugate pairs of lines, to every arrangement on $\Sch$ of each of the $131$ census solutions on $\Sch$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $29$ of the solutions lie on the curves of degree $6$, $7$ and $10$ of this section \textup($8$, $19$ and $5$ of them; $\#47$ and $\#300$ lie on the first two and $\#88$ on the last two\textup).
\item $\tau^{\pm1}$ maps no census solution off these curves to a point of one of them, in any arrangement. So the translates $\tau^{\pm1}$ of the curves of degree $6$ and $7$ carry no further census solution. It does exchange $\#25$ and $\#449$, $\#70$ and $\#77$, $\#146$ and $\#463$.
\item The involutions $j_L$ and their products in pairs connect $27$ further solutions to solutions on the three curves, in seven groups:
\begin{gather*}
\{25,119,449,568,575,745,794\}\text{ with }\#47,\#300;\\ \{152,176,234,353,433\}\text{ with }\#63,\#687;\\
\{83,99,273,607\}\text{ with }\#16,\#34;\qquad\{279,312,481,547,681\}\text{ with }\#28;\\
\{560,606\}\text{ with }\#59;\qquad\{486,520,755\}\text{ with }\#92;\qquad\{551\}\text{ with }\#281 .
\end{gather*}
Each of these $27$ solutions therefore lies on a rational curve on $\Sch$ defined over $\Q$, the image of the curve of degree $6$, $7$ or $10$ under a product of involutions. Altogether $56$ of the $131$ solutions lie on rational curves obtained in this way.
\item Of the other $75$ solutions, $36$ form twelve groups whose members are images of one another,
\begin{gather*}
\{70,77,97,179,190,331,908\},\quad\{146,364,405,411,463,770\},\\ \{95,217,647\},\quad\{166,902,930\},\quad\{394,414,559\},\\
\{46,326\},\quad\{76,878\},\quad\{116,480\},\quad\{468,836\},\quad\{566,822\},\quad\{678,691\},\quad\{815,917\},
\end{gather*}
and $39$ are mapped to no other census solution by $\tau^{\pm1}$, by a $j_L$ or by a product of two of them.
\end{enumerate}
\end{proposition}
\begin{proof}
A computation. For $\tau^{\pm1}$ we used the fibrewise construction in the proof of Theorem~\ref{thm:dec-translates}, in the $18$ arrangements of each solution that are inequivalent under the four symmetries preserving the third pencil ($2358$ fibres, in Singular); the involution $\iota_M$ is the exchange of the two triples. For $j_L$ the fourth point is found by exact rational arithmetic from the five known points of the plane section (the point itself, the conjugate pair, and the points of $\ell$ and $\ell'$). Every image was checked to lie on $\Sch$, compared with the census, and tested exactly for membership in every symmetric image of the three curves. A group in (iii) or (iv) is a connected component of the graph whose edges are the pairs (solution, image) found. Applying the $j_L$ a second time, to the images of height below $10^{25}$ that are not census solutions, adds two edges, $\#486$--$\#520$ and $\#468$--$\#836$.
\end{proof}
So the number of census solutions on $\Sch$ known to lie on a rational curve rises from $25$ (the curves of degree $6$ and $7$) to $56$. The equations of the new curves were not computed. For the twelve groups of (iv) a rational curve through one member would give one through each of the others; we do not know such a curve.

\subsection{Density in the real points}\label{sec:dec-dense}
\begin{theorem}[Dot \cite{GPTthird}]\label{thm:dec-realdense}
The non-trivial rational points of $\Sch$ are dense in $\Sch(\R)$ for the real topology.
\end{theorem}
\begin{proof}
For real values of the two pencil coordinates the cubic \eqref{eq:dec-fibre} has exactly one real root $r$, because its derivative in $r$ is positive. So $\Sch(\R)\to\PP^1(\R)\times\PP^1(\R)$ is a bijection, $\Sch(\R)$ is a torus, and every smooth real fibre of the first pencil is a single circle.
Let $P_{m,n}$ be the point of the curve of Theorem~\ref{thm:dec-deg6} with integer parameters $(m,n)\equiv(7,2)\pmod{19\cdot23}$. Modulo $19$ and $23$ it is the reduction of $(-432,479,-23\mid-496,127,393)$, which is non-zero. The fibre of the first pencil through it reduces to a smooth cubic with $15$ points modulo $19$ and with $18$ points modulo $23$ (recounted), so the torsion of the fibre over $\Q$ has order dividing $3$ and consists of its three trivial points, on which $x+y+z=0$; since $x+y+z\equiv5\pmod{19}$ at $P_{m,n}$, this point has infinite order, and its multiples are dense in the circle of real points of its fibre. Finally the first pencil coordinate of $P_{m,n}$ is $[-2\tau:\tau+6]$ with $\tau=m/n-14n/m$ (Proposition~\ref{prop:dec-d6geom}), and $\tau$ takes a dense set of real values on the admissible pairs $(m,n)$. So rational points are dense in a dense set of fibres, hence in $\Sch(\R)$; removing the six trivial lines does not change this.
\end{proof}
\begin{remark}
For each integer $k$ the points $kP_{m,n}$ lie, as $(m:n)$ varies, on a rational curve over $\Q$, the translate of the degree-$6$ curve by multiplication by $k$ in the fibres of the first pencil; these are infinitely many different curves, a second proof that $\Sch$ contains infinitely many rational curves over $\Q$ (cf.\ \S\ref{sec:Ch}). The theorem is about $\Sch$ only: nothing of the kind is known for the unexplained points or for $M_6$.
\end{remark}

\subsection{The least degree is $6$}\label{sec:dec-min}
\begin{theorem}[ChatGPT \cite{GPTstudy}, Dot \cite{GPTmin}]\label{thm:dec-min6}
Every curve of degree at most $5$ on $\Sch$ that can be parametrised over $\Q$ is one of the six rational lines of trivial solutions. So $6$ is the least degree of a non-trivial polynomial family on $\Sch$ over $\Q$, families with singular image included, and the curve of Theorem~\ref{thm:dec-deg6} attains it.
\end{theorem}
\begin{proof}
We follow \cite{GPTmin}; the enumeration at the end was done again with a program of our own.

\emph{Coordinates.} Write $2x_i=r+s_i+d_i$, $2u_i=r+s_i-d_i$ with $\sum s_i=\sum d_i=0$; then $M_2$ is $s\cdot d=0$, and its points off the vertex are $d=p\,(U,V,-U-V)$, $s=q\,(U+2V,-2U-V,U-V)$. The two pencils are $[U:V]$ and $[p:q]$, and the cubic of $\Sch$ becomes, for either pencil,
\begin{equation}\label{eq:dec-fibre}
10r^3+c\,\bigl(u^2+\tfrac13h^2\bigr)\,r+b\,u\,(u^2-h^2)=0,
\end{equation}
where for the first pencil $(u,h)=(q,p)$, $c=15(U^2+UV+V^2)$, $b=(U+2V)(-2U-V)(U-V)$, and for the second $(u,h)=(U-V,3(U+V))$, $c=\frac54(p^2+3q^2)$, $b=\frac14q(q^2-p^2)$. In both cases $c$ is positive definite, $b$ has three rational roots, and $H=2c^3+135b^2$ is a product of three irreducible quadratics; the singular fibres are the three of type $\mathrm I_2$ over $b=0$ and the six of type $\mathrm I_3$ over $H=0$.

\emph{Reduction to bisections.} Let $D$ be a curve of degree $\le5$ parametrised over $\Q$, and $(n_1,n_2)$ its degrees over the two pencils, so that $n_1+n_2=\deg D$. If $n_i=0$ then $D$ is a component of a fibre over a rational point of the base; such a fibre is smooth or of type $\mathrm I_2$, and in the second case it is $r=0$, a trivial line, together with the conic $10r^2+c(u^2+h^2/3)=0$, which has no real point. If $n_i=1$ then $D$ is a section, hence one of the three trivial lines of Proposition~\ref{prop:rank0} (which holds for both pencils, since a transposition of $u,v,w$ exchanges them). So $n_1,n_2\ge2$, and one of them, say the degree over the pencil \eqref{eq:dec-fibre}, is $2$. The sum of the two points of $D$ on the generic fibre is a rational section, so it is $2\tau$ for one of the three sections $\tau$, and $D$ is invariant under the negation about $\tau$. The cyclic permutation of $x,y,z$ alone is a symmetry of $\Sch$ that preserves both pencils and permutes the three sections transitively, so we may take $\tau$ to be the section $r=u=0$, whose negation is $h\mapsto-h$.

\emph{The equation of a bisection.} Then $w=r/u$ is a function on the base, homogeneous of degree $1$ in the base coordinates, and dividing \eqref{eq:dec-fibre} by $u^3$ gives
\[\Bigl(\frac hu\Bigr)^2=R:=-\frac{10w^3+cw+b}{cw/3-b}=-\frac{3F}{B^2\,G},\qquad F=10A^3+cAB^2+bB^3,\quad G=cA-3bB,\]
where $w=A/B$ with coprime binary forms $A,B$ over $\Q$ of degrees $k+1$ and $k$. Since $h/u$ is a coordinate of the other pencil, $\deg R=n_2$; and comparing the poles of $r/u$ on the normalisation of $D$ gives $2k\le\deg D-2$, so $k\le1$. For $D$ to be rational, $R$ must have exactly two places of odd order. Finally, $F$ is prime to $B$, and at a common zero of $F$ and $G$ one has $F\equiv 2bB^3H/c^3$ modulo $G$, so $\gcd(F,G)$ is a squarefree divisor of $bH$, and at a root of $b$ it requires $A=0$.

\emph{Enumeration.} We need all $(A,B)$ with $k\le1$, $\deg R\le3$ and exactly two odd places. For $k=0$ ($B=1$, two unknowns): either $F,G$ are coprime, and then both binary cubics must have a repeated root, which leaves finitely many rational $A$; or $A$ vanishes at a root of $b$, a one-parameter family in which a discriminant must vanish; or $G$ is divisible by a quadratic factor of $H$, which determines $A$. For $k=1$ one needs $\deg\gcd(F,G)\ge3$, so the gcd is a root of $b$ times a quadratic factor of $H$ (nine one-parameter families, on which the remaining cubic factor of $F$ must have a repeated root), or two roots of $b$ times a quadratic factor, or two quadratic factors (twelve isolated cases). Solving all of these exactly, for each pencil, we find:
\begin{itemize}
\item no case at all with $\deg R=3$ and two odd places (the cases with $\deg R=3$ that arise have four);
\item with $\deg R=2$, nine cases for each pencil, in each of which $-R$ is a positive definite quadratic form divided by a square, for example $R=-(329U^2+242UV+329V^2)/(25(U-V)^2)$ for $w=-\frac35(U-V)$; these are curves of degree $4$ and genus $0$ on $\Sch$, defined over $\Q$, with no real points;
\item and otherwise only $R=1$ ($w=0$, two trivial lines) and $R=-\,(\text{square})$, which are pairs of conjugate curves over $\Q(i)$.
\end{itemize}
None of these is a curve of degree $\le5$ with a parametrisation over $\Q$.
\end{proof}
\begin{remark}
The first report \cite{GPTstudy} proves the same statement by the same reduction and a different organisation of the cases. The proof in \cite{GPTmin} is independent of ours of Proposition~\ref{prop:rank0}: it derives rank zero for both pencils from point counts over $\F_{19^k}$, $k\le3$ ($411$, $136\,941$ and $47\,049\,018$ points, which we recounted), and it replaces Proposition~\ref{prop:Ch-lines} in the argument by the remark about real points used above. The nine pointless conic-like quartics for each pencil seem to be new; they show that the theorem would be false for curves of genus $0$ defined over $\Q$ that are not required to have a rational point.
\end{remark}

\subsection{The contrast with $V$}
The contrast with $V$ is the arithmetic content of the counts of Theorem~\ref{thm:census5}: on $V$ a rational curve of degree $4$ collects $219$ of the $726$ points of height $\le10^5$ and the Brudno pencil of rank $3$ makes almost every fibre productive; on $\Sch$ the smallest productive rational curve has degree $6$ (Theorem~\ref{thm:dec-min6}), Choudhry's pencil has rank $0$, and most solutions sit alone on fibres of rank $1$ or $2$.

\section{The pencil of hyperplanes $x+y+Cz=u+v+Cw$ and an elliptic fibration of $V$}\label{sec:pencil}

This section concerns the points of $W=M_6\cap M_2$ that lie on none of the surfaces we understand. Up to height $10^5$ there are $81$ of them (Theorem~\ref{thm:census5}), and the only hint of structure we have found among them is that eleven, more than expected, lie on one member of a particular pencil of hyperplanes. The excess is of moderate statistical significance (\S\ref{sec:whypencil}). Studying that pencil led to a new elliptic fibration $\varphi$ of $V$. We prove two things about the $V$-points of the members $Y_C$ of the pencil. For $C=5$ and $C=7$, all but finitely many of the non-trivial ones lie on copies of the fibres of $\varphi$ over $\pm C$ (Proposition~\ref{prop:types}, Corollary~\ref{cor:Vpoints57}); there are exceptions, such as the fourteen known ones on $Y_7$ in Table~\ref{tab:sporadic}. For all but finitely many $C$, these fibres give infinitely many $V$-points on $Y_C$ (Corollary~\ref{cor:YC-infinite}). We do not prove the first statement for every $C$. The searches of Section~\ref{sec:Ydata} measure what remains unexplained.

\subsection{The pencil and the surfaces $Y_C$}
Let $\Pi_1=\{u=x,\,v=y,\,w=z\}$ and $\Pi_2=\{u=y,\,v=x,\,w=z\}$, two of the $120$ planes of $W$ (\S\ref{sec:geo-W}). The hyperplanes of $\PP^5$ containing both form the pencil
\begin{equation}\label{eq:HC}
H_C\colon\quad x+y+Cz=u+v+Cw,\qquad C\in\PP^1,
\end{equation}
and we write $Y_C=W\cap H_C$, a complete intersection of type $(2,6)$ in $H_C\cong\PP^4$, a surface of degree $12$ containing $\Pi_1\cup\Pi_2$, and $T_C$ for the residual surface of degree $10$. A point of $W$ lies on $Y_C$ for \emph{some} $C$ in each of its $2304$ signed-permutation arrangements ($C=(u+v-x-y)/(z-w)$); the question is for which points some arrangement gives a small integer.

\begin{proposition}\label{prop:TC}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Y_{\pm1}$ is Choudhry's hyperplane section: $Y_1=\Sch\cup(\text{six planes})$, so $T_1=\Sch\cup(\text{four planes})$.
\item For $C=2,3,5,7,9,15$ the residual surface $T_C$ is irreducible \textup(a general $\PP^3\subset H_C$ cuts $Y_C$ in a curve whose plane projection factors as $[1,1,10]$, against $[1,1,1,1,1,1,6]$ for $C=1$ and $[12]$ for a general hyperplane of $\PP^5$\textup).
\item No copy of $V$ or of $\Sch$ is contained in any $H_C$ with $C\ne\pm1$; the sections $V\cap H_C$ are curves, described in Proposition~\ref{prop:types}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b) are Gr\"obner computations. (c) The copies of $V$ are $48$ and span $\PP^5$; a hyperplane containing one would contain its $8$ rational lines, and no $H_C$ does for $C\ne\pm1$.
\end{proof}

The surface $T_C$ is of general type for $C\ne\pm1$. This was shown by ChatGPT \cite{GPTstudy}; we checked it for the values of $C$ that matter here.

\begin{proposition}[ChatGPT \cite{GPTstudy}]\label{prop:dec-TC}
For $C=4,5,7,9,15$ the surface $T_C$ is a smooth complete intersection of a quadric and a quintic in $H_C\cong\PP^4$. Hence it is a minimal surface of general type with
\[
K=2H,\qquad K^2=40,\qquad p_g=14,\qquad q=0,\qquad c_2=140 .
\]
$T_2$ has exactly one singular point and $T_3$ has exactly four. According to \cite{GPTstudy}, for every rational $C\ne0,\pm1$ the surface $T_C$ is a geometrically integral $(2,5)$ complete intersection, smooth except for one $A_2$ point when $C=\pm2$ and four $A_1$ points when $C=\pm3$, so that the same invariants hold for its minimal resolution.
\end{proposition}
\begin{proof}
For each listed $C$ we computed in Singular the ideal of $Y_C$ in $\PP^4$, removed the two planes $\Pi_1,\Pi_2$ by saturation, and found a residual ideal generated by one quadric and one quintic, of dimension $2$ and degree $10$, whose singular locus is empty (for $C=2,3$: of dimension $0$, supported at one and four points). The invariants follow from adjunction ($K=(2+5-5)H$, $K^2=4\cdot10$), from the Koszul resolution ($q=0$, $p_g=h^0(\mathcal O_{\PP^4}(2))-1=14$) and from Noether's formula.
\end{proof}
In particular $T_5,T_7,T_9,T_{15}$, which carry $23$ of the $81$ unexplained points, are smooth surfaces of general type, and the Bombieri--Lang conjecture predicts that their rational points are not Zariski dense.

We use this as a heuristic: by the Bombieri--Lang philosophy the rational points of a surface of general type lie on finitely many curves of genus $\le1$ together with finitely many further points. The pencil thus interpolates between the degenerate member $C=\pm1$, whose residual surface is a K3 surface with infinitely many rational curves, and members of general type.

\subsection{Why this pencil}\label{sec:whypencil}
Table~\ref{tab:Ccensus} (in Section~\ref{sec:Ydata}) counts, for each class of points of $W$ of height $\le10^5$ (Theorem~\ref{thm:census5}), how many points have an arrangement on $H_C$ for a given small $|C|$. The entries for the $V$-points and $\Sch$-points are explained by the geometry: $C=1$ is the definition of $\Sch$, and $C=3$ on $V$ is Brudno's quartic, whose linear span is $3x+y+z=3u+v+w$ (Theorem~\ref{thm:quartic}(d); $227$ of the $726$ $V$-points, of which $219$ are on the quartic). For the $81$ unexplained points the entry that stands out is $C=7$, with eleven points. How surprising this is depends on what one compares it with. Random points of $M_2$ of the same heights give $1.6$ on average, but they are the wrong comparison, because on $W$ integer values of $C$ are favoured by a congruence. If a prime $p\ne3$ divides $z-w$ and not $x^2+y^2$, then $x^2+y^2\equiv u^2+v^2$ and $x^6+y^6\equiv u^6+v^6$ modulo $p$, hence $x^2y^2\equiv u^2v^2$ and $\{x^2,y^2\}\equiv\{u^2,v^2\}$, so that $p$ divides $u+v-x-y$ after a change of signs of $x,y,u,v$. If one estimates the rate at which $z-w$ divides $u+v-x-y$ from the $81$ points themselves, according to the factorisation type of $z-w$, the expected entry at $C=7$ is $3.0$, and the total expected for $4\le|C|\le15$, $C\ne\pm7$, is $27$, against $31$ observed; the average of the entries for $2\le|C|\le15$, $C\ne\pm7$, is $3.2$. With a mean between $3$ and $3.6$ the Poisson probability of eleven or more at $C=7$ is between $3\cdot10^{-4}$ and $1.3\cdot10^{-3}$, and the probability of an equally extreme entry at some $|C|\le15$ is between about $0.2\%$ and $2\%$. Since the family \eqref{eq:HC} was itself singled out after looking at others, even this overstates the evidence: the excess at $C=7$ is suggestive, and could be an accident. A wider census over the $14\,689$ hyperplanes $a(u-x)+b(v-y)+c(w-z)=0$ through $\Pi_1$ with $|a|,|b|,|c|\le16$ gives $1483$ incidences with the $81$ points against $1455$ expected for random points of $M_2$, a difference within the statistical error: there is no general excess.

The surface $Y_7$ itself contains $56$ of the $710$ nodes of $W$ ($22$ rational); the only curves of the $288$ positions of $V$ lying inside $H_7$ are $40$ conics, all in $\Pi_1\cup\Pi_2$; and its points of height $\le10^5$, up to the symmetries of $W$ preserving $H_7$, are $33$: $22$ on copies of $V$ and $11$ unexplained, none on $\Sch$ (the eleven are listed in \S\ref{sec:eleven}).

\subsection{The sections $V\cap H_C$}
A $V$-point of $Y_C$ lies on $gV\cap H_C$ for some $g$ in the symmetry group $G$ of $W$ (order $2304$), equivalently on $V\cap g^{-1}H_C$; the $G$-orbit of $H_C$ consists of $288$ hyperplanes, so there are $288$ curves on $V$ to decompose. We did this with Singular (minimal associated primes, degrees and arithmetic genera from Hilbert polynomials, smoothness from the Jacobian minors saturated by the other components), for $C=5$ and $C=7$ completely and for $C=9$ on a sample.

\begin{proposition}\label{prop:types}
For $C=5$ and $C=7$ the $288$ curves $V\cap h$, $h$ in the $G$-orbit of $H_C$, are of exactly four types, all components smooth:
\begin{center}\begin{tabular}{lr}\toprule
components \textup(degree, genus\textup) & number of $h$\\\midrule
irreducible octic of genus $5$ & $96$\\
conic $+$ sextic of genus $2$ & $96$\\
line $+$ septic of genus $3$ & $48$\\
line $+$ conic $+$ quintic of genus $1$ & $48$\\\bottomrule
\end{tabular}\end{center}
The octic is the general hyperplane section, a $(2,2,2)$ complete intersection in $\PP^4$. The sample for $C=9$ \textup($33$ of the $288$\textup) shows the same four types. We have not proved that these are the types for every $C$; what holds for every $C$ is that the elliptic quintics occur (Lemma~\ref{lem:h_t}).
\end{proposition}

\begin{corollary}\label{cor:Vpoints57}
For $C=5$ and $C=7$, all but finitely many of the $V$-points of $Y_C$ that do not lie on the planes of $W$ lie on the $48$ elliptic quintics of Proposition~\ref{prop:types}.
\end{corollary}

\begin{proof}
The components of genus $\ge2$ have finitely many rational points (Faltings). The lines and conics are among Bremner's $32$ lines and $24$ conics, each of which lies in one of the $120$ planes of $W$.
\end{proof}

The finitely many exceptions do occur: those known on $Y_7$ and $Y_5$ are given in \S\ref{sec:faltingspts}. For other values of $C$ the corollary is not proved here. The elliptic quintics, it turns out, are fibres of one elliptic fibration of $V$.

\subsection{The fibration $\varphi=|H-\Gamma_4-Q_6|$}\label{sec:phi}
In Bremner's coordinates the hyperplanes of elliptic type come in two families, and for the first of them a direct inspection of the equations gives:

\begin{lemma}\label{lem:h_t}
For every $t$, the hyperplane $h_t\colon x-ty-z-u-v-tw=0$ contains the line $\Gamma_4=\{x=v,\ y=-w,\ z=-u,\ x+y=z\}$ and the conic $Q_6=V\cap\{x=u,\ y=-w,\ z=-v\}$, and $V\cap h_t=\Gamma_4+Q_6+E_t$ with $E_t$ a quintic of arithmetic genus $1$.
\end{lemma}

\begin{proof}
Substituting the equations of $\Gamma_4$ (resp.\ $Q_6$) into the linear form gives $x-ty-z+z-x+ty$ (resp.\ $x-ty-z-x+z+ty$), identically zero. The hyperplanes containing the $\PP^3$ spanned by the line and the plane of the conic (which meet in a point) form a pencil, which is $\{h_t\}$. $V$ has degree $8$, so the residual curve has degree $5$, and on a K3 surface $E_t^2=(H-\Gamma_4-Q_6)^2=8-2-2-2\cdot1-2\cdot2+2\cdot1=0$ (using $\Gamma_4\cdot Q_6=1$), so $p_a(E_t)=1$.
\end{proof}

Hence $t\mapsto E_t$ is the complete linear system $|H-\Gamma_4-Q_6|$, a base-point-free pencil of genus-one curves, i.e.\ an elliptic fibration
\begin{equation}\label{eq:phi}
\varphi\colon V\to\PP^1,\qquad \varphi(x,y,z,u,v,w)=\frac{x-z-u-v}{y+w},
\end{equation}
and the elliptic quintic in $V\cap H_C$ is its fibre over $t=C$. The second family of elliptic hyperplanes, $x-ty-z+tu-v-w=0$, is a symmetric copy: its residual quintic is isomorphic over $\Q(t)$ to $E_{-t}$ (checked with Sage's \texttt{is\_isomorphic} on the Weierstrass models). In the notation of \S\ref{sec:conjecture}, $\varphi$ is one of the two $\Q$-rational orbits of pencils of degree $5$ with fibres $\mathrm I_4^3\mathrm I_3\mathrm I_2^3$; its fibres were already visible in the hyperplane search of \S\ref{sec:hypsearch} as the quintic genus-one curves found there.

\begin{proposition}\label{prop:fib}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A minimal Weierstrass model of the generic fibre of $\varphi$ over $\Q(t)$ is $E_t\colon y^2=x^3-27A(t)x-27B(t)$ with
\begin{align*}
A&=t^8-44t^7+98t^6+150t^5-129t^4-400t^3+202t^2-258t-99,\\
B&=2t^{12}-132t^{11}+1746t^{10}+4630t^9+17085t^8+16398t^7-1898t^6\\&\qquad+27564t^5+12090t^4+2410t^3+1746t^2+7074t-4077,\\
\Delta&=2^4\,3^{12}\,5^5\,D(t),\qquad j=\frac{2^8A^3}{5^5D(t)},\\ D&=(t+3)^2(t+1)^3(2t^2-2t+1)^2(t^2+1)^4(t^3-45t^2+27t-27).
\end{align*}
The singular fibres are $\mathrm I_2$ at $t=-3$, $\mathrm I_3$ at $t=-1$, $\mathrm I_2$ at $t=(1\pm i)/2$, $\mathrm I_4$ at $t=\pm i$, $\mathrm I_4$ at $t=\infty$, and $\mathrm I_1$ at the three roots of $t^3-45t^2+27t-27$ \textup(Euler number $24$\textup).
\item Of the $56$ lines and conics, $27$ are sections of $\varphi$, nine of them defined over $\Q$: $\Gamma_1,\Gamma_2,\Gamma_5,\Gamma_6,Q_1,Q_4,Q_7,Q_{10},Q_{11}$. The points of $E_t$ cut by $\Gamma_1,\Gamma_2,\Gamma_5,\Gamma_6$ are, in $\PP^5$,
\begin{gather*}(t-1,1,-t\mid -t,t-1,1),\qquad (t,1,t-1\mid 1-t,-t,1),\\ (t-1,t+1,-2t\mid -t-1,2t,1-t),\qquad (t+1,1-t,2t\mid 1-t,-2t,t+1):\end{gather*}
these are the trivial points of $E_C$, the ones on the planes of $W$.
\item The trivial lattice of $\varphi$ \textup(zero section, fibre, fibre components\textup) has rank $16$ and is saturated in $\NS(V)$. Hence $E(\bar\Q(t))\cong\Z^3$ and $E(\Q(t))\cong\Z^2$, both torsion-free; with $O=\Gamma_1$, $E(\Q(t))$ is generated by $\Gamma_5$ and $Q_4$, with height pairing matrix $\bigl(\begin{smallmatrix}3/2&1\\1&5/6\end{smallmatrix}\bigr)$ of determinant $1/4$, and
\begin{gather*}\Gamma_2=2\Gamma_5-2Q_4,\qquad \Gamma_6=\Gamma_5-2Q_4,\qquad Q_1=2\Gamma_5-3Q_4,\\ Q_7=-\Gamma_5+2Q_4,\qquad Q_{10}=\Gamma_5-Q_4,\qquad Q_{11}=3\Gamma_5-4Q_4 .\end{gather*}
\item Specialisations: $E_7=850\mathrm k2$ \textup(rank $1$\textup), $E_{-7}$ has conductor $2\,342\,490=2\cdot3\cdot5\cdot113\cdot691$ \textup(rank $2$\textup), $E_5$ and $E_{-5}$ have conductors $3\,565\,770$ and $2\,799\,290$ \textup(ranks $2$ and $3$\textup), $E_2=3480\mathrm t1$ \textup(rank $1$\textup), $E_{-3}$ is singular. The ranks of the fibres over small integers are
\begin{center}\small\begin{tabular}{c|rrrrrrrrrrrrrr}\toprule
$t$ & $2$ & $-2$ & $3$ & $4$ & $-4$ & $5$ & $-5$ & $6$ & $-6$ & $7$ & $-7$ & $-8$ & $9$ & $12$\\\midrule
$\operatorname{rank}E_t(\Q)$ & $1$ & $2$ & $1$ & $2$ & $2$ & $2$ & $3$ & $3$ & $2$ & $1$ & $2$ & $2$ & $2$ & $2$\\\bottomrule
\end{tabular}\end{center}
\textup(all torsion-free except $E_3$, with torsion $\Z/3$; $2$-descent with \texttt{mwrank}, which did not finish for $t=8$ and $t=-9$\textup).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The curve $E_t$ was obtained by decomposing $V\cap h_t$ over $\Q(t)$ with Singular; the Weierstrass model by projecting twice from rational points (first from the rational point cut out by one of the sections of (b) to a space quartic, then from a second one to a plane cubic) and applying Sage's \texttt{EllipticCurve\_from\_cubic}; the minimal model, discriminant, $j$-invariant and Kodaira types are then read off. (b) is a direct computation of intersection numbers in $\NS(V)$ (Theorem~\ref{thm:H}), $E_t\cdot C=1$. (c) The trivial lattice was computed from the fibre components (the $\mathrm I_n$ fibres with $n\ge2$ consist of lines and conics), and its saturation checked by a Hermite normal form; the Shioda--Tate formula then gives the ranks, and $\det\NS=48$ together with the fibre data gives $\det\MW(\bar\Q(t))$ and torsion-freeness by Shioda's formula \cite{Shioda1990}. The height pairing was computed from the intersection numbers and component data as in \S\ref{sec:lattice-MW}; the relations among the nine rational sections were found by solving in the lattice and verified on the Weierstrass models at several rational $t$. Independently of the lattice, the specialisations of $\Gamma_5$ and $Q_4$ at $t=-2$ have height pairing matrix of rank $2$, so $\operatorname{rank}E(\Q(t))\ge2$ unconditionally. (d) is \texttt{mwrank}.
\end{proof}

By Silverman's specialisation theorem, $E_C(\Q)$ has rank $\ge2$ for all but finitely many $C\in\Q$. So:

\begin{corollary}\label{cor:YC-infinite}
For all but finitely many $C$, the surface $Y_C$ contains two elliptic curves of rank at least $2$, namely the fibres $E_C$ and $E_{-C}$ of $\varphi$ in the appropriate copies of $V$, and in particular infinitely many $V$-points.
\end{corollary}

$C=7$ is one of the exceptions, and this explains the numbers of \S\ref{sec:whypencil}: in $E_7(\Q)=\Z g$ the sections $\Gamma_5$ and $Q_4$ specialise to $7g$ and $4g$, so the specialisation map has kernel generated by $4\Gamma_5-7Q_4$, and the fibre has rank $1$ instead of $2$ (at $t=2$ likewise, $3g'$ and $2g'$). The nine trivial points of $E_7$ are the specialisations of the nine rational sections of (b). The difference between $Y_5$ (fibre ranks $2$ and $3$) and $Y_7$ (ranks $1$ and $2$) is visible in the counts: $Y_5$ has $256$ and $Y_7$ $192$ arrangement-points on copies of $V$ of height $\le10^5$, and $Y_5$ gains five $V$-points between $10^5$ and $3\cdot10^5$ where $Y_7$ gains one (Theorem~\ref{thm:Ysearch}).

\subsection{The $V$-points of $Y_C$ on the elliptic quintics}\label{sec:lift}
For $C=5$ and $C=7$ the $48$ elliptic quintics fall into $24$ copies of $E_C$ and $24$ of $E_{-C}$, permuted by $G$, so each $G$-orbit of $V$-points on a quintic is accounted for once by one copy of each. Inverting the two projections maps every point of $E_{\pm C}(\Q)$ to an integer point of $W$ with an arrangement on $H_C$. The naive height of the point grows exponentially in the canonical height, so the points of each curve can be listed in order of height, and the list is complete up to any bound once the Mordell--Weil group is known (we enumerated all lattice points up to a canonical-height bound calibrated on the known points, with a safety factor).

The resulting lists for $C=5,7,9$ are given in \S\ref{sec:liftdata}; their nontrivial entries up to the search bounds are \emph{exactly} the $V$-points of $Y_C$ found on the elliptic quintics by the searches of Theorem~\ref{thm:Ysearch}, and nothing else was found there. On $E_7$ the logarithm of the height grows quadratically in the multiple of the generator, so its points of height $\le B$ number about $\sqrt{\log B}$; on $E_{-7}$, of rank $2$, about $\log B$.

\subsection{The remaining $V$-points: Faltings points of the higher-genus sections}\label{sec:faltingspts}
The $V$-points of $Y_7$ not on an elliptic quintic lie on sections of genus $2$, $3$ or $5$. There are $14$ of them up to height $10^6$, all of height $\le12\,776$ (Table~\ref{tab:sporadic} in \S\ref{sec:liftdata}); none appeared between $12\,776$ and $10^6$. Thirteen lie on the conic$+$sextic sections, the fourteenth (height $136$) only on octics of genus $5$. The $96$ genus-$2$ hyperplanes fall into four classes of $24$ according to which of the known points they carry: there are at most four genus-$2$ curves up to symmetry, carrying $4,1,4,5$ of the points (the point of height $23$, Subba Rao's solution, lies on two of them). A Chabauty computation on these four curves of genus $2$, if their Jacobians have rank $\le1$, would prove the list complete; we have not carried it out.

For $Y_5$ the $V$-points off the quintics are the four of heights $81$, $303$, $2551$, $60\,530$, and none appeared up to $3\cdot10^5$. In both cases the picture is the one Faltings' theorem leads one to expect: a bounded, small set of points on the curves of genus $\ge2$, and everything else on the elliptic fibres.

\subsection{What the searches say}\label{sec:pencil-outcome}
Interpolation cannot decide whether the unexplained points of $Y_C$ lie on a curve of low genus (\S\ref{sec:interp}); growth can. A rational curve of degree $d$ on $T_C$ through the points would contribute about $B^{2/d}$ points of height $\le B$, while finitely many points on curves of genus $\ge2$ contribute nothing new. The searches of Theorem~\ref{thm:Ysearch} (to height $10^6$ on $Y_7$ and $3\cdot10^5$ on $Y_5,Y_9,Y_{15}$) found seven new $V$-points beyond height $10^5$, all on elliptic quintics and exactly those predicted by the Mordell--Weil groups of \S\ref{sec:lift}, and \emph{no new unexplained point on any of the four surfaces}: on $Y_7$ there are $11$ at $10^5$ and still $11$ at $10^6$, where a rational curve of degree $d\le12$ through several of them would have added between $5$ and $25$. As far as these searches can tell, the unexplained points of the four surfaces behave like the Faltings points of their higher-genus curves and not like a family. This is the main evidence for the conjecture of Section~\ref{sec:shape}.

\section{Tangent sections and secant lines of $M_2$}\label{sec:secant}

The quadric $M_2$ is the one piece of the geometry of $W$ that is completely elementary, and this section uses it to organise the incidences among rational points of $W$. The results are of two kinds: a reinterpretation of the pencil of Section~\ref{sec:pencil}, which places it in a three-dimensional family of surfaces on $W$ and explains where the hyperplane census of \S\ref{sec:Ccensus} was looking; and a set of negative results, showing that the lines and planes of $M_2$ relate the known points of $W$ to one another in many ways but produce no new ones.

Throughout, $B(P,P')=\sum_{x,y,z}P_iP'_i-\sum_{u,v,w}P_iP'_i$ is the bilinear form of $M_2$, so that $T_PM_2=\{B(P,\cdot)=0\}$, and $M_2$ is the Klein quadric: its planes form two families, two planes of the same family meet in a point and two of opposite families in a line or not at all, and through a point of $M_2$ pass a $\PP^1$ of planes of each family.

\subsection{Tangent sections}
For $P\in W$ put $\Sigma_P=W\cap T_PM_2$, a hyperplane section of $W$ through $P$. Since $T_PM_2\cap M_2$ is the cone of lines of $M_2$ through $P$, $\Sigma_P$ is the union of the residual intersections $L\cap M_6$ over the lines $L$ of $M_2$ through $P$, and a point $P'\in W$ lies on $\Sigma_P$ if and only if $B(P,P')=0$, if and only if $P\in\Sigma_{P'}$: \emph{the relation ``$P'$ is collinear with $P$ in $M_2$'' is symmetric}. The surfaces $\Sigma_P$ form a three-dimensional family of degree-$12$ surfaces covering $W$; through a given point pass a two-dimensional subfamily.

\begin{proposition}\label{prop:YC-tangent}
The hyperplane $H_C\colon x+y+Cz=u+v+Cw$ is the tangent hyperplane of $M_2$ at the trivial point $n_C=(1,1,C\mid1,1,C)$ of the line $\Pi_1\cap\Pi_2$, so $Y_C=\Sigma_{n_C}$. More generally the hyperplanes $a(u-x)+b(v-y)+c(w-z)=0$ through $\Pi_1$ are the tangent hyperplanes of $M_2$ at the points $(a,b,c\mid a,b,c)$ of $\Pi_1$, and a point $P$ of $W$ lies on one of them if and only if $(a:b:c)$ lies on the line $(x-u)a+(y-v)b+(z-w)c=0$ of the plane $\Pi_1$.
\end{proposition}

\begin{proof}
$\nabla(\sum x^2-\sum u^2)$ at $n_C$ is proportional to $(1,1,C,-1,-1,-C)$, the normal of $H_C$; and $n_C\in W$ since it is a trivial point. The rest is the same computation for $(a,b,c\mid a,b,c)$.
\end{proof}

So the hyperplane census of \S\ref{sec:Ccensus}, which counted the points of $W$ on the hyperplanes through $\Pi_1$ with small coefficients, was counting the incidences of the census points with the tangent sections $\Sigma_n$ at the trivial points $n$ of $\Pi_1$ of small height, and the one entry that stood out belongs to the single point $n_7$. Every point $P$ of $W$ determines, for each of the $48$ rational planes $\Pi$, the line $T_PM_2\cap\Pi$ of trivial points $n$ with $P\in\Sigma_n$; the eleven unexplained points of $Y_7$ are eleven points whose line in $\Pi_1$ passes through $(1:1:7)$. Nothing in this geometry distinguishes $n_7$ from any other trivial point, and the excess, which is of moderate significance (\S\ref{sec:whypencil}), may be an accident; the eleven points may lie on finitely many curves of genus $\ge2$ in $T_7$, or be sporadic (\S\ref{sec:pencil-outcome}).

\subsection{Secant lines}
Let $L\subset M_2$ be a line through two rational points of $W$; then $L\cap M_6$ is a divisor of degree $6$ on $L\cong\PP^1$ containing the two points, and its other four points form a quartic over $\Q$, which may have rational roots: further rational points of $W$. We computed all lines of $M_2$ through two of the $938$ census points of $W$ (that is, all pairs $P,gP'$ with $B(P,gP')=0$, $g$ in the symmetry group of order $2304$), and factored the sextic on each line.

\begin{proposition}\label{prop:secant}
Among the $938$ census points there are $804$ pairs $\{P,P'\}$ such that $B(P,gP')=0$ for some symmetry $g$, and $1262$ lines of $M_2$ through two census points up to symmetry \textup(a pair may be collinear in several arrangements\textup): by class of the two points,
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
 & $V$--$V$ & $V$--unexpl. & $V$--$\Sch$ & $\Sch$--$\Sch$ & $\Sch$--unexpl. & unexpl.--unexpl.\\\midrule
collinear pairs & $662$ & $73$ & $39$ & $16$ & $7$ & $7$\\
lines & $1012$ & $111$ & $45$ & $68$ & $12$ & $14$\\
crude null for pairs & $57$ & $13$ & $14$ & $1$ & $2$ & $1$\\
\bottomrule\end{tabular}\end{center}
where the null treats $B(P,gP')$ as a random integer of size $h(P)h(P')$ \textup(expected number $\sum 2304/hh'$ over the pairs\textup); for the $104\,196$ pairs of points both of height $\ge3\cdot10^4$ the null predicts $0.08$ collinear pairs and there are $59$. On each line, besides the two census points, $L\cap M_6$ consists of $k=0,1,2$ or $3$ trivial points \textup(points of the $48$ rational planes\textup) and an irreducible residual of degree $4-k$, with one exception: the $66$ lines through two $\Sch$-points and three trivial points, on which the sixth point is rational and is an $\Sch$-point \textup(a third census point on $9$ of them, a point of height $>10^5$ on $57$\textup). In particular, apart from these, no line of $M_2$ through two census points carries a third rational point of $W$ off the planes.
\end{proposition}

The exception is the chord construction on an elliptic curve: $Y_1=\Sigma_{n_1}$ is a cone over a quadric surface with vertex $n_1=(1,1,1\mid1,1,1)$, the planes of $M_2$ through $n_1$ cut $\Sch$ in the plane cubics that are the fibres of Choudhry's two pencils (\S\ref{sec:choudhry}: in such a plane $\Lambda$, the three lines of trivial points are the residual of the cubic in the plane sextic $\Lambda\cap M_6$, and they are the three trivial points on each of our lines), and a line in the plane of a fibre through two of its rational points meets it in a third. The $57$ lines produce in this way $19$ points of height $>10^5$ on $\Sch$ up to symmetry (each three times, the cyclic permutation of the coordinates being a $3$-torsion translation on every fibre), the smallest of height $106\,692$; they are further points on fibres of positive rank, not new in any interesting sense. Everything else is negative: the many collinearities among the $V$-points, which reflect the abundance of rational curves and positive-rank fibres on $V$ and its symmetric copies, and the collinearities involving unexplained points, yield nothing beyond the census.

\subsection{Planes of $M_2$ through a point, and the quintics}
Fix one of the $48$ rational planes $\Pi$ of $W$ and a point $P\in W\setminus\Pi$. The line $\ell_P=T_PM_2\cap\Pi$ is contained in $M_2$ and in $T_PM_2$, so the plane $\Lambda_P=\langle P,\ell_P\rangle$ lies in $M_2$; it is the unique plane of $M_2$ through $P$ meeting $\Pi$ in a line. Its intersection with $M_6$ is a plane sextic containing the line $\ell_P\subset\Pi\subset M_6$, and the residual is a plane quintic $C_{P,\Pi}$ through $P$:
\begin{equation}\label{eq:quintic}
\Lambda_P\cap W=\ell_P\cup C_{P,\Pi},\qquad p_a(C_{P,\Pi})=6 .
\end{equation}
Thus every point of $W$ lies on $48$ plane quintics of this kind over $\Q$ ($120$ over $\Q(i)$), one for each plane, and two points $P,P'$ lie on the same quintic for $\Pi$ if and only if $\ell_P=\ell_{P'}$, i.e.\ the points $(x-u:y-v:z-w)$ of $\Pi^\vee$ coincide (for $\Pi=\{u=x,v=y,w=z\}$). The quintics are curves of geometric genus $6$ when smooth, so each carries finitely many rational points. For $P\in Y_C=\Sigma_{n_C}$ the line $\ell_P\subset\Pi_1$ passes through $n_C$ (as $B(P,n_C)=0$), so the quintics $C_{P,\Pi_1}$, $P\in Y_C$, form a pencil of plane quintics on $Y_C$ through the vertex $n_C$, and likewise for $\Pi_2$: the projection of $Y_C$ from $n_C$ onto the quadric surface $T_{n_C}M_2\cap M_2/n_C\cong\PP^1\times\PP^1$ has degree $5$, and the two pencils are the pull-backs of the two rulings. For $C=1$ they degenerate to the plane cubics of Choudhry's two pencils on $\Sch$ (plus lines in the planes); for $C\ne\pm1$ they are pencils of genus-$6$ curves on the residual surface $T_C$. The eleven unexplained points of $Y_7$ lie on eleven members of each pencil with a single coincidence: the points of heights $300$ and $2913$ lie on the same quintic (the member with $(x-u:y-v:z-w)=(9:19:-4)$). Two of the eleven, of heights $439$ and $787$, also lie on $Y_9$ (in other arrangements), and there they lie on the same member of the pencil of $T_9$.

Among the $938$ census points, the pairs lying on a common quintic (for some plane, up to symmetry) are: $310$ pairs of $V$-points, $30$ pairs $V$--unexplained, $7$ pairs of unexplained points, $5$ pairs of $\Sch$-points, $4$ pairs $V$--$\Sch$ and $2$ pairs $\Sch$--unexplained, together with a few triples; no quintic carries more than three census points, and no quintic carries three unexplained points. The pair of unexplained points of heights $439$ and $787$, both on $Y_7$, is the one case found by a different route: in the arrangements
\[
(120,431,-367\mid-345,-439,152),\qquad(604,778,-237\mid-564,-787,-298)
\]
both points satisfy $x-9y-z-9u-v-w=0$ and $x-4y+z-4u-v+w=0$, two hyperplanes of the family \eqref{eq:HC} up to symmetry (with $|C|=9$ and $4$; the pencil they span contains a third, with $|C|=3$), so both lie on $W\cap\PP^3$ for the same $\PP^3$. That $\PP^3$ meets $M_2$ in two planes, the plane $\Pi=\{y=-u,\,x=v,\,z=-w\}$ of $W$ and the plane $\Lambda=\{37y-5z+35u+13v=0\}\cap\PP^3$, and $\Lambda\cap W=\ell\cup C$ with $\ell=\Lambda\cap\Pi$ and $C$ a smooth plane quintic of genus $6$ on which both points lie: $C=C_{P,\Pi}$. In the coordinates $(a,b,c)=(y,z,u)$ of $\Lambda$ (with $w=-(5a+2b+5c)/2$, $v=(-37a+5b-35c)/13$, $x=9a+b+9c+v+w$) its equation is
{\small\begin{multline*}
24446520a^5+20532723a^4b-5118800a^3b^2-3515000a^2b^3-1401800ab^4-223488b^5\\
+133924419a^4c+85176102a^3bc-13862200a^2b^2c-6988000ab^3c-1391800b^4c\\
+292070006a^3c^2+132929648a^2bc^2-12342800ab^2c^2-3465000b^3c^2\\
+316903744a^2c^3+92468602abc^3-3596200b^2c^3+171291706ac^4+24182973bc^4+36888725c^5=0
\end{multline*}}
It is the member of the pencil of $T_9$ mentioned above (the two points also share a second quintic, for another plane). Its rational points are finite in number; we have not tried to determine them.

\subsection{The quintics in coordinates, and quotients of genus $2$}\label{sec:dec-quintic}
On each quintic \eqref{eq:quintic} the direction $(x-u:y-v:z-w)$ is constant. ChatGPT \cite{GPTstudy} made the quintics explicit in these terms. Write the two triples as $h\pm\lambda d$ with $d=(d_1,d_2,d_3)$ fixed; then $h\cdot d=0$, and with $r_i=h_id_i$ (so $r_1+r_2+r_3=0$),
\begin{equation}\label{eq:dec-quintic}
A+10R\lambda^2+L\lambda^4=0,\qquad A=\sum_i\frac{r_i^5}{d_i^4},\quad R=r_1r_2r_3,\quad L=\sum_id_i^4r_i ,
\end{equation}
which is $\sum x^6-\sum u^6$ divided by $12\lambda$ (verified by expansion). The involution $\lambda\mapsto-\lambda$ gives a quotient curve
\begin{equation}\label{eq:dec-genus2}
y^2=25R^2-AL,\qquad y=L\lambda^2+5R,
\end{equation}
of genus $2$ in the weighted coordinates $(r_1:r_2:y)$, when the $|d_i|$ are distinct and non-zero and no signed sum $d_1\pm d_2\pm d_3$ vanishes; the two discriminant formulas of \cite{GPTstudy} that prove smoothness were re-derived here. It follows \cite{GPTstudy} (we did not check the proof) that for every fixed direction $d\in\PP^2(\Q)$ there are only finitely many solutions on $W$ with that direction, apart from trivial ones and points of copies of $\Sch$; the remaining cases, where two of the $|d_i|$ coincide, lead to curves of genus $3$.

\begin{proposition}\label{prop:dec-genus2}
The curve \eqref{eq:dec-genus2} for $d=(9,19,-4)$, which is the quotient of the quintic on $T_7$ through the two unexplained points of heights $300$ and $2913$, has exactly $66$ rational points of naive height $\le10^5$, with $33$ different abscissas. The curve for $d=(13,2,-5)$, the quotient of the quintic on $T_9$ through the points of heights $439$ and $787$, has exactly $52$, with $26$ abscissas. On each curve the points for which $\lambda$ is rational are, besides trivial solutions, exactly the two known ones.
\end{proposition}
The points were found with PARI's \texttt{hyperellratpoints} and lifted by testing whether $(y-5R)/L$ is a square (the two points with $L=0$ and the points at infinity were treated directly). So the two quintics of Open Problem~(1) of Section~\ref{sec:open} carry no third unexplained point of small height. But a curve of genus $2$ with $33$ abscissas of rational points is likely to have a Jacobian of rank $\ge2$, in which case Chabauty's method does not apply to it directly, and proving that the two known points are the only ones needs another idea (a Mordell--Weil sieve, or working on the quintic itself).

\subsection{The secant correspondences}\label{sec:siblings}
Finally, let $\Pi_1,\Pi_2$ be two rational planes of $W$ of opposite families and $P\in W$ off both. The planes $\Lambda_P(\Pi_1)$ and $\Lambda_P(\Pi_2)$ of $M_2$ through $P$ are of opposite families and share the point $P$, so they meet in a line $L_P$: the unique line of $M_2$ through $P$ meeting both $\Pi_1$ and $\Pi_2$. It meets $M_6$ in $P$, a point of $\Pi_1$, a point of $\Pi_2$, and a residual cubic (when the two planes are disjoint; for the $216$ of the $576$ pairs that meet in a line, $L_P$ meets both planes in the same point and the residual has degree $4$). This defines, for each of the $24\cdot24$ ordered pairs of planes, a correspondence of degree $3$ on $W$ over $\Q$, $P\mapsto$ (the roots of the cubic), which can produce rational points of $W$ from rational points. We applied all $576$ correspondences to all $938$ census points. On the $527\,625$ lines so obtained (the degenerate cases, $P$ on one of the planes of a pair or the two planes of a pair meeting in a point, excluded) the residual cubic has a rational root off the planes in two kinds of cases. In the first, the root is a census point: $106$ pairs of census points are related in this way ($99$ pairs of $V$-points, $5$ pairs $V$--unexplained, $2$ pairs of unexplained points, among them the pair $439$, $787$; all of these are among the collinear pairs of Proposition~\ref{prop:secant}, the lines being those with two or more trivial points), In the second, the root is a point outside the census: $47$ such points up to symmetry, of heights between $1.05\cdot10^5$ and $7.3\cdot10^6$. Every one of the $47$ new points is a $V$-point, and every one is obtained from a $V$-point (of height between $28\,109$ and $99\,705$): the correspondences, applied to the census, produce new points only on $V$, where new points are not news. Applied to the $81$ unexplained points they produce nothing but the two pairs already mentioned.

The conclusion of this section is the same as that of \S\ref{sec:nothing}: the elementary geometry of $M_2$ relates the known points of $W$ among themselves in many ways, all of which are accounted for by the curves and pencils of $V$ and $\Sch$ once the heights are taken into account, and none of which leads out of the census.

\section{The shape of $W(\Q)$: what the census shows, and a conjecture}\label{sec:shape}

We now put together what Part~\ref{part:new} says about the rational points of $W$, with the numbers of Part~\ref{part:data} as evidence.

\subsection{The classification of the solutions}
Theorem~\ref{thm:census5} classifies the $1003$ primitive non-trivial solutions of \eqref{eq:sextic} with all terms $\le10^5$ (Figure~\ref{fig:map}): $65$ do not satisfy \eqref{eq:k2}; of the $938$ on $W$, $726$ are $V$-points, $131$ are $\Sch$-points, and $81$ are unexplained; no solution is both a $V$-point and an $\Sch$-point, and none can be (Proposition~\ref{prop:VcapS}). Within the two K3 surfaces the picture is as complete as one can hope for:
\begin{itemize}
\item on $V$, the solutions lie on rational curves and on fibres of positive rank of the elliptic pencils: $219$ of the $726$ lie on Brudno's quartic alone, $40$ of the $41$ with terms $\le1343$ lie on a smooth rational curve of degree $\le12$ (Theorem~\ref{thm:incidence}), and the $V$-points of each hyperplane $x+y+Cz=u+v+Cw$ are the rational points of two explicit elliptic curves of rank $\ge2$ for all but finitely many $C$, plus finitely many Faltings points (Proposition~\ref{prop:fib}, Corollary~\ref{cor:YC-infinite});
\item on $\Sch$, the solutions sit alone on fibres of positive rank of a pencil whose Mordell--Weil rank is $0$ (Proposition~\ref{prop:rank0}), and the first polynomial family has degree $7$ (\S\ref{sec:Ch-curves}); $19$ of the $131$ lie on it.
\end{itemize}

\subsection{Heuristics for the counts}\label{sec:heur}
For the $65$ solutions off $M_2$ the circle method gives a prediction. For the sextic fourfold the singular series of primitive solutions is $\sigma'\approx872$ and the singular integral $J(B)$ grows by $0.0169$ per unit of $\ln B$, so one expects about $15$ ``random'' solutions per unit of $\ln B$; the observed increments over the successive intervals of the table in Theorem~\ref{thm:census5} are $7.5$, $10.9$, $21.5$, $14.9$ and $28$ per unit $\ln B$, consistent with the prediction given its variance. The same heuristic for the threefold $W$, which is of general type ($\omega_W=\mathcal O(2)$, \S\ref{sec:geo-W}), predicts a \emph{convergent} number of random points. The $81$ unexplained solutions on $W$, whose count grows like $B^{0.4}$ over the range of the census, are therefore not random points of $W$: they must lie on algebraic families, or at least on subvarieties of $W$ with many points. (The $V$- and $\Sch$-points are, of course, exactly such families.) On the other hand the searches of Theorem~\ref{thm:Ysearch} show that on the four surfaces $Y_5,Y_7,Y_9,Y_{15}$, which carry $27$ of the $81$, the count does \emph{not} grow between $10^5$ and $10^6$ (resp.\ $3\cdot10^5$). The two observations are compatible if the unexplained points lie on finitely many curves of genus $\ge2$, or on finitely many curves of genus $\le1$ of large degree, whose points are sparse at the heights searched; they are not compatible with a surface of low degree through them, which the searches of \S\ref{sec:nothing} and \S\ref{sec:interp} exclude anyway.

\subsection{What the unexplained points are not}
Everything that was tried on the $81$ unexplained points, and found nothing, is recorded in \S\ref{sec:nothing} and \S\ref{sec:interp}: hyperplanes and quadrics with small coefficients, relations in symmetric-function coordinates, Delorme-type quartics, twists of $V$ and $\Sch$, further power sums, interpolation by surfaces and by curves with a large stabiliser; and, in Section~\ref{sec:secant}, the secant lines and correspondences of $W$, which relate pairs of known points to one another and produce new points only on $V$. What these exclude is a hidden surface of low degree, or a curve of low degree with a large stabiliser; what they cannot exclude is a family of curves of degree $\ge5$ lying on no low-degree surface, which is exactly the situation in which only the growth of the count is informative, and the growth on $Y_C$ is zero.

\subsection{A conjecture}
Everything we know about $W(\Q)$ is consistent with the following statement, which we state as a conjecture.

\begin{conjecture}\label{conj:W}
The rational points of the threefold $W=M_6\cap M_2$ are the points of the $120$ planes, of the $48$ copies of Bremner's surface $V$ and of the $32$ copies of Choudhry's surface $\Sch$, together with the points of finitely many further curves and a finite set of further points.
\end{conjecture}

The conjecture is in the spirit of Bombieri--Lang for the threefold $W$, which is of general type, with the subvarieties of non-general type made explicit: the planes and the two kinds of K3 surface are the only surfaces we know of on $W$ whose rational points are Zariski dense, and the class group computation of \S\ref{sec:classgroup} shows that every surface on $W$ is, up to the hyperplane class, a rational combination of the planes, so there is no ``hidden'' surface class. What the conjecture does not say is which curves: the eleven unexplained points of $Y_7$ (or the six of $Y_5$, five of $Y_9$, five of $Y_{15}$) could lie on curves of genus $\ge2$ in $T_C$, with the other $58$ unexplained points (four of the $27$ lie on two of the surfaces) on curves in other members of other pencils, or they could be sporadic. Distinguishing these is beyond interpolation and beyond searching; a Chabauty computation on candidate curves of genus $2$ through them would be the next step, if such curves can be found. The genus-$6$ plane quintics of Section~\ref{sec:secant}, each of which passes through every point of $W$ in a hundred and twenty ways, are the one family of curves of bounded genus through the unexplained points that we can write down, and they carry at most two census points each.

\subsection{Further restrictions on the exceptional set}\label{sec:dec-other}
The following statements are due to ChatGPT \cite{GPTstudy}. They come with proofs that we have read only in part, so they should be treated as claims; where a formula could be checked quickly, it was.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{The K3 surfaces of $W$.} The only smooth K3 surfaces contained in $W_\C$ are the $120$ copies of $V$ and the $320$ copies of $\Sch$ obtained from the complex symmetries, of which $48$ and $32$ are defined over $\Q$, and the others contain no non-trivial rational point; and $W$ contains no smooth minimal surface of Kodaira dimension $0$ of another kind. Moreover $W_\C$ contains only finitely many smooth surfaces of Kodaira dimension $\le1$, all of degree $\le90$. Singular surfaces are not covered, so this restricts the exceptional set of Conjecture~\ref{conj:W} without settling it.
\item \emph{A curve over quadratic fields.} There is a smooth curve of genus $1$ and degree $8$ in $W$, defined over $\Q$, whose eight rational points are trivial, but which has infinitely many points off the planes and off all copies of $V$ and $\Sch$ over each of infinitely many quadratic fields, for example
\[
(-3\sqrt{205},\,182,\,143\mid7\sqrt{205},\,-102,\,187).
\]
The parametrisation was checked here: with $w^2=(m^2-22m-4)(m^2+2m-4)$, $a=m^2+2m+2$, $b=m^2-4m+8$, $c=m^2-2m-4$, the point $(-m(m+4)w,\,-16(m-1)a,\,2ca\mid-4(m-1)w,\,-2m(m+4)b,\,bc)$ lies on $W$ identically, and $m=-6$ gives the example. So the unexplained locus of $W$ contains curves of genus $1$ that are invisible over $\Q$.
\item \emph{Deformations inside $M_2$.} On $M_2$, with $D_i=x_i^2-u_i^2$ and $r_i=x_iu_i$, the surfaces $V_\ell\colon D=\ell\,(r_3-r_2,\,r_1-r_3,\,r_2-r_1)$ form a family of K3 surfaces with $V_{\pm1}$ copies of $V$, on which $\sum x^6-\sum u^6=3(1-\ell^{-2})D_1D_2D_3$ (checked); similarly $\Sch$ is the member $t=2$ of the family $xyz+uvw+t\,(x+y+z)(x^2+y^2+z^2)=0$ on $\sum x=\sum u$, $\sum x^2=\sum u^2$, on which $\sum x^6-\sum u^6=3(2-t)(xyz-uvw)(x+y+z)(x^2+y^2+z^2)$. For $\ell\ne\pm1$ and $t\ne2$ these surfaces meet $M_6$ only in trivial points, and \cite{GPTstudy} shows that they have Zariski-dense rational points, none of which is a solution.
\end{enumerate}

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{The unexplained points of $W$.} Conjecture~\ref{conj:W} says that $W(\Q)$ is the union of the planes, the copies of $V$ and $\Sch$, finitely many curves and finitely many points. The $81$ unexplained solutions of height $\le10^5$, eleven of them on $Y_7$, are the test case. Are there curves of genus $\ge2$ in $T_7$ through several of the eleven, and if so, does Chabauty's method prove that the search of Theorem~\ref{thm:Ysearch} found all their points? The explicit candidates are the plane quintics of genus $6$ of \S\ref{sec:secant}, two pencils of which lie on every $T_C$; one member on $T_7$ and one on $T_9$ carry two of the eleven points each. Their quotients of genus $2$ have many rational points and no third unexplained point of height $\le10^5$ (Proposition~\ref{prop:dec-genus2}), but their rational points have not been determined. For a fixed direction $(x-u:y-v:z-w)$ there are only finitely many unexplained points \cite{GPTstudy}; whether the unexplained points are finite in number is open. More simply: is the concentration at $C=7$ (and the weaker ones at $C=5,9,15$, Table~\ref{tab:Ccensus}) a property of the hyperplane $H_7$, or an artefact of small heights?
\item \textbf{$M_6\setminus M_2$.} Nothing structural is known about the $65$ solutions of height $\le10^5$ with $\sum x^2\ne\sum u^2$, whose number grows at the circle-method rate (\S\ref{sec:heur}); Observation~\ref{obs:offV}(c) shows that nothing of low degree is there to be found. Is $\#62$ on a rational curve of the threefold $\sum x^6=\sum u^6$, $x^3+y^3+w^3=u^3+v^3+z^3$? There is no line or conic through it, and no curve of genus $\le1$ on the two natural surfaces through it (\S\ref{sec:dec-62}). Are there infinitely many $(3,6)$-multigrades of this shape?
\item \textbf{Points of $V$ on no rational curve.} $\#49=\sol{268}{499}{885}{65}{572}{879}$ lies on none of the $62$ $\Q$-rational smooth rational curves of degree $\le12$ on $V$ (Theorem~\ref{thm:incidence}), but it lies on a smooth rational curve of degree $50$ (Theorem~\ref{thm:dec-49}). What is the least degree of a rational curve through it? A search in the cone of classes through a given point, in the manner of Theorem~\ref{thm:degree21}, would decide this degree by degree. More generally, is there a height-theoretic statement quantifying the expectation that most rational points of $V$ lie on no rational curve?
\item \textbf{Bremner's conjecture, explicitly.} By Theorem~\ref{thm:Aprime} the conjecture holds with some finite sets $(\mathcal S_H,\mathcal H_H)$. Does the base set $\{\Gamma_1,\dots,\Gamma_8,Q_1,\dots,Q_{12}\}$ suffice, and do the involutions of the $\Q$-rational pencils of degree $\le8$ generate $\operatorname{Aut}(V_\Q)$? Theorem~\ref{thm:degree21} and the cone computation of \S\ref{sec:cone8} leave both open. The decisive computation is $\operatorname{Aut}(V)$ by Borcherds' method (\S\ref{sec:oscar-status}); the first induced chamber has resisted computation so far. Singular rational curves (arithmetic genus $>0$) over $\Q$ exist in infinitely many degrees according to \cite{GPTstudy}, but have not been enumerated (\S\ref{sec:singular}).
\item \textbf{The fibrations of $V$.} The Brudno pencil (rank $3$) and $\varphi$ (rank $2$) are two of the $14$ $\Q$-rational elliptic pencils of degree $\le6$ on $V$ (\S\ref{sec:conjecture}); another pencil of degree $5$ has rank $2$ according to \cite{GPTstudy} (not rechecked), and the Mordell--Weil lattices of the others, and of the pencils of degree $7$ and $8$, have not been computed. Which fibres of $\varphi$ have rank $>2$, and what governs the specialisation defect at $t=2,3,7$ (Proposition~\ref{prop:fib})? The sections of the Brudno pencil of degree $\le d$ number $\asymp d^{3/2}$ (Theorem~\ref{thm:degree}); the rank jumps of its fibres (Theorem~\ref{thm:rankjump}: all independent points sit on fibres of rank $\ge4$) suggest looking at the rank of $\mathcal E_\lambda$ as $\lambda$ varies in terms of the root number.
\item \textbf{Choudhry's surface.} The lattice, the least degree of a rational curve and the real density of the rational points are settled in Section~\ref{sec:Ch}, and $56$ of the $131$ census solutions on $\Sch$ lie on explicit rational curves (Proposition~\ref{prop:dec-orbits}). Do the other $75$ lie on rational curves, in particular the twelve groups of solutions that are images of one another? What is the group generated by the symmetries, Choudhry's involutions and the translations of the third pencil, and what is the analogue of Bremner's conjecture for $\Sch$?
\item \textbf{The threefold $W$.} Identify the $70$-dimensional Galois representation $H^3(\widetilde W)$ of a resolution of $W$ (Proposition~\ref{prop:geo-defect}); its traces for $p<2600$, computed from point counts of $W$, accompany the paper. The surfaces $T_C$ are of general type (Proposition~\ref{prop:dec-TC}); the only smooth K3 surfaces in $W$ are the copies of $V$ and $\Sch$ according to \cite{GPTstudy} (\S\ref{sec:dec-other}), but singular surfaces of small Kodaira dimension are not excluded.
\item \textbf{Density.} In the range of the census $93.5\%$ of the solutions lie on $W$ and $72\%$ on $V$ (Theorem~\ref{thm:census5}); the proportions have drifted slowly with the height. Do they tend to limits, and what does the comparison of the counting functions of $V(\Q)$, $W(\Q)$ and $M_6(\Q)$ say about the Batyrev--Manin heuristics for a Calabi--Yau fourfold with a general-type divisor full of K3 surfaces?
\end{enumerate}

\part{Bremner's conjecture}\label{part:bremner}
\section{Approaches to Bremner's conjecture}\label{sec:bremner-conj}

Bremner's conjecture (\cite[\S7]{Bremner1981}; \S\ref{sec:conjecture}) says that every curve of arithmetic genus~$0$
defined over~$\Q$ on $V$ is obtained from one of a finite set of such curves by repeated application of automorphisms
taken from a finite set, the degree increasing at every application of an automorphism that is not a symmetry. The
Theorem~\ref{thm:conjecture} verified it through degree~$12$ with the base set $\{\Gamma_1,\dots,\Gamma_8,Q_1,\dots,Q_{12}\}$ and the
$772$ $\Q$-rational involutions of the $14$ $\Q$-rational elliptic pencils of degree $\le6$, and Theorem~\ref{thm:degree21} below extends this to degree $21$ with the pencils of degree $\le8$. This section
answers two questions: what the literature on automorphisms of K3 surfaces already implies, and how one could try to
prove the conjecture in full. The short answers are: (i) the conjecture, including the degree clause, follows for
\emph{every} K3 surface over \emph{every} field of characteristic $\neq2$ from Sterk's theorem in the form of
Bright--Logan--van Luijk, combined with Looijenga's Dirichlet-domain construction (Theorem~\ref{thm:Aprime}), but with
finite sets that are not explicit; (ii) making the sets explicit for $V$ is a computation which is now within reach
(Borcherds' method as implemented by Shimada and in \textsc{Oscar}, or Bremner's own cone-cutting method), a first run
of Bremner's method on our data (\S\ref{sec:conerun}) shows that the pencils of degree $\le6$ do not suffice for
the \emph{proof} and identifies what is missing (involutions of pencils of degree~$8$, among them the negation of the
Kummer pencil); with the pencils of degree $\le8$ the statement holds through degree $21$ but the cone certificate still fails, in a way that enlarging the pool further does not repair (\S\ref{sec:cone8}); and Borcherds' method, which would settle the question, has so far resisted computation for this lattice (\S\ref{sec:oscar-status}).

Throughout, $\Sigma_k$ denotes the set of irreducible curves $\Gamma\subset V$ defined over a field $k\supset\Q$ with
$p_a(\Gamma)=0$; by adjunction these are exactly the smooth rational curves, $\Gamma^2=-2$, and we call them
$(-2)$-curves. Their classes are the $(-2)$-classes $D\in\NS(V_k)$ with $D\cdot H>0$ that are irreducible (Lemma~\ref{lem:irr}). $\deg\Gamma=\Gamma\cdot H$. $\operatorname{Aut}(V_k)$ is the group of automorphisms defined over $k$; it acts
on $\NS(V_{\bar\Q})$, on $\NS(V_k)$ and on $\Sigma_k$. The \emph{symmetries} are the elements of
$\operatorname{Aut}(V_\Q)$ fixing $H$, i.e.\ the linear automorphisms of $V\subset\PP^5$ over $\Q$; by Bremner's
Appendix~II they form the group of order $48$. By Theorem~\ref{thm:H}, $\NS(V_{\bar\Q})=\NS(V_{\Q(i)})=\Z\langle\Gamma_1,\dots,Q_{24}\rangle$ with the Gram
matrix of Bremner's basis (17), of determinant $48$; $c$ denotes complex conjugation acting on it.

\subsection{Involutions and Bremner's conjecture in degree $\le12$}\label{sec:involutions}\label{sec:conjecture}
For a genus-one pencil $F$ with sections $C_1,C_2$ (or a bisection $C$), Bremner's involution $\iota_{C_1+C_2}\colon R\mapsto C_1+C_2-R$ acts on $\NS$ as follows (his Lemma 5.3 and Theorem 5.4): it interchanges $C_1$ and $C_2$, acts on the cyclic components $j$ of each $\mathrm I_n$ fibre by the reflection $j\mapsto a+b-j$ ($a,b$ the components met by $C_1,C_2$), and acts as $-1$ on the orthogonal complement of the span of $C_1,C_2$ and the fibre components. We built these $19\times19$ integer matrices from first principles for the $532$ involutions $\iota_{C_1+C_2}$ ($C_1,C_2$ among the $32$ sections of $E$ among lines and conics, with repetition) and the $4$ bisections, checked that each is an integral isometric involution fixing $E$, and recovered Bremner's four $13\times13$ matrices of \S6.1 and his claims about the images of $\Gamma_1,\Gamma_8,\Gamma_1,Q_1$. Together with the symmetries these generate the same group as the symmetries and all fibrewise maps $R\mapsto\pm R+S$, $S\in\MW(E/\Q(i)(\lambda))$, because the $36$ horizontal curves and the $20$ fibre components generate $\NS$ (Theorem 3.3).

\begin{conjecture}[Bremner, \S7]
Let $\Gamma$ be a curve defined over $\Q$ lying on $V$, of arithmetic genus $0$. Then $\Gamma$ can be generated from one of a finite set of curves of genus $0$ by \textup(possibly repeated\textup) application of certain automorphisms of the surface taken from a finite set, in such a way that at each application of an automorphism which is not a symmetry, the degree of the curve under consideration increases.
\end{conjecture}

\begin{theorem}\label{thm:conjecture}
Consider only classes of degree $\le12$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The orbit of the lines and conics under the group generated by the $48$ symmetries and the involutions of the Brudno pencil \textup(equivalently, by the symmetries and the full groups $\MW\rtimes\{\pm1\}$ of the three Brudno-type pencils\textup) contains all $\Q$-rational irreducible $(-2)$-curves of degree $\le6$, but only $48$ of the $80$ of degree $7$: Delorme's $S(7;11)$ and the second new orbit of degree $7$ \textup(both of tridegree $(3,3,3)$\textup) are not reached, and in degrees $8,9,10,11,12$ only $5/8$, $2/5$, $3/12$, $8/19$, $3/11$ of the $\Q$-orbits are reached. Over $\Q(i)$ the orbit misses curves already in degree $4$ \textup($96$ of the $288$ quartics are reached\textup).
\item There are $30$, $192$, $3688$ primitive nef isotropic classes $F$ with $F\cdot H=4,5,6$, forming $4+6+70=80$ orbits under symmetries and conjugation, $2+2+10=14$ of them $\Q$-rational; all have reducible fibres of types $\mathrm I_n$ \textup($n\le6$\textup) and $\mathrm I_0^*$. With the involutions of all $80$ pencils \textup(built from their sections of degree $\le2$, or their eight sections of lowest degree\textup) and their conjugates, every one of the $668\,056$ irreducible $(-2)$-curves of degree $\le12$ over $\Q(i)$ lies in the orbit of the lines and conics. With only the $48$ symmetries and the $772$ $\Q$-rational involutions of the $14$ $\Q$-rational pencils, and requiring the degree to increase strictly at every involution step, every $\Q$-rational irreducible $(-2)$-curve of degree $\le12$ is reached from a rational line or conic, in at most three involution steps \textup(one step for most orbits, two for $16$ orbits, three for two orbits of degree $12$\textup).
\end{enumerate}
Thus Bremner's conjecture holds in degree $\le12$ with base set $\{\Gamma_1,\dots,\Gamma_8,Q_1,\dots,Q_{12}\}$ and the finite set of automorphisms $\{$symmetries$\}\cup\{$$\Q$-rational involutions of the $14$ $\Q$-rational pencils of degree $\le6\}$, but not with the involutions of the Brudno pencil alone.
\end{theorem}

The $14$ $\Q$-rational pencil orbits are: in degree $4$, $E$ and $\Gamma_5+\Gamma_8+(\Gamma_{19}+\Gamma_{20})$ (both $\mathrm I_4^4\mathrm I_2^2$; the latter is a symmetric image of Bremner's divisor (32), $\Gamma_5+\Gamma_6+(\Gamma_9+\Gamma_{10})$); in degree $5$, two orbits of size $24$ with fibres $\mathrm I_4^3\mathrm I_3\mathrm I_2^3$; in degree $6$, ten orbits with fibres $\mathrm I_4^4$; $\mathrm I_6^2\mathrm I_2^4$; $\mathrm I_6^2\mathrm I_3^2\mathrm I_2^2$; $\mathrm I_0^{*2}\mathrm I_4\mathrm I_2^4$ (two orbits); $\mathrm I_6^2\mathrm I_4$ (two); $\mathrm I_6^2\mathrm I_2^2$ (two, one of them $H-\Gamma_1-\Gamma_6$ of Bremner's Appendix II); $\mathrm I_6^2\mathrm I_3^2$ ($H-\Gamma_1-\Gamma_5\sim Q_1+Q_2+Q_5$). For instance Delorme's $S(7;11)$ is $\iota^F_{\Gamma_{21}+\Gamma_{22}}(\Gamma_1)$ and $S(11;7)$ is $\iota^F_{Q_1+Q_2}(\Gamma_1)$ for the pencil $F=-\Gamma_1-\Gamma_2+2\Gamma_5+(\Gamma_9+\Gamma_{10})+(\Gamma_{19}+\Gamma_{20})+(\Gamma_{27}+\Gamma_{28})$ of type $\mathrm I_0^{*2}\mathrm I_4\mathrm I_2^4$, and Choudhry's octic is $\iota^F_{Q_5+Q_{10}}(Q_1)$ for $F=-\Gamma_1+2\Gamma_5+\Gamma_8+(\Gamma_{19}+\Gamma_{20})+(\Gamma_{27}+\Gamma_{28})$ of type $\mathrm I_6^2\mathrm I_2^2$. One-step constructions for all but two of the $52$ new orbits are recorded in the data; the Brudno-pencil constructions, where they exist, are listed in Appendix~\ref{app:classes}.

Caveats: the involutions of a pencil were built from a subset of its sections, so the group used is in general a subgroup of the full $\MW\rtimes\{\pm1\}$ of that pencil; and the chains found have all intermediate classes of degree $\le12$ (automatic in the monotone version).

\subsection{The conjecture in lattice terms}\label{sec:latticeterms}

Fix a finite set $\mathcal S\subset\Sigma_\Q$ and a finite set $\mathcal H\subset\operatorname{Aut}(V_\Q)$ with
$\mathcal H=\mathcal H^{-1}$. Say that $\Gamma\in\Sigma_\Q$ is \emph{monotonically generated} from $(\mathcal S,\mathcal H)$
if $\Gamma=h_m\cdots h_1 C$ with $C\in\mathcal S$, $h_j\in\mathcal H$, and $\deg(h_j\cdots h_1C)>\deg(h_{j-1}\cdots h_1C)$
for all $j$ (for $m=0$, $\Gamma=C$). Bremner's conjecture asserts the existence of $(\mathcal S,\mathcal H)$ such that
every $\Gamma\in\Sigma_\Q$ is monotonically generated, where in Bremner's formulation $\mathcal H$ may also contain the
symmetries, which are used freely and do not change the degree; replacing $\mathcal H$ by its closure under conjugation
by the symmetries and $\mathcal S$ by its orbit under them, one may equivalently drop the symmetries. Note also that
``automorphism from a finite set'' may be taken to mean ``element of a finite set $\mathcal H$ of automorphisms'', the
inverses being included, since an automorphism and its inverse play symmetric roles in a chain.

The following observation is the engine of Bremner's proof for fifth powers \cite{Bremner1981fifth} and of his
cone-cutting procedure in \cite[\S7]{Bremner1981}. For a finite set $\mathcal C$ of classes in $\NS(V_\Q)$ and a finite
$\mathcal H$ as above, let
\begin{equation}\label{eq:K}
K_{\mathcal C,\mathcal H}=\{x\in\NS(V_\Q)_\R:\ x\cdot C\ge0\ (C\in\mathcal C),\quad \deg(hx)\ge\deg x\ (h\in\mathcal H)\},
\end{equation}
a rational polyhedral cone ($\deg(hx)-\deg x=x\cdot(h^{-1}H-H)$ is linear in $x$).

\begin{lemma}[cone criterion]\label{lem:cone}
Let $\mathcal S\subset\Sigma_\Q$ be finite and let $\mathcal C$ consist of the classes of the curves in $\mathcal S$
together with classes of the form $\sum_{C\in I}C$ for some Galois orbits $I$ of $(-2)$-curves on $V_{\bar\Q}$ not defined
over~$\Q$ \textup(for $V$, conjugate pairs $C+\bar C$\textup). If every $(-2)$-class in $K_{\mathcal C,\mathcal H}$ that
is a $\Q$-rational $(-2)$-curve belongs to $\mathcal S$ --- in particular if
$K_{\mathcal C,\mathcal H}\subset\{x: x^2\ge0\}$ --- then every $\Gamma\in\Sigma_\Q$ is monotonically generated from
$(\mathcal S,\mathcal H)$.
\end{lemma}

\begin{proof}
Let $\Gamma\in\Sigma_\Q$ be of minimal degree among the curves that are not monotonically generated. Then
$\Gamma\notin\mathcal S$, so $\Gamma\cdot C\ge0$ for every $C\in\mathcal S$ (distinct irreducible curves), and
$\Gamma\cdot C\ge0$ for every $C$ in a Galois orbit $I$ not defined over $\Q$ (such $C$ are not $\Q$-rational, hence
$\neq\Gamma$). If $\deg(h\Gamma)<\deg\Gamma$ for some $h\in\mathcal H$, then $h\Gamma\in\Sigma_\Q$ is monotonically
generated by minimality, and $\Gamma=h^{-1}(h\Gamma)$ with $h^{-1}\in\mathcal H$ and $\deg\Gamma>\deg h\Gamma$ is
monotonically generated, a contradiction. Hence $\Gamma\in K_{\mathcal C,\mathcal H}$, against the hypothesis
($\Gamma^2=-2<0$).
\end{proof}

\begin{theorem}[Bremner \cite{Bremner1981fifth}, main theorem and \S\S3--5; our reading of the text]\label{thm:fifth}
Let $W\subset\PP^5$ be the K3 surface $x^5+y^5+z^5=u^5+v^5+w^5$, $x+y+z=u+v+w$, $x-y=u-v$. Then $\NS(W_\Q)$ has rank~$9$,
generated by eight rational lines $L_1,\dots,L_8$ and $H$, $W$ has $16$ symmetries, and every irreducible curve of
arithmetic genus~$0$ on $W$ defined over $\Q$ is obtained from the line $L_1$ or the conic $H-L_1-L_2$ by repeated
application of the symmetries and of two involutions $\Theta_1,\Theta_2$ coming from two elliptic pencils, the degree
increasing strictly at each application of a $\Theta_i$.
\end{theorem}

Bremner's proof is exactly Lemma~\ref{lem:cone}: the cone cut out by the $24$ inequalities ``nonnegative intersection
with the lines and conics'' and by the inequalities ``$\Theta_i$ does not decrease the degree'' is shown, by a finite
computation at its extremal rays, to lie in $\{x^2\ge0\}$ (he writes $4\,T\!\cdot\!T=(\deg T)^2-(\text{positive definite
form})$, so that $T\cdot T$ is concave on the slice $\deg T=1$ and its minimum is attained at a vertex). The surface
$W$ has $\rho(W_\Q)=9$ and the relevant polyhedron is small; for $V$ ($\rho(V_\Q)=13$) Bremner reports that his
program found about $4000$ vertices with $\mathcal S=\{$lines, conics$\}$ and $\mathcal H=\emptyset$, and that he had
``no firm guarantee'' that the cutting procedure terminates \cite[p.~577]{Bremner1981}. Bremner's model was Swinnerton-Dyer's unpublished treatment of $x^4+y^4=z^4+t^4$; what is in print is
\cite{SwinnertonDyer1968}, where the elliptic pencils on that surface are used to show that every real solution is a limit
of rational ones (compare Elkies \cite{Elkies1988} for $A^4+B^4+C^4=D^4$), and the automorphism groups of diagonal quartics
over non-closed fields are discussed in \cite[\S4.3]{BLvL2020}. We return to Bremner's procedure in
\S\ref{sec:conerun}; first we explain why it \emph{must} terminate in principle.

\subsection{What is known: Torelli, Sterk, and Bright--Logan--van Luijk}\label{sec:bc-known}

Let $X$ be a complex projective K3 surface, $\NS=\NS(X)$ (hyperbolic, even), $\mathcal C_X$ the component of
$\{x\in\NS_\R: x^2>0\}$ containing an ample class, $W(\NS)$ the group generated by the reflections $s_\delta$ in the
$(-2)$-vectors $\delta\in\NS$, $O^+(\NS)$ the isometries preserving $\mathcal C_X$, and $A_{\NS}=\NS^\vee/\NS$ with its
discriminant form $q_{\NS}$ \cite{Nikulin1980}.

\begin{theorem}[Pjateckii-Shapiro--Shafarevich \cite{PSS1971}; see {\cite[Ch.~8, 15]{Huybrechts2016}}]\label{thm:torelli}
\textup{(a)} $\operatorname{Nef}(X)\cap\mathcal C_X$ is a fundamental domain for $W(\NS)$ acting on $\mathcal C_X$; its
walls are the hyperplanes $C^\perp$, $C$ a $(-2)$-curve, and $\operatorname{Nef}(X)=\{x:\ x\cdot C\ge0$ for all
$(-2)$-curves $C\}$ when $\rho(X)\ge12$ \textup(Kov\'acs \cite{Kovacs1994}\textup).
\textup{(b)} $W(\NS)$ is normal in $O^+(\NS)$ and $\operatorname{Aut}(X)\to O^+(\NS)/W(\NS)$ has finite kernel and image
of finite index; more precisely, an isometry $g\in O^+(\NS)$ with $g(\operatorname{Nef}X)=\operatorname{Nef}X$ is induced
by an automorphism if and only if its image $\bar g\in O(q_{\NS})$ lies in the image of the group of Hodge isometries of
the transcendental lattice $T_X$ under $O(T_X)\to O(q_{T_X})\cong O(q_{\NS})$, and then the automorphism is unique.
\textup{(c)} $\operatorname{Aut}(X)$ is finite if and only if $W(\NS)$ has finite index in $O(\NS)$, i.e.\ $\NS$ is
$2$-reflective; the $2$-reflective hyperbolic lattices are classified \textup(Nikulin \cite{Nikulin1979b,Nikulin1981,Nikulin1984},
Vinberg \cite{Vinberg2007}; Kond\=o \cite{Kondo1989}\textup).
\end{theorem}

\begin{proposition}\label{prop:AutV}
\textup{(a)} $\NS(V_{\bar\Q})\cong U(2)\oplus E_8(-1)^2\oplus\langle-12\rangle$, $A_{\NS}\cong(\Z/2)^2\times\Z/12$,
$q_{\NS}\cong v(2)\oplus\langle\tfrac14\rangle\oplus\langle\tfrac23\rangle$ \textup(Proposition~\ref{prop:geo-lattices}\textup), $|O(q_{\NS})|=24$, and $T_V\cong U(2)\oplus\langle12\rangle$.
\textup{(b)} The group of Hodge isometries of $T_V$ is $\{\pm1\}$. Consequently
\[
\operatorname{Aut}(V_\C)\;\cong\;\{g\in O^+(\NS):\ g(\operatorname{Nef}V)=\operatorname{Nef}V,\ \bar g=\pm1\in O(q_{\NS})\},
\]
$\operatorname{Aut}(V_\C)\to O(\NS)$ is injective, every automorphism of $V_{\bar\Q}$ is defined over $\Q(i)$, and
$\operatorname{Aut}(V_\Q)=\{\varphi\in\operatorname{Aut}(V_{\bar\Q}):\ \varphi^*c=c\varphi^*\text{ on }\NS\}$.
\textup{(c)} $\operatorname{Aut}(V_\Q)$ is infinite, $W(\NS)$ has infinite index in $O(\NS)$, and $\operatorname{Nef}(V)$
has infinitely many walls.
\end{proposition}

\begin{proof}
(a) was computed from the Gram matrix of basis (17) (Proposition~\ref{prop:geo-lattices}; the identification with the lattice of
Artebani--Laface--Testa \cite{ALT} uses Nikulin's uniqueness theorem, and we re-verified the genus equality in
Sage). (b) Let $g$ be a Hodge isometry of $T=T_V$, of rank~$3$ and signature $(2,1)$. It has finite order, preserves
the positive $2$-plane $P$ spanned by $\operatorname{Re}\omega,\operatorname{Im}\omega$ and acts on it by a rotation,
and acts on $P^\perp$ by $\pm1$. If the rotation is not $\pm1$, its eigenvalues are primitive $m$-th roots of unity with
$\varphi(m)\le2$, $m\in\{3,4,6\}$, so $P=\ker\Phi_m(g)\otimes\R$ is defined over $\Q$ and the rank-one lattice
$P^\perp\cap T$ is orthogonal to $\omega$, i.e.\ algebraic, contradicting $T\cap\NS=0$; the same argument excludes
$g=(1_P,-1_{P^\perp})$. So $g=\pm1$. Since $-1$ acts as $-1\ne1$ on $A_T$ (which has elements of order $4$), the kernel
of $\operatorname{Aut}(V_\C)\to O(\NS)$ is trivial and the description of $\operatorname{Aut}(V_\C)$ is
Theorem~\ref{thm:torelli}(b). For $\sigma\in\Gal(\bar\Q/\Q(i))$ and $\varphi\in\operatorname{Aut}(V_{\bar\Q})$,
$\varphi^\sigma$ and $\varphi$ induce the same isometry of $\NS=\NS(V_{\Q(i)})$, so $\varphi^\sigma=\varphi$; the
statement about $\operatorname{Aut}(V_\Q)$ follows in the same way. (c) The sections of the Brudno pencil are
infinitely many $\Q$-rational $(-2)$-curves (Theorem~\ref{thm:degree}), so $\operatorname{Nef}(V)$ has infinitely
many walls and (Theorem~\ref{thm:torelli}(a),(c)) $W(\NS)$ has infinite index and $\operatorname{Aut}$ is infinite.
\end{proof}

\begin{theorem}[Sterk \cite{Sterk1985}]\label{thm:sterk}
Let $X$ be a complex algebraic K3 surface. \textup{(a)} $\operatorname{Aut}(X)$ is finitely generated. \textup{(b)} For every
even $d\ge-2$ there are finitely many $\operatorname{Aut}(X)$-orbits of complete linear systems containing irreducible
curves of self-intersection $d$; for $d=-2$: finitely many orbits of smooth rational curves, for $d=0$: of elliptic pencils,
for $d=2g-2>0$: of polarisations of degree $d$. \textup{(c)} $\operatorname{Aut}(X)$ acts on $\operatorname{Nef}_e(X)$, the
convex hull of $\operatorname{Nef}(X)\cap\NS(X)$, with a rational polyhedral fundamental domain.
\end{theorem}

Part (c), which implies (a) and (b), is the K3 case of the Morrison--Kawamata cone conjecture
\cite{Morrison1993,Kawamata1997}; see Totaro \cite{Totaro2010} for dimension~$2$ in general (using Sterk, Looijenga and
Namikawa \cite{Namikawa1985}), Lieblich--Maulik \cite{LieblichMaulik2018} for characteristic $p>2$, and Looijenga
\cite{Looijenga2014} for the general theory of ``polyhedral triples'' $(\NS_\R,\operatorname{Amp},\Gamma)$. Over a
non-closed field the relevant statements are those of Bright, Logan and van Luijk.

\begin{theorem}[Bright--Logan--van Luijk \cite{BLvL2020}]\label{thm:blvl}
Let $k$ be a field of characteristic $\neq2$ with separable closure $k^s$, $X$ a K3 surface over $k$,
$\Gamma_k=\Gal(k^s/k)$, $\operatorname{Aut}X$ the group of automorphisms defined over $k$,
$\operatorname{Nef}(X)=\operatorname{Nef}(X_{k^s})\cap\operatorname{Pic}(X)_\R$, and $R_X=W(\operatorname{Pic}X^s)^{\Gamma_k}$.
\textup{(a)} \textup{(Prop.~3.6, 3.7)} $R_X$ is a Coxeter group generated by the longest elements of the finite groups
$W_I$ attached to the Galois orbits $I$ of $(-2)$-curves consisting of pairwise disjoint curves or of disjoint pairs of
curves meeting in one point, and $\operatorname{Nef}(X)\cap\mathcal C_X$ is a fundamental domain for $R_X$ on the
positive cone of $\operatorname{Pic}(X)_\R$.
\textup{(b)} \textup{(Prop.~3.10)} The natural map $\operatorname{Aut}X\ltimes R_X\to O(\operatorname{Pic}X)$ has finite
kernel and image of finite index.
\textup{(c)} \textup{(Cor.~3.15)} $\operatorname{Aut}X$ acts on $\operatorname{Nef}_e(X)$ with a rational polyhedral
fundamental domain.
\textup{(d)} \textup{(Cor.~3.16)} There are finitely many $\operatorname{Aut}X$-orbits of $k$-rational $(-2)$-curves on $X$,
finitely many orbits of primitive classes of irreducible curves of arithmetic genus~$1$, and, for each $g\ge2$, finitely
many orbits of classes of irreducible curves of arithmetic genus~$g$.
\end{theorem}

\begin{remark}
(i) The objects in (d) are exactly Bremner's: a $k$-rational $(-2)$-curve is an irreducible curve of arithmetic genus~$0$
defined over $k$. So Theorem~\ref{thm:blvl}(d) \emph{is} the finiteness part of Bremner's conjecture for $V$ over $\Q$
(Corollary~\ref{cor:A}), with $\operatorname{Aut}X=\operatorname{Aut}(V_\Q)$, which is what Bremner needs: his automorphisms
must map $\Q$-rational curves to $\Q$-rational curves. (ii) Finite generation of $\operatorname{Aut}X$ is not stated in
\cite{BLvL2020} (we searched the text), but it follows from (b): $O(\operatorname{Pic}X)$ is an arithmetic group, hence
finitely generated, so is its finite-index subgroup, hence the finite extension $\operatorname{Aut}X\ltimes R_X$ and its
quotient $\operatorname{Aut}X$; Looijenga's Corollary~4.15 gives even finite presentation (see below). (iii) In
\cite[\S4]{BLvL2020} there are K3 surfaces $X/\Q$ with $\operatorname{Aut}X$ finite although $\operatorname{Aut}\bar X$ is
infinite; so over $\Q$ the finiteness of $\operatorname{Aut}$ is not determined by the lattice alone. For $V$ this does not
happen (Proposition~\ref{prop:AutV}(c), with $\Q$-rational automorphisms). (iv) Over $\Q$ the walls of $\operatorname{Nef}(V_\Q)$
in $\NS(V_\Q)_\R$ are of two kinds: $C^\perp$ for $\Q$-rational $(-2)$-curves $C$, and $(C+\bar C)^\perp$ for conjugate
pairs with $C\cdot\bar C\in\{0,1\}$ (classes of square $-4$, e.g.\ $\Gamma_9+\Gamma_{10}$, or of square $-2$ when the two
curves meet in a point). This is why the constraints $\mathcal C$ in Lemma~\ref{lem:cone}
must include the pair classes.
\end{remark}

\begin{corollary}\label{cor:A}
The set $\Sigma_\Q$ of smooth rational curves on $V$ defined over $\Q$ is the union of finitely many
$\operatorname{Aut}(V_\Q)$-orbits, and $\operatorname{Aut}(V_\Q)$ is finitely generated \textup(indeed finitely presented\textup).
The same holds over $\Q(i)$ and over $\bar\Q$. Neither the number of orbits nor the generators are given by the proof.
\end{corollary}

The degree clause is not addressed by \cite{BLvL2020} or \cite{Sterk1985}, but it follows from the shape of the fundamental
domain. Fix an ample class $h\in\operatorname{Pic}(X)$ (for $V$: $h=H$) and put
\begin{equation}\label{eq:dirichlet}
\sigma_h=\{x\in\operatorname{Nef}_e(X):\ x\cdot h\le x\cdot gh\ \text{for all }g\in\operatorname{Aut}X\},
\end{equation}
the Dirichlet domain of the orbit $\operatorname{Aut}(X)\cdot h$. By Looijenga \cite[Application~4.14]{Looijenga2014}, whose
hypothesis (``polyhedral type'') is supplied by Theorem~\ref{thm:blvl}(c), $\sigma_h$ is a rational polyhedral cone with
$\operatorname{Aut}(X)\cdot\sigma_h=\operatorname{Nef}_e(X)$, and its stabiliser is the finite group $\operatorname{Aut}(X)_h$
(for $V$: the $48$ symmetries). By \cite[Cor.~4.15]{Looijenga2014}, $\operatorname{Aut}X$ is finitely presented and generated by
$\operatorname{Aut}(X)_h$ together with the finitely many $g$ with $g\sigma_h\cap\sigma_h$ a facet of $\sigma_h$.

\begin{theorem}\label{thm:Aprime}
Let $k$ be a field of characteristic $\neq2$, $X$ a K3 surface over $k$, $h\in\operatorname{Pic}X$ ample, $\sigma_h$ as in
\eqref{eq:dirichlet}. Let $\mathcal S_h$ be the set of $k$-rational $(-2)$-curves $C$ such that $C^\perp\cap\sigma_h$ is a facet
of $\sigma_h$, and $\mathcal H_h$ the set of $g\in\operatorname{Aut}X$ such that $g\sigma_h\cap\sigma_h$ is a facet of
$\sigma_h$. Both are finite, $\mathcal H_h=\mathcal H_h^{-1}$, and every $k$-rational $(-2)$-curve on $X$ is monotonically
generated from $(\mathcal S_h,\mathcal H_h)$ with respect to $\deg=h\cdot(\ )$. In particular Bremner's conjecture holds for
$V$ over $\Q$, with respect to $H$, with the \textup(non-explicit\textup) finite sets $\mathcal S_H$ and
$\mathcal H_H\cup\{\text{symmetries}\}$.
\end{theorem}

\begin{proof}
Write $N=\operatorname{Pic}(X)_\R$ and $G=\operatorname{Aut}X$ acting on $N$. $\sigma_h$ is full-dimensional: for
$g\notin G_h$ one has $h\cdot h<h\cdot gh$ (reverse Cauchy--Schwarz for two non-proportional vectors of equal positive
norm in the same component of the positive cone), and only finitely many $gh$ satisfy $x\cdot gh\le x\cdot h+1$ for $x$ in
a neighbourhood of $h$, because $\{y\in\operatorname{Pic}X: y^2=h^2,\ x\cdot y\le c\}$ is finite for $x$ in the open
positive cone. Hence $\sigma_h$ is the intersection of its facet half-spaces. Let $F$ be a facet and $x$ a point of its
relative interior. Since $F$ spans a hyperplane and the isotropic cone contains no open subset of a hyperplane, we may
take $x^2>0$. Either $x\in\partial\operatorname{Nef}(X)$: then, by Theorem~\ref{thm:blvl}(a) and the local finiteness of
the $(-2)$-walls inside the open positive cone, $x\cdot C=0$ for some $(-2)$-curve $C$ on $X_{k^s}$, hence
$x\cdot\sum_{C'\in I}C'=0$ for the Galois orbit $I$ of $C$, and this hyperplane supports $\sigma_h$ at $x$, so it is the
hyperplane of $F$; the facet inequality is $x\cdot\sum_{I}C'\ge0$. Or $x$ is in the interior of $\operatorname{Nef}(X)$ and
on the boundary of the Dirichlet cell: by the finiteness just noted, $x\cdot h=x\cdot gh$ for some $g\ne1$, the hyperplane of
$F$ is the bisector $\{y\cdot h=y\cdot gh\}$, and since at most two points of the orbit of equal norm have a given bisector,
the cell on the other side is $g\sigma_h$ (translate the Dirichlet cell of $h$ by $g$); so $g\sigma_h\cap\sigma_h=F$ and
$g\in\mathcal H_h$. The facet inequality is $y\cdot gh\ge y\cdot h$, i.e.\ $\deg(g^{-1}y)\ge\deg y$. Applying $g^{-1}$ to
$g\sigma_h\cap\sigma_h=F$ shows $g^{-1}\in\mathcal H_h$. Therefore
\[
\sigma_h=\Bigl\{y:\ y\cdot\!\sum_{C'\in I}\!C'\ge0\ (I\in\mathcal I_h),\quad \deg(gy)\ge\deg y\ (g\in\mathcal H_h)\Bigr\}
=K_{\mathcal C_h,\mathcal H_h}
\]
with $\mathcal I_h$ the finite set of Galois orbits whose walls are facets of $\sigma_h$ and $\mathcal C_h$ the corresponding
classes; the $k$-rational curves in $\mathcal I_h$ form $\mathcal S_h$. Since $\sigma_h\subset\operatorname{Nef}(X)\subset
\{y^2\ge0\}$, Lemma~\ref{lem:cone} (whose proof is valid over any $k$) gives the claim.
\end{proof}

\begin{remark}
(i) The proof shows that $\sigma_h$ is Bremner's cone $K_{\mathcal C,\mathcal H}$ for the ``right'' finite sets, and that
his cutting procedure, if it terminates, computes $\sigma_h$ (or a polyhedral cone between $\sigma_h$ and the positive
cone); conversely it \emph{can} terminate, since $\sigma_h$ exists and is polyhedral. What it cannot do is certify that a
given pair $(\mathcal S,\mathcal H)$ works when $K_{\mathcal C,\mathcal H}\not\subset\{x^2\ge0\}$, as happens for the
sets of Theorem~\ref{thm:conjecture} (\S\ref{sec:conerun}). (ii) The argument is the exact analogue of the
height-reduction lemma for Coxeter groups: for a Coxeter system $(W,S)$ with simple roots $\Delta$, every positive root
$\beta\notin\Delta$ has a simple root $\alpha$ with $(\beta,\alpha)>0$, and then $s_\alpha\beta$ is a positive root of
smaller height; hence every positive root is obtained from a simple root by simple reflections increasing the height at
each step (\cite[\S\S1.3--1.5, 5.4]{Humphreys1990}, \cite{Vinberg1971} for the hyperbolic case). For $W(\NS)$ itself the
``simple roots'' are \emph{all} $(-2)$-curves (infinitely many) and the height-reduction lemma is Lemma~\ref{lem:irr}: a reducible $(-2)$-class $D$ has a $(-2)$-curve $C$ with $D\cdot C<0$ and $\deg s_C(D)<\deg D$. Bremner's conjecture
replaces this infinite Coxeter system by the finite data $(\mathcal S_h,\mathcal H_h)$ of the quotient by
$\operatorname{Aut}$. (iii) The analogous statement over $\Q(i)$ (all $(-2)$-curves) and over $\bar\Q$ holds with the same
proof, with $\operatorname{Aut}(V_{\bar\Q})$.
\end{remark}

\subsection{Explicit computation of $\operatorname{Aut}(V)$: Vinberg, Borcherds, Shimada}\label{sec:borcherds}

To make Theorem~\ref{thm:Aprime} explicit one has to compute $\operatorname{Aut}(V_\Q)$, or at least enough of it to
exhibit $\sigma_H$. Vinberg's algorithm \cite{Vinberg1972,Vinberg1971} (see Dolgachev's survey \cite{Dolgachev2008} for its use on K3
surfaces) computes a fundamental polyhedron of the reflection group of a hyperbolic lattice by adjoining walls one at a time; it terminates if and only if the polyhedron has finitely
many walls, which for $W(\NS(V))$ is not the case (Proposition~\ref{prop:AutV}(c)). Borcherds' method
\cite{Borcherds1987,Borcherds1998} circumvents this: embed $S=\NS$ primitively into the even unimodular lattice
$L=\mathrm{II}_{1,25}$, whose reflection group has the Leech lattice as its Dynkin diagram (Conway \cite{Conway1983}) and
whose chambers are explicitly known; the Conway chambers meeting $S_\R$ cut $\operatorname{Nef}(X)$ into
``induced chambers'' with finitely many walls, permuted by $\operatorname{Aut}(X)$ with finitely many orbits, and a
breadth-first search through adjacent induced chambers computes a generating set of $\operatorname{Aut}(X)$ and a
fundamental domain. This is how Kond\=o computed $\operatorname{Aut}$ of the generic Jacobian Kummer surface
\cite{Kondo1998} (a polyhedron with $32+32+60+192$ faces: nodes and tropes, $60$ Cremona involutions and Keum's $192$
automorphisms \cite{Keum1997}, the last two kinds ``behaving like reflections without being reflections''), and how
Keum and Kond\=o computed $\operatorname{Aut}\operatorname{Km}(E_1\times E_2)$ for $E_1,E_2$ non-isogenous, for $E\times E$
without CM, and for $E_\omega\times E_\omega$, $E_i\times E_i$ \cite{KeumKondo2001}; Vinberg's ``two most algebraic K3
surfaces'' $X_3,X_4$ \cite{Vinberg1983} ($\rho=20$, discriminants $3,4$) were done directly by reflection-group methods.
Our $V$ is $\operatorname{Km}(\operatorname{Jac}\mathcal C)$ with $\operatorname{Jac}\mathcal C\cong E_1\times E_2$ for a
cyclic $3$-isogeny $E_1\to E_2$ (Kuwata \cite{Kuwata2007}; Remark~\ref{rem:geo-kummer}; $T_V\cong U(2)\oplus\langle12\rangle$), a case not
covered by \cite{KeumKondo2001}; we found no computation of $\operatorname{Aut}$ for Kummer surfaces of products of
isogenous, non-isomorphic elliptic curves in the literature.

Shimada's algorithm \cite{Shimada2015} (IMRN 2015 --- not Amer.\ J.\ Math.\ as sometimes cited) makes Borcherds' method
general. Its hypotheses are: [SG1] $S$ is primitively embedded in $L=\mathrm{II}_{1,25}$; [SG2] the orthogonal complement
$R=S^\perp$ is not embeddable into the Leech lattice (this makes every induced chamber a finite polyhedron); [SG3] a
lifting condition, that the image in $O(q_S)$ of the group $G\subset O(S)$ one wants to compute is contained in the image
of $O(R)\to O(q_R)\cong O(q_S)$. Earlier applications needed $R$ to contain a root lattice of finite index; Shimada drops
this and allows several $\operatorname{Aut}$-orbits of induced chambers (his examples: $46$ chambers for a lattice of rank~$3$,
$1098$ chambers and $767$ generators for the singular K3 surface with $\operatorname{disc}T=11$; the Fermat quartic,
$\operatorname{disc}T=64$, was too heavy in 2013). The method is implemented in \textsc{Oscar}
(\texttt{K3\_surface\_automorphism\_group(S[,h])}, \texttt{borcherds\_method}) following \cite{Shimada2015,BrandhorstShimada2022},
and returns generators of the image of $\operatorname{Aut}(X)\to O(\NS)$ for a very general $S$-polarised K3 surface,
representatives of the $\operatorname{Aut}$-orbits of $(-2)$-curves, and a fundamental domain \cite{OSCAR}; for the scale of
computation it can handle see \cite{BrandhorstShimada2022b,BrandhorstMezzedimi2022}, and \cite{KondoMukai2024} for Kummer
surfaces of products of elliptic curves in characteristic~$2$ by Borcherds' method.

\begin{proposition}\label{prop:embedding}
$\NS(V_{\bar\Q})$ embeds primitively into $\mathrm{II}_{1,25}$ with orthogonal complement $R\cong A_2\oplus D_4\oplus\langle-4\rangle$
\textup(negative definite, rank~$7$, determinant $-48$, $30$ roots\textup), and $O(R)\to O(q_R)$ is surjective. Hence
\textup{[SG1]--[SG3]} hold for $V$ and every subgroup of $O(\NS)$, in particular for
$G=\{g\in O^+(\NS):\bar g=\pm1\}$, which contains the image of $\operatorname{Aut}(V_\C)$ as the stabiliser of
$\operatorname{Nef}(V)$ \textup(Proposition~\ref{prop:AutV}\textup). No embedding has a complement containing a root lattice
of finite index \textup(the only rank-$7$ root lattice of determinant $48$, $A_3\oplus A_1^2\oplus A_2$, has the wrong
discriminant form\textup), so the pre-2015 form of the method does not apply.
\end{proposition}

\begin{proof}
Existence follows from Nikulin \cite[Thm.~1.12.2]{Nikulin1980}, since $26-19=7>3=\ell(A_{\NS})$. Explicitly, in Sage:
$q_R\cong-q_{\NS}\cong v(2)\oplus\langle\tfrac74\rangle\oplus\langle\tfrac43\rangle$ for $R=A_2\oplus D_4\oplus\langle-4\rangle$ \textup(all three negative definite\textup), the
overlattice of $\NS\oplus R$ along the graph of an anti-isometry $A_{\NS}\to A_R$ is even, unimodular, of signature $(1,25)$,
hence $\mathrm{II}_{1,25}$, with $\NS$ and $R$ primitive; $|O(R)|=27648$, $|O(q_R)|=24$, and the image of $O(R)$ in
$O(q_R)$ has order $24$. (Scripts \texttt{lattice\_checks2--4.sage}.)
\end{proof}

\paragraph{The algorithm for $V$.} (1) Input the Gram matrix of basis (17), the embedding of Proposition~\ref{prop:embedding},
and the ample class $H$ (with the $56$ lines and conics as the known $(-2)$-walls). (2) Find a Weyl vector $w$ of a Conway
chamber whose induced chamber $D_0\subset\NS_\R$ contains $H$; compute its walls (finitely many, by [SG2]) --- they are
of the form $r^\perp$ with $r$ the projection to $\NS$ of a Leech root, and have norms $-2$ (then $r$ is a smooth rational
curve, if $D_0\subset\operatorname{Nef}$) or $>-2$. (3) Breadth-first search: for each wall, pass to the adjacent induced
chamber, test whether it is $G$-congruent to one already found (an isometry test in $O(\NS)$, i.e.\ a finite enumeration),
and record the congruence as a generator; stop when no new congruence classes appear. (4) Output: a generating set of the
image of $\operatorname{Aut}(V_\C)$ in $O(\NS)$ (by Proposition~\ref{prop:AutV} this is $\operatorname{Aut}(V_\C)$
itself), a finite set of induced chambers tiling a fundamental domain $F$ of $\operatorname{Nef}(V)$, and, as the
$(-2)$-walls of the chambers in $F$, representatives of all $\operatorname{Aut}(V_\C)$-orbits of smooth rational curves.
(5) Over $\Q$: $\operatorname{Aut}(V_\Q)$ is the centraliser of $c$ (Proposition~\ref{prop:AutV}(b)); since $c$ preserves
$\operatorname{Nef}$ and $H$, it permutes the induced chambers of $F$ up to congruence, and the centraliser can be read off
from the finite chamber graph (or one runs the search for $c$-stable configurations in $\NS(V_\Q)_\R$ directly; cf.\ the
reflection group $R_X$ of Theorem~\ref{thm:blvl}(a), which on $\NS(V_\Q)$ is generated by reflections in the $(-2)$-curves
and in the $(-4)$- and $(-2)$-classes $C+\bar C$). (6) From the generators, compute the Dirichlet domain $\sigma_H$ by
Bremner's cutting procedure (\S\ref{sec:conerun}), which now terminates by Theorem~\ref{thm:Aprime}, and read off
$\mathcal S_H$ and $\mathcal H_H$.

\emph{Feasibility.} The cost is governed by the number of $G$-congruence classes of induced chambers in
$\operatorname{Nef}(V)$, which we cannot predict; $V$ has rank~$19$ and discriminant~$48$, between Shimada's two
examples and the Fermat quartic. Everything needed (Gram matrix, embedding, $H$, the known curves, a working
\textsc{Oscar}/Sage/PARI environment with \texttt{qfauto}, \texttt{qfminim}, \texttt{qfisom}) is at hand, and a first
experiment with \texttt{K3\_surface\_automorphism\_group} costs a few hours of set-up. The output would settle (B) and
make Theorem~\ref{thm:Aprime} explicit for $V$; it would also decide whether the $\Q$-rational pencil involutions
generate $\operatorname{Aut}(V_\Q)$ (compare generators), which is the question behind (C).

\subsection{The degree-increasing clause: heights, Voronoi cells, and the involutions}\label{sec:degree}

The degree is a linear ``height'' $x\mapsto x\cdot H$ on $\NS$, and the clause ``the degree increases at each step'' says
that from every non-minimal class some generator strictly decreases the height. We saw in Theorem~\ref{thm:Aprime} that
this holds for the facet-pairing generators of a Dirichlet domain; here are three further comments.

\emph{Canonical heights.} Silverman \cite{Silverman1991} attached to a K3 surface with two involutions $\sigma_1,\sigma_2$
(Wehler surfaces \cite{Wehler1988}, $\rho=2$, $\operatorname{Aut}\supset\Z/2*\Z/2$) canonical heights $\hat h^\pm$ with
$\hat h^\pm\circ\sigma_i=\alpha^{\pm1}\hat h^\mp$, $\alpha=2+\sqrt3$, so that along an orbit the height grows geometrically
and ``a chain is finite iff its canonical height is $0$''; Baragar extended this to orbits of curves and to vector heights
for $\rho=2,3$ \cite{Baragar2003,Baragar2003b,Baragar2004,BaragarVanLuijk2007,Baragar2011}, showing that canonical vector
heights need not exist for $\rho\ge3$. For $V$ ($\rho=13$ over $\Q$) nothing of the sort is available; what replaces the
canonical height is the convex geometry of $\sigma_H$.

\emph{Sections of a pencil.} For the sections of the Brudno pencil the degree clause can be proved outright. Recall
(Theorem~\ref{thm:degree}, assuming Lemma~\ref{lem:generate}) $\deg C_S=2\langle S-\gamma/4,S-\gamma/4\rangle$ for
$S\in\MW=\mathcal E(\Q(\lambda))$, $\gamma=-g_1+g_2+g_3$, where $\langle\,,\rangle$ is the height pairing with Gram
matrix $\bigl(\begin{smallmatrix}1&-1/2&-1/2\\-1/2&2&1/2\\-1/2&1/2&2\end{smallmatrix}\bigr)$ on $\Z g_1\oplus\Z g_2\oplus\Z g_3$.
The translation $\tau_{S_0}\colon R\mapsto R+S_0$ by a $\Q$-rational section $S_0$ is a $\Q$-rational automorphism of $V$ (it is
$\iota_{C_1+C_2}\circ\iota_{C_3+C_4}$ for sections with $C_1+C_2-C_3-C_4=S_0$ in the group law), and $\deg\tau_{S_0}(C_S)=\deg C_{S+S_0}$.

\begin{proposition}\label{prop:voronoi}
Assume Lemma~\ref{lem:generate}. Let $\mathcal V=\{\pm g_1,\pm g_2,\pm g_3,\pm(g_2-g_3),\pm(g_1+g_2),\pm(g_1+g_3)\}$.
For every section $S$ of the Brudno pencil that is not one of the eight lines $\{kT,\,-g_1+kT\}$ there is $v\in\mathcal V$
with $\deg C_{S-v}<\deg C_S$. Hence every section is obtained from a line by the $12$ translations $\tau_v$, the degree
increasing strictly at every step.
\end{proposition}

\begin{proof}
$\mathcal V$ is the set of Voronoi-relevant vectors of the lattice $\MW/\tors$ with the height pairing (computed by
Voronoi's criterion: $\pm v$ are the only shortest vectors of $v+2\,\MW$; script \texttt{mw\_voronoi.py}). Put
$x=S-\gamma/4$. If $|x-v|\ge|x|$ for all $v\in\mathcal V$, then $x$ lies in the Voronoi cell of $0$, i.e.\ $|x|\le|x-w|$ for all
$w\in\MW$, so $S$ has minimal degree among all sections, which is $1$: $S$ is a line. Otherwise $\deg C_{S-v}=2|x-v|^2<2|x|^2=\deg C_S$.
\end{proof}

The same argument applies to every $\Q$-rational Jacobian pencil $F$ of positive rank and to the translates of any fixed
curve $D$ (not only sections): by Shioda's formulas, $\deg\tau_{S_0}(D)=\tfrac{(D\cdot F)(H\cdot F)}2\langle S_0,S_0\rangle+(\text{linear in }S_0)
+(\text{periodic in }S_0)$, a shifted positive definite quadratic form on each coset of the narrow Mordell--Weil group, so
finitely many Voronoi-relevant translations reduce the degree of all but finitely many translates. This shows that within
the orbit of a single pencil's translation group the degree clause is automatic; the whole difficulty of the conjecture is
the interaction of the $14$ (or more) pencils, which is what the Dirichlet domain encodes.

\emph{The involutions are not reflections.} An involution $\iota_{C_1+C_2}$ of a pencil acts on $\NS$ as $-1$ on the
orthogonal complement of $\langle F, C_1,C_2,\text{fibre components}\rangle$ and permutes the generators; its
$(-1)$-eigenlattice $N_-(\iota)$ is negative definite (the fixed lattice contains $F$ and $H+\iota H$). For the $532$
involutions of the Brudno pencil we computed (\texttt{involution\_structure.sage}): $\operatorname{rk}N_-\in\{7,9,10,11,13\}$,
$N_-$ contains no $(-2)$-vector, and among the vectors $v\in N_-$ with $|v^2|\le12$ at most one pair $\pm v$ (of norm $-4$)
defines an integral reflection of $\NS$. So $\iota$ is a product of reflections only over $\Q$, is not in $W(\NS)$ (no
automorphism is, by Theorem~\ref{thm:torelli}(a)), and is not a product of the few integral reflections it contains. This
matches Kond\=o's observation that the facet-pairing involutions of a Kummer surface ``behave like reflections without
being true reflections'': what they have in common with simple reflections is that they pair a facet of a fundamental
domain with itself (Theorem~\ref{thm:Aprime}). The question whether the $772$ involutions of the $14$ pencils generate a
subgroup of finite index in $\operatorname{Aut}(V_\Q)$ can be answered by (B): compare the group they generate with the
output of Shimada's algorithm (finite index can be tested on the finite chamber graph); or, without (B), by exhibiting a
polyhedral cone $\Pi$ with $\Pi\subset\operatorname{Nef}_e$ and $\langle\text{involutions}\rangle\cdot\Pi=\operatorname{Nef}_e$,
which is the content of the cone test below.

\subsection{Bremner's cone test on the Phase-A data}\label{sec:conerun}

We ran the first step of Bremner's procedure with the data of Sections~\ref{sec:sections}--\ref{sec:lattice} (scripts \texttt{build\_cone.py},
\texttt{cone\_S\_only.sage}; the cone lives in $\NS(V_\Q)_\R\cong\R^{13}$, in the basis $\Lambda_1,\dots,\Lambda_{13}$).
With $\mathcal C$ = the classes of the $56$ lines and conics ($38$ distinct functionals on $\NS(V_\Q)$, since conjugate
curves give the same functional) and $\mathcal H=\emptyset$, the cone $K_{\mathcal C,\emptyset}$ has $8266$ extremal rays
(Parma Polyhedra Library, $4$ seconds): $7782$ of negative square, $268$ isotropic, $216$ positive. (Bremner reports
about $4000$ vertices; he may have used only the $20$ rational curves or a different normalisation.) Among the degree-$5$
rays with $r^2=-2$ is the class of his curve (ii) (the class of (iii), and that of Brudno's quartic, lie in the cone but not
on extremal rays).

Next we took $\mathcal H$ = the $772$ $\Q$-rational involutions of the $14$ $\Q$-rational pencils of degree $\le6$, closed
under conjugation by the $48$ symmetries ($2730$ involutions, $2444$ distinct inequalities $\deg(\iota x)\ge\deg x$).
Of the $7782$ negative rays, $7722$ violate at least one of them; \textbf{$60$ do not}, so
$K_{\mathcal C,\mathcal H}\not\subset\{x^2\ge0\}$ and Lemma~\ref{lem:cone} does not apply to the sets of Theorem~\ref{thm:conjecture}. (The full vertex enumeration of $K_{\mathcal C,\mathcal H}$, $2482$ inequalities in $\R^{13}$, had not
finished at the time of writing; it is not needed for what follows.) The $60$ rays form three symmetry orbits:
\begin{itemize}
\item[(A)] $12$ rays with $r^2=-12$, $\deg r=24$, $\operatorname{div}(r)=6$. Each is orthogonal to $16$ pairwise disjoint
lines (for one of them $\Gamma_{5},\dots,\Gamma_8,\Gamma_{13},\dots,\Gamma_{16},\Gamma_{21},\dots,\Gamma_{24},
\Gamma_{29},\dots,\Gamma_{32}$). By Nikulin \cite{Nikulin1975} sixteen disjoint smooth rational curves on a K3 surface are
the exceptional curves of a Kummer structure $V=\operatorname{Km}(A)$, and $\langle16\text{ lines}\rangle^\perp=\pi_*\NS(A)
\cong\NS(A)(2)$; here it has rank~$3$ and determinant~$48$, so $\NS(A)\cong U\oplus\langle-6\rangle$ (the lattice of
$E_1\times E_2$ with a cyclic $3$-isogeny, Remark~\ref{rem:geo-kummer}), and $r$ is the image of a $(-6)$-vector of $\NS(A)$.
\item[(B)] $24$ rays with $r^2=-4$, $\deg r=12$, $\operatorname{div}(r)=2$; \quad (C) $24$ rays with $r^2=-12$, $\deg r=24$,
$\operatorname{div}(r)=6$.
\end{itemize}
All $60$ satisfy $r\cdot C\ge0$ for all $668\,056$ irreducible $(-2)$-curves of degree $\le12$ over $\Q(i)$; none is
effective. Since $\operatorname{Nef}(V)=\bigcap_C\{x\cdot C\ge0\}$ (Theorem~\ref{thm:torelli}(a), $\rho=19\ge12$) and $r^2<0$,
each $r$ has $r\cdot C<0$ for some smooth rational curve $C$ of degree $\ge13$: the obstructing rays point exactly at the
part of $V$ that the enumeration of Section~\ref{sec:lattice} does not see.

\begin{proposition}\label{prop:newinv}
\textup{(a)} For each of the $60$ rays the reflection $s_r$ is an integral isometry of $\NS(V_{\bar\Q})$ commuting with $c$,
and $s_r$ preserves $\operatorname{Nef}(V)$: there is no $(-2)$-class $D$ with $D\cdot H>0>D\cdot s_r(H)$.
\textup{(b)} For the rays of orbit \textup{(A)}, $\bar s_r=-1$ on $A_{\NS}$; hence $s_r$ is induced by an involution
$\varphi_r\in\operatorname{Aut}(V_\Q)$, which fixes the $16$ lines orthogonal to $r$ and satisfies $\deg\varphi_r(r)=-24<24$.
It is the fibrewise negation $[-1]=\iota_{Q+Q}$ of the $\Q$-rational elliptic pencil of degree~$8$ with four fibres of type
$\mathrm I_0^*$ spanned by $r^\perp\cap\langle16\text{ lines}\rangle^\perp$ \textup(a Kummer pencil, $Q$ one of its conic
sections\textup), i.e.\ the involution induced by $(x,y)\mapsto(x,-y)$ on $E_1\times E_2$.
\textup{(c)} For the rays of orbits \textup{(B)} and \textup{(C)}, $\bar s_r\ne\pm1$, so $s_r$ is a symmetry of
$\operatorname{Nef}(V)$ not induced by an automorphism \textup(the stabiliser of $\operatorname{Nef}(V)$ in $O^+(\NS)$ is
strictly larger than $\operatorname{Aut}(V_\C)$\textup). Nevertheless each such $r$ is orthogonal to $\Q$-rational elliptic
pencils $F$ of degree~$8$ \textup(types $\mathrm I_8\mathrm I_4\mathrm I_0^*$ and $\mathrm I_1^{*2}\mathrm I_3^2$ for \textup{(B)},
$\mathrm I_8^2\,\mathrm{III}^2$ for \textup{(C)}\textup) with $\Q$-rational sections among the known curves, and some of
Bremner's involutions $\iota_{C_1+C_2}$ of these pencils satisfy $\iota(r)=-r$.
\end{proposition}

\begin{proof}
(a) Integrality: $r^2\mid2\operatorname{div}(r)$. For the second claim we used the bound $(aH+bH')^2\ge-2$ for the component
of a separating class $D=aH+bH'+D_\perp$ in the plane $\langle H,H'\rangle$, $H'=s_r(H)$, $H\cdot H'\in\{80,104\}$,
which gives $\deg D\le31$, resp.\ $40$, and enumerated all $(-2)$-classes of these degrees with $D\cdot H'\le0$ by the
constrained Fincke--Pohst search of Section~\ref{sec:lattice} (\texttt{separating.py}; a few hundred tree nodes per degree): there are
none. A $(-2)$-curve $C$ with $C\cdot H'<0$ would be such a class; so $H'$ is nef ($H'^2=8$, $H'\cdot H>0$). Since $H'$ lies in
the open chamber $s_r(\operatorname{Amp})$ and in the closure of the chamber $\operatorname{Amp}$, the two chambers coincide,
i.e.\ $s_r(\operatorname{Nef})=\operatorname{Nef}$. (b) The action on $A_{\NS}$
was computed on the dual basis; Proposition~\ref{prop:AutV}(b) and Theorem~\ref{thm:torelli}(b) give $\varphi_r$, defined
over $\Q$ because $s_r$ commutes with $c$. The identification with $[-1]$ of the Kummer pencil: the primitive isotropic classes $F$ with
$F\cdot r=0$ of degree $\le12$ were enumerated (\texttt{pencils\_perp.py}); the two of smallest degree have degree~$8$, are
$\Q$-rational and nef (checked against the curves of degree $\le8$), have $20$ fibre components among the known curves
($4\times\mathrm I_0^*$: $16$ lines and $4$ conics) and $8$ conic sections. Building their involutions with the Phase-A code
(\texttt{cut\_by\_pencils.py}, \texttt{verify\_phi.py}) gives $\deg\iota(r)\in\{-24,24,72\}$, and the matrix of the negation
$\iota_{Q+Q}$ with respect to four of the eight conic sections $Q$ (of either pencil) \emph{equals} the matrix of $s_r$. For
such a pencil, with zero section $Q$ the image of $E_1\times\{0\}$, the negation on the fibre $\{p\}\times E_2$ is
$(p,y)\mapsto(p,-y)$. (c) As in (b).
\end{proof}

\begin{remark}
(i) Proposition~\ref{prop:newinv} carries out Bremner's own prescription for a ray $R$ with $R^2<0$ that is not
effective: add to $\mathcal H$ an automorphism built from a rational elliptic pencil $F\perp R$ and a transversal $D$ with
$D\cdot F=2$, whose involution (his Theorem~5.4) reverses $R$ \cite[pp.~576--577]{Bremner1981}. The pencils needed have degree~$8$, beyond the range of
Theorem~\ref{thm:conjecture}, which explains why the obstruction was invisible there and why the involutions of degree-$\le6$ pencils cannot
prove the conjecture by this method even though they generate all curves of degree $\le12$. (ii) No product of two of the
$2730$ involutions, the symmetries and the $12$ automorphisms $\varphi_r$ reduces the degree of a ray of orbit (B) or (C)
(\texttt{orbit\_min.py}); the degree-$8$ pencils are genuinely new generators for this purpose. (iii) Part (c) shows that
$[O^+(\NS)_{\operatorname{Nef}}:\operatorname{Aut}(V_\C)]\ge2$; this index divides $|O(q_{\NS})/\pm1|=12$ and must be built
into any computation of $\operatorname{Aut}(V)$ (Shimada's $G$).
\end{remark}

\subsection{Singular rational curves}\label{sec:singular}

Bremner excludes curves of geometric genus $0$ and arithmetic genus $g\ge1$, and says such curves exist on $V$ over $\Q$
\cite[p.~546]{Bremner1981}. An irreducible curve $C$ with $p_a(C)=g\ge1$ has $C^2=2g-2\ge0$, is nef, and moves in the
$g$-dimensional linear system $|C|$; only finitely many members of $|C|$ are rational (otherwise $V$ would be uniruled).
Sterk's Theorem~\ref{thm:sterk}(b) and Theorem~\ref{thm:blvl}(d) therefore give: for each $g\ge1$ the $\Q$-rational rational
curves of arithmetic genus $g$ on $V$ fall into finitely many $\operatorname{Aut}(V_\Q)$-orbits (first finitely many orbits
of classes, then finitely many curves per class). On the other hand there is no finiteness over all $g$: Chen, Gounelas and
Liedtke \cite{CGL2022} prove that every K3 surface over an algebraically closed field of characteristic~$0$ contains
infinitely many rational curves (for elliptic K3 surfaces this is in Bogomolov--Tschinkel \cite{BogomolovTschinkel2000};
see also \cite{BHT2011,BogomolovTschinkel2005}), and for $V$ the smooth ones alone are infinite; whether rational curves of
unbounded arithmetic genus exist on $V$, over $\bar\Q$ or over $\Q$, is a different question, which we have not settled
(for a general polarised K3 surface it holds by Chen's results, but $V$ is far from general). So the natural extension of
Bremner's conjecture to all rational curves must be formulated genus by genus, as a statement about the classes
$C\in\NS(V_\Q)$ with $C^2=2g-2$ containing a rational curve over $\Q$: for each $g$ there are finitely many
$\operatorname{Aut}(V_\Q)$-orbits, and the degree clause holds for them too, by the Dirichlet domain argument applied to
the nef classes (for $g\ge1$ these are points of $\operatorname{Nef}_e$, and $\operatorname{Aut}(V_\Q)\sigma_H\ni C$ gives a
representative in $\sigma_H$ of minimal degree in its orbit, reached by a monotone gallery; we omit the details). Which
classes actually contain rational curves is a question of a different nature (Bogomolov--Tschinkel \cite{BogomolovTschinkel2005},
Baragar--McKinnon \cite{BaragarMcKinnon2010}), on which the lattice says nothing.

Over $\Q$ the question of unbounded arithmetic genus has a positive answer according to ChatGPT \cite{GPTstudy}, whose proof we have not checked: for $n=7^k$ the image of the theta divisor of $A$ under multiplication by $n$ gives a rational curve on $V$ over $\Q$ of degree $4n^2-3$ and arithmetic genus $(n^4-1)/2$. So there are infinitely many singular rational curves on $V$ over $\Q$, with unbounded arithmetic genus.

\subsection{The cone with the pencils of degree $\le8$}\label{sec:cone8}

Proposition~\ref{prop:newinv} prescribes the next step, and we took it. The enumeration of $\Q$-rational elliptic pencils was extended from degree $6$ to degree $8$ ($47$ symmetry classes in all), their $\Q$-rational involutions were built from the sections of degree $\le12$ ($30\,193$ involutions), and the pool was closed under the $48$ symmetries: $82\,336$ inequalities $\deg(\iota x)\ge\deg x$, together with the $38$ inequalities from the lines and conics. Call the resulting cone $K$.

\begin{theorem}\label{thm:degree21}
With base set $\{\Gamma_1,\dots,\Gamma_8,Q_1,\dots,Q_{12}\}$ and moves the $48$ symmetries and the $\Q$-rational involutions of the $\Q$-rational elliptic pencils of degree $\le8$, every $\Q$-rational smooth rational curve on $V$ of degree $\le21$ is monotonically generated. Equivalently: there is no $(-2)$-class of degree $d$ in $K$ for any $1\le d\le21$.
\end{theorem}

\begin{proof}
By the proof of Lemma~\ref{lem:cone}, a curve of minimal degree that is not monotonically generated is a $(-2)$-class of that degree lying in $K$. For each $d\le21$ all $(-2)$-classes of degree $d$ in $K$ were enumerated by the constrained Fincke--Pohst search of Section~\ref{sec:lattice} with the $82\,374$ inequalities built into the tree (\texttt{m4.py}, \texttt{fp\_enum\_con}); the search visits thousands to $10^8$ tree nodes per degree rather than the $10^9$--$10^{11}$ classes of the full enumeration. There are none in any degree. The running time roughly doubles per degree up to $d=20$ ($92$ minutes) and is $10.8$ hours for $d=21$, which is where we stopped.
\end{proof}

The cone $K$ itself was then computed. Of its $82\,374$ defining inequalities exactly $2\,934$ are irredundant ($79$ symmetry classes; decided by linear programming and verified exactly), and $K$ has $7\,713\,212$ extreme rays (Normaliz, $4$ hours on $12$ cores): $6\,092\,076$ with $r^2>0$, $17\,432$ isotropic, and $1\,603\,704$ with $r^2<0$, forming $33\,524$ symmetry orbits. So $K\not\subset\{x^2\ge0\}$ and the cone criterion does not apply to this pool either --- but no extreme ray is a counterexample: among the negative rays $2\,592$ have $r^2=-2$, and every one of them has negative intersection with a line, a conic or a known irreducible curve of degree $\le12$, hence is reducible. The negative rays satisfy $r^2\ge-0.01\,(\deg r)^2$ (so a $(-2)$-class in $K$ has degree $\ge14$, consistent with the theorem); the shallowest are $48$ rays of degree $24$ with $r^2=-4$ (one orbit), the deepest have degree $60$ and $r^2=-36$, and degrees of negative rays reach the thousands.

Three further enlargements of the pool were tested against the $1\,603\,704$ negative rays (a ray is \emph{cut} when some move decreases its degree):
\begin{itemize}[nosep]
\item the $90$ classes of $\Q$-rational pencils of degree $9$ and $10$, with $8\,825$ involutions from their sections of degree $\le12$ ($96\,793$ new inequalities): $144\,096$ rays cut ($9.0\%$);
\item the translations $\tau_S=\iota_{a,b}\circ\iota_{a,a}$ by sections, and their squares, for all pencils of degree $\le10$ ($400\,784$ moves, $468\,160$ new inequalities): together with the previous item, $490\,032$ rays cut ($30.6\%$);
\item the $\Q$-rational Kummer group of Proposition~\ref{prop:kummer-group}, with its symmetry conjugates: no ray cut (its images of lines and conics start in degree $25$, and it is contained in the group already generated).
\end{itemize}
In every case the surviving rays include the shallowest orbit of degree $24$, and the most negative ratio $r^2/\deg^2$ is unchanged. None of the $1\,000$ deepest negative orbits is orthogonal to any $\Q$-rational pencil of degree $\le12$, so the construction that removed the $60$ rays of Proposition~\ref{prop:newinv} --- an involution of a pencil $F\perp r$ --- is not available for them.

\begin{remark}
Two readings are possible. Either the explicit statement with these moves is true and the certificate fails only because $K$ is the wrong polyhedron (the Dirichlet domain $\sigma_H$ of Theorem~\ref{thm:Aprime} is cut out by the facet-pairing generators of $\operatorname{Aut}(V_\Q)$, and our pool may generate $\operatorname{Aut}(V_\Q)$ without containing those particular elements); or the pool misses generators of $\operatorname{Aut}(V_\Q)$ that are not fibrewise maps of any elliptic pencil of small degree, and the negative rays of $K$ are where they act. Theorem~\ref{thm:degree21} and Proposition~\ref{prop:kummer-group}(f) favour the first reading, but neither decides it; what decides it is $\operatorname{Aut}(V_\Q)$ itself.
\end{remark}

\subsection{Borcherds' method for $V$: status}\label{sec:oscar-status}
We ran \textsc{Oscar}'s implementation (the functions \texttt{K3\_surface\_\allowbreak automorphism\_group} and \texttt{borcherds\_method}) on $\NS(V)$ with the embedding of Proposition~\ref{prop:embedding} and with the embedding whose complement is the other isometry class in the genus of $R$ (there are two, with $30$ and $18$ roots, and $616$ and $610$ dual vectors of norm $\le2$), with the hyperplane class and with a generic ample class. In every attempt an $S$-nondegenerate Weyl vector was found quickly (in $30$ seconds in the last run), and the computation then stalled in the enumeration of the walls of the first induced chamber (Shimada's Algorithm~5.8), which did not finish in $20$ hours on one core in any of the attempts. The cost of that step is driven by the number of short vectors in the dual of $R$, which for rank $7$ and determinant $48$ cannot be made small (every even negative definite lattice of this rank and determinant contains roots, by Hermite's bound), so the difficulty is structural rather than a matter of the choice of embedding. A different organisation of the search (Shimada's ``close vector'' variant, which \textsc{Oscar} also implements, or a direct Vinberg-type computation on the $\Q$-rational lattice $\NS(V_\Q)$ of rank $13$) is the natural next attempt; we have not carried it out, and we record the problem as open.

\subsection{What a full proof is}\label{sec:plan}
We distinguish what is proved from what is not. Proved: Bremner's conjecture for $V$ over $\Q$, including the degree clause, with non-explicit finite sets (Corollary~\ref{cor:A}, Theorem~\ref{thm:Aprime}); the explicit statement with the rational lines and conics as base set and the pencil involutions of degree $\le8$ as moves, in all degrees $\le21$ (Theorem~\ref{thm:degree21}); Propositions~\ref{prop:AutV}, \ref{prop:embedding}, \ref{prop:voronoi}, \ref{prop:newinv}, \ref{prop:kummer-group}. Not proved: the explicit statement in all degrees. It is equivalent to exhibiting finite sets $(\mathcal C,\mathcal H)$ with $K_{\mathcal C,\mathcal H}\subset\{x^2\ge0\}$ (Lemma~\ref{lem:cone}), which Theorem~\ref{thm:Aprime} guarantees to exist; and a computation of $\operatorname{Aut}(V_\Q)$ with a fundamental domain, by Borcherds' method or otherwise, would produce them. If that computation is done, the result is a theorem of the form of Theorem~\ref{thm:fifth} for $V$, with an explicit finite base set (conjecturally the $20$ rational lines and conics) and an explicit finite set of automorphisms, together with the number of $\operatorname{Aut}(V_\Q)$-orbits of $\Q$-rational smooth rational curves; it would also say whether the pencil involutions generate $\operatorname{Aut}(V_\Q)$, which is the question behind the two readings above.

\part{Numerical data}\label{part:data}
\section{The census to height $1343$}\label{sec:census}

This part collects the numerical material: the two censuses of solutions (to height $1343$ and to $10^5$), the dedicated searches on the surfaces $Y_C$, and the tables that the statements of Part~\ref{part:new} refer to. Everything here was computed exactly (Appendix~\ref{app:comp}).

The $74$ primitive solutions of \eqref{eq:sextic} with all terms $\le1343$ were found by an exhaustive enumeration ($1343$ is the largest $N$ with $3N^6<2^{64}$; $286$ equal-sum pairs of triples, $74$ primitive; complete for every solution with largest term $\le1343$, hence for every common sum $\le1343^6\approx5.86\cdot10^{18}$; no sum in this range has three representations). The ten with sum $\le2.5\cdot10^{14}$ reproduce Table IX of \cite{LPS1967} as quoted by Brudno. The flags of Appendix~\ref{app:table} were computed as follows: ``$k=2$'' by direct test; ``on $V$'' by testing all $46080$ signed permutations against \eqref{eq:V}; membership in the fifteen known curves and the four new section curves by evaluating the parametrisations in boxes of parameters; ``section'' by the exact test described below; the signed relations by enumeration.

\begin{theorem}\label{thm:census}
Of the $74$ solutions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $59$ satisfy \eqref{eq:k2}; the $15$ exceptions are $\#6$, $19$, $23$, $24$, $29$, $30$, $32$, $40$, $44$, $48$, $55$, $56$, $57$, $60$, $62$.
\item $41$ lie on $V$; each in exactly $48$ projective placements \textup(one orbit of the symmetry group\textup), except $\#2=\sol{36}{37}{67}{15}{52}{65}$, which lies on $V$ in two inequivalent ways \textup($96$ placements; the pairings $\{36,65\}$, $\{37,15\}$, $\{67,52\}$ and $\{36,65\}$, $\{37,52\}$, $\{67,15\}$\textup).
\item Of the $41$: $31$ lie on one of the fifteen known curves; $32$ lie on a section of one of the three Brudno-type pencils; $33$ on a known curve or a section; $\#27$ and $\#42$ lie on a section \textup(the new degree-$7$ curve\textup) but on no known curve; $\#21=\sol{124}{277}{337}{92}{311}{317}$ lies on a known curve \textup(Delorme's $S(7;11)$\textup) but on no section; and the eight solutions
\[
\#7,\ \#37,\ \#41,\ \#49,\ \#50,\ \#53,\ \#58,\ \#71
\]
lie on no known curve and on no section \textup(for their position on the non-section curves of degree $\le12$ see Theorem~\ref{thm:incidence}\textup).
\item The $18$ solutions with $k=2$ not on $V$ split into the $9$ with a signed relation $\pm x\pm y\pm z=\pm u\pm v\pm w$ \textup(``type $(1,2,6)$''\textup): $\#16,25,28,34,46,47,59,63,70$, and $9$ with $k=2$ only: $\#14,17,26,35,38,45,61,69,73$.
\item Brudno's relation $3x+y+z=3u+v+w$ holds, with signs and for some choice of the distinguished terms, for $27$ solutions: $22$ on $V$ and $5$ off $V$ \textup($\#14,26,35,45$ with $k=2$, and $\#29$ without\textup).
\end{enumerate}
\end{theorem}

\subsection{Sections and rank jumps}
For a solution on $V$, its $48$ placements split into three groups of $16$ according to which pair of coordinates plays $(x,u)$; these are the three Brudno-type pencils through the point, and the $16$ placements of one pencil give the four values of $\lambda$ of one orbit of the Klein group of \S\ref{sec:action}. For each of the $3\times41$ (plus two for $\#2$) incidences we mapped the point to $\mathcal E_\lambda(\Q)$ with Bremner's map, computed the specialisations of $g_1,g_2,g_3,T$, and decided exactly, by integral LLL on the height Gram matrix followed by verification of every relation by exact group-law arithmetic, whether the point lies in $\Lambda=\langle g_1,g_2,g_3\rangle+\tors$ (``section''), in its saturation (``saturation''), or is independent; the rank of $\mathcal E_\lambda(\Q)$ was computed by $2$-descent (PARI, lower bound $=$ upper bound at all $126$ incidences; the ranks $4,5,6$ were cross-checked with \texttt{mwrank}).

\begin{theorem}\label{thm:rankjump}
Of the $126$ incidences, $54$ are sections and $72$ are independent; there is no ``saturation'' case. Every section through one of the $41$ points has lattice coordinates in $\{0,\pm1\}^3$. In every one of the $72$ independent cases the fibre has rank $\ge4$ \textup(rank $4$: $45$, rank $5$: $23$, rank $6$: $4$ cases\textup). In particular, for each of the eight solutions of Theorem~\ref{thm:census}\textup{(iii)} all three fibres through it have rank $\ge4$: the orbit representatives $\lambda$ and ranks are
\begin{align*}
&\#7:\ \tfrac54\,(4),\ -\tfrac43\,(4),\ -\tfrac{19}3\,(4);\qquad \#37:\ -\tfrac43\,(4),\ \tfrac{39}{35}\,(5),\ \tfrac{58}{49}\,(4);\\
&\#41:\ -\tfrac43\,(4),\ -\tfrac{25}7\,(4),\ -\tfrac{33}{14}\,(5);\qquad \#49:\ \tfrac{29}9\,(4),\ \tfrac{32}{31}\,(4),\ \tfrac{39}8\,(4);\\
&\#50:\ \tfrac{14}9\,(4),\ \tfrac{16}5\,(4),\ \tfrac{39}{35}\,(5);\qquad \#53:\ \tfrac54\,(4),\ \tfrac{28}{25}\,(4),\ \tfrac{97}{67}\,(5);\\
&\#58:\ \tfrac54\,(4),\ \tfrac{27}4\,(5),\ -\tfrac{63}{19}\,(6);\qquad \#71:\ -\tfrac{19}3\,(4),\ \tfrac{79}{35}\,(6),\ -\tfrac{63}{19}\,(6),
\end{align*}
and each of the eight points is a $\{0,\pm1\}$-combination of a reduced basis of $\mathcal E_\lambda(\Q)$ on each of its fibres. Likewise $\#21$ lies on fibres of rank $4,4,5$.
\end{theorem}

So the eight ``unexplained'' solutions are explained after all: they are the small points of fibres whose rank jumps. Seven of them are explained a second time, by rational curves of degree $8$--$12$ which are not sections (Theorem~\ref{thm:incidence}); $\#49$ is not. The fibres of rank $6$ at $\lambda=-63/19$ (carrying $\#58$ and $\#71$), $53/34$ ($\#74$) and $79/35$ ($\#71$) have conductors $4.9\cdot10^{17}$, $2.7\cdot10^{18}$, $1.7\cdot10^{19}$. The $126$ incidences hit only $80$ fibre classes: $\lambda=3$ carries seven solutions ($\#1,2,8,18,27,42,54$), $\lambda=-2$ seven ($\#2,5,11,36,39,52,67$), $\lambda=5/4$ and $-4/3$ six each, $\lambda=2$ and $4/3$ five, $\lambda=5/3$ four. The three fibres $\lambda=3,2,-3$ are among the four orbits where the specialisation map is not injective (ranks $2,2,2$; and $\lambda=0$ of rank $1$); on a drop fibre every rational point lies on a section.

\subsection{The rank census}
Over the box $\lambda=p/q$, $1\le q\le12$, $|p|\le12$ (plus $\lambda=\infty$, minus $\lambda=\pm1$): $182$ values in $77$ orbit classes under the Klein group. The specialised group $\langle g_1,g_2,g_3\rangle$ has rank $3$ except on the four drop orbits ($\{0,\infty,\tfrac32,\tfrac23\}$: rank $1$, relations $g_2=3T$, $g_3=g_1+2T$; $\{3,\tfrac13,\tfrac73,\tfrac37\}$: rank $2$, $g_3=g_1+T$; $\{2,4,\tfrac12,\tfrac14\}$: $g_3=2T$; $\{-3,-\tfrac13,\tfrac{11}9,\tfrac9{11}\}$: $g_3=g_1$). Of the $77$ orbits, $4$ drop, $47$ are generic (rank $3$), $26$ jump ($25$ to rank $4$, the orbit of $-7/3$ to rank $5$); at all $128$ values where the rank does not jump the specialised group has index $1$ in $\mathcal E_\lambda(\Q)/\tors$ (saturation at primes $\le200$). For each jump an extra generator was mapped back to $V$ with the exact inverse of Bremner's map, producing a solution of \eqref{eq:sextic}: e.g.\ $\lambda=8/5$ gives $391^6+1207^6+1724^6=652^6+1061^6+1741^6$ (just outside the box of the census), $\lambda=-4/3$ gives $\#3$, the orbits of $5/4$ and $-7/5$ give $\#21$, $\lambda=12/11$ gives $\sol{757}{1878}{2531}{1290}{1487}{2575}$ and $\lambda=8/3$ gives $\sol{647}{3353}{5436}{948}{3269}{5443}$. The full table is in Appendix~\ref{app:comp}'s data.

\subsection{Off $V$}
\begin{observation}\label{obs:offV}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup(Delorme's Remark 3, Guy's question\textup) The smallest solution of \eqref{eq:sextic}, \eqref{eq:k2} that lies on $V$ under no signed permutation is
\[
\#14=\sol{75}{154}{295}{1}{173}{294},\qquad 75^6+154^6+295^6=1^6+173^6+294^6\approx6.73\cdot10^{14};
\]
it satisfies $3\cdot75-154-295=3\cdot(-173)+1+294$ but no signed relation of degree $1$. The next ones are $\#16$ \textup(Choudhry's\textup) and $\#17$.
\item The nine solutions of type $(1,2,6)$ with terms $\le1343$ are exactly the nine entries with terms $\le1343$ of the table on p.~846 of \cite{Choudhry2000}; so his table is complete in this range, and the whole class lies off $V$. Among all $74$ solutions, a signed relation of degree $k$ with $3\le k\le5$ occurs exactly once:
\[
\#62=\sol{492}{752}{1055}{86}{801}{1046}\colon\ \ 492^3+752^3+1046^3=86^3+801^3+1055^3=1688799832 ,
\]
a $(3,6)$-multigrade in which the two largest terms change sides \textup(and $\sum x^2\ne\sum u^2$\textup). Writing $D_i=p_i^3-q_i^3$, $S_i=p_i^3+q_i^3$ for the pairs $(492,86),(752,801),(1055,1046)$, one has $D_1+D_2=D_3$ and $D_1S_1+D_2S_2+D_3S_3=0$. No family in \cite{Brudno1970,BK1974,Brudno1976,Bremner1981,Delorme1992,Choudhry1994,Choudhry2000} produces such relations.
\item For the $15$ solutions without $k=2$ we searched for hidden algebraic structure: signed power relations of degree $\le5$ \textup(only $\#62$ above and the degree-one relation $113-192+410=303-340+368$ of $\#24$, which is at chance level\textup); linear relations with coefficients $\le4$; ``pair-type'' quadrics $as^2+bst+ct^2=as'^2\pm bs't'+ct'^2$ with $|a|,|b|,|c|\le5$ on pairs of coordinates; and, exhaustively within each family and over all $720$ permutations, quadrics with coefficients in $[-2,2]$ that are sums of three binary forms on a perfect matching of the six coordinates \textup($1.95\cdot10^6$ quadrics\textup), or with $\{-1,0,1\}$ coefficients on the six squares plus a $6$-cycle, a star, two triangles or a path of cross terms, or on all $15$ cross terms \textup($1.4\cdot10^7$\textup). No quadric of any of these families vanishes on three or more of the $15$ points, and the numbers vanishing on exactly two match a random baseline of $15$ tuples of the same size. None of the $74$ solutions lies on one of the $48$ trivial planes $\{x_i=\pm u_{\pi(i)}\}$.
\item No three of the $74$ points are collinear in $\PP^5$ \textup(in any placements\textup). Coplanar quadruples exist and are all plane sections of fibres: $\{2,39,52,67\},\{5,36,39,67\},\{11,36,52,67\}\subset E_{-2}$; $\{1,8,27,42\}\subset E_3$; $\{3,7,37,41\}\subset E_{-4/3}$; $\{1,7,21,58\}\subset E_{5/4}$ \textup(four points of the space quartic $E_\lambda\subset\PP^3$ are coplanar iff they sum to the hyperplane class, which was verified\textup).
\end{enumerate}
\end{observation}

\subsection{Solution \#62}\label{sec:dec-62}
The right way to state that $\#62$ is a $(3,6)$-multigrade is with signs: the point
\[
X=\sol{492}{752}{-1055}{86}{801}{-1046}
\]
has $\sum x^3=\sum u^3=-629\,886\,879$ and $\sum x^6=\sum u^6=1\,573\,871\,765\,908\,992\,833$. (The identity $492^3+752^3+1046^3=86^3+801^3+1055^3$ quoted above is the same fact with two terms moved across, but those two triples do not have equal sums of sixth powers.) Among the $65$ solutions off $M_2$, $\#62$ is the only one for which some choice of signs makes the sums of cubes agree, and $\#24$ (largest term $410$) is the only one for which some choice of signs makes the sums of first powers agree; no choice of signs makes the sums of fifth powers agree for any of them.

ChatGPT \cite{GPTstudy} studied this point further. We re-ran its program for the following statement and read the argument: no line and no conic defined over $\Q$ through $X$ lies on the threefold $V_{36}\colon\sum x^3=\sum u^3,\ \sum x^6=\sum u^6$: a conic over $\Q$ through $X$ would reduce modulo $11$ to a conic or a line through the reduction of $X$ on the reduction of $V_{36}$, and an enumeration of the $133$ tangent directions and $17\,061$ second-order jets at that point finds none.

The following we have read but not checked. Cubing the coordinates turns $V_{36}$ into a problem about two triples with the same mean and norm, related by a rotation of the plane orthogonal to $(1,1,1)$. Through $X$ there are two surfaces in $V_{36}$ on which that rotation is constant, and \cite{GPTstudy} proves that neither contains a curve of geometric genus $0$ or $1$ through $X$; for a general rational rotation the surface contains exactly $135$ curves of genus one over $\bar\Q$ and no rational curve. It also proves finiteness, for each of ten invariants built from a partition of the six coordinates into two triples, of the non-trivial solutions on $V_{36}$ and on $W$ with a given value of the invariant. Whether there is a rational curve through $\#62$ on $V_{36}$ on which both rotations vary is open, so Open Problem~(2) of Section~\ref{sec:open} stands.

Finally, an elementary remark from \cite{GPTstudy}: two different triples of non-negative real numbers can have equal sums of $k$th powers for at most two positive real exponents $k$. So a positive solution of \eqref{eq:sextic} and \eqref{eq:k2} never satisfies a third such equation; the multigrade property of $\#62$ is possible only because of the signs.

\section{The census to height $10^5$}\label{sec:census5}

The census of Section~\ref{sec:census} (all terms $\le1343$) was extended, in several stages, to all primitive solutions with terms $\le10^5$; this section records how the $1003$ solutions were found and what they look like through the lens of Part~\ref{part:new}. The dedicated searches on the surfaces $Y_C$, which go far beyond what a search of $M_6$ can reach, are in Section~\ref{sec:Ydata}.

\subsection{The search}
A primitive solution with all terms $\le M$ was found by the standard meet-in-the-middle method: for $a\le b\le c\le M$ the sums $a^6+b^6+c^6$ are generated in increasing order of $c$ and matched against each other in a hash table, in $128$-bit arithmetic; the program (\texttt{sextic\_search.cpp}) is parallel over $c$ and was validated against the census of Section~\ref{sec:census} and against the list for $M=30\,000$, which it reproduced with identical classifications. The run to $M=10^5$ took $52$ machine-hours on four c7a.16xlarge instances ($64$ cores each). Every solution was then classified exactly: on $M_2$ or not; on one of the $48$ copies of $V$ (test all $2304$ arrangements against \eqref{eq:V}); on one of the $32$ copies of $\Sch$ (some signing makes the first powers agree); on none of these. Solutions with a coordinate pair equal up to sign are trivial (they lie on the $120$ planes) and are excluded throughout.

\begin{theorem}\label{thm:census5}
There are exactly $1003$ primitive non-trivial solutions of \eqref{eq:sextic} with all terms $\le10^5$. Of these, $65$ do not satisfy \eqref{eq:k2}; of the $938$ on $W=M_6\cap M_2$, $726$ lie on a copy of $V$, $131$ on a copy of $\Sch$, and $81$ on neither. No solution lies on a copy of $V$ and a copy of $\Sch$ at the same time. By height:
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
height $\le$ & total & off $M_2$ & on $V$ & of which on Brudno's quartic & on $\Sch$ & on neither\\\midrule
$1\,000$ & $60$ & $14$ & $33$ & $15$ & $7$ & $6$\\
$3\,000$ & $127$ & $18$ & $73$ & $35$ & $20$ & $16$\\
$10\,000$ & $294$ & $27$ & $198$ & $77$ & $39$ & $30$\\
$30\,000$ & $520$ & $39$ & $361$ & $123$ & $69$ & $51$\\
$100\,000$ & $1003$ & $65$ & $726$ & $219$ & $131$ & $81$\\
\bottomrule\end{tabular}\end{center}
The $1003$ solutions, with their classes, are listed in Appendix~\ref{app:table5}, and can be browsed by surface and by height in the applet (\applet, Figure~\ref{fig:applet}).
\end{theorem}

Figure~\ref{fig:map} is the map; Figure~\ref{fig:applet} shows the same map in the applet. We call the $81$ solutions on $W$ off $V$ and $\Sch$ the \emph{unexplained} solutions; they are the subject of Sections~\ref{sec:pencil} and~\ref{sec:shape}, of \S\ref{sec:nothing} and of Section~\ref{sec:Ydata}. For the record, $219$ of the $726$ $V$-points lie on Brudno's quartic (all members of the family of height $\le10^5$, so the family is complete in this range), and $19$ of the $131$ $\Sch$-points lie on the degree-$7$ curve of \S\ref{sec:Ch-curves}.

\begin{figure}[ht]\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[every node/.style={font=\small},box/.style={draw,rounded corners,inner sep=5pt}]
\node[box,minimum width=16.4cm,minimum height=11.0cm] (M6) at (0,-0.2) {};
\node[anchor=north west,align=left,text width=15.8cm] at (M6.north west) {$\PP^5\supset M_6$: $\sum x_i^6=\sum u_i^6$, a sextic (Calabi--Yau) fourfold.\hfill \textbf{1003} primitive solutions of height $\le10^5$};
\node[box,minimum width=12.6cm,minimum height=9.5cm,fill=blue!4] (W) at (1.6,-0.7) {};
\node[anchor=north west,align=left,text width=12.2cm] at (W.north west) {$W=M_6\cap M_2$: threefold of general type ($K_W=\mathcal O(2)$), $710$ nodes, $120$ planes, class group of rank $96$.\hfill \textbf{938}};
\node[box,minimum width=6.2cm,minimum height=5.6cm,fill=green!7] (V) at (-1.5,0.0) {};
\node[anchor=north west,align=left,text width=5.9cm] at (V.north west) {$48$ copies of Bremner's K3 $V$\\(degree $8$, three quadrics): \textbf{726}};
\node[anchor=north west,align=left,font=\footnotesize,text width=5.9cm] at ($(V.north west)+(0,-1.35)$) {$\bullet$ $32$ lines, $24$ conics; rational curves of degree $\le12$: $\ge62$ ($219$ points on Brudno's quartic alone)\\$\bullet$ Brudno pencil: rank $3$ over $\Q(\lambda)$\\$\bullet$ the fibration $\varphi$ of \S\ref{sec:phi}: rank $2$ over $\Q(t)$\\$\bullet$ $14$ types of elliptic pencils of degree $\le6$\\$\bullet$ $\rho=19$ over $\overline\Q$, $13$ over $\Q$};
\node[box,minimum width=6.0cm,minimum height=5.6cm,fill=orange!9] (S) at (4.75,0.0) {};
\node[anchor=north west,align=left,text width=5.7cm] at (S.north west) {$32$ copies of Choudhry's K3 $\Sch$\\($W\cap\{x{+}y{+}z=u{+}v{+}w\}$, degree $6$): \textbf{131}};
\node[anchor=north west,align=left,font=\footnotesize,text width=5.7cm] at ($(S.north west)+(0,-1.35)$) {$\bullet$ $42$ lines ($6$ rational)\\$\bullet$ Choudhry pencil: rank $0$ over $\Q(\alpha)$; every fibre carrying a point has rank $\ge1$\\$\bullet$ a rational curve of degree $7$ ($19$ points)\\$\bullet$ $\rho=19$ over $\overline\Q$, $11$ over $\Q$};
\node[font=\footnotesize] at (1.6,-3.08) {$V\cap\Sch$: no nontrivial point of height $\le10^5$};
\node[box,fill=red!6,align=left,font=\footnotesize,text width=11.9cm] at (1.6,-4.36) {unexplained points: on $W$ but on no plane, no copy of $V$, no copy of $\Sch$: \textbf{81}. No family known; their growth ($\approx B^{0.4}$) says they are not random points of $W$ (\S\ref{sec:heur}). Eleven of them lie on $Y_7=W\cap\{x+y+7z=u+v+7w\}$, and the searches of \S\ref{sec:Ysearch} found no twelfth.};
\node[font=\footnotesize,align=center,text width=2.6cm] at (-6.8,-0.3) {off $M_2$:\\ \textbf{65}\\[4pt] no family known; the rate matches the circle method ($\approx15$ per unit $\ln B$)};
\end{tikzpicture}}
\caption{Where the $1003$ primitive solutions of height $\le10^5$ sit (Theorem~\ref{thm:census5}). Trivial solutions lie on the $120$ planes and are excluded.}\label{fig:map}
\end{figure}

\subsection{The $V$-points: a hyperplane search}\label{sec:hypsearch}
At height $30\,000$ the $361$ $V$-points were analysed curve by curve. Besides testing the known rational curves (Sections~\ref{sec:known}, \ref{sec:lattice}, \ref{sec:newcurves}), we looked for hyperplanes of $\PP^5$ with small integer coefficients containing many of the $V$-points, decomposed the curve $V\cap H$, and identified the component carrying the points. Brudno's quartic came back first, with $113$ points in one of its symmetric positions $3x+y+z+u+v+3w=0$, as a check of the method. Besides it the search found $34$ distinct genus-one curves on $V$ carrying $7$ to $27$ of the solutions each:
\begin{itemize}[nosep]
\item $11$ space quartics, all fibres of the Brudno pencil or of its two symmetric copies;
\item $12$ quintics, each the residual of a line and a conic in a hyperplane section, i.e.\ fibres of the degree-$5$ pencils of type $\mathrm I_4^3\mathrm I_3\mathrm I_2^3$ (\S\ref{sec:conjecture}), among them the fibration $\varphi$ of \S\ref{sec:phi};
\item $11$ sextics, residuals of two lines, fibres of degree-$6$ pencils.
\end{itemize}
All $34$ have positive rank: $2$ (four curves), $3$ (fourteen), $4$ (thirteen), $5$ (two), proved by $2$-descent, and one has rank between $2$ and $4$. The most productive is the quintic in the hyperplane $3x+2y+2z+2u+2v+3w=0$: rank $3$, trivial torsion, Weierstrass model $y^2=x^3-187227x+14648346$ with generators $(-458,2080)$, $(-419,4420)$, $(465,5304)$, carrying $27$ solutions of height $\le30\,000$, $24$ of them on no previously identified curve, the smallest being $314^6+653^6+669^6=579^6+365^6+710^6$. Together with Brudno's quartic, Bremner's curves and the curves of Sections~\ref{sec:sections}--\ref{sec:newcurves}, these $34$ curves contain $312$ of the $348$ $V$-points of height between $300$ and $30\,000$; the remaining $36$ lie only on fibres of positive rank of the Brudno pencil (and of the other pencils), the generic situation described in \S\ref{sec:census}. The data for the $34$ curves (hyperplane, degree, genus, rank, torsion, conductor, model, points) accompany the paper.

\subsection{What was \emph{not} found on the unexplained solutions}\label{sec:nothing}
Before the pencil of Section~\ref{sec:pencil} was noticed, the following searches were run on the $81$ unexplained solutions (and on the $65$ off $M_2$), each validated on the $V$- and $\Sch$-points, each finding nothing: hyperplanes with small coefficients in all arrangements (the strongest signal being $x+y+7z=u+v+7w$, which is where Section~\ref{sec:pencil} starts); quadrics with small coefficients, up to the symmetries of $M_6$; relations of weighted degree $4$--$6$ in the symmetric-function coordinates $(e_1,f_1,p_2,e_3,f_3)$ modulo the equation of $W$; Delorme-type quartics, sums of three binary quartics on a matching of the six coordinates; the $7776$ twists of $V$ and of $\Sch$ by sixth roots of unity; equal products $e_3=\pm f_3$ and further power sums $\sum x^r=\sum u^r$ for $r=1,3,4,5,8,10,12$; and the interpolation tests of \S\ref{sec:interp}. What these exclude is a hidden surface of low degree, or a curve of low degree with a large stabiliser; what they cannot exclude is a family of curves of degree $\ge5$ lying on no low-degree surface, which is exactly the situation in which only the growth of the count is informative.

\section{The surfaces $Y_C$: census, lifted points, and the searches}\label{sec:Ydata}

This section contains the numerical side of Section~\ref{sec:pencil}: the hyperplane census that singled out $C=7$, the eleven unexplained points of $Y_7$, the lists of $V$-points predicted by the fibration $\varphi$, the interpolation tests, and the dedicated searches on $Y_5,Y_7,Y_9,Y_{15}$.

\subsection{The hyperplane census}\label{sec:Ccensus}
\begin{table}[ht]\centering\small
\caption{Points of $W$ of height $\le10^5$ having an arrangement on $H_{\pm C}$, by class (Section~\ref{sec:census5}); a point is counted once per $|C|$.}\label{tab:Ccensus}
\begin{tabular}{@{}lrrrrrrrrrrrrrrrr@{}}\toprule
$|C|$ & $0$&$1$&$2$&$3$&$4$&$5$&$6$&$7$&$8$&$9$&$10$&$11$&$12$&$13$&$14$&$15$\\\midrule
unexplained ($81$) & 5&0&6&5&4&6&0&\textbf{11}&3&5&1&2&3&1&1&5\\
on $V$ ($726$) & 8&0&13&\textbf{227}&10&28&19&22&8&14&15&18&9&12&3&7\\
on $\Sch$ ($131$) & 0&131&0&0&0&1&0&0&0&1&0&0&1&1&0&2\\
off $M_2$ ($65$) & 0&1&3&1&0&0&2&3&0&2&0&3&1&0&0&0\\
\bottomrule\end{tabular}
\end{table}

A wider census over the $14\,689$ hyperplanes $a(u-x)+b(v-y)+c(w-z)=0$ through $\Pi_1$ with $|a|,|b|,|c|\le16$ gives $1483$ incidences with the $81$ unexplained points against $1455$ expected for random points of $M_2$, so there is no general excess; the significance of the entry at $C=7$ is discussed in \S\ref{sec:whypencil}.

\subsection{The eleven unexplained points of $Y_7$}\label{sec:eleven}
The unexplained points of $Y_7$ of height $\le10^5$ (and, by Theorem~\ref{thm:Ysearch}, of height $\le10^6$) are (they are also shown on the \appletpage{y7}{$Y_7$ page of the applet}), written $x,y,z\mid u,v,w$ with $x+y+7z=u+v+7w$ after signs,
{\small\[\begin{array}{ll}
68,249,289\mid125,211,300; & 120,367,431\mid152,345,439;\\ 6,445,605\mid201,383,614; & 237,604,778\mid298,564,787;\\
185,780,1198\mid548,562,1209; & 100,1929,2065\mid161,1913,2076;\\ 626,1905,1985\mid1006,1549,2133; & 89,2577,2687\mid1265,1945,2913;\\
1079,4227,4277\mid1385,3885,4507; & 3400,14785,16034\mid8129,11344,17102;\\
8133,49024,49282\mid10288,46658,51141.
\end{array}\]}
No hyperplane of $H_7\cong\PP^4$ contains more than four of them, and the quadrics and cubics of $\PP^4$ through them have exactly the generic dimension.

\subsection{The lifted point lists}\label{sec:liftdata}
For $C=7$: on $E_7$, with $g$ the generator, the points $ng$ for $n=1,\dots,9$ are the trivial points (heights $3,3,5,5,7,7,7,7,11$); then, in order of height, $67$, $245$, $3367$, $11\,705$, $47\,693$, $385\,804$, $6\,142\,007$, $1.66\cdot10^8$, $7.9\cdot10^9$, \dots. On $E_{-7}$: nine trivial points of heights $7$ to $50$, then $147$, $2832$, $6703$, $100\,829$, $1\,520\,452$, $5\,904\,156$, $6\,445\,429$, \dots. The nontrivial entries up to $10^6$ are \emph{exactly} the ten $V$-points of $Y_7$ of height $\le10^6$ lying on elliptic quintics, and the search of Theorem~\ref{thm:Ysearch} below found no others. The next one is
\[2632505^6+3126030^6+6142007^6=1739922^6+6112541^6+3746453^6 .\]
For $C=5$ the lists predict $29$ nontrivial points of height $\le3\cdot10^5$ on the two curves, and these were all found, and nothing else on the quintics (Theorem~\ref{thm:Ysearch}).

The $V$-points of $Y_7$ that lie on no elliptic quintic, i.e.\ on the sections of genus $2$, $3$ or $5$ of Proposition~\ref{prop:types}, are listed in Table~\ref{tab:sporadic}; the letters A--D are the four classes of genus-$2$ curves of \S\ref{sec:lift}.

\begin{table}[ht]\centering\small
\caption{The $V$-points of $Y_7$ of height $\le10^6$ not on an elliptic quintic, in Bremner's coordinates, with the type of section they lie on and the class of genus-$2$ curve.}\label{tab:sporadic}
\begin{tabular}{@{}rllc@{}}\toprule
height & point $(x,y,z\mid u,v,w)$ & section & genus-$2$ class\\\midrule
23 & $3,-19,22\mid10,23,15$ & $2+6$ & C, D\\
74 & $33,-74,47\mid54,73,23$ & $2+6$ & D\\
136 & $40,129,-125\mid-51,136,-113$ & $8$ & --\\
276 & $169,-276,65\mid-179,275,36$ & $2+6$ & C\\
556 & $1,-500,-515\mid-409,197,-556$ & $2+6$ & A\\
652 & $497,-652,449\mid-539,643,412$ & $2+6$ & C\\
892 & $221,-884,-603\mid-892,-359,-519$ & $2+6$ & A\\
1493 & $184,1475,-1005\mid-1493,744,-661$ & $2+6$ & A\\
1986 & $555,1319,-1982\mid617,1285,-1986$ & $2+6$ & D\\
6247 & $5393,-6061,-6102\mid-5482,5829,-6247$ & $2+6$ & C\\
6950 & $2739,6950,-3665\mid-6921,4213,-1894$ & $2+6$ & A\\
7740 & $4887,-6479,7604\mid5851,7740,5435$ & $2+6$ & D\\
8567 & $31,-6982,8289\mid-5946,-2951,8567$ & $2+6$ & D\\
12776 & $1161,-11896,11177\mid-5521,12776,8607$ & $2+6$ & B\\\bottomrule
\end{tabular}
\end{table}

For $Y_5$ the $V$-points off the quintics are the four of heights $81$, $303$, $2551$, $60\,530$, and none appeared up to $3\cdot10^5$. In both cases the picture is the one Faltings' theorem leads one to expect: a bounded, small set of points on the curves of genus $\ge2$, and everything else on the elliptic fibres.

\subsection{Interpolation tests on the unexplained points}\label{sec:interp}
For the eleven unexplained points of $Y_7$ two tests, both negative, with controls:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{A pencil-invariant surface.} If a surface $S\subset W$ invariant under the stabiliser of the pencil contained the unexplained points that have an integer-$C$ arrangement, then all $1312$ such arrangement-points ($34$ of the $81$ points) would lie on $S$. The spaces of quadrics, cubics and quartics of $\PP^5$ vanishing on all of them are exactly the multiples of the quadric $\sum x^2-\sum u^2$: there is no pencil-invariant surface of $V$-type (cut out by quadrics) or of $\Sch$-type (a $(2,3)$ complete intersection) through them.
\item \emph{An invariant curve on $Y_C$.} For $C=5,7,9,15$, take the orbit of each unexplained point of $Y_C$ under the stabiliser of $H_C$ (eight arrangements) and compute the forms of degree $3$ and $4$ on $H_C$ vanishing on all of them modulo the ideal $(h,q_0)$. The result is identical to that for random points of $M_2\cap H_C$ with the same orbit structure (for $C=7$: no extra cubic, three extra quartics in both cases), whereas a stabiliser-invariant curve of degree $\le8$ through the eleven points of $Y_7$ would produce at least $27$ extra quartics.
\end{enumerate}
These tests cannot see a curve with a small stabiliser: with eleven points, a curve of degree $\ge6$ in $\PP^4$ imposes fewer conditions than the points themselves. What interpolation cannot decide, growth can: a rational curve of degree $d$ on $T_C$ through the points would contribute about $B^{2/d}$ points of height $\le B$, while finitely many points on curves of genus $\ge2$ contribute nothing new. This is what the searches of the next section measure.

\subsection{The searches on $Y_C$}\label{sec:Ysearch}
A search of $M_6$ to height $10^6$ would cost about a hundred times the search to $10^5$. On a surface $Y_C$ one can do much better. Put $a=x+y$, $c=x-y$, $b=u+v$, $d=u-v$, $m=z-w$; the hyperplane gives $b=a+Cm$, and the quadric becomes $c^2-d^2=m\,(2Ca+(C^2-2)m-4w)$. For each pair $(c,d)$ with $0\le c,d\le2B$ and each divisor $m$ of $c^2-d^2$ with $m\le2B$ the remaining unknowns lie on a line, on which the sextic restricts to a quintic in one variable whose integer roots are found numerically and verified exactly in $128$-bit arithmetic. The number of lines is about $B^2(\log B)^{3/2}$, about $1.5\cdot10^{14}$ for $B=10^6$, at $100$\,ns per line (\texttt{ysearch.c}, $4200$ core-hours, run on four c7a.16xlarge instances). The program reproduces every known point at $B=10^3,3\cdot10^3,10^4,3\cdot10^4,10^5$ and, in a test mode, all $64$ values of $c$ of the $33$ known points of $Y_7$ at $B=10^6$ (an earlier version, whose root isolation skipped intervals with a nearly vanishing critical value, had missed $12$ of them, which is why the test exists).

\begin{theorem}\label{thm:Ysearch}
Up to the symmetries of $W$ preserving $H_C$ \textup(and excluding the trivial points on the planes\textup):
\begin{center}\small
\begin{tabular}{@{}p{5.2cm}rrrr@{}}\toprule
 & $Y_7$ & $Y_5$ & $Y_9$ & $Y_{15}$\\\midrule
searched to height & $10^6$ & $3\cdot10^5$ & $3\cdot10^5$ & $3\cdot10^5$\\
lines examined & $1.59\cdot10^{14}$ & $1.23\cdot10^{13}$ & $1.23\cdot10^{13}$ & $1.23\cdot10^{13}$\\
points of height $\le10^5$ (on $V$ / on $\Sch$ / unexpl.) & $33$ ($22/0/11$) & $35$ ($28/1/6$) & $20$ ($14/1/5$) & $14$ ($7/2/5$)\\
points up to the search bound & $35$ ($24/0/11$) & $40$ ($33/1/6$) & $20$ ($14/1/5$) & $14$ ($7/2/5$)\\
new points & $2$, on $V$ & $5$, on $V$ & $0$ & $0$\\\bottomrule
\end{tabular}\end{center}
Every known point was recovered. All seven new points lie on the elliptic quintics of Proposition~\ref{prop:types}, and they are exactly the points predicted by the Mordell--Weil lattices of \S\ref{sec:lift}: for $Y_7$ the points of heights $100\,829$ \textup(on $E_{-7}$\textup) and $385\,804$ \textup(on $E_7$\textup); for $Y_5$ two points on $E_5$, with coordinates $(-1,1)$ and $(0,-1)$ in the generators $(1043/4,21343/8)$, $(290,-4045)$ of $y^2+xy=x^3+24455x-16291975$, and three on $E_{-5}$, with coordinates $(1,0,0)$, $(-2,-3,0)$, $(-3,-5,-1)$ in the generators $(-217,413)$, $(-207,753)$, $(-181,935)$ of $y^2+xy+y=x^3+x^2-101380x-11746875$. Conversely, all $29$ nontrivial points of height $\le3\cdot10^5$ predicted on the two curves of $Y_5$, and all $7$ predicted on $E_9$ and $4$ on $E_{-9}$, were found. \textbf{No unexplained point appeared on any of the four surfaces beyond height $10^5$.}
\end{theorem}

For the $V$-points of $Y_7$ and $Y_5$ the theorem agrees with what Section~\ref{sec:pencil} leads one to expect: within the search bounds every $V$-point of height above $12\,776$ on $Y_7$, and above $60\,530$ on $Y_5$, lies on an elliptic quintic, and the points off the quintics stopped long before the search bounds, as Faltings points should. For the unexplained points it is the first result that discriminates between the possible explanations. On $Y_7$ there are $11$ at $10^5$ and still $11$ at $10^6$; a rational curve of degree $d\le12$ on $T_7$ through several of them would have added of the order of $11\,(10^{2/d}-1)$ points, between $5$ and $25$ depending on $d$, and even finitely many curves of genus $1$ carrying them, or a sporadic set, would have been expected to add one or two. The same flatness holds on $Y_5$, $Y_9$ and $Y_{15}$ over the smaller range from $10^5$ to $3\cdot10^5$. The unexplained points of the four surfaces therefore behave, as far as these searches can tell, like the Faltings points of their higher-genus curves and not like a family.


\appendix
\section{Misprints in the sources}\label{app:misprints}

All formulas of \cite{Bremner1981,Kuwata2007,Delorme1992,Choudhry1994,Choudhry2000} were re-typed from the page images and checked by computation. The following discrepancies were found (page numbers of the journals).

\apphead{Bremner \cite{Bremner1981}.}
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item p.~549, Table 1, $\Gamma_{23}$: the last equation ``$u+x-w=0$'' should be $u+x+w=0$ (as printed the line is not on $V$).
\item p.~549: the quartic through the $32$ lines, printed ``$vywu+wzux+uxvy=0$'', should be $vywz+wzux+uxvy=0$.
\item p.~555: the last term of the $3$-division quartic should be $-625P^4Q^4$; moreover the specialisation $\lambda=1$ used there is at a singular fibre (the conclusion, no $3$-torsion, is correct: at $\lambda=0$ the quartic $3a^4-64a^3+600a^2-10000$ is irreducible over $\Q(i)$).
\item p.~556, Remark: the generator ``$(P,3B,Q)$'' should be $(P,3BP,Q)$.
\item p.~563, relations (24): the last one is wrong as printed; the correct relation is $Q_{17}+Q_{18}\sim-\Gamma_1-\Gamma_2+2\Gamma_5+\Gamma_7+\Gamma_8+(\Gamma_9+\Gamma_{10})+(\Gamma_{19}+\Gamma_{20})+(\Gamma_{27}+\Gamma_{28})-2Q_5$ (the Corollary is unaffected).
\item p.~564, (26): $N_{11}^2=+4$, not $-4$ ($N_{11}$ is the positive direction).
\item p.~572: ``$E\sim Q_5+Q_{12}$'' should be $E\sim Q_5+Q_{10}$.
\item p.~574, Conway's form of the degree-five curve: $z$ and $v$ are interchanged (as printed the sextuple is not on $V$).
\item p.~578, Appendix II: the ``defining equations of $V$'' repeated there differ from those of p.~548 by signs and a relabelling; all tables are consistent with p.~548.
\item p.~578: the quoted values of the $j$-invariant do not match the standard $j$ of $(14')$, which is $85184/5625$ at $\lambda=0,\infty$ (the conclusion that $j$ is non-constant is correct).
\item p.~578, Table 6: the rows of $\Gamma_5$ and $\Gamma_6$ are interchanged relative to the map of Appendix I (Remark~\ref{rem:zero}); the $Y$-coordinates of the entries for $\Gamma_9,\Gamma_{10},Q_{13},Q_{17}$ differ in sign or conjugation from that map.
\end{enumerate}

\apphead{Kuwata \cite{Kuwata2007}.}
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item p.~509, Table 1, $\Gamma_9$: ``$x=i$'' should read $x=iy$.
\item p.~509, Table 1, $\Gamma_{19}$ and $\Gamma_{20}$: the fourth equation should be $u-z-x=0$ (printed $u-z+x=0$; as printed the lines are not on $K_B$).
\item p.~511: the double point of the plane quartic (5.16) is at $(a_0:a_1:a_2)=(1:-1:4)$, not $(-1:4:1)$.
\item p.~516, Table 3, third row: should read $(33,47,74,-73,54,-23)\mapsto(71:41:76:107)$ (printed with $w=23$ and $a_3=-107$).
\item p.~498 and Table 3 say that Subba Rao's solution maps to $(5:3:4:7)$ under $\pi$ (correct); p.~508 takes $p=(3:4:5:7)$ and says it ``corresponds to Subba Rao's first solution'', which is true only up to the $S_4$-symmetry of $S$; the factorisation and the plane on p.~511 are correct for $(3:4:5:7)$.
\item p.~505: the displayed conic is $-2$ times the restriction of $F$ (harmless), with a stray ``$s$'' after the $s_1s_2$ term; p.~511 uses $s_1,s_2,s_3$ for the $s_0,s_1,s_2$ of (4.10).
\end{enumerate}

\apphead{Delorme \cite{Delorme1992}, Choudhry \cite{Choudhry1994,Choudhry2000}.}
Delorme: p.~705, Theorem 2(b), ``$M_1V_1=V_1$'' should read $M_1V_1=V_2$; p.~710, the two off-diagonal entries of $M_1$ in the second solution are interchanged (the printed solutions are correct); p.~714, Remark 3, ``$x_2^5$'' should be $x_2^6$; Bremner's paper is dated ``1979'' in the text. Choudhry 1994: the formulas (6)--(12) are stated with $w$ held fixed, but all the printed examples (including the degree-eight curve) are obtained from the same formulas with $u$ held fixed, i.e.\ after the cyclic relabelling $(x,y,z,u,v,w)\mapsto(y,z,x,v,w,u)$ (both versions are valid involutions of $V$); the second numerical output on p.~839 is printed with the common factor $23$ left in; reference 3 cites the Brudno--Kaplansky paper for the degree-four family, which is in \cite{Brudno1976}. Choudhry 2000: p.~847, ``$t=9$'' should be $t=38/23$.

\section{Computational verification}\label{app:comp}

All computations were done in exact arithmetic unless stated otherwise, with sympy 1.14, PARI/GP 2.17 (via cypari2), passagemath/Sage 10.8 (function-field arithmetic over $\Q(\lambda)$) and Cremona's \texttt{mwrank}; the scripts and their logs, the machine-readable lists (the $74$ solutions with all flags; the $144$ sections of degree $\le12$ with their forms, heights, component indices and tridegrees; the $1372$ sections with $|n_i|\le3$ and the $2916$ with $|n_i|\le4$; the classes of all irreducible $(-2)$-curves of degree $\le12$ with orbit data and one-step constructions; the section and rank censuses; the fibre tables) and a notebook reproducing the main computations accompany the paper: the Sage notebook \texttt{Brudno sextic -- Bremner K3 and the Brudno pencil.ipynb} with its module \texttt{brudno\_sextic.py}, the folder \texttt{data/} (the $74$ solutions) and the folder \texttt{computations/} (the scripts, logs and JSON lists of all sections, including \texttt{new\_curves.json} with the $48$ parametrisations, forms and ideals, and the point counts of $W$). What was checked:
\begin{itemize}
\item \S\ref{sec:brudno}: the identities behind \eqref{eq:1970family}, \eqref{eq:E1map}, \eqref{eq:brudno-quartic} (for $k=1,\dots,6$) and \eqref{eq:cube}; Brudno's numerical examples and the corrected $5P$; Proposition~\ref{prop:480f4} (PARI: \texttt{ellminimalmodel}, \texttt{ellrank}, \texttt{ellsaturation}, \texttt{elltors}, \texttt{ellheight}, BSD quotient $1.0000000000$; Cremona's \texttt{allcurves}, \texttt{allgens}, \texttt{allisog}, \texttt{allbsd}); Proposition~\ref{prop:isogeny} (the isogeny-class identifications with \texttt{ellfromeqn}, \texttt{ellminimalmodel}, \texttt{ellisisom}; the identities of (c) symbolically in $x,y,z,c$; the height of $\varphi(P_0)$; the $2:1$ statement).
\item \S\ref{sec:bremner}: every formula of \cite{Bremner1981} (Tables 1--6, the relations (24), the function divisors, the fibre list (16), the $D_i$ of Theorem 3.3, the four involution matrices, the four parametrisations, the symmetry group), of \cite{Kuwata2007} (the change of basis, $G,F,H$, $S,S^*$, $\pi,\pi^{-1},\pi^*,(\pi^*)^{-1}$, the genus-two curve and its automorphisms, Table 3; Frobenius polynomials of $\Jac(\mathcal C)$ for $p\le61$ against $E\times E$), of \cite{Delorme1992} (Theorems 1--3, all nine families and their rederivation from the solving triples, the $(\PP^1)^3$ model) and of \cite{Choudhry1994,Choudhry2000} (the involution, the degree-six and degree-eight curves, the $26$ table rows and their non-membership in $V$).
\item \S\ref{sec:quartic}--\ref{sec:sections}: the zero section (Remark~\ref{rem:zero}) by an exact local computation at the base points of Bremner's map; the inverse of Bremner's map as four polynomials in $\Q[\lambda,\xi,\eta]$, checked both ways; the sections \eqref{eq:lines-sections}; the heights \eqref{eq:gram} and the component indices (two independent formulas); Theorem~\ref{thm:degree} on all $4288$ sections of the two boxes, each of whose six forms was computed and checked on $V$ and for \eqref{eq:sextic}, \eqref{eq:k2}, and the proof's ingredients against the $56\times56$ intersection matrix; the stabiliser action; Table~\ref{tab:sections}; the parameters at which the new curves pass through the listed solutions; the placements, tridegrees and Mordell--Weil coordinates of the fifteen known curves; Theorem~\ref{thm:quartic}(d) by linear algebra on the defining forms.
\item \S\ref{sec:lattice}: the $56\times56$ intersection matrix recomputed from the equations (and independently by a second implementation); Gram determinants $48$ and $768$; the enumeration with the cross-checks listed in the text; the classes of the known curves; the involutions and the two closure computations (breadth-first search over classes of degree $\le12$).
\item \S\ref{sec:newcurves}: for each of the $48$ curves, the expression $kH-D$, the kernel dimension $\dim I(V)_k+1$, the vanishing of $f_D$ on exactly the curves of $\mathcal S_D$, the Hilbert polynomial $dt+1$ of the saturated ideal, the $56$ intersection numbers and the recovered class, the identities \eqref{eq:V}, \eqref{eq:sextic}, \eqref{eq:k2} on the parametrisation, degree, content and coprimality of the six forms, the vanishing of the ideal on the parametrisation, the intersection numbers of the parametrisation (birationality); the incidences by two independent exact methods plus a box search; the direct check that no census point lies on a line or conic.
\item \S\ref{sec:geometry}: smoothness of $M_6$ and $V$ and the bad primes of $V$ (Gr\"obner bases over $\Z$); the $710$ nodes by exact enumeration over $\Q(i)$ and by the degree of the singular scheme over $\Q$ and two finite fields, their Hessians and tangent-cone discriminants; the rank $615$ (exact over $\Z[i]$ and modulo three primes; Schoen's quintic as a control); the orbit sizes under the group of order $4608$ and the incidences of the census with the $48+32$ K3 surfaces and $120$ planes; the $56\times56$ intersection matrix recomputed from the equations; the discriminant forms, genera and the uniqueness of $T_V$ in its genus (Sage); the point counts of $V$ by two methods for $44$ primes and over $\F_{p^2},\F_{p^3}$, of $M_6$ for $p\le109$ against Weil's formula, of $W$ for all $316$ primes $7\le p<2600$ by two convolution methods. The author re-ran, independently of these scripts, the node count and the rank $615$ modulo $10009$, the discriminant forms, and brute-force counts of $V$, $W$ and $M_6$ for $p\le17$.
\item \S\ref{sec:bremner-conj}: the discriminant forms and the embedding into $\mathrm{II}_{1,25}$ (Sage); the Voronoi-relevant vectors of the Mordell--Weil lattice; the $(-1)$-eigenlattices of the $532$ involutions of the Brudno pencil; the vertex enumeration of the cone with $38$ inequalities (Parma Polyhedra Library) and the test of the $2444$ degree inequalities on its $7782$ negative rays; the reflections $s_r$, their action on $A_{\NS}$, the enumeration of separating $(-2)$-classes, the degree-$8$ pencils orthogonal to the $60$ rays and their involutions.
\item \S\ref{sec:census}: the enumeration of the $74$ solutions (C program with $64$-bit arithmetic, every line re-checked in Python); all flags; the section census with $320$-bit heights and exact verification of every relation; the rank census (PARI \texttt{ellrank} with the specialised points as hints; \texttt{mwrank} for the ranks $\ge5$); the hidden-structure searches with a random baseline; the collinearity and coplanarity tests.
\item \S\ref{sec:NS}: the bipartition of the $32$ lines and the two sets of $16$ disjoint lines (search over the intersection matrix); the half-sums \eqref{eq:halfsum} in the basis (17); the even eights and the affine structure; the orthogonal complement of the nodes in $L_0$ with its Gram matrix \eqref{eq:NSA2} (integer kernel by Smith normal form); the $\pi_*$-classes of the conics and tropes; the $19\times19$ matrices of the Kummer group and their integrality; the isotropic elements of the discriminant form of $L_0$ (scripts in \texttt{computations/kummer\_structure/}, \texttt{A2\_lattice/}).
\item \S\ref{sec:classgroup}: the rulings of the $710$ tangent cones, the $\pm1$ labelling of the $12\,744$ incidences and its consistency, the rank $95$ of the $200\times710$ matrix and the Galois decomposition $65+30$ (\texttt{computations/class\_group\_W/}).
\item \S\ref{sec:Ch}: the $42$ lines of $\Sch$ over $\Q(i)$; the lattice of rank $19$ and discriminant $54$; point counts of $\Sch$ over $\F_{p^k}$, $k\le3$, fibre by fibre and directly, the characteristic polynomials of Frobenius on the orthogonal complement of the trivial lattice at $p=19,31,43$, and the quadratic fields at $p=11,13$; the Weierstrass models and $2$-descents of $27$ fibres of Choudhry's pencil and of $49$ fibres of the residual-quartic pencil; the section $X(\mu)$ and the identity for the degree-$7$ curve \eqref{eq:deg7} (\texttt{computations/choudhry\_surface/}).
\item \S\ref{sec:census5}: the search to $10^5$ (\texttt{sextic\_search.cpp}, $128$-bit arithmetic, validated on the $1343$ and $30\,000$ lists); the exact classification of all $1003$ solutions; the hyperplane search at $30\,000$ with the decomposition of $V\cap H$ and $2$-descents on the $34$ genus-one curves; the negative searches of \S\ref{sec:nothing}; the circle-method constants (\texttt{computations/hyperplane\_scripts/}, \texttt{unexplained/}, \texttt{known\_curves/}).
\item \S\ref{sec:pencil}: the splitting of $Y_C$ for $C=1,2,3,5,7,9,15$; the hyperplane census over $14\,689$ hyperplanes with its random null; the expected number of integer values of $C$ on $W$ and the congruence behind it (\texttt{cnull3.py}, \texttt{congruence\_check.py} in \texttt{computations/x\_curves\_y7/}); the decomposition of the $288$ sections $V\cap h$ for $C=5,7$ (Singular, \texttt{vcut.py}) and the Weierstrass models, ranks and generators of the $48$ quintics (\texttt{vell.py}, \texttt{vell\_mw\_k.py}); the generic fibre over $\Q(t)$, its model, discriminant, Kodaira types, the $27$ sections, the trivial lattice and its saturation, the height pairing and the relations among the nine rational sections (\texttt{vgen*.py}, \texttt{vgen\_mw.py}); \texttt{mwrank} on the fibres over $t=\pm2,\dots,\pm9,12$; the lifted point lists for $C=5,7,9$ and their comparison with the searches; the interpolation tests of \S\ref{sec:interp} with their random controls (\texttt{pinv.py}); the searches on $Y_C$ (\texttt{ysearch.c}, with the self-tests described in \S\ref{sec:Ysearch}) and the classification of their output (\texttt{yprocess.py}); all in \texttt{computations/Y\_geometry/} and \texttt{sextic\_aws\_kit/}.
\item \S\ref{sec:secant}: the family split of the $120$ planes (parity of the dimension of pairwise intersections); the enumeration of all pairs $(P,gP')$ of census points with $B(P,gP')=0$ and the factorisation of $F_6$ on each of the $1280$ lines, with the identification of every rational point as a plane point, a census point or a new point, and the sign test for $\Sch$ on the new points; the quintic invariants and the decomposition of the $\PP^3$ through the two points of heights $439$, $787$ (Singular: factorisation, singular locus, genus); the $576$ secant correspondences applied to the $938$ points (\texttt{computations/secant\_lines/}).
\item \S\ref{sec:cone8}: the $\Q$-rational pencils of degree $\le10$ and their involutions (\texttt{qpencils.py}, \texttt{qpenc2.py}); the constrained enumeration of $(-2)$-classes in the cone for degrees $\le21$ (\texttt{m4.py}, \texttt{fp\_enum\_con}, logs with node counts and times); the irredundant inequalities (\texttt{redund.py}, LP then exact verification) and the extreme rays (Normaliz 3.10, \texttt{bremner\_cone2.in/out}); the tests of the degree-$9$--$10$ involutions, the translations and the Kummer group against the negative rays (\texttt{cuttest.py}, \texttt{transtest.py}, \texttt{perp.py}); the \textsc{Oscar} runs (\texttt{v\_aut*.jl}, \texttt{oscarkit/}) with their logs (\texttt{computations/bremner\_degree20/}, \texttt{cone/}).
\end{itemize}
Conditional statements: Lemma~\ref{lem:generate} and everything built on it rest on Bremner's Theorems 3.2 and 3.3 and on Kuwata's $\rho(V_{\bar\Q})=19$ (through Theorem~\ref{thm:H}); the ranks in \S\ref{sec:census} are $2$-descent results with lower bound equal to upper bound, and the bases on jump fibres are saturated at primes $\le200$.

\section{The $74$ primitive solutions with terms $\le1343$}\label{app:table}

Columns: number (by increasing common sum $S$); the two triples; $S$; $k{=}2$: \eqref{eq:k2} holds; $V$: some signed permutation lies on $V$; curves: known curves and new section curves through the point (Br4 $=$ Brudno's quartic; B5ii, B5iii, B6 $=$ Bremner's (ii), (iii), (iv); D7, D8a, D8b, D9, D11 $=$ Delorme's $S(7;11)$, $S(8;8;a)$, $S(8;8;b)$, $S(9;5)$, $S(11;7)$; Ch8 $=$ Choudhry's octic; N7, N10, N11a, N11b $=$ the new section curves of orbits $6,9,10,11$ of Table~\ref{tab:sections}); Sec: on a section of a Brudno-type pencil; $k{=}1$: a signed relation $\pm x\pm y\pm z=\pm u\pm v\pm w$ holds; $311$: Brudno's relation $3x+y+z=3u+v+w$ holds with signs; J: on $V$, on no known curve or section (fibres of jumping rank; seven of these eight lie on the non-section curves of Theorem~\ref{thm:incidence}).

{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}r rrr rrr r c c >{\raggedright\arraybackslash}p{3.1cm} c c c c@{}}
\caption{The $74$ primitive solutions of $a^6+b^6+c^6=x^6+y^6+z^6$ with all terms $\le1343$.}\\
\toprule
\# & $a$ & $b$ & $c$ & $x$ & $y$ & $z$ & $S$ & $k{=}2$ & $V$ & curves & Sec & $k{=}1$ & 311 & J\\\midrule
\endfirsthead
\toprule
\# & $a$ & $b$ & $c$ & $x$ & $y$ & $z$ & $S$ & $k{=}2$ & $V$ & curves & Sec & $k{=}1$ & 311 & J\\\midrule
\endhead
\bottomrule
\endfoot
1 & 10 & 15 & 23 & 3 & 19 & 22 & 160426514 & $\bullet$ & $\bullet$ & Br4, D8a, N7 & $\bullet$ &  & $\bullet$ &  \\
2 & 36 & 37 & 67 & 15 & 52 & 65 & 95200890914 & $\bullet$ & $\bullet$ & Br4, B5ii, B5iii, B6, D8b, Ch8, N7, N10, N11a, N11b & $\bullet$ &  & $\bullet$ &  \\
3 & 33 & 47 & 74 & 23 & 54 & 73 & 176277173474 & $\bullet$ & $\bullet$ & Br4, D9, N7 & $\bullet$ &  & $\bullet$ &  \\
4 & 32 & 43 & 81 & 3 & 55 & 80 & 289824641354 & $\bullet$ & $\bullet$ & Br4, B5iii, N11a & $\bullet$ &  & $\bullet$ &  \\
5 & 37 & 50 & 81 & 11 & 65 & 78 & 300620262890 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
6 & 25 & 62 & 138 & 82 & 92 & 135 & 6963806813393 &  &  &  &  &  &  &  \\
7 & 51 & 113 & 136 & 40 & 125 & 129 & 8427066928346 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
8 & 71 & 92 & 147 & 1 & 132 & 133 & 10824753654794 & $\bullet$ & $\bullet$ & Br4, D8b, N11a & $\bullet$ &  & $\bullet$ &  \\
9 & 111 & 121 & 230 & 26 & 169 & 225 & 153044731928882 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
10 & 75 & 142 & 245 & 14 & 163 & 243 & 224646509202194 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
11 & 103 & 148 & 249 & 11 & 188 & 243 & 250042799853794 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
12 & 131 & 139 & 267 & 29 & 197 & 261 & 374565823668011 & $\bullet$ & $\bullet$ & B5iii & $\bullet$ &  &  &  \\
13 & 65 & 169 & 276 & 36 & 179 & 275 & 465406299992882 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
14 & 75 & 154 & 295 & 1 & 173 & 294 & 672587848981946 & $\bullet$ &  &  &  &  & $\bullet$ &  \\
15 & 173 & 186 & 293 & 113 & 241 & 282 & 700927616287874 & $\bullet$ & $\bullet$ & B5iii & $\bullet$ &  & $\bullet$ &  \\
16 & 124 & 185 & 303 & 83 & 211 & 300 & 817572880006130 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
17 & 125 & 211 & 300 & 68 & 249 & 289 & 821060636898386 & $\bullet$ &  &  &  &  &  &  \\
18 & 99 & 173 & 311 & 37 & 199 & 309 & 932570530494851 & $\bullet$ & $\bullet$ & B5iii, B6 & $\bullet$ &  &  &  \\
19 & 1 & 55 & 330 & 159 & 268 & 311 & 1291495649640626 &  &  &  &  &  &  &  \\
20 & 107 & 243 & 326 & 23 & 282 & 311 & 1407735515439074 & $\bullet$ & $\bullet$ & Br4, B5ii, N11b & $\bullet$ &  & $\bullet$ &  \\
21 & 124 & 277 & 337 & 92 & 311 & 317 & 1920168505244874 & $\bullet$ & $\bullet$ & D7 &  &  &  &  \\
22 & 127 & 271 & 372 & 27 & 317 & 356 & 3050377608426914 & $\bullet$ & $\bullet$ & Br4, N7 & $\bullet$ &  & $\bullet$ &  \\
23 & 102 & 149 & 400 & 75 & 226 & 398 & 4108068689005865 &  &  &  &  &  &  &  \\
24 & 113 & 192 & 410 & 303 & 340 & 368 & 4802282691293153 &  &  &  &  & $\bullet$ &  &  \\
25 & 140 & 307 & 405 & 43 & 371 & 372 & 5257693035235874 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
26 & 152 & 345 & 439 & 120 & 367 & 431 & 8856478728790850 & $\bullet$ &  &  &  &  & $\bullet$ &  \\
27 & 177 & 281 & 508 & 148 & 299 & 507 & 17709354231008114 & $\bullet$ & $\bullet$ & N7, N10 & $\bullet$ &  &  &  \\
28 & 127 & 393 & 496 & 23 & 432 & 479 & 18578339512027634 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
29 & 34 & 229 & 518 & 421 & 424 & 448 & 19462946724322761 &  &  &  &  &  & $\bullet$ &  \\
30 & 53 & 176 & 524 & 230 & 395 & 506 & 20730572264890281 &  &  &  &  &  &  &  \\
31 & 271 & 293 & 528 & 93 & 409 & 512 & 22696058508314474 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
32 & 317 & 400 & 537 & 281 & 419 & 534 & 29090550554577578 &  &  &  &  &  &  &  \\
33 & 197 & 409 & 556 & 1 & 500 & 515 & 34282067133265626 & $\bullet$ & $\bullet$ & Ch8, N7 & $\bullet$ &  &  &  \\
34 & 271 & 387 & 562 & 178 & 461 & 543 & 35263327902960314 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
35 & 201 & 383 & 614 & 6 & 445 & 605 & 56803276057577906 & $\bullet$ &  &  &  &  & $\bullet$ &  \\
36 & 305 & 412 & 625 & 157 & 523 & 596 & 65300488831364034 & $\bullet$ & $\bullet$ & B5iii & $\bullet$ &  &  &  \\
37 & 391 & 499 & 612 & 351 & 571 & 572 & 71553895322142026 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
38 & 415 & 419 & 655 & 269 & 569 & 617 & 89486918493364731 & $\bullet$ &  &  &  &  &  &  \\
39 & 449 & 497 & 652 & 412 & 539 & 643 & 100086526118831394 & $\bullet$ & $\bullet$ & Ch8 & $\bullet$ &  &  &  \\
40 & 152 & 311 & 721 & 440 & 575 & 679 & 141396211726782546 &  &  &  &  &  &  &  \\
41 & 365 & 579 & 710 & 314 & 653 & 669 & 168141453267168146 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
42 & 353 & 375 & 770 & 158 & 501 & 763 & 213138148541239154 & $\bullet$ & $\bullet$ & N7 & $\bullet$ &  &  &  \\
43 & 426 & 431 & 775 & 86 & 655 & 729 & 229062432743624882 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
44 & 150 & 568 & 771 & 404 & 582 & 765 & 243643844132094745 &  &  &  &  &  &  &  \\
45 & 298 & 564 & 787 & 237 & 604 & 778 & 270487957334711609 & $\bullet$ &  &  &  &  & $\bullet$ &  \\
46 & 271 & 627 & 796 & 167 & 699 & 764 & 315531689421679706 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
47 & 248 & 637 & 801 & 109 & 728 & 753 & 331158137647928474 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
48 & 196 & 282 & 865 & 402 & 769 & 770 & 419446379796655745 &  &  &  &  &  &  &  \\
49 & 268 & 499 & 885 & 65 & 572 & 879 & 496271593541626850 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
50 & 359 & 519 & 892 & 221 & 603 & 884 & 525404255450429666 & $\bullet$ & $\bullet$ &  &  &  & $\bullet$ & J \\
51 & 389 & 590 & 891 & 46 & 775 & 831 & 545986640792466002 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
52 & 443 & 641 & 890 & 295 & 781 & 838 & 573905803846854090 & $\bullet$ & $\bullet$ & Ch8 & $\bullet$ &  &  &  \\
53 & 473 & 566 & 919 & 229 & 746 & 883 & 646487407694257986 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
54 & 508 & 509 & 939 & 233 & 711 & 916 & 720054631797562946 & $\bullet$ & $\bullet$ & Ch8, N7 & $\bullet$ &  & $\bullet$ &  \\
55 & 133 & 545 & 957 & 647 & 665 & 927 & 794405490418449443 &  &  &  &  &  &  &  \\
56 & 141 & 725 & 960 & 239 & 831 & 918 & 927986185097490466 &  &  &  &  &  &  &  \\
57 & 110 & 283 & 995 & 89 & 778 & 953 & 970887991619010594 &  &  &  &  &  &  &  \\
58 & 258 & 751 & 991 & 94 & 813 & 971 & 1126902545865343586 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
59 & 423 & 724 & 997 & 251 & 852 & 953 & 1131885827014925594 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
60 & 144 & 790 & 983 & 457 & 810 & 974 & 1145334355941443825 &  &  &  &  &  &  &  \\
61 & 463 & 579 & 1040 & 241 & 720 & 1027 & 1312846718194007930 & $\bullet$ &  &  &  &  &  &  \\
62 & 492 & 752 & 1055 & 86 & 801 & 1046 & 1573871765908992833 &  &  &  &  &  &  &  \\
63 & 536 & 673 & 1077 & 120 & 965 & 977 & 1677238501210993514 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
64 & 663 & 715 & 1075 & 477 & 901 & 1033 & 1761844611253738259 & $\bullet$ & $\bullet$ & B5iii & $\bullet$ &  &  &  \\
65 & 517 & 535 & 1104 & 128 & 755 & 1089 & 1853111281568261690 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
66 & 281 & 852 & 1067 & 47 & 948 & 1021 & 1858658425371005114 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
67 & 427 & 809 & 1082 & 227 & 959 & 1018 & 1890993323790027354 & $\bullet$ & $\bullet$ & D9 & $\bullet$ &  &  &  \\
68 & 526 & 657 & 1127 & 267 & 827 & 1106 & 2150611907870652914 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\
69 & 548 & 562 & 1209 & 185 & 780 & 1198 & 3181487990044510289 & $\bullet$ &  &  &  &  &  &  \\
70 & 535 & 809 & 1212 & 93 & 1076 & 1115 & 3473475009349383650 & $\bullet$ &  &  &  & $\bullet$ &  &  \\
71 & 573 & 815 & 1255 & 1 & 1123 & 1143 & 4235616918437286539 & $\bullet$ & $\bullet$ &  &  &  &  & J \\
72 & 257 & 769 & 1266 & 99 & 811 & 1262 & 4324294269742791746 & $\bullet$ & $\bullet$ & B6, N7 & $\bullet$ &  &  &  \\
73 & 233 & 916 & 1266 & 46 & 956 & 1257 & 4708070550854124401 & $\bullet$ &  &  &  &  &  &  \\
74 & 386 & 1021 & 1323 & 69 & 1154 & 1267 & 6498509100201385346 & $\bullet$ & $\bullet$ & Br4 & $\bullet$ &  & $\bullet$ &  \\

\end{longtable}
}

\section{Classes of the rational curves of degree $\le12$, the two section curves of degree $11$, and the $48$ non-section curves}\label{app:classes}

\apphead{The two section curves of degree $11$.}
Orbit $10$ of Table~\ref{tab:sections}, representative $S=2g_3=(0,0,2,0)$, $\lambda=m/n$:
{\small
\begin{align*}
x &= m^{11} - 12m^{10}n + 74m^{9}n^{2} - 304m^{8}n^{3} + 883m^{7}n^{4} - 1768m^{6}n^{5}\\
&\quad  + 2237m^{5}n^{6} - 1306m^{4}n^{7} - 674m^{3}n^{8} + 1818m^{2}n^{9} - 1269mn^{10} + 324n^{11},\\
y &= 3m^{10}n - 34m^{9}n^{2} + 186m^{8}n^{3} - 640m^{7}n^{4} + 1531m^{6}n^{5} - 2724m^{5}n^{6}\\
&\quad  + 3831m^{4}n^{7} - 4384m^{3}n^{8} + 3850m^{2}n^{9} - 2214mn^{10} + 603n^{11},\\
z &= m^{11} - 13m^{10}n + 70m^{9}n^{2} - 194m^{8}n^{3} + 219m^{7}n^{4} + 321m^{6}n^{5}\\
&\quad  - 1695m^{5}n^{6} + 3185m^{4}n^{7} - 3564m^{3}n^{8} + 2624m^{2}n^{9} - 1275mn^{10} + 333n^{11},\\
u &= -5m^{10}n + 58m^{9}n^{2} - 298m^{8}n^{3} + 886m^{7}n^{4} - 1619m^{6}n^{5} + 1660m^{5}n^{6}\\
&\quad  - 277m^{4}n^{7} - 1848m^{3}n^{8} + 2866m^{2}n^{9} - 2004mn^{10} + 585n^{11},\\
v &= -m^{11} + 11m^{10}n - 52m^{9}n^{2} + 108m^{8}n^{3} + 55m^{7}n^{4} - 921m^{6}n^{5}\\
&\quad  + 2571m^{5}n^{6} - 3907m^{4}n^{7} + 3518m^{3}n^{8} - 1670m^{2}n^{9} + 165mn^{10} + 135n^{11},\\
w &= m^{11} - 14m^{10}n + 82m^{9}n^{2} - 280m^{8}n^{3} + 657m^{7}n^{4} - 1248m^{6}n^{5}\\
&\quad  + 2233m^{5}n^{6} - 3708m^{4}n^{7} + 4850m^{3}n^{8} - 4278m^{2}n^{9} + 2181mn^{10} - 468n^{11}.
\end{align*}

}
Orbit $11$, representative $S=g_1-g_2+g_3=(1,-1,1,0)$:
{\small
\begin{align*}
x &= 729m^{11} - 4374m^{10}n + 12393m^{9}n^{2} - 20034m^{8}n^{3} + 18684m^{7}n^{4} - 7218m^{6}n^{5}\\
&\quad  - 4888m^{5}n^{6} + 9158m^{4}n^{7} - 6389m^{3}n^{8} + 2464m^{2}n^{9} - 497mn^{10} + 36n^{11},\\
y &= -729m^{11} + 5103m^{10}n - 16119m^{9}n^{2} + 31995m^{8}n^{3} - 44514m^{7}n^{4} + 45354m^{6}n^{5}\\
&\quad  - 33474m^{5}n^{6} + 16986m^{4}n^{7} - 5245m^{3}n^{8} + 631m^{2}n^{9} + 113mn^{10} - 37n^{11},\\
z &= 1215m^{10}n - 6480m^{9}n^{2} + 16119m^{8}n^{3} - 24876m^{7}n^{4} + 26658m^{6}n^{5} - 21448m^{5}n^{6}\\
&\quad  + 13470m^{4}n^{7} - 6636m^{3}n^{8} + 2439m^{2}n^{9} - 592mn^{10} + 67n^{11},\\
u &= 729m^{10}n - 2916m^{9}n^{2} + 4293m^{8}n^{3} - 378m^{7}n^{4} - 8640m^{6}n^{5} + 15054m^{5}n^{6}\\
&\quad  - 13636m^{4}n^{7} + 7618m^{3}n^{8} - 2713m^{2}n^{9} + 590mn^{10} - 65n^{11},\\
v &= 729m^{11} - 4860m^{10}n + 14337m^{9}n^{2} - 25272m^{8}n^{3} + 28890m^{7}n^{4} - 22440m^{6}n^{5}\\
&\quad  + 12598m^{5}n^{6} - 6028m^{4}n^{7} + 3013m^{3}n^{8} - 1380m^{2}n^{9} + 401mn^{10} - 52n^{11},\\
w &= 729m^{11} - 4617m^{10}n + 14985m^{9}n^{2} - 31347m^{8}n^{3} + 45558m^{7}n^{4} - 46542m^{6}n^{5}\\
&\quad  + 33278m^{5}n^{6} - 16310m^{4}n^{7} + 5313m^{3}n^{8} - 1137m^{2}n^{9} + 169mn^{10} - 15n^{11}.
\end{align*}

}
Both satisfy \eqref{eq:V}, \eqref{eq:sextic} and \eqref{eq:k2} identically. The first passes through $\#2$ at $(m,n)=(0,1)$, $\#4$ at $(4,1)$, $\#8$ at $(3,1)$; the second through $\#2$ at $(0,1)$ and $\#20$ at $(1,2)$.

\apphead{The $\Q$-rational smooth rational curves of degree $\le12$.}
One representative per orbit of the $48$ symmetries (the non-section curves of degree $\ge7$ carry the names of Section~\ref{sec:newcurves} in the first column), as a vector of coordinates in Bremner's basis
\[
\Lambda_1,\dots,\Lambda_{13}=\Gamma_1,\ \Gamma_2,\ \Gamma_3,\ \Gamma_5,\ \Gamma_6,\ \Gamma_7,\ \Gamma_8,\ \Gamma_9+\Gamma_{10},\ \Gamma_{19}+\Gamma_{20},\ \Gamma_{27}+\Gamma_{28},\ Q_1,\ Q_2,\ Q_5
\]
of $\NS(V_\Q)$. Columns: degree; class; orbit size; tridegree (sorted); whether a section of a Brudno-type pencil; known curve in the orbit; for degree $\ge7$, the minimal number of generator applications from the lines and conics (a) with symmetries and Brudno-pencil involutions only (``--'' $=$ not reached within degree $\le12$), (b) with symmetries and the $\Q$-rational involutions of the $14$ rational pencils, degree strictly increasing; and a one-step construction $\iota(K)$ with a Brudno-pencil involution $\iota=\iota_{C_1+C_2}$ ($\iota_{\Gamma_{10}+\Gamma_{10}}$ is the negation with respect to the section $\Gamma_{10}$, defined over $\Q(i)$) and a known curve $K$ ($C_4$ $=$ Brudno's quartic, $C_5^{\mathrm{iii}}$ $=$ Bremner (iii), $C_6$ $=$ Bremner (iv)), when one exists.

\begin{landscape}
{\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l r l r l c >{\raggedright\arraybackslash}p{4.6cm} c l@{}}
\toprule
name & $d$ & class & orbit & tridegree & BK-sect. & known & steps (a)/(b) & $E$-construction\\\midrule
\endfirsthead
\toprule
name & $d$ & class & orbit & tridegree & BK-sect. & known & steps (a)/(b) & $E$-construction\\\midrule
\endhead
\bottomrule
\endfoot
 & 1 & $(-3,-1,-1,3,1,1,1,2,2,2,-2,-2,-2)$ & 8 & $(1, 1, 1)$ & yes &  &  &  \\
 & 2 & $(-1,-1,-1,2,0,1,0,1,1,1,-1,0,-1)$ & 12 & $(0, 1, 1)$ & yes &  &  &  \\
 & 4 & $(-2,-1,-1,3,0,1,0,1,1,2,-1,0,-1)$ & 24 & $(1, 1, 2)$ & yes & Brudno quartic (= Bremner (i), S(4;4;a), S(4;4;b)) &  &  \\
 & 5 & $(-1,-1,-1,2,0,0,0,1,1,1,0,0,0)$ & 8 & $(1, 1, 1)$ & yes & Bremner (ii) = S(5;1) &  &  \\
 & 5 & $(-1,-1,0,2,0,0,1,0,1,1,0,0,0)$ & 24 & $(1, 3, 3)$ & yes & Bremner (iii) = S(5;9) &  &  \\
 & 6 & $(-1,-1,-1,3,-1,2,1,0,2,2,-1,0,-1)$ & 24 & $(1, 4, 5)$ & yes & Bremner (iv) &  &  \\
 & 7 & $(-2,-2,-1,4,0,2,0,2,1,3,-1,0,-2)$ & 48 & $(1, 4, 4)$ & yes &  & 1 / 1 & $\iota_{\Gamma_{3}+Q_{1}}(C_4)$ \\
R7a & 7 & $(-2,0,0,2,0,0,1,1,1,1,0,0,0)$ & 24 & $(3, 3, 3)$ & no &  & -- / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(S(11;7))$ \\
 & 7 & $(-2,0,0,3,0,0,0,1,1,1,0,0,0)$ & 8 & $(3, 3, 3)$ & no & S(7;11) & -- / 1 & $\iota_{Q_{1}+Q_{2}}(S(11;7))$ \\
 & 8 & $(-3,-1,-1,4,0,1,0,2,2,2,-1,0,-1)$ & 24 & $(2, 3, 3)$ & no & S(8;8;b) & -- / 1 & $\iota_{Q_{1}+Q_{2}}(S(8;8;a))$ \\
R8a & 8 & $(-3,-1,-1,4,0,2,1,1,2,3,-2,0,-1)$ & 48 & $(2, 5, 5)$ & no &  & 3 / 1 & $\iota_{\Gamma_{3}+Q_{1}}(C_4)$ \\
R8b & 8 & $(-3,-1,-1,4,0,2,1,2,2,2,-2,0,-1)$ & 48 & $(3, 4, 5)$ & no &  & -- / 1 & none \\
R8c & 8 & $(-3,-1,-1,4,0,3,0,1,2,3,-2,0,-1)$ & 48 & $(2, 5, 5)$ & no &  & 3 / 1 & $\iota_{\Gamma_{3}+Q_{1}}(C_4)$ \\
R8d & 8 & $(-2,-2,-2,3,1,1,1,2,2,2,-1,0,-1)$ & 24 & $(2, 3, 3)$ & no &  & 3 / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(C_4)$ \\
R8e & 8 & $(-2,-2,-1,4,0,1,0,1,2,2,0,0,-1)$ & 24 & $(2, 3, 3)$ & no &  & 3 / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(C_4)$ \\
 & 8 & $(-2,-1,-1,4,-1,2,1,0,2,3,-1,0,-1)$ & 48 & $(1, 5, 6)$ & yes & Choudhry octic & 1 / 1 & $\iota_{\Gamma_{6}+\Gamma_{7}}(C_4)$ \\
 & 8 & $(-1,-2,-1,3,1,1,-1,2,1,2,-1,0,0)$ & 24 & $(2, 3, 3)$ & no & S(8;8;a) & -- / 1 & $\iota_{Q_{1}+Q_{2}}(S(8;8;b))$ \\
R9a & 9 & $(-3,-1,-1,5,-1,3,1,1,3,3,-2,0,-2)$ & 48 & $(3, 5, 7)$ & no &  & -- / 2 & $\iota_{\Gamma_{3}+Q_{1}}(S(8;8;b))$ \\
R9b & 9 & $(-2,-3,-1,5,0,1,1,2,2,3,-1,0,-2)$ & 48 & $(3, 4, 4)$ & no &  & -- / 1 & none \\
R9c & 9 & $(-2,-2,-2,4,0,3,2,1,3,3,-2,0,-2)$ & 48 & $(3, 5, 7)$ & no &  & -- / 2 & $\iota_{\Gamma_{3}+Q_{1}}(S(8;8;a))$ \\
R9d & 9 & $(-2,-1,-1,4,-1,1,1,1,1,2,0,0,0)$ & 48 & $(3, 3, 5)$ & no &  & 3 / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(S(9;5))$ \\
 & 9 & $(1,-1,0,1,-1,-1,0,-1,0,0,2,2,2)$ & 24 & $(1, 3, 3)$ & yes & S(9;5) & 1 / 1 & $\iota_{Q_{1}+Q_{2}}(C_5^{\mathrm{iii}})$ \\
R10a & 10 & $(-4,-2,-1,6,0,3,0,2,3,4,-2,0,-3)$ & 48 & $(4, 5, 5)$ & no &  & -- / 1 & none \\
R10b & 10 & $(-4,-2,-1,6,0,3,0,3,2,4,-2,0,-3)$ & 48 & $(3, 5, 6)$ & no &  & 3 / 2 & $\iota_{\Gamma_{3}+Q_{1}}(C_5^{\mathrm{iii}})$ \\
R10c & 10 & $(-3,-3,-2,5,1,3,1,3,2,4,-2,0,-3)$ & 48 & $(3, 5, 6)$ & no &  & -- / 2 & $\iota_{\Gamma_{3}+Q_{1}}(S(7;11))$ \\
R10d & 10 & $(-3,-2,-1,5,0,3,0,1,2,3,-1,1,-2)$ & 48 & $(4, 5, 5)$ & no &  & -- / 1 & none \\
R10e & 10 & $(-3,-2,-1,5,1,3,-1,2,1,4,-1,0,-2)$ & 48 & $(2, 5, 7)$ & no &  & -- / 2 & $\iota_{\Gamma_{3}+Q_{1}}(S(8;8;a))$ \\
R10f & 10 & $(-3,-1,-1,4,0,0,1,2,2,2,0,0,-1)$ & 48 & $(3, 3, 4)$ & no &  & -- / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(S(8;8;a))$ \\
R10g & 10 & $(-3,-1,-1,5,-1,2,1,2,2,2,-1,0,-1)$ & 48 & $(4, 5, 5)$ & no &  & -- / 1 & none \\
R10h & 10 & $(-2,-3,-1,5,0,1,0,2,2,3,-1,0,-1)$ & 48 & $(3, 3, 4)$ & no &  & -- / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(S(8;8;b))$ \\
R10i & 10 & $(-2,-3,-1,5,0,1,2,1,3,3,-1,0,-2)$ & 48 & $(3, 5, 6)$ & no &  & -- / 1 & none \\
R10j & 10 & $(-2,-3,-1,5,0,3,0,2,2,4,-1,0,-3)$ & 48 & $(3, 5, 6)$ & no &  & 3 / 2 & $\iota_{\Gamma_{3}+Q_{1}}(C_5^{\mathrm{iii}})$ \\
R10k & 10 & $(-2,0,0,3,-1,1,1,1,1,1,0,1,0)$ & 48 & $(4, 5, 5)$ & no &  & -- / 1 & none \\
 & 10 & $(-1,-2,-1,4,-1,1,0,0,2,2,0,1,0)$ & 48 & $(1, 4, 5)$ & yes &  & 2 / 1 & $\iota_{\Gamma_{3}+Q_{1}}(C_5^{\mathrm{iii}})$ \\
R11a & 11 & $(-4,-3,-2,6,1,4,1,2,3,4,-3,0,-2)$ & 48 & $(4, 6, 7)$ & no &  & 3 / 1 & none \\
R11b & 11 & $(-4,-2,-2,6,0,4,1,2,2,4,-1,0,-3)$ & 48 & $(4, 6, 7)$ & no &  & 3 / 1 & none \\
R11c & 11 & $(-4,-2,-1,6,0,2,0,2,3,3,-1,0,-2)$ & 48 & $(4, 4, 5)$ & no &  & -- / 1 & none \\
R11d & 11 & $(-4,-2,-1,6,0,4,0,2,2,4,-1,0,-3)$ & 48 & $(4, 6, 7)$ & no &  & -- / 1 & none \\
R11e & 11 & $(-4,-2,-1,6,1,3,0,2,3,3,-2,0,-2)$ & 48 & $(5, 5, 7)$ & no &  & -- / 1 & none \\
R11f & 11 & $(-4,-2,-1,6,1,4,-1,2,2,4,-2,0,-2)$ & 48 & $(5, 5, 7)$ & no &  & -- / 1 & none \\
R11g & 11 & $(-4,-1,-1,5,0,3,1,1,3,4,-2,0,-2)$ & 48 & $(3, 7, 7)$ & no &  & 5 / 2 & none \\
R11h & 11 & $(-4,-1,-1,6,-1,3,1,1,3,4,-2,0,-2)$ & 48 & $(3, 7, 7)$ & no &  & 5 / 2 & none \\
R11i & 11 & $(-4,-1,-1,6,-1,3,1,2,2,4,-2,0,-2)$ & 48 & $(5, 5, 7)$ & no &  & -- / 1 & none \\
R11j & 11 & $(-4,-1,-1,6,0,2,1,3,2,3,-2,0,-2)$ & 48 & $(5, 5, 7)$ & no &  & -- / 1 & none \\
R11k & 11 & $(-3,-3,-2,5,1,4,1,2,3,4,-3,0,-2)$ & 48 & $(4, 6, 7)$ & no &  & -- / 1 & none \\
R11l & 11 & $(-3,-2,-2,6,0,2,2,1,3,4,-2,0,-2)$ & 48 & $(3, 7, 7)$ & no &  & 5 / 2 & none \\
R11m & 11 & $(-3,-2,-2,6,0,4,0,1,3,4,-2,0,-2)$ & 48 & $(3, 7, 7)$ & no &  & 5 / 2 & none \\
R11n & 11 & $(-3,-1,0,4,0,0,1,1,2,2,0,0,0)$ & 48 & $(3, 5, 5)$ & no &  & -- / 1 & none \\
R11o & 11 & $(-2,-3,-2,4,2,2,0,3,2,3,-2,0,-1)$ & 48 & $(4, 4, 5)$ & no &  & -- / 1 & none \\
 & 11 & $(-2,-1,-1,4,-1,2,0,0,2,3,-1,1,0)$ & 48 & $(1, 6, 6)$ & yes &  & 2 / 2 & $\iota_{\Gamma_{3}+Q_{1}}(C_4)$ \\
 & 11 & $(0,-2,-1,3,-1,1,-1,1,0,2,1,2,0)$ & 48 & $(1, 4, 4)$ & yes &  & 1 / 1 & $\iota_{\Gamma_{3}+Q_{1}}(C_6)$ \\
R11p & 11 & $(0,0,0,1,-1,-1,0,0,0,0,2,2,2)$ & 24 & $(3, 3, 3)$ & no &  & -- / 1 & $\iota_{\Gamma_{10}+\Gamma_{10}}(S(7;11))$ \\
 & 11 & $(0,0,0,2,-1,-1,-1,0,0,0,2,2,2)$ & 8 & $(3, 3, 3)$ & no & S(11;7) & -- / 1 & $\iota_{Q_{1}+Q_{2}}(S(7;11))$ \\
R12a & 12 & $(-4,-3,-3,7,0,3,2,2,4,5,-3,0,-3)$ & 48 & $(3, 6, 7)$ & no &  & -- / 2 & none \\
R12b & 12 & $(-4,-3,-1,7,0,1,2,2,4,3,-1,0,-3)$ & 48 & $(4, 5, 7)$ & no &  & -- / 3 & none \\
R12c & 12 & $(-4,-2,-1,6,0,2,1,3,2,4,-1,0,-3)$ & 48 & $(3, 6, 7)$ & no &  & 3 / 2 & $\iota_{\Gamma_{3}+Q_{1}}(C_5^{\mathrm{iii}})$ \\
R12d & 12 & $(-4,-2,-1,6,1,3,-1,2,2,4,-1,0,-2)$ & 48 & $(4, 5, 7)$ & no &  & -- / 1 & none \\
R12e & 12 & $(-4,-1,-1,6,-1,2,1,2,2,3,-1,0,-1)$ & 48 & $(5, 5, 6)$ & no &  & -- / 1 & none \\
R12f & 12 & $(-3,-3,-2,7,0,3,0,2,3,5,-3,0,-2)$ & 48 & $(3, 6, 7)$ & no &  & 3 / 2 & $\iota_{\Gamma_{3}+Q_{1}}(C_5^{\mathrm{iii}})$ \\
R12g & 12 & $(-3,-3,-1,6,0,0,3,2,4,2,0,0,-3)$ & 48 & $(3, 6, 7)$ & no &  & -- / 2 & none \\
R12h & 12 & $(-3,-3,-1,6,1,0,2,2,4,2,-1,0,-2)$ & 48 & $(3, 5, 8)$ & no &  & -- / 3 & none \\
R12i & 12 & $(-3,-1,-1,5,-1,4,1,0,3,4,-1,0,-2)$ & 48 & $(3, 8, 9)$ & no &  & -- / 1 & none \\
R12j & 12 & $(-2,-3,-1,6,1,0,1,2,2,3,-1,0,-1)$ & 48 & $(5, 5, 6)$ & no &  & -- / 1 & none \\
R12k & 12 & $(-2,-1,-1,5,2,-1,2,3,3,0,-1,0,-1)$ & 24 & $(2, 9, 9)$ & no &  & 3 / 2 & $\iota_{\Gamma_{6}+\Gamma_{7}}(C_4)$ \\

\end{longtable}\addtocounter{table}{-1}
}
\end{landscape}

\begin{landscape}
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}l r l r l c >{\raggedright\arraybackslash}p{8.6cm} >{\raggedright\arraybackslash}p{3.4cm}@{}}
\caption{The $48$ $\Q$-rational smooth rational curves of degree $\le12$ on $V$ that are not sections of a Brudno-type pencil (Section~\ref{sec:newcurves}): name, degree $d$, class $D$ in the basis $\Lambda_1,\dots,\Lambda_{13}$, orbit size, sorted tridegree, the degree $k$ of the form $f_D$, the multiplicity-free expression $kH-D=\sum C_i$ ($C_i$ lines and conics; the zero locus of $f_D$ on $V$ is $C_D\cup\bigcup C_i$), and the solutions of Appendix~\ref{app:table} lying on a symmetric image of $C_D$ (exact test, all placements).}\label{tab:newcurves}\\
\toprule
name & $d$ & class & orbit & tridegree & $k$ & $kH-D$ & solutions on it\\\midrule
\endfirsthead
\toprule
name & $d$ & class & orbit & tridegree & $k$ & $kH-D$ & solutions on it\\\midrule
\endhead
\bottomrule
\endfoot
R7a & 7 & $(-2,0,0,2,0,0,1,1,1,1,0,0,0)$ & 24 & $(3,3,3)$ & 2 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+Q_{7}+Q_{9}+Q_{10}$ & 1, 4, 5 \\
R8a & 8 & $(-3,-1,-1,4,0,2,1,1,2,3,-2,0,-1)$ & 48 & $(2,5,5)$ & 2 & $\Gamma_{1}+\Gamma_{3}+\Gamma_{15}+\Gamma_{16}+Q_{1}+Q_{9}$ & 1, 31, 37, 39, 41, 52, 53 \\
R8b & 8 & $(-3,-1,-1,4,0,2,1,2,2,2,-2,0,-1)$ & 48 & $(3,4,5)$ & 2 & $\Gamma_{1}+\Gamma_{6}+Q_{1}+Q_{3}+Q_{6}$ & 1, 2, 5, 15, 31 \\
R8c & 8 & $(-3,-1,-1,4,0,3,0,1,2,3,-2,0,-1)$ & 48 & $(2,5,5)$ & 2 & $\Gamma_{1}+\Gamma_{4}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{11}$ & 2, 5, 7, 11, 58 \\
R8d & 8 & $(-2,-2,-2,3,1,1,1,2,2,2,-1,0,-1)$ & 24 & $(2,3,3)$ & 2 & $\Gamma_{2}+\Gamma_{3}+\Gamma_{5}+\Gamma_{7}+Q_{3}+Q_{6}$ & 7, 15, 67 \\
R8e & 8 & $(-2,-2,-1,4,0,1,0,1,2,2,0,0,-1)$ & 24 & $(2,3,3)$ & 2 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{7}+\Gamma_{8}+Q_{7}+Q_{11}$ & 2, 21, 36, 50 \\
R9a & 9 & $(-3,-1,-1,5,-1,3,1,1,3,3,-2,0,-2)$ & 48 & $(3,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{29}+\Gamma_{30}+Q_{1}+Q_{2}+Q_{3}+Q_{11}+Q_{23}+Q_{24}$ & 18, 42, 52 \\
R9b & 9 & $(-2,-3,-1,5,0,1,1,2,2,3,-1,0,-2)$ & 48 & $(3,4,4)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{7}+\Gamma_{31}+\Gamma_{32}+Q_{1}+Q_{9}+Q_{11}+Q_{13}+Q_{14}$ & 1, 7, 15, 50 \\
R9c & 9 & $(-2,-2,-2,4,0,3,2,1,3,3,-2,0,-2)$ & 48 & $(3,5,7)$ & 3 & $\Gamma_{2}+\Gamma_{3}+\Gamma_{5}+Q_{1}+Q_{3}+Q_{7}+Q_{8}+Q_{9}+Q_{11}$ & 7, 11, 27 \\
R9d & 9 & $(-2,-1,-1,4,-1,1,1,1,1,2,0,0,0)$ & 48 & $(3,3,5)$ & 2 & $\Gamma_{1}+\Gamma_{3}+\Gamma_{6}+\Gamma_{15}+\Gamma_{16}+\Gamma_{19}+\Gamma_{20}$ & 2, 8 \\
R10a & 10 & $(-4,-2,-1,6,0,3,0,2,3,4,-2,0,-3)$ & 48 & $(4,5,5)$ & 3 & $\Gamma_{1}+\Gamma_{8}+\Gamma_{15}+\Gamma_{16}+Q_{2}+Q_{5}+Q_{9}+Q_{15}+Q_{16}$ & 1, 7 \\
R10b & 10 & $(-4,-2,-1,6,0,3,0,3,2,4,-2,0,-3)$ & 48 & $(3,5,6)$ & 3 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+\Gamma_{8}+Q_{5}+Q_{6}+Q_{9}+Q_{10}+Q_{11}$ & 2, 22, 27 \\
R10c & 10 & $(-3,-3,-2,5,1,3,1,3,2,4,-2,0,-3)$ & 48 & $(3,5,6)$ & 3 & $\Gamma_{2}+\Gamma_{3}+\Gamma_{5}+\Gamma_{7}+Q_{5}+Q_{6}+Q_{9}+Q_{10}+Q_{11}$ & 3, 7, 58 \\
R10d & 10 & $(-3,-2,-1,5,0,3,0,1,2,3,-1,1,-2)$ & 48 & $(4,5,5)$ & 3 & $\Gamma_{1}+\Gamma_{8}+\Gamma_{9}+\Gamma_{10}+Q_{2}+Q_{6}+Q_{9}+Q_{15}+Q_{16}$ & 64 \\
R10e & 10 & $(-3,-2,-1,5,1,3,-1,2,1,4,-1,0,-2)$ & 48 & $(2,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{7}+\Gamma_{8}+\Gamma_{17}+\Gamma_{18}+\Gamma_{21}+\Gamma_{22}+Q_{8}+Q_{9}+Q_{11}$ & 2, 27, 42 \\
R10f & 10 & $(-3,-1,-1,4,0,0,1,2,2,2,0,0,-1)$ & 48 & $(3,3,4)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{6}+\Gamma_{7}+\Gamma_{21}+\Gamma_{22}+Q_{4}+Q_{7}+Q_{15}+Q_{16}$ & 1, 67 \\
R10g & 10 & $(-3,-1,-1,5,-1,2,1,2,2,2,-1,0,-1)$ & 48 & $(4,5,5)$ & 3 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{21}+\Gamma_{22}+\Gamma_{27}+\Gamma_{28}+Q_{1}+Q_{10}+Q_{23}+Q_{24}$ & 21, 50, 65 \\
R10h & 10 & $(-2,-3,-1,5,0,1,0,2,2,3,-1,0,-1)$ & 48 & $(3,3,4)$ & 3 & $\Gamma_{2}+\Gamma_{3}+\Gamma_{7}+\Gamma_{8}+\Gamma_{15}+\Gamma_{16}+Q_{6}+Q_{8}+Q_{19}+Q_{20}$ & 8, 21, 36 \\
R10i & 10 & $(-2,-3,-1,5,0,1,2,1,3,3,-1,0,-2)$ & 48 & $(3,5,6)$ & 3 & $\Gamma_{2}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{31}+\Gamma_{32}+Q_{9}+Q_{10}+Q_{23}+Q_{24}$ & 21, 74 \\
R10j & 10 & $(-2,-3,-1,5,0,3,0,2,2,4,-1,0,-3)$ & 48 & $(3,5,6)$ & 3 & $\Gamma_{2}+\Gamma_{5}+\Gamma_{7}+\Gamma_{8}+Q_{2}+Q_{5}+Q_{6}+Q_{9}+Q_{11}$ & 1 \\
R10k & 10 & $(-2,0,0,3,-1,1,1,1,1,1,0,1,0)$ & 48 & $(4,5,5)$ & 3 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{19}+\Gamma_{20}+\Gamma_{29}+\Gamma_{30}+Q_{3}+Q_{10}+Q_{23}+Q_{24}$ & 10, 15 \\
R11a & 11 & $(-4,-3,-2,6,1,4,1,2,3,4,-3,0,-2)$ & 48 & $(4,6,7)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{5}+\Gamma_{9}+\Gamma_{10}+Q_{1}+Q_{3}+Q_{6}+Q_{11}$ & 7, 12 \\
R11b & 11 & $(-4,-2,-2,6,0,4,1,2,2,4,-1,0,-3)$ & 48 & $(4,6,7)$ & 3 & $\Gamma_{1}+\Gamma_{3}+\Gamma_{8}+\Gamma_{19}+\Gamma_{20}+Q_{6}+Q_{7}+Q_{9}+Q_{11}$ & 5, 41 \\
R11c & 11 & $(-4,-2,-1,6,0,2,0,2,3,3,-1,0,-2)$ & 48 & $(4,4,5)$ & 4 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{8}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{6}+Q_{12}+Q_{13}+Q_{14}+Q_{15}+Q_{16}$ & 1, 2 \\
R11d & 11 & $(-4,-2,-1,6,0,4,0,2,2,4,-1,0,-3)$ & 48 & $(4,6,7)$ & 4 & $\Gamma_{1}+\Gamma_{15}+\Gamma_{16}+\Gamma_{27}+\Gamma_{28}+Q_{5}+Q_{7}+Q_{9}+Q_{11}+Q_{13}+Q_{14}+Q_{19}+Q_{20}$ & 2, 10, 22 \\
R11e & 11 & $(-4,-2,-1,6,1,3,0,2,3,3,-2,0,-2)$ & 48 & $(5,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{8}+\Gamma_{9}+\Gamma_{10}+\Gamma_{29}+\Gamma_{30}+Q_{3}+Q_{6}+Q_{11}$ & 1, 5, 7 \\
R11f & 11 & $(-4,-2,-1,6,1,4,-1,2,2,4,-2,0,-2)$ & 48 & $(5,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{7}+\Gamma_{8}+\Gamma_{15}+\Gamma_{16}+\Gamma_{17}+\Gamma_{18}+\Gamma_{27}+\Gamma_{28}+Q_{9}+Q_{11}$ & 10 \\
R11g & 11 & $(-4,-1,-1,5,0,3,1,1,3,4,-2,0,-2)$ & 48 & $(3,7,7)$ & 3 & $\Gamma_{1}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{9}+Q_{12}+Q_{23}+Q_{24}$ & 1, 5, 71 \\
R11h & 11 & $(-4,-1,-1,6,-1,3,1,1,3,4,-2,0,-2)$ & 48 & $(3,7,7)$ & 3 & $\Gamma_{1}+\Gamma_{3}+\Gamma_{6}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+\Gamma_{29}+\Gamma_{30}+Q_{9}+Q_{11}$ & 10 \\
R11i & 11 & $(-4,-1,-1,6,-1,3,1,2,2,4,-2,0,-2)$ & 48 & $(5,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{3}+\Gamma_{6}+\Gamma_{15}+\Gamma_{16}+\Gamma_{19}+\Gamma_{20}+\Gamma_{29}+\Gamma_{30}+Q_{9}+Q_{11}$ & 10, 21, 50, 53, 58 \\
R11j & 11 & $(-4,-1,-1,6,0,2,1,3,2,3,-2,0,-2)$ & 48 & $(5,5,7)$ & 3 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+\Gamma_{19}+\Gamma_{20}+\Gamma_{29}+\Gamma_{30}+Q_{3}+Q_{6}+Q_{11}$ & 1, 5, 11 \\
R11k & 11 & $(-3,-3,-2,5,1,4,1,2,3,4,-3,0,-2)$ & 48 & $(4,6,7)$ & 4 & $\Gamma_{2}+\Gamma_{5}+\Gamma_{8}+\Gamma_{25}+\Gamma_{26}+Q_{1}+Q_{2}+Q_{3}+Q_{9}+Q_{10}+Q_{11}+Q_{23}+Q_{24}$ & 1, 37, 58 \\
R11l & 11 & $(-3,-2,-2,6,0,2,2,1,3,4,-2,0,-2)$ & 48 & $(3,7,7)$ & 3 & $\Gamma_{3}+\Gamma_{6}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+\Gamma_{25}+\Gamma_{26}+Q_{9}+Q_{11}$ & 21 \\
R11m & 11 & $(-3,-2,-2,6,0,4,0,1,3,4,-2,0,-2)$ & 48 & $(3,7,7)$ & 3 & $\Gamma_{8}+\Gamma_{9}+\Gamma_{10}+Q_{3}+Q_{10}+Q_{11}+Q_{23}+Q_{24}$ & 2, 39, 54, 74 \\
R11n & 11 & $(-3,-1,0,4,0,0,1,1,2,2,0,0,0)$ & 48 & $(3,5,5)$ & 4 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+Q_{6}+Q_{7}+Q_{9}+Q_{19}+Q_{20}+Q_{21}+Q_{22}$ & 8, 50 \\
R11o & 11 & $(-2,-3,-2,4,2,2,0,3,2,3,-2,0,-1)$ & 48 & $(4,4,5)$ & 4 & $\Gamma_{2}+\Gamma_{5}+\Gamma_{8}+\Gamma_{25}+\Gamma_{26}+\Gamma_{31}+\Gamma_{32}+Q_{2}+Q_{9}+Q_{10}+Q_{19}+Q_{20}+Q_{23}+Q_{24}$ & 2, 3, 5, 21 \\
R11p & 11 & $(0,0,0,1,-1,-1,0,0,0,0,2,2,2)$ & 24 & $(3,3,3)$ & 4 & $\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+Q_{7}+Q_{9}+Q_{10}+Q_{13}+Q_{14}+Q_{15}+Q_{16}+Q_{17}+Q_{18}$ & 3, 8 \\
R12a & 12 & $(-4,-3,-3,7,0,3,2,2,4,5,-3,0,-3)$ & 48 & $(3,6,7)$ & 4 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{3}+\Gamma_{7}+\Gamma_{31}+\Gamma_{32}+Q_{1}+Q_{3}+Q_{4}+Q_{9}+Q_{11}+Q_{23}+Q_{24}$ & -- \\
R12b & 12 & $(-4,-3,-1,7,0,1,2,2,4,3,-1,0,-3)$ & 48 & $(4,5,7)$ & 4 & $\Gamma_{1}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+Q_{5}+Q_{6}+Q_{11}+Q_{15}+Q_{16}+Q_{21}+Q_{22}$ & 3, 7, 9 \\
R12c & 12 & $(-4,-2,-1,6,0,2,1,3,2,4,-1,0,-3)$ & 48 & $(3,6,7)$ & 3 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{6}+\Gamma_{7}+\Gamma_{21}+\Gamma_{22}+Q_{5}+Q_{6}+Q_{9}$ & 1 \\
R12d & 12 & $(-4,-2,-1,6,1,3,-1,2,2,4,-1,0,-2)$ & 48 & $(4,5,7)$ & 4 & $\Gamma_{1}+\Gamma_{8}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{5}+Q_{6}+Q_{13}+Q_{14}+Q_{19}+Q_{20}$ & 37 \\
R12e & 12 & $(-4,-1,-1,6,-1,2,1,2,2,3,-1,0,-1)$ & 48 & $(5,5,6)$ & 4 & $\Gamma_{1}+\Gamma_{4}+\Gamma_{6}+\Gamma_{7}+\Gamma_{15}+\Gamma_{16}+\Gamma_{19}+\Gamma_{20}+\Gamma_{21}+\Gamma_{22}+\Gamma_{27}+\Gamma_{28}+Q_{3}+Q_{10}+Q_{23}+Q_{24}$ & 1, 3, 5, 10 \\
R12f & 12 & $(-3,-3,-2,7,0,3,0,2,3,5,-3,0,-2)$ & 48 & $(3,6,7)$ & 3 & $\Gamma_{2}+\Gamma_{3}+\Gamma_{7}+\Gamma_{8}+\Gamma_{15}+\Gamma_{16}+Q_{1}+Q_{9}+Q_{11}$ & 27 \\
R12g & 12 & $(-3,-3,-1,6,0,0,3,2,4,2,0,0,-3)$ & 48 & $(3,6,7)$ & 4 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{3}+\Gamma_{7}+\Gamma_{15}+\Gamma_{16}+Q_{5}+Q_{6}+Q_{7}+Q_{8}+Q_{12}+Q_{15}+Q_{16}$ & 42 \\
R12h & 12 & $(-3,-3,-1,6,1,0,2,2,4,2,-1,0,-2)$ & 48 & $(3,5,8)$ & 4 & $\Gamma_{2}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{5}+Q_{6}+Q_{15}+Q_{16}+Q_{21}+Q_{22}$ & 18, 42 \\
R12i & 12 & $(-3,-1,-1,5,-1,4,1,0,3,4,-1,0,-2)$ & 48 & $(3,8,9)$ & 4 & $\Gamma_{1}+\Gamma_{8}+Q_{1}+Q_{2}+Q_{3}+Q_{4}+Q_{7}+Q_{9}+Q_{11}+Q_{23}+Q_{24}$ & 2, 39 \\
R12j & 12 & $(-2,-3,-1,6,1,0,1,2,2,3,-1,0,-1)$ & 48 & $(5,5,6)$ & 4 & $\Gamma_{1}+\Gamma_{2}+\Gamma_{5}+\Gamma_{7}+\Gamma_{9}+\Gamma_{10}+\Gamma_{15}+\Gamma_{16}+\Gamma_{19}+\Gamma_{20}+\Gamma_{31}+\Gamma_{32}+Q_{5}+Q_{8}+Q_{19}+Q_{20}$ & 2, 4, 65 \\
R12k & 12 & $(-2,-1,-1,5,2,-1,2,3,3,0,-1,0,-1)$ & 24 & $(2,9,9)$ & 3 & $\Gamma_{1}+\Gamma_{7}+\Gamma_{25}+\Gamma_{26}+\Gamma_{27}+\Gamma_{28}+\Gamma_{29}+\Gamma_{30}+\Gamma_{31}+\Gamma_{32}+Q_{11}$ & 2 \\
\end{longtable}
}
\end{landscape}

\section{Parametrisations of the non-section curves of degree $\le9$}\label{app:param}
\apphead{Explicit parametrisations of the new curves of degree $7$, $8$ and $9$.} Each sextuple of binary forms below parametrises the curve $C_D$ of the indicated class birationally (verified: the forms satisfy the three quadrics of $V$ identically, have degree exactly $d$ and no common factor, vanish on $f_D$ and on the whole ideal of $C_D$, and their intersection numbers with the $56$ lines and conics give back the class $D$ with $D^2=-2$). The coefficient lists of all $48$ curves, the forms $f_D$ and generators of the ideals are in \texttt{new\_curves.json}.
{\small
\par\smallskip\noindent\textbf{R7a} ($d=7$, $D=(-2,0,0,2,0,0,1,1,1,1,0,0,0)$, $2H-D=\Gamma_{1}+\Gamma_{6}+\Gamma_{7}+Q_{7}+Q_{9}+Q_{10}$; $f_D=2xz + 2yz - xu - yu + zu - u^{2} + xv + yv - zv + 2uv + v^{2} + xw + yw - 3zw + 2uw - w^{2}$):
\begin{align*}
x &= 3m^{7} - 127m^{6}n - 100m^{5}n^{2} - 69m^{4}n^{3} - 24m^{3}n^{4}\\
&\quad  - 7m^{2}n^{5} - mn^{6},\\
y &= 80m^{7} + 57m^{6}n - 5m^{5}n^{2} - 36m^{4}n^{3} - 23m^{3}n^{4}\\
&\quad  - 14m^{2}n^{5} - 3mn^{6} - n^{7},\\
z &= 55m^{7} + 104m^{6}n + 83m^{5}n^{2} + 87m^{4}n^{3} + 37m^{3}n^{4}\\
&\quad  + 19m^{2}n^{5} + 4mn^{6} + n^{7},\\
u &= 32m^{7} + 129m^{6}n + 107m^{5}n^{2} + 84m^{4}n^{3} + 33m^{3}n^{4}\\
&\quad  + 16m^{2}n^{5} + 3mn^{6} + n^{7},\\
v &= -43m^{7} - 8m^{6}n - 81m^{5}n^{2} - 59m^{4}n^{3} - 37m^{3}n^{4}\\
&\quad  - 17m^{2}n^{5} - 4mn^{6} - n^{7},\\
w &= -81m^{7} - 67m^{6}n - 18m^{5}n^{2} - 23m^{4}n^{3} + 4m^{3}n^{4}\\
&\quad  - m^{2}n^{5} + mn^{6}.
\end{align*}
\par\smallskip\noindent\textbf{R8a} ($d=8$, $D=(-3,-1,-1,4,0,2,1,1,2,3,-2,0,-1)$, $2H-D=\Gamma_{1}+\Gamma_{3}+\Gamma_{15}+\Gamma_{16}+Q_{1}+Q_{9}$; $f_D=3xy + yz + 5xu + yu + 4zu - 2u^{2} - 2xv - 5yv - 2uv + 3v^{2} + 3xw + 2yw - 6zw + 3uw - 3vw - 5w^{2}$):
\begin{align*}
x &= 175m^{7}n + 95m^{6}n^{2} + 85m^{5}n^{3} + 51m^{4}n^{4} + 9m^{3}n^{5}\\
&\quad  + 17m^{2}n^{6} - mn^{7} + n^{8},\\
y &= -125m^{8} - 175m^{7}n - 115m^{6}n^{2} - 161m^{5}n^{3} - 35m^{4}n^{4}\\
&\quad  - 29m^{3}n^{5} - 5m^{2}n^{6} - 3mn^{7},\\
z &= 125m^{8} + 50m^{7}n + 30m^{6}n^{2} - 8m^{5}n^{3} + 10m^{4}n^{4}\\
&\quad  + 2m^{3}n^{5} + 6m^{2}n^{6} + n^{8},\\
u &= 125m^{8} + 125m^{7}n + 205m^{6}n^{2} + 95m^{5}n^{3} + 59m^{4}n^{4}\\
&\quad  + 35m^{3}n^{5} - m^{2}n^{6} + 5mn^{7},\\
v &= -125m^{8} - 100m^{7}n - 90m^{6}n^{2} - 78m^{5}n^{3} - 34m^{4}n^{4}\\
&\quad  + 4m^{3}n^{5} - 10m^{2}n^{6} + 2mn^{7} - n^{8},\\
w &= 25m^{7}n + 45m^{6}n^{2} + 99m^{5}n^{3} + 7m^{4}n^{4} + 35m^{3}n^{5}\\
&\quad  + 3m^{2}n^{6} + mn^{7} + n^{8}.
\end{align*}
\par\smallskip\noindent\textbf{R8b} ($d=8$, $D=(-3,-1,-1,4,0,2,1,2,2,2,-2,0,-1)$, $2H-D=\Gamma_{1}+\Gamma_{6}+Q_{1}+Q_{3}+Q_{6}$; $f_D=3xy - 2xz - 6yz - 2xu - yu + u^{2} - 3xv - 6yv + 6zv + uv + 5v^{2} - 2yw + 3zw + 2uw + 2vw - w^{2}$):
\begin{align*}
x &= 12m^{8} - 46m^{7}n + 97m^{6}n^{2} - 109m^{5}n^{3} + 84m^{4}n^{4}\\
&\quad  - 34m^{3}n^{5} - m^{2}n^{6} + 7mn^{7} - 4n^{8},\\
y &= 4m^{8} + 20m^{7}n - 35m^{6}n^{2} + 89m^{5}n^{3} - 100m^{4}n^{4}\\
&\quad  + 98m^{3}n^{5} - 50m^{2}n^{6} + 20mn^{7} - 2n^{8},\\
z &= -16m^{8} + 28m^{7}n - 43m^{6}n^{2} + 31m^{5}n^{3} - 43m^{4}n^{4}\\
&\quad  + 29m^{3}n^{5} - 31m^{2}n^{6} + 13mn^{7} - 6n^{8},\\
u &= -4m^{8} + 50m^{7}n - 79m^{6}n^{2} + 99m^{5}n^{3} - 42m^{4}n^{4}\\
&\quad  + 6m^{3}n^{5} + 22m^{2}n^{6} - 12mn^{7} + 6n^{8},\\
v &= 16m^{8} - 36m^{7}n + 89m^{6}n^{2} - 99m^{5}n^{3} + 90m^{4}n^{4}\\
&\quad  - 48m^{3}n^{5} + 23m^{2}n^{6} - 7mn^{7} + 2n^{8},\\
w &= -12m^{8} + 12m^{7}n + 29m^{6}n^{2} - 81m^{5}n^{3} + 121m^{4}n^{4}\\
&\quad  - 91m^{3}n^{5} + 53m^{2}n^{6} - 15mn^{7} + 4n^{8}.
\end{align*}
\par\smallskip\noindent\textbf{R8c} ($d=8$, $D=(-3,-1,-1,4,0,3,0,1,2,3,-2,0,-1)$, $2H-D=\Gamma_{1}+\Gamma_{4}+\Gamma_{15}+\Gamma_{16}+Q_{3}+Q_{11}$; $f_D=xy + 4xz + yz - 3xu - yu - 2u^{2} - 2xv + 3yv - 4zv - 2uv - v^{2} + 5xw + 2yw + 6zw + uw - 3vw + 7w^{2}$):
\begin{align*}
x &= 3m^{8} - m^{7}n + 29m^{6}n^{2} + 5m^{5}n^{3} + 119m^{4}n^{4}\\
&\quad  + 65m^{3}n^{5} + 55m^{2}n^{6} - 25mn^{7} - 250n^{8},\\
y &= -2m^{8} - 11m^{7}n - 37m^{6}n^{2} - 69m^{5}n^{3} - 223m^{4}n^{4}\\
&\quad  - 257m^{3}n^{5} - 595m^{2}n^{6} - 375mn^{7} - 375n^{8},\\
z &= -m^{8} + 10m^{7}n + 12m^{6}n^{2} + 148m^{5}n^{3} + 164m^{4}n^{4}\\
&\quad  + 526m^{3}n^{5} + 360m^{2}n^{6} + 600mn^{7} + 125n^{8},\\
u &= 2m^{8} - 5m^{7}n - 23m^{6}n^{2} - 87m^{5}n^{3} - 231m^{4}n^{4}\\
&\quad  - 355m^{3}n^{5} - 545m^{2}n^{6} - 325mn^{7} - 375n^{8},\\
v &= m^{8} + 16m^{7}n + 12m^{6}n^{2} + 94m^{5}n^{3} - 12m^{4}n^{4}\\
&\quad  + 164m^{3}n^{5} - 200m^{2}n^{6} + 50mn^{7} - 125n^{8},\\
w &= -3m^{8} - m^{7}n - 51m^{6}n^{2} - 75m^{5}n^{3} - 291m^{4}n^{4}\\
&\quad  - 323m^{3}n^{5} - 525m^{2}n^{6} - 425mn^{7} - 250n^{8}.
\end{align*}
\par\smallskip\noindent\textbf{R8d} ($d=8$, $D=(-2,-2,-2,3,1,1,1,2,2,2,-1,0,-1)$, $2H-D=\Gamma_{2}+\Gamma_{3}+\Gamma_{5}+\Gamma_{7}+Q_{3}+Q_{6}$; $f_D=7xy + 2xz + 6yz + 2xu - 3yu + 4zu - 3u^{2} - xv + 10yv - 2zv + 7uv - 3v^{2} - 2xw + 4yw - zw + 6uw + 2vw + 5w^{2}$):
\begin{align*}
x &= m^{8} - 10m^{7}n + 13m^{6}n^{2} - 50m^{5}n^{3} - 137m^{4}n^{4}\\
&\quad  - 118m^{3}n^{5} - 245m^{2}n^{6} - 750mn^{7},\\
y &= -3m^{8} - m^{7}n - 32m^{6}n^{2} - 51m^{5}n^{3} - 116m^{4}n^{4}\\
&\quad  - 379m^{3}n^{5} - 60m^{2}n^{6} - 825mn^{7} - 1125n^{8},\\
z &= 2m^{8} + 6m^{7}n + 5m^{6}n^{2} + 138m^{5}n^{3} + 117m^{4}n^{4}\\
&\quad  + 430m^{3}n^{5} + 1015m^{2}n^{6} + 1050mn^{7} + 1125n^{8},\\
u &= 2m^{8} - 2m^{7}n + 41m^{6}n^{2} + 50m^{5}n^{3} + 161m^{4}n^{4}\\
&\quad  + 586m^{3}n^{5} + 575m^{2}n^{6} + 1350mn^{7} + 1125n^{8},\\
v &= m^{8} + 3m^{7}n + 4m^{6}n^{2} + 57m^{5}n^{3} - 48m^{4}n^{4}\\
&\quad  + 137m^{3}n^{5} + 200m^{2}n^{6} - 525mn^{7} - 1125n^{8},\\
w &= -3m^{8} - 2m^{7}n - 31m^{6}n^{2} - 54m^{5}n^{3} - 217m^{4}n^{4}\\
&\quad  - 170m^{3}n^{5} - 765m^{2}n^{6} - 1350mn^{7}.
\end{align*}
\par\smallskip\noindent\textbf{R8e} ($d=8$, $D=(-2,-2,-1,4,0,1,0,1,2,2,0,0,-1)$, $2H-D=\Gamma_{1}+\Gamma_{2}+\Gamma_{7}+\Gamma_{8}+Q_{7}+Q_{11}$; $f_D=2xy - 6xz + 5yz + 5xu - 2yu - 4zu + 5u^{2} + 4xv - 4yv - 3zv + 6uv - 3v^{2} + 2xw + 7yw + 4zw - 2uw + 5vw - 3w^{2}$):
\begin{align*}
x &= 4500m^{8} + 8950m^{7}n + 5735m^{6}n^{2} + 3930m^{5}n^{3} + 443m^{4}n^{4}\\
&\quad  + 94m^{3}n^{5} - 243m^{2}n^{6} - 54mn^{7} - 27n^{8},\\
y &= -4625m^{8} + 3050m^{7}n + 3025m^{6}n^{2} + 5386m^{5}n^{3} + 2791m^{4}n^{4}\\
&\quad  + 1478m^{3}n^{5} + 439m^{2}n^{6} + 102mn^{7} + 18n^{8},\\
z &= 8375m^{8} + 7175m^{7}n + 10200m^{6}n^{2} + 4893m^{5}n^{3} + 3388m^{4}n^{4}\\
&\quad  + 669m^{3}n^{5} + 292m^{2}n^{6} - 9mn^{7} + 9n^{8},\\
u &= -8125m^{8} - 8350m^{7}n - 9915m^{6}n^{2} - 5130m^{5}n^{3} - 2657m^{4}n^{4}\\
&\quad  - 726m^{3}n^{5} - 113m^{2}n^{6} + 6mn^{7} + 18n^{8},\\
v &= -6500m^{8} - 850m^{7}n - 3005m^{6}n^{2} + 298m^{5}n^{3} - 953m^{4}n^{4}\\
&\quad  - 214m^{3}n^{5} - 347m^{2}n^{6} - 66mn^{7} - 27n^{8},\\
w &= -1875m^{8} - 6875m^{7}n - 4660m^{6}n^{2} - 5529m^{5}n^{3} - 2296m^{4}n^{4}\\
&\quad  - 1553m^{3}n^{5} - 384m^{2}n^{6} - 147mn^{7} - 9n^{8}.
\end{align*}
\par\smallskip\noindent\textbf{R9a} ($d=9$, $D=(-3,-1,-1,5,-1,3,1,1,3,3,-2,0,-2)$, $3H-D=\Gamma_{1}+\Gamma_{29}+\Gamma_{30}+Q_{1}+Q_{2}+Q_{3}+Q_{11}+Q_{23}+Q_{24}$; $f_D=2xyu + 2xzu - xu^{2} + 2yu^{2} + 2zu^{2} - u^{3} + 2xyv + 2xzv - 2yzv - 5xuv + 3yuv - 3u^{2}v - xv^{2} + 2yv^{2} - 2uv^{2} - v^{3} + 2yzw - 2xuw - 2yuw - zuw + 2yvw - 2v^{2}w + xw^{2} + vw^{2}$):
\begin{align*}
x &= 3m^{9} + 4m^{8}n + 29m^{7}n^{2} + 34m^{6}n^{3} + 105m^{5}n^{4}\\
&\quad  + 92m^{4}n^{5} + 166m^{3}n^{6} + 86m^{2}n^{7} + 96mn^{8} + 10n^{9},\\
y &= 2m^{9} + 6m^{8}n + 16m^{7}n^{2} + 50m^{6}n^{3} + 45m^{5}n^{4}\\
&\quad  + 148m^{4}n^{5} + 59m^{3}n^{6} + 184m^{2}n^{7} + 35mn^{8} + 80n^{9},\\
z &= m^{9} - 2m^{8}n + 12m^{7}n^{2} + 2m^{6}n^{3} + 55m^{5}n^{4}\\
&\quad  + 64m^{4}n^{5} + 112m^{3}n^{6} + 168m^{2}n^{7} + 83mn^{8} + 130n^{9},\\
u &= 2m^{9} + 6m^{8}n + 24m^{7}n^{2} + 38m^{6}n^{3} + 105m^{5}n^{4}\\
&\quad  + 78m^{4}n^{5} + 199m^{3}n^{6} + 46m^{2}n^{7} + 137mn^{8} - 10n^{9},\\
v &= -m^{9} + 2m^{8}n + m^{7}n^{2} + 20m^{6}n^{3} + 35m^{5}n^{4}\\
&\quad  + 86m^{4}n^{5} + 98m^{3}n^{6} + 174m^{2}n^{7} + 80mn^{8} + 130n^{9},\\
w &= 3m^{9} + 4m^{8}n + 28m^{7}n^{2} + 26m^{6}n^{3} + 95m^{5}n^{4}\\
&\quad  + 72m^{4}n^{5} + 136m^{3}n^{6} + 112m^{2}n^{7} + 69mn^{8} + 80n^{9}.
\end{align*}
\par\smallskip\noindent\textbf{R9b} ($d=9$, $D=(-2,-3,-1,5,0,1,1,2,2,3,-1,0,-2)$, $3H-D=\Gamma_{1}+\Gamma_{2}+\Gamma_{7}+\Gamma_{31}+\Gamma_{32}+Q_{1}+Q_{9}+Q_{11}+Q_{13}+Q_{14}$; $f_D=xyz - 5xyu + 4yzu + 2xu^{2} - yu^{2} - 2zu^{2} - 7u^{3} + 3xyv - xzv - yzv + 7xuv + 8yuv - 6zuv + 3u^{2}v - 3xv^{2} - 3yv^{2} + zv^{2} + uv^{2} + 3v^{3} - xyw + 9xzw + yzw + 8xuw + 4yuw - 5zuw - 6u^{2}w - xvw - 5yvw - 3zvw - 4uvw + 5v^{2}w + 6xw^{2} + 2yw^{2} - 10zw^{2} + 2uw^{2} - 6w^{3}$):
\begin{align*}
x &= 4m^{9} - 10m^{8}n + 7m^{7}n^{2} - 46m^{6}n^{3} + 98m^{5}n^{4}\\
&\quad  - 92m^{4}n^{5} + 60m^{3}n^{6} - 46m^{2}n^{7} + 13mn^{8} - 4n^{9},\\
y &= 8m^{9} - 24m^{8}n + 63m^{7}n^{2} - 113m^{6}n^{3} + 97m^{5}n^{4}\\
&\quad  - 59m^{4}n^{5} + 37m^{3}n^{6} - 24m^{2}n^{7} + 9mn^{8} - 6n^{9},\\
z &= -12m^{9} + 36m^{8}n - 43m^{7}n^{2} + 8m^{6}n^{3} - m^{5}n^{4}\\
&\quad  + 6m^{4}n^{5} + 22m^{3}n^{6} - 16m^{2}n^{7} + 6mn^{8} - 2n^{9},\\
u &= -12m^{9} + 34m^{8}n - 31m^{7}n^{2} - 10m^{6}n^{3} + 77m^{5}n^{4}\\
&\quad  - 84m^{4}n^{5} + 58m^{3}n^{6} - 32m^{2}n^{7} + 10mn^{8} - 6n^{9},\\
v &= 4m^{9} + 16m^{8}n - 71m^{7}n^{2} + 105m^{6}n^{3} - 87m^{5}n^{4}\\
&\quad  + 43m^{4}n^{5} + 7m^{3}n^{6} - 2m^{2}n^{7} + 5mn^{8} - 4n^{9},\\
w &= 8m^{9} - 40m^{8}n + 55m^{7}n^{2} - 58m^{6}n^{3} + 84m^{5}n^{4}\\
&\quad  - 94m^{4}n^{5} + 70m^{3}n^{6} - 30m^{2}n^{7} + 19mn^{8} - 2n^{9}.
\end{align*}
\par\smallskip\noindent\textbf{R9c} ($d=9$, $D=(-2,-2,-2,4,0,3,2,1,3,3,-2,0,-2)$, $3H-D=\Gamma_{2}+\Gamma_{3}+\Gamma_{5}+Q_{1}+Q_{3}+Q_{7}+Q_{8}+Q_{9}+Q_{11}$; $f_D=xyu - 2xzu + yu^{2} - 2zu^{2} - u^{3} + xyv + 2yzv - 3xuv + yuv - u^{2}v + yv^{2} - v^{3} + xzw - 2xuw - 2zuw - 2u^{2}w + 2yvw + 2zvw + xw^{2} - yw^{2} + 2zw^{2} - uw^{2} + vw^{2} + 2w^{3}$):
\begin{align*}
x &= 25m^{9} - 29m^{8}n + 15m^{7}n^{2} + 19m^{6}n^{3} - 45m^{5}n^{4}\\
&\quad  + 45m^{4}n^{5} - 28m^{3}n^{6} + 10m^{2}n^{7} - 2mn^{8},\\
y &= -15m^{9} + 29m^{8}n - 73m^{7}n^{2} + 73m^{6}n^{3} - 56m^{5}n^{4}\\
&\quad  + 16m^{4}n^{5} + m^{3}n^{6} - 7m^{2}n^{7} + 3mn^{8} - n^{9},\\
z &= 5m^{9} + 17m^{8}n - 36m^{7}n^{2} + 58m^{6}n^{3} - 53m^{5}n^{4}\\
&\quad  + 47m^{4}n^{5} - 30m^{3}n^{6} + 16m^{2}n^{7} - 5mn^{8} + n^{9},\\
u &= -15m^{9} + 3m^{8}n + 25m^{7}n^{2} - 55m^{6}n^{3} + 62m^{5}n^{4}\\
&\quad  - 50m^{4}n^{5} + 31m^{3}n^{6} - 15m^{2}n^{7} + 5mn^{8} - n^{9},\\
v &= 25m^{9} - 31m^{8}n + 21m^{7}n^{2} + 3m^{6}n^{3} + m^{5}n^{4}\\
&\quad  - 7m^{4}n^{5} + 12m^{3}n^{6} - 6m^{2}n^{7} + 2mn^{8},\\
w &= 5m^{9} - 51m^{8}n + 68m^{7}n^{2} - 70m^{6}n^{3} + 35m^{5}n^{4}\\
&\quad  - 21m^{4}n^{5} + 10m^{3}n^{6} - 8m^{2}n^{7} + 3mn^{8} - n^{9}.
\end{align*}
\par\smallskip\noindent\textbf{R9d} ($d=9$, $D=(-2,-1,-1,4,-1,1,1,1,1,2,0,0,0)$, $2H-D=\Gamma_{1}+\Gamma_{3}+\Gamma_{6}+\Gamma_{15}+\Gamma_{16}+\Gamma_{19}+\Gamma_{20}$; $f_D=xy - 4xz + 2yz + 17xu - 3yu + 7zu - 5u^{2} - xv + 9yv + zv - 2uv + 11v^{2} - 3xw - yw - 2zw - uw - 3vw - 5w^{2}$):
\begin{align*}
x &= 74m^{9} + 157m^{8}n + 126m^{7}n^{2} + 845m^{6}n^{3} - 91m^{5}n^{4}\\
&\quad  + 1231m^{4}n^{5} - 291m^{3}n^{6} + 825m^{2}n^{7} - 160mn^{8} + 200n^{9},\\
y &= 72m^{9} - 55m^{8}n + 200m^{7}n^{2} - 394m^{6}n^{3} + 858m^{5}n^{4}\\
&\quad  - 540m^{4}n^{5} + 636m^{3}n^{6} + 25m^{2}n^{7} + 70mn^{8} + 100n^{9},\\
z &= 134m^{9} + 138m^{8}n + 496m^{7}n^{2} + 82m^{6}n^{3} + 370m^{5}n^{4}\\
&\quad  + 557m^{4}n^{5} - 298m^{3}n^{6} + 545m^{2}n^{7} - 180mn^{8} + 100n^{9},\\
u &= -104m^{9} + 95m^{8}n + 48m^{7}n^{2} + 565m^{6}n^{3} - 23m^{5}n^{4}\\
&\quad  + 977m^{4}n^{5} - 219m^{3}n^{6} + 585m^{2}n^{7} - 80mn^{8} + 100n^{9},\\
v &= 130m^{9} + 198m^{8}n + 248m^{7}n^{2} + 518m^{6}n^{3} - 184m^{5}n^{4}\\
&\quad  + 415m^{4}n^{5} - 188m^{3}n^{6} - 95m^{2}n^{7} + 30mn^{8} - 100n^{9},\\
w &= 30m^{9} + 343m^{8}n + 112m^{7}n^{2} + 724m^{6}n^{3} + 1146m^{4}n^{5}\\
&\quad  - 324m^{3}n^{6} + 845m^{2}n^{7} - 160mn^{8} + 200n^{9}.
\end{align*}
}

\section{The $1003$ primitive solutions with terms $\le10^5$}\label{app:table5}
The same list, searchable and sorted by surface, is in the applet (\applet). Each entry is $x,y,z\mid u,v,w$ (absolute values, each side in increasing order) with $x^6+y^6+z^6=u^6+v^6+w^6$; the signs making $\sum x^2=\sum u^2$ and the other relations hold are recovered by the classification. Labels: V on a copy of Bremner's $V$; S on a copy of Choudhry's $\Sch$; X on $W$ but on no plane, no copy of $V$ and no copy of $\Sch$ (the unexplained solutions of Section~\ref{sec:census5}); $\ast$ not on $M_2$. Superscripts: q on Brudno's quartic family; 7 on $Y_7$, i.e.\ some arrangement satisfies $x+y+7z=u+v+7w$. Sorted by height, down the columns. (Data file \texttt{primitive\_M100000\_classified.txt}.)
\begin{center}\fontsize{7}{8.6}\selectfont
\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}ll@{\hspace{8pt}}ll@{\hspace{8pt}}ll@{}}
\toprule
solution & & solution & & solution & \\\midrule
\endfirsthead
\toprule
solution & & solution & & solution & \\\midrule
\endhead
\bottomrule
\endfoot
3,19,22$\mid$10,15,23 & V$^{\mathrm{q7}}$ & 3946,9175,12465$\mid$5459,8131,12618 & X & 10039,38404,48577$\mid$14629,36116,49163 & V\\
15,52,65$\mid$36,37,67 & V$^{\mathrm{q7}}$ & 1161,11177,11896$\mid$5521,8607,12776 & V$^{\mathrm{7}}$ & 4663,37279,48192$\mid$18481,31097,49248 & V$^{\mathrm{q}}$\\
23,54,73$\mid$33,47,74 & V$^{\mathrm{q7}}$ & 5403,12011,12646$\mid$5606,11661,12883 & X & 3953,43012,45729$\mid$23756,30963,49333 & V\\
3,55,80$\mid$32,43,81 & V$^{\mathrm{q}}$ & 5916,8602,12889$\mid$6567,8044,12934 & X & 12827,36484,48843$\mid$20583,31601,49588 & V$^{\mathrm{q}}$\\
11,65,78$\mid$37,50,81 & V$^{\mathrm{q}}$ & 3457,10211,12774$\mid$4661,9463,12966 & V & 10739,14961,49965$\mid$24705,37689,48161 & $\ast$\\
40,125,129$\mid$51,113,136 & V$^{\mathrm{7}}$ & 1268,10879,12537$\mid$5116,8933,13083 & V$^{\mathrm{q}}$ & 4137,34214,49457$\mid$21926,25303,50127 & V$^{\mathrm{q}}$\\
25,62,138$\mid$82,92,135 & $\ast$ & 2711,10041,12757$\mid$6185,7815,13099 & X & 10483,39196,48579$\mid$25959,28577,50156 & V\\
1,132,133$\mid$71,92,147 & V$^{\mathrm{q7}}$ & 2399,9323,13030$\mid$5297,7739,13210 & V & 1947,45266,48487$\mid$12503,41067,50606 & V$^{\mathrm{q}}$\\
26,169,225$\mid$111,121,230 & V$^{\mathrm{q}}$ & 4167,10651,12809$\mid$7471,7937,13269 & V & 26396,42513,49025$\mid$34019,34395,50668 & V\\
14,163,243$\mid$75,142,245 & V$^{\mathrm{q7}}$ & 487,12211,12804$\mid$2629,11364,13313 & V & 3435,45019,46828$\mid$20945,34983,50684 & S\\
11,188,243$\mid$103,148,249 & V$^{\mathrm{q}}$ & 718,12237,12409$\mid$4203,10354,13393 & V & 3305,37788,49619$\mid$25055,26244,50837 & V$^{\mathrm{q}}$\\
29,197,261$\mid$131,139,267 & V & 3588,9347,13289$\mid$6653,7164,13463 & S & 11405,44125,47946$\mid$23851,34731,50998 & S\\
36,179,275$\mid$65,169,276 & V$^{\mathrm{q7}}$ & 1931,10721,13078$\mid$6431,8053,13546 & V & 20323,33717,51044$\mid$21327,32972,51121 & V\\
113,241,282$\mid$173,186,293 & V & 7352,11681,13043$\mid$8936,9853,13553 & X & 8133,49024,49282$\mid$10288,46658,51141 & X$^{\mathrm{7}}$\\
1,173,294$\mid$75,154,295 & X & 2339,12033,12524$\mid$6348,9079,13579 & S & 8623,31517,51102$\mid$13022,29737,51237 & V\\
68,249,289$\mid$125,211,300 & X$^{\mathrm{7}}$ & 1977,7625,13564$\mid$4300,6515,13605 & X & 7572,41921,49207$\mid$23588,32307,51341 & V$^{\mathrm{q}}$\\
83,211,300$\mid$124,185,303 & S & 3381,9901,13408$\mid$6149,8099,13632 & V$^{\mathrm{q}}$ & 9676,37811,50397$\mid$26121,27044,51473 & X\\
37,199,309$\mid$99,173,311 & V & 3976,11738,13439$\mid$5440,10625,13846 & X & 8920,45867,47791$\mid$23675,35064,51743 & S\\
23,282,311$\mid$107,243,326 & V$^{\mathrm{q}}$ & 7035,12370,13068$\mid$8868,10107,13874 & X & 4383,43135,50140$\mid$16573,37868,51819 & S\\
1,55,330$\mid$159,268,311 & $\ast$ & 10690,11337,13891$\mid$11810,11983,13131 & $\ast$ & 167,39510,50515$\mid$22506,30223,51893 & V\\
92,311,317$\mid$124,277,337 & V & 809,12477,13544$\mid$2579,11833,13896 & V & 7537,46917,51311$\mid$9865,45685,52023 & V\\
27,317,356$\mid$127,271,372 & V$^{\mathrm{q}}$ & 8470,13199,13232$\mid$8920,12134,13937 & X & 10003,47207,48770$\mid$18193,40853,52030 & V\\
75,226,398$\mid$102,149,400 & $\ast$ & 218,11731,13197$\mid$7563,7675,13990 & S & 11617,44763,49531$\mid$23187,36401,52243 & V\\
43,371,372$\mid$140,307,405 & S & 5199,10681,13801$\mid$7409,8871,14071 & V & 2284,32749,52267$\mid$8321,31588,52369 & V\\
113,192,410$\mid$303,340,368 & $\ast$ & 1151,12066,13393$\mid$5441,9873,14114 & V & 146,39413,51153$\mid$23521,29403,52462 & V$^{\mathrm{q}}$\\
120,367,431$\mid$152,345,439 & X$^{\mathrm{7}}$ & 1931,12003,13484$\mid$6529,9183,14236 & X & 10097,43157,50616$\mid$22235,35608,52575 & V\\
23,432,479$\mid$127,393,496 & S & 3031,9721,14100$\mid$6011,7940,14259 & V$^{\mathrm{q}}$ & 25117,47891,51592$\mid$26683,45608,52859 & V\\
148,299,507$\mid$177,281,508 & V & 995,12788,13245$\mid$5631,10148,14327 & S & 16068,33703,52715$\mid$22977,28877,53020 & V\\
34,229,518$\mid$421,424,448 & $\ast$ & 3589,8523,14356$\mid$3972,8329,14369 & V & 5523,48376,50497$\mid$14568,43261,53263 & V\\
53,176,524$\mid$230,395,506 & $\ast$ & 3065,9370,14415$\mid$4317,9085,14444 & $\ast$ & 9737,44265,51244$\mid$21669,36988,53315 & V\\
93,409,512$\mid$271,293,528 & V$^{\mathrm{q}}$ & 3423,10916,14137$\mid$6587,8859,14452 & V & 15710,37865,53081$\mid$21826,33899,53597 & V\\
281,419,534$\mid$317,400,537 & $\ast$ & 6427,11584,14097$\mid$8784,9353,14477 & V & 9869,47585,50164$\mid$23341,37825,53876 & S\\
1,500,515$\mid$197,409,556 & V$^{\mathrm{7}}$ & 433,11219,14066$\mid$6247,8654,14491 & V & 29287,50268,50489$\mid$32947,43924,54027 & V\\
178,461,543$\mid$271,387,562 & S & 1364,12345,13879$\mid$5444,10275,14549 & V$^{\mathrm{q}}$ & 9113,46826,52545$\mid$15926,43005,54163 & V\\
351,571,572$\mid$391,499,612 & V & 4121,8931,14662$\mid$6017,7659,14726 & V & 26380,40399,54027$\mid$28563,38425,54356 & V\\
6,445,605$\mid$201,383,614 & X$^{\mathrm{7}}$ & 2826,7693,14943$\mid$6609,11747,14322 & $\ast$ & 8954,34403,54474$\mid$31389,46394,50638 & $\ast$\\
157,523,596$\mid$305,412,625 & V & 6692,8629,15013$\mid$7553,7852,15031 & V & 8009,40302,53303$\mid$26485,29262,54515 & V\\
412,539,643$\mid$449,497,652 & V$^{\mathrm{7}}$ & 7962,11723,14939$\mid$8887,10810,15105 & V & 155,52803,53750$\mid$3818,51759,54623 & V$^{\mathrm{q}}$\\
269,569,617$\mid$415,419,655 & X & 815,13326,14425$\mid$5609,10994,15297 & V & 13265,48695,51244$\mid$22571,40981,54628 & V\\
314,653,669$\mid$365,579,710 & V & 1293,12107,14996$\mid$5031,10588,15353 & V & 951,34957,54509$\mid$12313,32341,54741 & V\\
152,311,721$\mid$440,575,679 & $\ast$ & 1657,9573,15406$\mid$2962,9201,15437 & V & 39075,51989,52151$\mid$41335,47179,54909 & V\\
158,501,763$\mid$353,375,770 & V & 1198,12735,15313$\mid$4093,11707,15630 & X & 17521,32953,55121$\mid$23999,28193,55321 & V\\
150,568,771$\mid$404,582,765 & $\ast$ & 7057,14431,14646$\mid$8266,12633,15641 & V & 15837,37372,55079$\mid$20388,34609,55387 & V\\
86,655,729$\mid$426,431,775 & V$^{\mathrm{q}}$ & 317,13915,14430$\mid$7262,10109,15717 & V$^{\mathrm{q}}$ & 2350,47837,53155$\mid$16558,42139,55403 & V\\
237,604,778$\mid$298,564,787 & X$^{\mathrm{7}}$ & 2512,12957,15329$\mid$7552,9849,15973 & V$^{\mathrm{q}}$ & 40628,48917,54741$\mid$43569,45212,55657 & V\\
167,699,764$\mid$271,627,796 & S & 2258,14541,15853$\mid$2802,14255,16025 & V & 23581,42034,55023$\mid$29361,37070,55805 & V\\
109,728,753$\mid$248,637,801 & S & 1462,15249,15977$\mid$2230,14855,16257 & V & 1636,38464,55961$\mid$46108,46535,49202 & $\ast$\\
196,282,865$\mid$402,769,770 & $\ast$ & 3495,14564,15859$\mid$4665,13724,16301 & X & 2139,50621,52748$\mid$16140,44155,56029 & S\\
65,572,879$\mid$268,499,885 & V & 2517,13355,15731$\mid$7405,10427,16389 & V & 4418,48819,52267$\mid$29534,32993,56337 & V\\
295,781,838$\mid$443,641,890 & V & 51,14950,15787$\mid$3665,13702,16479 & S & 16767,39301,56278$\mid$21802,36129,56677 & V$^{\mathrm{q}}$\\
46,775,831$\mid$389,590,891 & V$^{\mathrm{q}}$ & 11009,11554,16508$\mid$11519,13840,15710 & $\ast$ & 14759,44168,55523$\mid$23053,38825,56680 & V\\
221,603,884$\mid$359,519,892 & V$^{\mathrm{7}}$ & 531,14537,15308$\mid$7188,11003,16529 & V & 8019,46478,54293$\mid$25563,36125,56690 & V$^{\mathrm{q}}$\\
229,746,883$\mid$473,566,919 & V & 4194,13729,15833$\mid$8254,10691,16563 & V & 2305,50282,51759$\mid$28810,34173,56699 & V$^{\mathrm{q}}$\\
233,711,916$\mid$508,509,939 & V & 1956,14053,16087$\mid$6948,11323,16841 & V$^{\mathrm{q}}$ & 429,38506,56347$\mid$20938,31169,56991 & V$^{\mathrm{q}}$\\
133,545,957$\mid$647,665,927 & $\ast$ & 836,11079,16729$\mid$4731,9859,16844 & V & 35208,47681,55859$\mid$40547,41704,57009 & X\\
141,725,960$\mid$239,831,918 & $\ast$ & 3382,11581,16767$\mid$7306,9243,16967 & V$^{\mathrm{q}}$ & 4769,35407,57067$\mid$8711,34523,57143 & V\\
144,790,983$\mid$457,810,974 & $\ast$ & 2517,14338,16129$\mid$7362,11383,16979 & V & 4793,36444,57011$\mid$10756,34911,57157 & V\\
94,813,971$\mid$258,751,991 & V & 9912,10789,17089$\mid$10341,10367,17096 & S & 8882,47286,54085$\mid$21061,32430,57182 & $\ast$\\
89,778,953$\mid$110,283,995 & $\ast$ & 3400,14785,16034$\mid$8129,11344,17102 & X$^{\mathrm{7}}$ & 1263,53167,55655$\mid$8223,50873,57185 & V\\
251,852,953$\mid$423,724,997 & S & 1499,12694,16767$\mid$8591,8726,17163 & V$^{\mathrm{q}}$ & 471,54310,56083$\mid$6822,52355,57511 & V$^{\mathrm{q}}$\\
241,720,1027$\mid$463,579,1040 & X & 1262,14636,16609$\mid$4964,13106,17183 & X & 11846,45225,55655$\mid$29759,32961,57542 & V\\
86,801,1046$\mid$492,752,1055 & $\ast$ & 4679,10847,17093$\mid$8165,8305,17207 & V & 6129,35987,57424$\mid$12919,33845,57600 & V\\
47,948,1021$\mid$281,852,1067 & V$^{\mathrm{q}}$ & 4779,12895,16894$\mid$8275,10434,17239 & V$^{\mathrm{q}}$ & 23931,50308,54499$\mid$32532,41201,57601 & V\\
477,901,1033$\mid$663,715,1075 & V & 2972,15429,16223$\mid$6620,12885,17327 & S & 857,40517,56831$\mid$25007,30185,57755 & V\\
120,965,977$\mid$536,673,1077 & S & 2327,11909,17172$\mid$8243,8436,17407 & V$^{\mathrm{q}}$ & 2292,47771,54821$\mid$30169,32348,57759 & S\\
227,959,1018$\mid$427,809,1082 & V & 2187,14129,16772$\mid$7683,11063,17444 & V$^{\mathrm{q}}$ & 20693,46109,56596$\mid$26545,41425,57764 & S\\
128,755,1089$\mid$517,535,1104 & V$^{\mathrm{q}}$ & 2479,14398,16611$\mid$9149,10046,17457 & V$^{\mathrm{q}}$ & 5763,49291,54196$\mid$31945,32121,57860 & V\\
267,827,1106$\mid$526,657,1127 & V$^{\mathrm{q}}$ & 2647,12719,17172$\mid$7987,9661,17508 & V$^{\mathrm{q}}$ & 7987,53139,56044$\mid$12927,50071,57916 & S\\
185,780,1198$\mid$548,562,1209 & X$^{\mathrm{7}}$ & 195,12595,17212$\mid$8569,8577,17548 & V & 5080,53187,53735$\mid$19352,44487,58211 & S\\
93,1076,1115$\mid$535,809,1212 & S & 810,11075,17503$\mid$3511,10443,17558 & V & 4681,52335,57917$\mid$7485,51439,58423 & V\\
1,1123,1143$\mid$573,815,1255 & V & 645,16171,16780$\mid$4657,14361,17764 & S & 1059,54020,56549$\mid$10089,50900,58519 & V$^{\mathrm{q}}$\\
46,956,1257$\mid$233,916,1266 & X & 7908,13537,17531$\mid$9677,11961,17788 & V & 9404,52969,56367$\mid$15645,48940,58579 & S\\
99,811,1262$\mid$257,769,1266 & V & 4525,13551,17386$\mid$8991,10390,17821 & V$^{\mathrm{q}}$ & 3173,40046,58089$\mid$24174,30679,58843 & V$^{\mathrm{q}}$\\
69,1154,1267$\mid$386,1021,1323 & V$^{\mathrm{q}}$ & 2796,15345,17840$\mid$11279,15864,17352 & $\ast$ & 13312,36459,58561$\mid$21885,31495,58864 & V\\
140,1245,1259$\mid$393,1084,1351 & S & 4779,12949,17860$\mid$7759,11031,18100 & V$^{\mathrm{q}}$ & 14393,41275,58320$\mid$23153,36077,58944 & V$^{\mathrm{q}}$\\
526,997,1347$\mid$655,895,1362 & V & 347,13643,17664$\mid$7829,10437,18112 & V$^{\mathrm{q}}$ & 3581,38506,58487$\mid$18922,32909,58951 & V\\
530,1077,1367$\mid$558,1055,1373 & S & 555,12317,18115$\mid$6773,9939,18317 & V & 10273,31079,58836$\mid$19671,25873,58964 & X\\
447,1244,1333$\mid$659,1047,1412 & X & 183,16190,17375$\mid$5854,13877,18363 & S & 3516,52237,54643$\mid$23932,40955,58965 & S\\
159,1214,1415$\mid$606,979,1475 & V$^{\mathrm{q}}$ & 1157,16276,16923$\mid$8252,12105,18385 & V & 6827,41719,58204$\mid$26591,31100,59165 & V\\
25,1373,1440$\mid$251,1297,1488 & V$^{\mathrm{q}}$ & 1673,15328,17869$\mid$7408,12479,18613 & V & 15975,42089,58454$\mid$24874,36385,59169 & V$^{\mathrm{q}}$\\
184,1005,1475$\mid$661,744,1493 & V$^{\mathrm{7}}$ & 3537,16342,17191$\mid$9770,11535,18617 & S & 16026,39553,59167$\mid$18665,38118,59335 & V\\
439,1467,1576$\mid$491,1416,1607 & V & 3236,12127,18587$\mid$4601,11588,18643 & V & 9153,48352,57049$\mid$27849,36928,59473 & V$^{\mathrm{q}}$\\
772,1405,1575$\mid$924,1237,1633 & X & 1559,15982,17637$\mid$8357,12178,18729 & V & 17667,50989,57044$\mid$30183,40636,60031 & V\\
293,1184,1617$\mid$720,937,1645 & V$^{\mathrm{q}}$ & 267,17414,18187$\mid$2918,16543,18759 & V$^{\mathrm{q}}$ & 19445,29900,60341$\mid$36896,45763,57811 & $\ast$\\
459,1388,1571$\mid$935,996,1655 & S & 13155,17090,18191$\mid$14466,15227,18839 & V & 5467,44417,59166$\mid$25037,35079,60382 & V\\
229,1424,1665$\mid$631,1216,1725 & V$^{\mathrm{q}}$ & 201,17786,18455$\mid$2554,17041,18975 & V$^{\mathrm{q}}$ & 25229,52473,57422$\mid$34623,42715,60530 & V\\
5,1521,1652$\mid$567,1300,1741 & S & 2828,13007,18759$\mid$8821,9477,19012 & V$^{\mathrm{q}}$ & 16317,45728,59441$\mid$29712,36281,60757 & V$^{\mathrm{q}}$\\
391,1207,1724$\mid$652,1061,1741 & V & 701,13278,18773$\mid$7825,10242,19055 & V & 383,33886,60770$\mid$6092,45814,59105 & $\ast$\\
251,1185,1765$\mid$531,1069,1777 & V & 1167,16481,18278$\mid$6009,14362,19097 & V$^{\mathrm{q}}$ & 16162,52329,57563$\mid$28578,42407,60811 & V\\
159,1523,1738$\mid$677,1270,1815 & V$^{\mathrm{q}}$ & 4724,16299,17987$\mid$10236,11905,19105 & S & 7783,48156,59833$\mid$17452,44139,60883 & V\\
933,1693,1796$\mid$1004,1583,1857 & V & 1569,15620,18419$\mid$7740,12611,19151 & V & 21134,55603,56605$\mid$28513,47111,60910 & V\\
202,1437,1859$\mid$695,1215,1898 & V$^{\mathrm{q}}$ & 708,17131,18469$\mid$4748,15569,19239 & V$^{\mathrm{q}}$ & 9497,37913,60904$\mid$16255,35185,61112 & V\\
421,1676,1803$\mid$1049,1180,1935 & S & 2293,17078,18799$\mid$7403,15578,19471 & $\ast$ & 15719,42535,60564$\mid$23475,37909,61124 & V$^{\mathrm{q}}$\\
205,1832,1857$\mid$552,1613,1985 & S & 1651,15938,18843$\mid$8002,12811,19587 & V & 12595,42522,60479$\mid$24614,35673,61205 & V\\
555,1319,1982$\mid$617,1285,1986 & V$^{\mathrm{7}}$ & 2967,17396,18481$\mid$6911,14873,19596 & X & 2127,54997,59126$\mid$14737,50186,61557 & V$^{\mathrm{q}}$\\
100,1929,2065$\mid$161,1913,2076 & X$^{\mathrm{7}}$ & 1591,14890,19239$\mid$7594,12225,19679 & V$^{\mathrm{q}}$ & 15579,42064,61205$\mid$21680,38629,61611 & V\\
729,1472,2069$\mid$848,1389,2081 & V$^{\mathrm{q}}$ & 4512,13459,19573$\mid$8123,11293,19776 & V$^{\mathrm{q}}$ & 3361,41144,61197$\mid$22385,33560,61821 & V\\
381,1592,2069$\mid$1035,1181,2120 & S & 4994,5485,19780$\mid$7516,12014,19603 & $\ast$ & 19938,50773,60391$\mid$26846,45427,61953 & S\\
626,1905,1985$\mid$1006,1549,2133 & X$^{\mathrm{7}}$ & 543,17947,19114$\mid$4245,16598,19855 & V$^{\mathrm{q}}$ & 9153,49258,59839$\mid$29418,37129,62023 & V$^{\mathrm{q}}$\\
31,2027,2124$\mid$300,1945,2179 & S & 3923,15165,19580$\mid$6473,13876,19857 & S & 15957,46349,60752$\mid$31827,34997,62096 & V\\
1195,1440,2179$\mid$1229,1408,2181 & S & 2977,10647,19864$\mid$5656,9417,19903 & X & 3100,38809,62025$\mid$9813,37484,62141 & V\\
67,1966,2103$\mid$494,1807,2187 & V$^{\mathrm{q}}$ & 7947,15475,19852$\mid$8407,15108,19945 & S & 331,59982,61457$\mid$5947,58305,62770 & V$^{\mathrm{q}}$\\
67,1590,2242$\mid$1662,1700,2147 & $\ast$ & 3288,16297,19709$\mid$4953,15560,19955 & V & 1297,56967,57494$\mid$24307,44749,62922 & V\\
723,2144,2191$\mid$933,1904,2329 & V & 5969,14068,20017$\mid$6443,13795,20060 & V & 1665,58480,61421$\mid$8907,56096,63001 & V\\
93,2101,2272$\mid$603,1901,2368 & V$^{\mathrm{q}}$ & 3691,13263,20204$\mid$8748,10271,20389 & V & 11943,52019,60728$\mid$26157,43256,63097 & V\\
411,1970,2351$\mid$1191,1475,2446 & V$^{\mathrm{q}}$ & 5529,13567,20372$\mid$6308,13147,20421 & V & 5646,54299,59147$\mid$34926,35273,63361 & V\\
191,2112,2347$\mid$761,1853,2448 & V & 740,18405,19667$\mid$4916,16767,20513 & V$^{\mathrm{q}}$ & 4682,55003,58719$\mid$33685,36662,63375 & V$^{\mathrm{q}}$\\
730,745,2465$\mid$1373,1795,2386 & $\ast$ & 3014,16767,19907$\mid$7237,14598,20519 & V$^{\mathrm{q}}$ & 12552,51211,61067$\mid$29672,40083,63421 & V\\
809,1851,2443$\mid$1277,1491,2489 & X & 5869,14583,20348$\mid$8577,12821,20572 & V & 799,55669,61788$\mid$13124,52131,63463 & X\\
321,1658,2479$\mid$1030,1289,2505 & V & 4085,14887,20218$\mid$9158,11827,20575 & V & 14863,38825,63330$\mid$21918,34879,63577 & V\\
388,2259,2371$\mid$785,1996,2505 & S & 3238,12743,20649$\mid$4911,12113,20698 & V & 8237,39557,63576$\mid$14488,37429,63747 & V\\
213,2144,2393$\mid$897,1808,2509 & V$^{\mathrm{q}}$ & 667,18441,19517$\mid$8233,14667,20941 & V & 22730,57573,59615$\mid$31223,48291,63862 & V\\
708,1787,2509$\mid$1033,1580,2535 & V$^{\mathrm{q}}$ & 6877,15146,20925$\mid$9270,13463,21151 & V & 6593,41879,63552$\mid$16736,38383,63897 & V$^{\mathrm{q}}$\\
33,2368,2461$\mid$373,2256,2537 & V$^{\mathrm{q}}$ & 545,17820,20213$\mid$11577,11644,21373 & S & 20189,53198,61279$\mid$34382,41329,64051 & V\\
1157,1966,2509$\mid$1433,1714,2551 & V & 2333,18049,20214$\mid$10869,12745,21430 & V & 26423,49065,63488$\mid$30185,45952,64137 & S\\
757,1878,2531$\mid$1290,1487,2575 & V & 5902,15691,21417$\mid$8690,13943,21675 & V$^{\mathrm{q}}$ & 38217,56369,61657$\mid$44951,48007,64143 & V\\
166,461,2578$\mid$698,2099,2434 & $\ast$ & 9167,18723,21302$\mid$13163,14838,22247 & V & 14377,49306,62597$\mid$30883,38362,64271 & V\\
445,2130,2519$\mid$1221,1646,2623 & V & 4975,16621,21876$\mid$10891,12695,22356 & V$^{\mathrm{q}}$ & 9791,45284,63417$\mid$27532,35571,64381 & V\\
791,2259,2588$\mid$1587,1591,2716 & S & 4959,19718,21257$\mid$9423,16390,22535 & V & 17647,56138,60779$\mid$29813,46006,64433 & V\\
1013,2141,2671$\mid$1429,1795,2735 & X & 1964,19345,22053$\mid$5196,18115,22567 & S & 12517,56972,60381$\mid$29745,44228,64865 & S\\
564,2099,2705$\mid$1429,1516,2775 & V$^{\mathrm{q}}$ & 3347,14807,22746$\mid$5421,14057,22822 & V & 23696,45943,64439$\mid$27961,42832,64871 & V\\
43,1775,2811$\mid$445,1709,2817 & V & 1580,15611,22599$\mid$9729,11741,22900 & V$^{\mathrm{q}}$ & 4479,48533,63706$\mid$22457,41446,64899 & X\\
143,2496,2597$\mid$1459,1687,2832 & V$^{\mathrm{q7}}$ & 8385,17681,22378$\mid$12566,14183,22905 & V & 15239,50202,63299$\mid$34263,36659,65126 & V$^{\mathrm{q}}$\\
401,2213,2811$\mid$1459,1569,2893 & V & 4894,16265,22599$\mid$9475,13579,22914 & V$^{\mathrm{q}}$ & 10354,58153,61819$\mid$23027,49919,65486 & V\\
89,2577,2687$\mid$1265,1945,2913 & X$^{\mathrm{7}}$ & 6987,14824,22793$\mid$9337,13256,22917 & V & 17943,46465,65293$\mid$20205,45233,65497 & V\\
439,2388,2783$\mid$1507,1693,2916 & V$^{\mathrm{q}}$ & 3115,19083,22084$\mid$9759,15308,23065 & V & 5489,43357,65268$\mid$18452,38891,65703 & V$^{\mathrm{q}}$\\
453,1823,2974$\mid$601,1773,2978 & V & 9679,20369,21753$\mid$12889,16831,23073 & V & 12237,43297,65279$\mid$29987,32247,65929 & V\\
1607,2603,2901$\mid$2003,2153,3021 & V & 5731,15473,22898$\mid$9587,13070,23105 & V & 3798,57463,60889$\mid$35963,37194,65933 & S\\
416,1139,3029$\mid$487,2215,2948 & $\ast$ & 887,14880,23021$\mid$6015,13424,23147 & V & 3537,45247,65204$\mid$24541,36763,66012 & V\\
804,2317,2995$\mid$1519,1812,3065 & V$^{\mathrm{q}}$ & 9701,19511,22242$\mid$13849,15458,23211 & V & 23945,48931,65125$\mid$32489,42253,66091 & V\\
37,2594,2969$\mid$955,2270,3079 & V & 4413,16481,23398$\mid$9887,13373,23706 & V & 9969,60067,62266$\mid$20741,52730,66135 & V\\
716,2423,3069$\mid$1691,1727,3156 & V & 126,21703,22369$\mid$6174,19219,23747 & V & 18755,49380,65033$\mid$31428,40469,66287 & V$^{\mathrm{q}}$\\
51,2917,2924$\mid$1503,2081,3236 & V & 37,21315,21460$\mid$12577,13841,23772 & V & 38333,50941,66119$\mid$39259,49993,66299 & V\\
628,2577,3139$\mid$1684,1863,3253 & V$^{\mathrm{q}}$ & 4069,15179,23808$\mid$4672,14971,23829 & V$^{\mathrm{q}}$ & 33887,41351,66320$\mid$37217,38215,66416 & X\\
111,2947,3142$\mid$762,2695,3275 & V$^{\mathrm{q}}$ & 8544,15011,23783$\mid$10949,13168,23889 & S & 4252,57607,61771$\mid$33764,39847,66517 & V\\
181,2455,3216$\mid$1601,1725,3296 & V$^{\mathrm{q}}$ & 4759,18203,23315$\mid$12643,12821,23945 & X & 3797,58092,63269$\mid$21647,49927,66564 & V\\
43,2526,3283$\mid$1534,1863,3367 & V$^{\mathrm{q7}}$ & 2757,21640,21823$\mid$11525,15487,24072 & S & 4455,58100,63857$\mid$21381,50372,66923 & V$^{\mathrm{q}}$\\
75,3085,3262$\mid$653,2882,3381 & V$^{\mathrm{q}}$ & 279,4501,24256$\mid$14423,14805,23852 & $\ast$ & 12476,59175,62705$\mid$27639,48319,67012 & S\\
278,2183,3431$\mid$853,2003,3446 & V & 3205,22284,23143$\mid$6604,20117,24375 & S & 11323,38060,66865$\mid$19153,34469,67028 & X\\
511,2945,3285$\mid$1339,2457,3449 & V & 53,17141,24249$\mid$10445,12905,24621 & V & 381,57356,63317$\mid$27196,45431,67047 & S\\
1307,3069,3284$\mid$1839,2524,3487 & V & 10485,19738,24151$\mid$14789,15770,24807 & V & 841,60377,60407$\mid$33367,41063,67049 & V\\
1389,2719,3448$\mid$1791,2381,3512 & S & 6201,21328,24049$\mid$8879,19417,24816 & S & 1166,56361,63407$\mid$33221,39813,67154 & S\\
300,3349,3475$\mid$401,3292,3519 & S & 4215,18835,24161$\mid$13007,13081,24819 & V & 11957,45902,66309$\mid$29875,35278,67155 & V$^{\mathrm{q}}$\\
570,2411,3479$\mid$1606,1799,3525 & V$^{\mathrm{q}}$ & 2430,22235,23473$\mid$8143,19074,24923 & V & 23663,54699,64817$\mid$38793,41527,67259 & V\\
86,3039,3365$\mid$1174,2595,3529 & S & 8724,15023,24851$\mid$11404,12937,24939 & V & 2699,59909,61803$\mid$35381,39813,67669 & V\\
621,2290,3539$\mid$1359,1895,3566 & X & 1388,22291,22931$\mid$10631,16964,24977 & V & 5304,57953,66481$\mid$14184,54887,67769 & V\\
13,2327,3561$\mid$963,2081,3583 & V & 19391,23501,24828$\mid$19524,23197,25009 & V & 5531,50283,66308$\mid$34241,34263,67892 & V$^{\mathrm{q}}$\\
1985,3114,3491$\mid$2454,2581,3625 & V & 8399,14403,25156$\mid$9125,13911,25180 & V & 10747,46422,67109$\mid$31295,34230,67993 & V\\
415,2267,3615$\mid$857,2119,3627 & V & 1759,22406,23775$\mid$13574,14985,25721 & V$^{\mathrm{q}}$ & 14928,50801,66613$\mid$33517,38432,68121 & V$^{\mathrm{q}}$\\
307,3141,3392$\mid$1963,2080,3645 & V$^{\mathrm{q}}$ & 6015,17923,25822$\mid$9442,16025,26043 & V & 5289,44983,67499$\mid$24559,36891,68143 & V\\
677,2891,3582$\mid$1150,2653,3645 & V$^{\mathrm{q}}$ & 4021,23407,25791$\mid$5351,22697,26181 & V & 4353,44951,67679$\mid$19345,40015,68151 & V\\
890,2827,3675$\mid$1638,2353,3751 & V$^{\mathrm{q}}$ & 7599,18043,26044$\mid$10337,16309,26244 & S & 29117,51460,67245$\mid$37521,44108,68297 & S\\
815,3057,3676$\mid$1629,2540,3797 & V & 1583,19288,25681$\mid$13064,13177,26263 & V & 12909,43748,68053$\mid$26977,35828,68559 & V\\
179,3499,3810$\mid$1081,3134,3975 & V$^{\mathrm{q}}$ & 4442,21417,25991$\mid$8879,19162,26607 & V$^{\mathrm{q}}$ & 5745,60269,63731$\mid$29765,46149,68639 & V\\
1248,2561,4019$\mid$1744,2213,4041 & V & 5427,21086,25889$\mid$14163,15041,26786 & V$^{\mathrm{q}}$ & 9861,55837,67636$\mid$18871,51908,68841 & S\\
1268,2909,4041$\mid$2164,2217,4099 & V & 1645,23430,25703$\mid$8058,20621,26873 & V & 4455,59270,65987$\mid$22278,51347,68951 & V$^{\mathrm{q}}$\\
725,3200,4147$\mid$2171,2272,4253 & V & 14970,24940,26421$\mid$15819,24146,26892 & $\ast$ & 1987,61140,64795$\mid$23929,50972,69063 & V\\
541,3303,4154$\mid$2099,2391,4282 & V & 821,20794,26139$\mid$11686,15969,26921 & V & 11408,54253,67089$\mid$34528,39689,69333 & V$^{\mathrm{q}}$\\
379,2837,4253$\mid$1237,2531,4283 & V & 6928,19429,26577$\mid$11833,16256,26973 & V$^{\mathrm{q}}$ & 10937,50412,68231$\mid$31428,38651,69533 & V$^{\mathrm{q}}$\\
811,2782,4251$\mid$1854,2153,4289 & V & 4807,17126,26973$\mid$5094,17027,26983 & V$^{\mathrm{q}}$ & 9109,44015,69198$\mid$20786,39205,69567 & V\\
947,3314,4185$\mid$2095,2549,4302 & V & 7015,21971,26883$\mid$7685,21579,27017 & V & 2636,60197,64803$\mid$36940,40035,69733 & S\\
13,1890,4381$\mid$770,1721,4383 & X & 2796,23407,25303$\mid$12252,17707,27061 & V & 9785,52281,68093$\mid$35473,36525,69809 & V\\
312,3187,4303$\mid$2077,2273,4392 & V & 1794,20761,26293$\mid$12525,15359,27070 & V & 26342,47179,69864$\mid$33058,43851,70156 & $\ast$\\
97,4071,4282$\mid$838,3807,4441 & V$^{\mathrm{q}}$ & 3581,18547,26802$\mid$9554,15817,27087 & V & 1091,54642,70195$\mid$1294,54635,70197 & X\\
1688,3507,4355$\mid$2597,2715,4472 & S & 1247,14179,27202$\mid$8009,11627,27262 & X & 17632,61031,69687$\mid$20263,59232,70519 & S\\
397,3807,4246$\mid$1814,3057,4477 & V$^{\mathrm{q}}$ & 3823,20704,26877$\mid$9301,18192,27353 & V$^{\mathrm{q}}$ & 18967,59481,66904$\mid$37304,44785,70545 & S\\
1237,3343,4404$\mid$2196,2663,4493 & V & 2791,18934,27093$\mid$10230,15595,27431 & V & 2195,63827,64185$\mid$30071,47947,70677 & V\\
1315,2761,4482$\mid$2046,2227,4505 & V & 1199,20267,27066$\mid$12413,15031,27654 & V & 11412,54199,69043$\mid$32565,41780,70913 & S\\
1079,4227,4277$\mid$1385,3885,4507 & X$^{\mathrm{7}}$ & 6311,23315,26403$\mid$12955,18551,27723 & V & 30252,43883,70849$\mid$31500,42887,70915 & V\\
975,3322,4481$\mid$2074,2635,4563 & V & 4095,21517,27040$\mid$12592,16667,27831 & S & 1764,44879,70705$\mid$13925,42324,70931 & V\\
135,2845,4577$\mid$353,2823,4579 & V & 5427,21389,27278$\mid$14834,14997,28037 & V$^{\mathrm{q}}$ & 955,53618,69459$\mid$31090,40749,71227 & V$^{\mathrm{q}}$\\
1877,2754,4573$\mid$2153,2526,4583 & V & 9552,20053,27889$\mid$11737,18528,28109 & V$^{\mathrm{q}}$ & 26623,48131,71261$\mid$32885,43381,71695 & V\\
489,3986,4303$\mid$1971,3107,4594 & V & 3299,24101,26511$\mid$13391,17859,28219 & V & 3252,65515,70489$\mid$10329,63253,71860 & S\\
29,3219,4642$\mid$1854,2521,4703 & V & 1918,17987,28521$\mid$5883,16958,28609 & V & 9837,64772,65141$\mid$40428,41185,72145 & S\\
89,3707,4572$\mid$1783,3051,4708 & V & 12285,22270,28067$\mid$16258,18693,28651 & V & 4361,58210,69645$\mid$29167,46814,72219 & V\\
1123,3447,4666$\mid$1671,3142,4717 & S & 6071,26294,29041$\mid$15947,27605,27898 & $\ast$ & 11617,64520,66909$\mid$30067,51441,72280 & S\\
1009,3560,4696$\mid$2927,2962,4748 & $\ast$ & 251,27495,28366$\mid$3506,26475,29111 & V$^{\mathrm{q}}$ & 12185,54758,71415$\mid$22982,49731,72427 & V$^{\mathrm{q}}$\\
142,3422,4763$\mid$667,3338,4778 & X & 2193,21601,28549$\mid$14699,14711,29223 & V & 7135,61902,67915$\mid$39758,40613,72561 & V$^{\mathrm{q}}$\\
2091,3587,4748$\mid$2423,3303,4796 & S & 15041,26468,27513$\mid$17932,22515,29245 & V & 7691,63598,70197$\mid$25667,54254,73683 & V\\
175,3992,4723$\mid$1507,3512,4865 & V & 3193,26644,26685$\mid$11276,21205,29247 & S & 22983,53288,72941$\mid$35699,44007,74008 & V\\
1257,4288,4885$\mid$1552,4083,4975 & S & 5156,26377,28257$\mid$8637,24076,29437 & S & 14826,46351,73727$\mid$26471,40086,74137 & V\\
28,4309,4833$\mid$1372,3867,5009 & V & 4481,19767,29528$\mid$8728,17991,29713 & V & 663,60661,71641$\mid$25857,51439,74149 & V\\
486,4447,4817$\mid$1605,3875,5062 & V & 1986,25673,27817$\mid$13767,19006,29767 & V & 14956,53629,72897$\mid$32923,42764,74169 & V\\
1237,3832,4941$\mid$2627,2843,5064 & V & 11140,17631,29759$\mid$13605,15661,29836 & V & 47799,66187,71441$\mid$54279,57601,74197 & V\\
1628,3265,5047$\mid$2005,3013,5068 & V & 3408,24481,28717$\mid$12608,19541,29913 & V$^{\mathrm{q}}$ & 32479,52804,74223$\mid$33780,51755,74381 & V\\
201,3613,4987$\mid$2281,2643,5077 & V & 5772,20579,29767$\mid$13133,16201,30132 & V$^{\mathrm{q}}$ & 6737,51621,73426$\mid$28654,41751,74413 & V\\
43,3480,5098$\mid$3708,4442,4565 & $\ast$ & 7327,23970,29491$\mid$12066,20977,30205 & V & 9012,60787,71801$\mid$32332,47981,74727 & V$^{\mathrm{q}}$\\
104,4513,4693$\mid$2273,3352,5099 & V & 8231,22013,30167$\mid$10445,20737,30385 & V & 9038,48747,74219$\mid$27407,40146,74857 & V\\
2036,4523,4969$\mid$2285,4244,5105 & X & 757,28435,29196$\mid$5465,26521,30468 & S & 48359,69060,73445$\mid$49747,66396,74959 & V\\
1466,4317,4919$\mid$2759,3270,5165 & S & 4765,20743,30240$\mid$10288,18181,30513 & V & 13559,21363,74990$\mid$14638,20635,74991 & X\\
1031,4064,5025$\mid$2455,3151,5184 & V$^{\mathrm{q}}$ & 10459,19608,30463$\mid$14933,16111,30648 & S & 16118,57951,73117$\mid$34442,46259,75087 & V$^{\mathrm{q}}$\\
309,4535,4954$\mid$1574,3975,5189 & V$^{\mathrm{q}}$ & 22237,27255,30017$\mid$24323,24615,30673 & V & 16741,61947,73616$\mid$25035,57040,75211 & V\\
3239,4616,5013$\mid$3736,3977,5211 & V & 345,28795,29842$\mid$4206,27547,30713 & V$^{\mathrm{q}}$ & 8662,63705,73345$\mid$20243,58634,75267 & V\\
141,4768,5045$\mid$1093,4416,5245 & V$^{\mathrm{q}}$ & 7314,28579,28885$\mid$10559,25345,30834 & V & 4573,27948,75481$\mid$11508,25841,75493 & X\\
1985,4166,5129$\mid$3061,3226,5275 & V & 4303,27684,27985$\mid$15243,19604,30845 & S & 11546,70827,73309$\mid$15866,67479,75623 & V\\
333,3719,5188$\mid$2537,2564,5277 & V & 2997,26147,29474$\mid$11742,21659,30893 & V$^{\mathrm{q}}$ & 18196,45247,75861$\mid$20519,44108,75939 & V\\
559,1314,5279$\mid$1014,3691,5171 & $\ast$ & 759,28069,29780$\mid$6271,26099,30900 & V$^{\mathrm{q}}$ & 3231,47693,75776$\mid$13456,45559,75963 & V\\
2994,4273,5195$\mid$3415,3826,5283 & V & 6947,21011,30792$\mid$10392,19211,30997 & V & 11643,54833,74681$\mid$32793,43195,76015 & X\\
1255,4051,5227$\mid$2099,3545,5323 & X & 13093,19062,31181$\mid$15382,17119,31263 & V & 13703,57434,75087$\mid$23386,52897,76023 & V$^{\mathrm{q}}$\\
800,5027,5079$\mid$1317,4609,5360 & V & 12253,24516,30599$\mid$17831,19644,31363 & V & 39009,65173,73067$\mid$49635,53425,76093 & V\\
257,3378,5431$\mid$675,3310,5437 & V & 5128,8267,31536$\mid$9003,25552,29834 & $\ast$ & 1439,57643,74493$\mid$32891,44223,76397 & V\\
970,4347,5239$\mid$2678,3245,5439 & V$^{\mathrm{q}}$ & 6920,24629,30579$\mid$16741,17699,31560 & V & 18509,69210,71575$\mid$30246,58969,76573 & V\\
647,3353,5436$\mid$948,3269,5443 & V & 2237,19921,31533$\mid$4779,19387,31583 & V & 407,73102,74991$\mid$7342,71051,76587 & V$^{\mathrm{q}}$\\
487,4432,5204$\mid$706,953,5492 & $\ast$ & 2824,28381,30257$\mid$9160,25169,31805 & V & 718,73541,75205$\mid$7342,71425,76871 & V\\
1536,4475,5473$\mid$2000,4173,5561 & X & 5779,29168,29579$\mid$11440,24691,31915 & X & 35408,64425,74345$\mid$48624,51097,77177 & V\\
1018,4429,5557$\mid$1313,4303,5594 & V & 2997,26693,30656$\mid$12315,22037,32000 & V$^{\mathrm{q}}$ & 20993,65374,74775$\mid$30099,58675,77182 & S\\
1215,4262,5555$\mid$2843,3174,5687 & V$^{\mathrm{q}}$ & 4909,21643,31791$\mid$10389,19183,32051 & V & 41947,69525,73120$\mid$49573,59232,77291 & V\\
291,5038,5461$\mid$1611,4477,5714 & V$^{\mathrm{q}}$ & 3579,29347,31079$\mid$6835,27595,32121 & X & 3709,53788,76131$\mid$34881,38828,77321 & V\\
1299,4639,5585$\mid$2169,4105,5731 & V & 734,28963,29241$\mid$15991,19874,32307 & V$^{\mathrm{q}}$ & 36789,58637,76474$\mid$42310,53579,77325 & V\\
1357,4044,5687$\mid$2292,3491,5753 & V$^{\mathrm{q}}$ & 5725,25722,31435$\mid$12587,21894,32323 & V & 17849,60736,75483$\mid$38384,46691,77793 & V\\
486,3611,5717$\mid$729,3023,5756 & $\ast$ & 7824,24785,31469$\mid$16725,18464,32329 & V$^{\mathrm{q}}$ & 52255,71007,74605$\mid$57667,62889,77833 & V\\
960,4651,5735$\mid$1296,4513,5779 & V & 3331,29149,29538$\mid$14017,22089,32386 & S & 6647,66929,74829$\mid$25801,57907,78129 & V\\
2859,4960,5647$\mid$3369,4400,5827 & X & 3053,29619,31028$\mid$7561,27233,32412 & V & 26645,53030,78171$\mid$28166,52049,78297 & V\\
697,3060,5875$\mid$2132,2267,5889 & X & 4726,20893,32483$\mid$6847,20183,32554 & V & 823,73782,76369$\mid$10399,70713,78538 & V$^{\mathrm{q}}$\\
1104,5255,5699$\mid$1664,4885,5889 & S & 15898,29983,31119$\mid$17722,27171,32677 & V & 4639,16193,78591$\mid$24627,29999,78539 & $\ast$\\
242,5041,5745$\mid$1453,4635,5906 & V & 19,21870,32377$\mid$11135,18258,32699 & V & 6814,59501,76893$\mid$29989,49179,78622 & V$^{\mathrm{q}}$\\
1415,4261,5940$\mid$2053,3916,5991 & V & 634,11086,32713$\mid$14800,27689,30250 & $\ast$ & 3818,48785,78891$\mid$6387,48470,78919 & V\\
1727,4703,6021$\mid$2315,4327,6105 & V & 3089,28571,30542$\mid$14375,21874,32765 & V & 16379,62100,78689$\mid$23531,58540,79599 & V$^{\mathrm{q}}$\\
103,5754,6011$\mid$1027,5439,6214 & V$^{\mathrm{q}}$ & 3447,29404,29851$\mid$15315,21380,32801 & S & 5017,73653,78851$\mid$46143,71615,79655 & $\ast$\\
5393,6061,6102$\mid$5482,5829,6247 & V$^{\mathrm{7}}$ & 1576,20287,32803$\mid$2675,20152,32815 & V & 21824,59877,78173$\mid$38637,48032,79829 & V$^{\mathrm{q}}$\\
1249,4503,6208$\mid$2673,3673,6304 & V$^{\mathrm{q}}$ & 2827,28153,31794$\mid$11929,23758,33237 & V & 555,66023,77213$\mid$25675,57347,79833 & V\\
2303,4443,6326$\mid$2511,4298,6347 & V$^{\mathrm{q}}$ & 10223,27514,32361$\mid$13905,24710,33239 & S & 2089,70713,73792$\mid$36647,51831,80128 & V$^{\mathrm{q}}$\\
1709,5404,6063$\mid$3513,3941,6404 & S & 6649,18838,33471$\mid$19331,28622,30771 & $\ast$ & 44084,61883,79701$\mid$47121,58844,80263 & V\\
1753,5101,6243$\mid$3547,3721,6453 & V & 6907,21444,33487$\mid$7292,21291,33503 & V & 14860,71429,75573$\mid$33127,58385,80796 & S\\
1117,4815,6389$\mid$2195,4293,6481 & V & 5382,11052,33527$\mid$19447,23172,32658 & $\ast$ & 33165,67447,77984$\mid$48565,52784,81153 & V\\
1443,4516,6487$\mid$2393,3996,6547 & V & 5253,25982,32939$\mid$15838,19737,33871 & S & 62625,75577,79106$\mid$66645,69346,81493 & V\\
3999,5938,6241$\mid$4677,5011,6574 & X & 6013,22324,33739$\mid$9311,20924,33887 & V & 20807,60454,80865$\mid$30815,54521,81882 & V\\
687,5558,6301$\mid$2591,4557,6602 & V$^{\mathrm{q}}$ & 2623,30482,31709$\mid$12398,25009,34093 & V & 14416,50301,81685$\mid$21405,47371,81904 & V\\
1814,4629,6647$\mid$2511,4211,6698 & V$^{\mathrm{q}}$ & 15406,30014,31975$\mid$15833,17608,34772 & $\ast$ & 27145,74394,80989$\mid$29021,72346,82185 & V\\
2621,5457,6472$\mid$4029,4168,6703 & V$^{\mathrm{7}}$ & 12623,19537,34764$\mid$13405,18965,34788 & V & 12693,75827,77429$\mid$24475,67195,82413 & V\\
523,6240,6305$\mid$1977,5392,6781 & S & 14916,26183,34301$\mid$18931,22679,34812 & S & 1874,77623,80901$\mid$9189,75346,82537 & V\\
1743,4231,6752$\mid$2944,3423,6793 & V & 6169,31068,32821$\mid$13220,26151,34955 & S & 4383,53147,82094$\mid$22643,47449,82578 & V\\
1181,6033,6302$\mid$3015,4702,6805 & S & 3994,29253,33527$\mid$13387,24346,34983 & V$^{\mathrm{q}}$ & 8869,69408,78893$\mid$32893,56640,82645 & V$^{\mathrm{q}}$\\
2277,6299,6430$\mid$3153,5335,6914 & V & 18006,24185,34967$\mid$19315,22986,35077 & S & 61001,75921,80033$\mid$65775,68791,82655 & V\\
1894,4213,6921$\mid$2739,3665,6950 & V$^{\mathrm{7}}$ & 2820,29983,33925$\mid$12636,25337,35443 & V$^{\mathrm{q}}$ & 23329,57531,82523$\mid$27501,55153,82861 & V\\
1322,5235,6845$\mid$3147,4139,6998 & S & 9698,24347,35739$\mid$13726,21907,35997 & V$^{\mathrm{q}}$ & 1263,76967,80254$\mid$13154,72963,82883 & V$^{\mathrm{q}}$\\
1126,5305,6909$\mid$2269,4775,7014 & V$^{\mathrm{q}}$ & 5356,29369,34837$\mid$13949,24716,36047 & V & 41079,58480,82507$\mid$49215,50909,83072 & S\\
3419,6044,6713$\mid$4420,4945,7021 & V & 6851,27291,35224$\mid$18571,19539,36136 & V & 10354,65033,82021$\mid$26254,58217,83579 & V\\
2575,4336,7025$\mid$2864,4127,7039 & V & 26517,30466,36151$\mid$26729,30206,36213 & V & 11957,60930,81995$\mid$38637,45698,83651 & V$^{\mathrm{q}}$\\
128,5541,6887$\mid$2753,4509,7088 & V & 5133,31987,34999$\mid$10407,29077,36341 & V & 79,60853,81999$\mid$38649,43867,83719 & X\\
1801,2329,7122$\mid$4821,5804,6563 & $\ast$ & 2817,26419,35873$\mid$16279,19753,36573 & V & 2766,71251,80615$\mid$26379,62095,83854 & V\\
571,4610,7095$\mid$2174,4021,7143 & V & 1259,30612,34973$\mid$19777,20225,36900 & S & 573,79747,81986$\mid$9022,77163,83941 & V$^{\mathrm{q}}$\\
2676,4985,7171$\mid$2775,4916,7181 & V$^{\mathrm{q}}$ & 6193,28354,36065$\mid$19283,19870,37099 & V & 27529,68900,82863$\mid$32617,65060,84111 & S\\
3307,6566,6891$\mid$4186,5499,7333 & V & 6226,26247,36673$\mid$15053,21501,37198 & V & 5930,73479,77755$\mid$42449,50966,84147 & V\\
929,5614,7275$\mid$2606,4851,7415 & V$^{\mathrm{q}}$ & 3185,33435,35095$\mid$11721,28847,37285 & X & 19465,73152,81205$\mid$29873,65808,84269 & S\\
1000,6154,7385$\mid$1574,5936,7463 & X & 15871,34011,34843$\mid$20241,28499,37427 & X & 11828,73297,80001$\mid$30884,62043,84317 & V\\
1217,5539,7424$\mid$2743,4784,7541 & V & 1642,34287,35929$\mid$7725,31757,37430 & V & 30674,48355,84225$\mid$37071,43309,84398 & V\\
104,6823,6877$\mid$3352,5021,7577 & V & 21387,31496,36707$\mid$25784,26683,37683 & V & 214,15047,84399$\mid$36061,73731,76382 & $\ast$\\
2837,6877,7356$\mid$3156,6487,7577 & V & 1277,24749,37503$\mid$10475,22033,37755 & V & 9319,67580,81975$\mid$37453,52539,84916 & S\\
815,6350,7499$\mid$1714,6017,7621 & V & 6725,30336,36481$\mid$18905,22416,37901 & V$^{\mathrm{q}}$ & 14282,52359,84703$\mid$22235,49083,84950 & V\\
2949,6107,7519$\mid$4493,4751,7731 & V & 16885,32915,35844$\mid$24324,25003,37901 & X & 10025,69361,81696$\mid$36415,55001,85056 & V$^{\mathrm{q}}$\\
4887,6479,7604$\mid$5435,5851,7740 & V$^{\mathrm{7}}$ & 16161,30865,36878$\mid$20861,26478,37915 & X & 29450,74251,82822$\mid$58805,64136,85108 & $\ast$\\
1258,4993,7791$\mid$1603,4874,7803 & V$^{\mathrm{q}}$ & 9299,25602,37751$\mid$12523,23874,37951 & V & 4443,79388,84619$\mid$8577,78100,85495 & V\\
3463,4485,7865$\mid$3797,4191,7873 & V & 705,36671,36776$\mid$11820,35111,38039 & $\ast$ & 28487,72150,81569$\mid$45851,56970,85573 & V\\
86,6473,7641$\mid$2609,5583,7894 & V & 1049,29024,38269$\mid$12913,30100,37957 & $\ast$ & 36439,75254,81003$\mid$48661,61942,85719 & V\\
1128,5779,7765$\mid$3032,4835,7899 & V & 771,35758,37517$\mid$7003,33573,38866 & V$^{\mathrm{q}}$ & 2696,77315,83378$\mid$42755,71434,86212 & $\ast$\\
2387,5589,7921$\mid$3189,5071,7987 & V & 6587,31148,37739$\mid$15281,26308,38887 & V & 15031,69012,84433$\mid$28163,62364,86227 & V$^{\mathrm{q}}$\\
3217,7388,7479$\mid$3917,6429,8012 & V & 9607,24727,38706$\mid$17874,19037,38987 & V & 8829,55886,85571$\mid$28991,47406,86231 & V\\
452,6959,7677$\mid$2428,6113,8019 & V$^{\mathrm{q}}$ & 3012,33541,37199$\mid$13348,28611,39001 & V$^{\mathrm{q}}$ & 1600,59013,85846$\mid$40480,49019,86682 & $\ast$\\
1926,5449,7943$\mid$3226,4667,8019 & V$^{\mathrm{q}}$ & 6904,24981,39673$\mid$12919,22104,39877 & V & 25481,76368,79331$\mid$28461,52423,86764 & $\ast$\\
59,7673,7908$\mid$907,7415,8100 & V$^{\mathrm{q}}$ & 5793,28627,39269$\mid$16285,23167,39915 & V & 9829,61278,85429$\mid$35874,48307,86771 & V\\
359,7060,7506$\mid$4220,4761,8114 & X & 6331,32475,39026$\mid$13714,28705,40071 & V$^{\mathrm{q}}$ & 13878,56705,86533$\mid$21995,53553,86858 & V\\
3307,6929,7787$\mid$4733,5533,8159 & V & 10533,34541,39860$\mid$11516,33865,40167 & S & 21627,66418,84811$\mid$44407,50271,87022 & V$^{\mathrm{q}}$\\
600,6338,7925$\mid$4162,4363,8184 & X & 8935,28742,40071$\mid$16611,24230,40603 & V$^{\mathrm{q}}$ & 8757,78649,79552$\mid$35248,61439,87027 & S\\
2860,6799,7853$\mid$4588,5279,8195 & V & 10371,26687,40285$\mid$17643,21931,40625 & V & 3522,67927,84469$\mid$37442,52613,87129 & V\\
8,1983,8199$\mid$2179,4077,8178 & $\ast$ & 13302,27679,40547$\mid$17173,25014,40823 & V & 22775,65587,85218$\mid$45083,49455,87202 & V\\
2653,7551,7604$\mid$3603,6449,8204 & V & 5948,33589,40335$\mid$9540,32107,40849 & S & 9187,74267,84714$\mid$24598,67435,87315 & V\\
1040,7325,7791$\mid$2656,6377,8229 & V & 7533,32599,39418$\mid$20742,23863,40909 & V$^{\mathrm{q}}$ & 10457,57158,86881$\mid$32287,46918,87641 & V\\
1750,6361,8087$\mid$3155,5558,8251 & V & 5441,34089,38900$\mid$21820,23371,41019 & V$^{\mathrm{q}}$ & 32663,80097,81772$\mid$43093,67707,87908 & V\\
1837,6365,8100$\mid$3756,5143,8303 & V$^{\mathrm{q}}$ & 8762,34801,40641$\mid$11723,33114,41299 & V & 8009,59507,87408$\mid$36576,45647,88453 & V\\
1627,6368,8349$\mid$2509,5952,8437 & V$^{\mathrm{q}}$ & 2633,29906,40673$\mid$19253,21554,41477 & V & 39103,81099,82924$\mid$48481,68715,88940 & V\\
3729,6373,8422$\mid$4691,5527,8538 & S & 6467,26836,41457$\mid$9425,25772,41565 & V & 15019,81048,88315$\mid$16685,80019,88952 & S\\
31,6982,8289$\mid$2951,5946,8567 & V$^{\mathrm{7}}$ & 8403,36284,38525$\mid$22723,25020,41581 & S & 26313,65659,87506$\mid$41019,55342,88969 & V$^{\mathrm{q}}$\\
461,7113,8198$\mid$3642,5569,8587 & S & 6978,28507,41051$\mid$19518,20851,41603 & X & 4319,43747,89008$\mid$21115,38297,89120 & X\\
814,5869,8475$\mid$3855,4274,8591 & V$^{\mathrm{q}}$ & 1060,37917,40055$\mid$8452,35211,41617 & V$^{\mathrm{q}}$ & 29775,63959,88414$\mid$37779,58370,89219 & V$^{\mathrm{q}}$\\
3387,7323,8329$\mid$4793,5997,8691 & X & 20463,35414,39967$\mid$26678,28747,41619 & V & 22553,73025,88719$\mid$25439,71343,89305 & V\\
1873,7610,8235$\mid$3782,6207,8741 & S & 7121,37812,41039$\mid$8884,36705,41695 & S & 9065,74045,85728$\mid$35707,60353,89424 & V$^{\mathrm{q}}$\\
32,5911,8673$\mid$3129,4847,8768 & V$^{\mathrm{q}}$ & 1001,29560,41976$\mid$3870,37786,38441 & $\ast$ & 26027,74836,86583$\mid$38333,65484,89537 & S\\
117,5753,8749$\mid$2435,5115,8807 & V & 17487,34133,40741$\mid$26067,26081,42083 & V & 14037,58940,88975$\mid$37732,45731,89847 & V\\
1041,7988,8069$\mid$4877,5164,8919 & S & 2118,28877,41621$\mid$15695,23425,42138 & V & 4201,64371,88793$\mid$40479,47279,90397 & V\\
1089,6184,8813$\mid$4189,4424,8943 & V & 843,32129,41603$\mid$18427,24589,42657 & V & 2837,83841,87388$\mid$16137,78724,90643 & V\\
1483,7241,8592$\mid$4512,5279,8957 & V$^{\mathrm{q}}$ & 10431,32051,42493$\mid$12891,30763,42769 & V & 23463,61751,90368$\mid$35527,54464,91113 & V$^{\mathrm{q}}$\\
1380,7075,8653$\mid$4332,5273,8959 & V$^{\mathrm{q}}$ & 6271,26792,42611$\mid$12191,24344,42797 & V & 733,76751,85800$\mid$48712,50739,91135 & S\\
925,7605,8608$\mid$3547,6227,9024 & V$^{\mathrm{q}}$ & 13910,29185,42431$\mid$19274,25349,42797 & V & 35531,82222,85147$\mid$46969,68978,91153 & V\\
3083,8133,8447$\mid$4337,6813,9043 & V & 137,41474,42291$\mid$3202,40601,43011 & V$^{\mathrm{q}}$ & 16349,81967,85953$\mid$32407,70515,91385 & V\\
767,8021,8454$\mid$3727,6309,9094 & V & 15527,27669,42914$\mid$17581,26209,43038 & V & 5930,57159,91205$\mid$16371,54737,91414 & V\\
1683,2524,9187$\mid$5597,7974,8243 & $\ast$ & 7159,31230,42419$\mid$19275,24254,43199 & V$^{\mathrm{q}}$ & 13880,70225,88941$\mid$47533,48879,91576 & S\\
365,6912,9025$\mid$4393,4944,9253 & V$^{\mathrm{q}}$ & 6805,35541,41177$\mid$22665,24979,43213 & V & 27407,76350,88157$\mid$47618,60057,92075 & S\\
279,8390,8909$\mid$2039,7725,9274 & V$^{\mathrm{q}}$ & 8292,37967,40121$\mid$20715,28660,43237 & S & 29861,66023,91071$\mid$40517,58519,92079 & V\\
262,6965,9075$\mid$4343,5047,9306 & V$^{\mathrm{q}}$ & 8826,29257,42971$\mid$14215,26571,43270 & V & 7456,59573,91607$\mid$28337,51824,92237 & V\\
691,7745,9048$\mid$3768,6269,9425 & S & 9552,21673,43402$\mid$33426,34690,39241 & $\ast$ & 38830,65203,92285$\mid$40681,63758,92497 & V\\
207,8429,8801$\mid$4061,6423,9529 & V & 2388,38129,41483$\mid$12692,33663,43429 & V$^{\mathrm{q}}$ & 1191,59969,91993$\mid$23639,54249,92513 & V\\
1619,7497,9452$\mid$3353,6627,9644 & S & 16371,31037,43639$\mid$18901,29177,43899 & V & 12541,87337,91344$\mid$15168,85451,92719 & V\\
3911,7646,9513$\mid$5598,6151,9751 & V & 10279,36713,43714$\mid$12413,35486,44171 & V & 39533,69719,91509$\mid$48635,61891,92745 & V\\
3187,7431,9946$\mid$3911,6950,10035 & V & 8146,38259,43433$\mid$11835,36206,44335 & V & 1003,57448,92789$\mid$4024,57293,92803 & V\\
919,6910,9915$\mid$3714,5689,10037 & V & 13689,32591,43817$\mid$19545,28529,44425 & V & 21971,40058,92763$\mid$28373,35706,92803 & X\\
298,8131,9793$\mid$3433,6965,10090 & V & 8203,35438,43011$\mid$21717,26734,44573 & V$^{\mathrm{q}}$ & 61713,83389,89534$\mid$69193,73214,92901 & V\\
3839,7884,9899$\mid$5676,6311,10141 & V & 7353,32761,43724$\mid$21029,24573,44644 & V & 7193,68896,90753$\mid$46609,47168,92937 & V$^{\mathrm{q}}$\\
867,9496,9679$\mid$2159,8744,10173 & V & 2307,28687,44587$\mid$11483,25997,44817 & V & 17616,71401,90613$\mid$49344,49949,93217 & V$^{\mathrm{q}}$\\
7979,9191,10023$\mid$8421,8609,10177 & V & 279,42919,44122$\mid$4661,41606,45123 & V$^{\mathrm{q}}$ & 23099,86424,87007$\mid$33317,75944,93249 & V\\
481,6928,10323$\mid$3680,5707,10425 & V & 14480,37059,44015$\mid$19657,33051,45184 & S & 6805,70547,91140$\mid$36553,57399,93268 & V$^{\mathrm{q}}$\\
3829,6543,10456$\mid$4699,5880,10495 & S & 723,35723,44266$\mid$18695,28345,45642 & V & 22033,85319,90548$\mid$27427,80572,93379 & X\\
7202,9943,10309$\mid$7499,9337,10658 & V & 5716,39781,43397$\mid$16111,33929,45692 & V & 4300,60745,92943$\mid$27453,53252,93581 & V\\
1955,7307,10560$\mid$4723,5664,10693 & V$^{\mathrm{q}}$ & 1868,30071,45467$\mid$12833,26732,45779 & V & 29803,72165,91400$\mid$50643,55667,93736 & V\\
2873,7071,10694$\mid$4589,5949,10778 & V & 6068,33005,45065$\mid$18907,26417,45844 & V & 3850,73947,92189$\mid$35469,61237,94730 & V\\
841,9449,9771$\mid$3321,3881,10789 & $\ast$ & 3475,39396,43333$\mid$19135,31052,45951 & V$^{\mathrm{q}}$ & 2093,81404,90301$\mid$33425,68279,94900 & S\\
1366,9323,10785$\mid$1775,9174,10853 & S & 7099,40220,44517$\mid$13015,36943,45996 & V & 17829,74012,95033$\mid$55407,80776,91693 & $\ast$\\
2713,6878,10758$\mid$3306,5174,10855 & $\ast$ & 7275,36206,44471$\mid$22510,26791,46011 & V$^{\mathrm{q}}$ & 10699,75459,91724$\mid$43121,57711,95036 & V\\
4841,10167,10223$\mid$5785,8775,10993 & V & 15142,34129,45294$\mid$25366,25937,46146 & X & 2549,67403,93491$\mid$42469,49363,95131 & V\\
2722,7755,10885$\mid$4299,6818,11003 & X & 933,42458,44759$\mid$8538,39829,46343 & V$^{\mathrm{q}}$ & 7919,78382,91393$\mid$37423,64046,95167 & V\\
4829,6389,11028$\mid$5583,5711,11044 & V & 2043,39094,45113$\mid$12207,35594,46387 & V & 30473,66454,95579$\mid$36970,62245,96119 & V\\
2505,10177,10870$\mid$2843,9878,11061 & V & 7433,41219,44142$\mid$15183,36299,46418 & X & 28361,85017,92517$\mid$37249,77163,96177 & X\\
2803,4973,11231$\mid$3037,4829,11233 & X & 12330,29513,46135$\mid$21846,22703,46463 & V & 8581,82883,89994$\mid$52369,54634,96513 & V\\
1687,8161,11052$\mid$4355,6812,11235 & V & 1188,33529,45737$\mid$22093,23547,46636 & V & 23867,65657,95844$\mid$38455,56868,96715 & V$^{\mathrm{q}}$\\
1027,7454,11253$\mid$3102,6739,11323 & V$^{\mathrm{q}}$ & 1808,6628,46641$\mid$35279,38128,41748 & $\ast$ & 9637,64574,95679$\mid$39075,50306,96745 & V\\
1505,10285,10404$\mid$4853,7929,11396 & S & 11843,37751,46194$\mid$15119,35790,46795 & V & 10817,67714,95409$\mid$44834,49011,96917 & V\\
699,8257,11360$\mid$2416,7815,11437 & X & 1294,41483,43953$\mid$16178,34615,46845 & X & 10452,81911,93613$\mid$31683,71788,97081 & V\\
902,10591,10947$\mid$2618,9689,11493 & V & 3913,35799,46082$\mid$17891,29637,47138 & V & 914,73065,94691$\mid$42671,55275,97106 & V$^{\mathrm{q}}$\\
3967,6691,11469$\mid$5009,5893,11499 & V & 19531,43158,45007$\mid$22445,39210,47207 & V & 1765,60107,97164$\mid$4623,59929,97180 & V\\
71,11028,11321$\mid$1181,10692,11579 & V$^{\mathrm{q}}$ & 28761,42692,44993$\mid$32748,37019,47237 & V & 3652,65071,96387$\mid$31597,55457,97284 & V$^{\mathrm{q}}$\\
626,10267,11157$\mid$3117,9230,11635 & V & 8717,41617,43524$\mid$26953,27164,47307 & S & 31599,89623,91211$\mid$40641,78937,97301 & V\\
307,8391,11483$\mid$5645,5787,11705 & V$^{\mathrm{7}}$ & 19788,36247,46733$\mid$26028,30817,47563 & X & 207,94774,96283$\mid$5942,93179,97647 & V$^{\mathrm{q}}$\\
2075,10357,10836$\mid$5345,7959,11708 & S & 30377,38955,47170$\mid$32322,36757,47639 & V & 20883,78194,94457$\mid$44082,63167,97669 & V\\
1432,7911,11671$\mid$3729,6961,11768 & V & 9883,37077,46336$\mid$22208,29195,47685 & V$^{\mathrm{q}}$ & 21739,86157,92374$\mid$40609,71889,98038 & V\\
335,7894,11661$\mid$3926,6659,11775 & V$^{\mathrm{q}}$ & 8913,37907,46009$\mid$23679,28247,47693 & V$^{\mathrm{7}}$ & 25770,79738,94309$\mid$49253,62270,98046 & X\\
1915,9668,11265$\mid$6227,6777,11804 & V & 20511,43249,44714$\mid$26029,36406,47829 & V & 21595,71815,96812$\mid$44581,57388,98567 & S\\
6689,10287,11348$\mid$8067,8644,11813 & V & 15217,33346,47337$\mid$24123,26597,47906 & V & 10197,72194,96697$\mid$40578,57431,98597 & V\\
1028,10655,11031$\mid$6235,7221,12052 & S & 11779,35808,47081$\mid$20539,30271,47952 & V$^{\mathrm{q}}$ & 26295,83780,95369$\mid$38523,74804,98621 & S\\
1355,9908,11749$\mid$3617,8924,12055 & S & 11923,34881,47882$\mid$14651,33462,48137 & V & 163,66452,97591$\mid$35276,54427,98657 & V\\
2003,9072,12041$\mid$5893,6720,12305 & V & 15766,41649,45853$\mid$24813,33569,48406 & V & 9693,85051,92936$\mid$52989,57208,99419 & V\\
1229,10105,11940$\mid$4119,8804,12317 & S & 7111,36907,47952$\mid$16349,32657,48768 & V$^{\mathrm{q}}$ & 42415,75147,98794$\mid$46250,71961,99443 & S\\
88,10103,11961$\mid$4175,8657,12360 & V & 15591,45787,47338$\mid$17066,43663,48813 & X & 3529,37172,99490$\mid$34952,76364,95785 & $\ast$\\
8781,10913,12281$\mid$9587,9919,12519 & V & 643,45463,47394$\mid$7313,43294,48843 & V$^{\mathrm{q}}$ & 6352,85793,95421$\mid$32000,74437,99705 & V$^{\mathrm{q}}$\\
2069,11157,11812$\mid$4425,9580,12527 & V & 457,44125,44970$\mid$19178,34619,49023 & V &  & \\
65,11385,11843$\mid$3487,9987,12569 & V & 5745,41570,46117$\mid$25182,29129,49043 & V &  & \\

\end{longtable}
\end{center}

\bibliographystyle{amsplain}
\bibliography{refs}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{ALT}
Michela Artebani, Antonio Laface, and Damiano Testa, \emph{On {B}\"uchi's {K3}
  surface}, Math. Z. \textbf{278} (2014), no.~3--4, 1113--1131, DOI
  10.1007/s00209-014-1348-9; arXiv:1212.1426.

\bibitem{Baragar2003b}
Arthur Baragar, \emph{Canonical vector heights on algebraic {K3} surfaces with
  {P}icard number two}, Canad. Math. Bull. \textbf{46} (2003), no.~4, 495--508.

\bibitem{Baragar2003}
\bysame, \emph{Orbits of curves on certain {K3} surfaces}, Compos. Math.
  \textbf{137} (2003), no.~2, 115--134.

\bibitem{Baragar2004}
\bysame, \emph{Canonical vector heights on {K3} surfaces with {P}icard number
  three---an argument for nonexistence}, Math. Comp. \textbf{73} (2004),
  no.~248, 2019--2025.

\bibitem{Baragar2011}
\bysame, \emph{The ample cone for a {K3} surface}, Canad. J. Math. \textbf{63}
  (2011), no.~3, 481--499.

\bibitem{BaragarMcKinnon2010}
Arthur Baragar and David McKinnon, \emph{{K3} surfaces, rational curves, and
  rational points}, J. Number Theory \textbf{130} (2010), no.~7, 1470--1479.

\bibitem{BaragarVanLuijk2007}
Arthur Baragar and Ronald van Luijk, \emph{{K3} surfaces with {P}icard number
  three and canonical vector heights}, Math. Comp. \textbf{76} (2007),
  1493--1498.

\bibitem{BHT2011}
Fedor Bogomolov, Brendan Hassett, and Yuri Tschinkel, \emph{Constructing
  rational curves on {K3} surfaces}, Duke Math. J. \textbf{157} (2011), no.~3,
  535--550.

\bibitem{BogomolovTschinkel2000}
Fedor Bogomolov and Yuri Tschinkel, \emph{Density of rational points on
  elliptic {K3} surfaces}, Asian J. Math. \textbf{4} (2000), 351--368.

\bibitem{BogomolovTschinkel2005}
\bysame, \emph{Rational curves and points on {K3} surfaces}, Amer. J. Math.
  \textbf{127} (2005), no.~4, 825--835.

\bibitem{Borcherds1987}
Richard Borcherds, \emph{Automorphism groups of {L}orentzian lattices}, J.
  Algebra \textbf{111} (1987), 133--153.

\bibitem{Borcherds1998}
Richard~E. Borcherds, \emph{Coxeter groups, {L}orentzian lattices, and {K3}
  surfaces}, Int. Math. Res. Not. IMRN \textbf{1998} (1998), no.~19,
  1011--1031.

\bibitem{BrandhorstMezzedimi2022}
Simon Brandhorst and Giacomo Mezzedimi, \emph{Borcherds lattices and {K3}
  surfaces of zero entropy}, arXiv:2211.09600, 2022.

\bibitem{BrandhorstShimada2022b}
Simon Brandhorst and Ichiro Shimada, \emph{Automorphism groups of certain
  {E}nriques surfaces}, Found. Comput. Math. \textbf{22} (2022), no.~5,
  1463--1512.

\bibitem{BrandhorstShimada2022}
\bysame, \emph{Borcherds' method for {E}nriques surfaces}, Michigan Math. J.
  \textbf{71} (2022), no.~1, 3--18.

\bibitem{Bremner1981fifth}
Andrew Bremner, \emph{A geometric approach to equal sums of fifth powers}, J.
  Number Theory \textbf{13} (1981), 337--354.

\bibitem{Bremner1981}
\bysame, \emph{A geometric approach to equal sums of sixth powers}, Proc.
  London Math. Soc. (3) \textbf{43} (1981), 544--581.

\bibitem{BLvL2020}
Martin Bright, Adam Logan, and Ronald van Luijk, \emph{Finiteness results for
  {K3} surfaces over arbitrary fields}, European J. Math. \textbf{6} (2020),
  no.~2, 336--366, arXiv:1810.04905.

\bibitem{Brudno1969}
Simcha Brudno, \emph{Some new results on equal sums of like powers}, Math.
  Comp. \textbf{23} (1969), 877--880.

\bibitem{Brudno1970}
\bysame, \emph{On generating infinitely many solutions of the {D}iophantine
  equation {$A^6+B^6+C^6=D^6+E^6+F^6$}}, Math. Comp. \textbf{24} (1970),
  453--454.

\bibitem{Brudno1976}
\bysame, \emph{Triples of sixth powers with equal sums}, Math. Comp.
  \textbf{30} (1976), 646--648.

\bibitem{BK1974}
Simcha Brudno and Irving Kaplansky, \emph{Equal sums of sixth powers}, J.
  Number Theory \textbf{6} (1974), 401--403.

\bibitem{CEP1971}
J.~W.~S. Cassels, W.~J. Ellison, and A.~Pfister, \emph{On sums of squares and
  on elliptic curves over function fields}, J. Number Theory \textbf{3} (1971),
  125--149.

\bibitem{Charles2013}
Fran\c{c}ois Charles, \emph{The {T}ate conjecture for {K3} surfaces over finite
  fields}, Invent. Math. \textbf{194} (2013), 119--145.

\bibitem{GPTstudy}
{ChatGPT (OpenAI)}, \emph{The arithmetic of a sextic: independent study of
  draft v5; and final research report}, 2026, Two unpublished reports with
  programs, prepared for A. Amit, December 2026.

\bibitem{CGL2022}
Xi~Chen, Frank Gounelas, and Christian Liedtke, \emph{Curves on {K3} surfaces},
  Duke Math. J. \textbf{171} (2022), no.~16, 3283--3362.

\bibitem{Choudhry1994}
Ajai Choudhry, \emph{On equal sums of sixth powers}, Indian J. Pure Appl. Math.
  \textbf{25} (1994), no.~8, 837--841.

\bibitem{Choudhry2000}
\bysame, \emph{On equal sums of sixth powers}, Rocky Mountain J. Math.
  \textbf{30} (2000), no.~3, 843--848.

\bibitem{Clemens1983}
C.~Herbert Clemens, \emph{Double solids}, Adv. in Math. \textbf{47} (1983),
  107--230.

\bibitem{Conway1983}
J.~H. Conway, \emph{The automorphism group of the $26$-dimensional even
  unimodular {L}orentzian lattice}, J. Algebra \textbf{80} (1983), 159--163.

\bibitem{Cremona}
J.~E. Cremona, \emph{Algorithms for modular elliptic curves}, second ed.,
  Cambridge University Press, Cambridge, 1997, Tables of elliptic curves over
  $\mathbb{Q}$ (files \texttt{allcurves}, \texttt{allgens}, \texttt{allisog},
  \texttt{allbsd}), \url{https://github.com/JohnCremona/ecdata}.

\bibitem{Cynk2001}
S{\l}awomir Cynk, \emph{Defect of a nodal hypersurface}, Manuscripta Math.
  \textbf{104} (2001), 325--331.

\bibitem{Cynk2016}
\bysame, \emph{Defect formula for nodal complete intersection threefolds},
  2016, arXiv:1607.08106.

\bibitem{CynkRams2011}
S{\l}awomir Cynk and S{\l}awomir Rams, \emph{Defect via differential forms with
  logarithmic poles}, Math. Nachr. \textbf{284} (2011), arXiv:0909.4655. Issue
  and pages not checked.

\bibitem{Degtyarev2019}
Alex Degtyarev, \emph{Lines on smooth polarized {K3}-surfaces}, Discrete
  Comput. Geom. \textbf{62} (2019), 601--648.

\bibitem{Delorme1992}
Jean-Jo{\"e}l Delorme, \emph{On the {D}iophantine equation
  {$x_1^6+x_2^6+x_3^6=y_1^6+y_2^6+y_3^6$}}, Math. Comp. \textbf{59} (1992),
  no.~200, 703--715.

\bibitem{Desboves1879}
A.~Desboves, \emph{M\'emoire sur la r\'esolution en nombres entiers de
  l'\'equation {$aX^m+bY^m=cZ^n$}}, Nouv. Ann. Math. (2) \textbf{18} (1879),
  265--279, 398--410, 433--444, 481--499, Title not checked against the
  original.

\bibitem{Dickson}
Leonard~Eugene Dickson, \emph{History of the theory of numbers. {V}ol. {II}:
  {D}iophantine analysis}, Chelsea Publishing Co., New York, 1952, Reprint of
  the 1920 edition; Ch. XXII, p. 637.

\bibitem{Dolgachev2008}
Igor~V. Dolgachev, \emph{Reflection groups in algebraic geometry}, Bull. Amer.
  Math. Soc. (N.S.) \textbf{45} (2008), no.~1, 1--60.

\bibitem{GPTcert}
{Dot (ChatGPT agent, OpenAI)}, \emph{Exact geometry of a nodal sextic on
  {C}houdhry's {K3} surface: independent certification}, 2026, Unpublished note
  with a verification program, prepared for A. Amit, 14 December 2026.

\bibitem{GPTmin}
\bysame, \emph{Minimum degree on {C}houdhry's {K3} surface; with: Picard rank
  and rational sections of {C}houdhry's {K3} surface; {C}houdhry's sextic
  surface: no nontrivial rational curves in a pencil fibre}, 2026, Three
  unpublished notes with verification programs, prepared for A. Amit, 14
  December 2026.

\bibitem{GPTjac}
\bysame, \emph{The third {C}houdhry {J}acobian has rank one}, 2026, Unpublished
  note with verification programs, prepared for A. Amit, 14 December 2026.

\bibitem{GPTthird}
\bysame, \emph{The third {C}houdhry pencil and real density}, 2026, Unpublished
  note with verification programs, prepared for A. Amit, 14 December 2026.

\bibitem{Elkies1988}
Noam~D. Elkies, \emph{On {$A^4+B^4+C^4=D^4$}}, Math. Comp. \textbf{51} (1988),
  no.~184, 825--835.

\bibitem{GoreskyMacPherson}
Mark Goresky and Robert MacPherson, \emph{Stratified {M}orse theory},
  Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~14,
  Springer-Verlag, Berlin, 1988.

\bibitem{Guy}
Richard~K. Guy, \emph{Unsolved problems in number theory}, second ed.,
  Springer-Verlag, New York, 1994, Problem D1.

\bibitem{Humphreys1990}
James~E. Humphreys, \emph{Reflection groups and {C}oxeter groups}, Cambridge
  Studies in Advanced Mathematics, vol.~29, Cambridge University Press,
  Cambridge, 1990.

\bibitem{Huybrechts2016}
Daniel Huybrechts, \emph{Lectures on {K3} surfaces}, Cambridge Studies in
  Advanced Mathematics, vol. 158, Cambridge University Press, Cambridge, 2016.

\bibitem{Kani1994}
Ernst Kani, \emph{Elliptic curves on abelian surfaces}, Manuscripta Math.
  \textbf{84} (1994), 199--223.

\bibitem{Kawamata1997}
Yujiro Kawamata, \emph{On the cone of divisors of {C}alabi--{Y}au fiber
  spaces}, Internat. J. Math. \textbf{8} (1997), no.~5, 665--687.

\bibitem{Keum1997}
Jong~Hae Keum, \emph{Automorphisms of {J}acobian {K}ummer surfaces}, Compos.
  Math. \textbf{107} (1997), no.~3, 269--289.

\bibitem{KeumKondo2001}
Jonghae Keum and Shigeyuki Kond\=o, \emph{The automorphism groups of {K}ummer
  surfaces associated with the product of two elliptic curves}, Trans. Amer.
  Math. Soc. \textbf{353} (2001), no.~4, 1469--1487.

\bibitem{Kondo1989}
Shigeyuki Kond\=o, \emph{Algebraic {K3} surfaces with finite automorphism
  groups}, Nagoya Math. J. \textbf{116} (1989), 1--15.

\bibitem{Kondo1998}
\bysame, \emph{The automorphism group of a generic {J}acobian {K}ummer
  surface}, J. Algebraic Geom. \textbf{7} (1998), no.~3, 589--609.

\bibitem{KondoMukai2024}
Shigeyuki Kond\=o and Shigeru Mukai, \emph{The automorphism groups of {K}ummer
  surfaces in characteristic two and their complex analogues},
  arXiv:2412.18902, 2024.

\bibitem{Kovacs1994}
S\'andor~J. Kov\'acs, \emph{The cone of curves of a {K3} surface}, Math. Ann.
  \textbf{300} (1994), no.~4, 681--691.

\bibitem{Kuwata2007}
Masato Kuwata, \emph{Equal sums of sixth powers and quadratic line complexes},
  Rocky Mountain J. Math. \textbf{37} (2007), no.~2, 497--517.

\bibitem{Kuwata2013}
\bysame, \emph{Equal sums of sixth powers and a certain {K3} surface},
  Keizaigaku ronsan (J. Econom., Ch\=u\=o Univ.) \textbf{53} (2013), no.~5--6,
  395--404, Not seen; data as reported.

\bibitem{LPS1967}
L.~J. Lander, T.~R. Parkin, and J.~L. Selfridge, \emph{A survey of equal sums
  of like powers}, Math. Comp. \textbf{21} (1967), 446--459.

\bibitem{Lebesgue1853}
V.~A. Lebesgue, \emph{R\'esolution des \'equations biquadratiques {$z^2=x^4\pm
  2^m y^4$}, {$z^2=2^m x^4-y^4$}, {$2^m z^2=x^4\pm y^4$}}, J. Math. Pures Appl.
  (1) \textbf{18} (1853), 73--86, Title taken from the Numdam summary, not from
  the paper.

\bibitem{LieblichMaulik2018}
Max Lieblich and Davesh Maulik, \emph{A note on the cone conjecture for {K3}
  surfaces in positive characteristic}, Math. Res. Lett. \textbf{25} (2018),
  no.~6, 1879--1891.

\bibitem{Looijenga2014}
Eduard Looijenga, \emph{Discrete automorphism groups of convex cones of finite
  type}, Compos. Math. \textbf{150} (2014), no.~11, 1939--1962,
  arXiv:0908.0165.

\bibitem{Lutz1937}
{\'E}lisabeth Lutz, \emph{Sur l'\'equation {$y^2=x^3-Ax-B$} dans les corps
  {$p$}-adiques}, J. Reine Angew. Math. \textbf{177} (1937), 237--247.

\bibitem{MadapusiPera2015}
Keerthi Madapusi~Pera, \emph{The {T}ate conjecture for {K3} surfaces in odd
  characteristic}, Invent. Math. \textbf{201} (2015), 625--668.

\bibitem{Morrison1984}
David~R. Morrison, \emph{On {K3} surfaces with large {P}icard number}, Invent.
  Math. \textbf{75} (1984), 105--121.

\bibitem{Morrison1993}
\bysame, \emph{Compactifications of moduli spaces inspired by mirror symmetry},
  Journ\'ees de g\'eom\'etrie alg\'ebrique d'{O}rsay (Orsay, 1992),
  Ast\'erisque, vol. 218, 1993, pp.~243--271.

\bibitem{Nagell1935}
Trygve Nagell, \emph{Solution de quelques probl\`emes dans la th\'eorie
  arithm\'etique des cubiques planes du premier genre}, Skr. Norske Vid.-Akad.
  Oslo I (1935), no.~1, 1--25, Title and bibliographic data not checked against
  the original.

\bibitem{Namikawa1985}
Yukihiko Namikawa, \emph{Periods of {E}nriques surfaces}, Math. Ann.
  \textbf{270} (1985), 201--222.

\bibitem{Nikulin1975}
V.~V. Nikulin, \emph{Kummer surfaces}, Math. USSR Izv. \textbf{9} (1975),
  261--275.

\bibitem{Nikulin1979b}
\bysame, \emph{On factor groups of the automorphism groups of hyperbolic forms
  modulo subgroups generated by $2$-reflections}, Soviet Math. Dokl.
  \textbf{20} (1979), 1156--1158, Russian original: Dokl. Akad. Nauk SSSR 248
  (1979) 1307--1309.

\bibitem{Nikulin1980}
\bysame, \emph{Integral symmetric bilinear forms and some of their
  applications}, Math. USSR Izv. \textbf{14} (1980), 103--167.

\bibitem{Nikulin1981}
\bysame, \emph{Factor groups of groups of automorphisms of hyperbolic forms
  with respect to subgroups generated by $2$-reflections. {A}lgebro-geometric
  applications}, J. Soviet Math. \textbf{22} (1983), 1401--1475, Russian
  original: Itogi Nauki i Tekhniki, Sovrem. Probl. Mat. 18 (1981) 3--114.

\bibitem{Nikulin1984}
\bysame, \emph{Surfaces of type {K3} with finite group of automorphisms and
  {P}icard group of rank three}, Proc. Steklov Inst. Math. \textbf{165} (1985),
  131--155, Russian original: Trudy Mat. Inst. Steklov. 165 (1984) 119--142.

\bibitem{OSCAR}
{OSCAR}, \emph{{K3} surfaces \textup(functions
  \texttt{K3\_surface\_automorphism\_group},
  \texttt{borcherds\_method}\textup), in: {OSCAR} -- {O}pen {S}ource {C}omputer
  {A}lgebra {R}esearch system}, Documentation,
  \url{https://docs.oscar-system.org/stable/AlgebraicGeometry/Surfaces/K3Surfaces/},
  accessed October 2026.

\bibitem{PSS1971}
I.~I. Pjatecki{\u\i}-{\v S}apiro and I.~R. {\v S}afarevi{\v c}, \emph{A
  {T}orelli theorem for algebraic surfaces of type {K3}}, Math. USSR Izv.
  \textbf{5} (1971), 547--588, Russian original: Izv. Akad. Nauk SSSR Ser. Mat.
  35 (1971).

\bibitem{Shimada2015}
Ichiro Shimada, \emph{An algorithm to compute automorphism groups of {K3}
  surfaces and an application to singular {K3} surfaces}, Int. Math. Res. Not.
  IMRN \textbf{2015} (2015), no.~22, 11961--12014, arXiv:1304.7427.

\bibitem{Shioda1990}
Tetsuji Shioda, \emph{On the {M}ordell--{W}eil lattices}, Comment. Math. Univ.
  St. Pauli \textbf{39} (1990), no.~2, 211--240.

\bibitem{Silverman1991}
Joseph~H. Silverman, \emph{Rational points on {K3} surfaces: a new canonical
  height}, Invent. Math. \textbf{105} (1991), 347--373.

\bibitem{Silverman}
\bysame, \emph{The arithmetic of elliptic curves}, second ed., Graduate Texts
  in Mathematics, vol. 106, Springer, Dordrecht, 2009.

\bibitem{Sterk1985}
Hans Sterk, \emph{Finiteness results for algebraic {K3} surfaces}, Math. Z.
  \textbf{189} (1985), 507--513.

\bibitem{SubbaRao1934}
K.~Subba~Rao, \emph{On sums of sixth powers}, J. London Math. Soc. \textbf{9}
  (1934), 172--173.

\bibitem{SwinnertonDyer1968}
H.~P.~F. Swinnerton-Dyer, \emph{{$A^4+B^4=C^4+D^4$} revisited}, J. London Math.
  Soc. \textbf{43} (1968), 149--151.

\bibitem{LMFDB480c4}
{The LMFDB Collaboration}, \emph{The {L}-functions and modular forms database,
  elliptic curve 480.c4 ({C}remona label 480f4)},
  \url{https://www.lmfdb.org/EllipticCurve/Q/480/c/4}, 2026, accessed November
  2026.

\bibitem{Totaro2010}
Burt Totaro, \emph{The cone conjecture for {C}alabi--{Y}au pairs in dimension
  2}, Duke Math. J. \textbf{154} (2010), no.~2, 241--263.

\bibitem{Vinberg1971}
{\`E}.~B. Vinberg, \emph{Discrete linear groups generated by reflections},
  Math. USSR Izv. \textbf{5} (1971), 1083--1119.

\bibitem{Vinberg1972}
\bysame, \emph{On groups of unit elements of certain quadratic forms}, Math.
  USSR Sb. \textbf{16} (1972), 17--35.

\bibitem{Vinberg1983}
\bysame, \emph{The two most algebraic {K3} surfaces}, Math. Ann. \textbf{265}
  (1983), 1--21.

\bibitem{Vinberg2007}
\bysame, \emph{Classification of $2$-reflective hyperbolic lattices of rank 4},
  Trans. Moscow Math. Soc. \textbf{2007} (2007), 39--66.

\bibitem{Wehler1988}
Joachim Wehler, \emph{{K3}-surfaces with {P}icard number 2}, Arch. Math.
  (Basel) \textbf{50} (1988), no.~1, 73--82.

\bibitem{Werner1987}
Jürgen Werner, \emph{Kleine {A}ufl\"osungen spezieller dreidimensionaler
  {V}ariet\"aten}, Bonner Mathematische Schriften, vol. 186, Universit\"at
  Bonn, Mathematisches Institut, Bonn, 1987.

\end{thebibliography}

\end{document}